\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[margin=25mm]{geometry}
\usepackage{indentfirst}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs,booktabs,longtable,array}
\usepackage[expansion=false]{microtype}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\usepackage{etoolbox}
\makeatletter
\patchcmd{\NR@part}{\thepart\hspace{1em}}
  {\partname~\thepart\hspace{1em}}{}
  {\PackageError{manuscript}{Could not format part contents labels}{}}
\makeatother
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\eps}{\epsilon}
\newcommand{\Rea}{\operatorname{Re}}
\newcommand{\OO}{\mathcal O}

\hypersetup{pdfauthor={Baiying Liu},pdftitle={An improved zero-free half-plane for Hecke L-functions over number fields and Quasi-Riemann Hypothesis}}
\title{An improved zero-free half-plane for Hecke\texorpdfstring{ $L$}{ L}-functions over number fields and Quasi-Riemann Hypothesis}
\makeatletter
\newcommand{\address}[1]{\gdef\@address{#1}}
\newcommand{\email}[1]{\gdef\@email{#1}}
\let\paper@author\author
\renewcommand{\author}[2][]{\paper@author{#2}}
\newcommand{\printauthorcontact}{\par\bigskip
  \begin{flushleft}\small
  \@address\\
  \href{mailto:\@email}{\texttt{\@email}}
  \end{flushleft}}
\makeatother
\author[Baiying Liu]{Baiying Liu}
\address{Department of Mathematics,
Purdue University, 
West Lafayette, IN, 47907, USA}
\email{liu2053@purdue.edu}
\date{}
\begin{document}
\maketitle
\begingroup
\makeatletter
\def\Hy@footnote@currentHref{date.note}
\makeatother
\renewcommand{\thefootnote}{}
\footnotetext{The research of the author is partially supported by the Simons Foundation Grant MPS-TSM-00006679.}
\endgroup
\begin{abstract}
In this paper, we obtain a zero-free half-plane $\Re s>B_{\rm tw}$
for every finite-order Hecke $L$-function over every number field,
where $B_{\rm tw}=0.87405850379185900499\ldots$ is an explicitly
defined algebraic number of degree six. The proof refines the
cubic-theta comparison in three parts. In Part~I, we require sufficient prime-product length
for length restoration and fix the short side of the
equal-product comparison rectangle at $1/4$. Direct and complementary
Poisson estimates give an amplified Gauss norm with an additional
prime product. Its separate applications to the numerator and the
counting detector, combined with contour displacement and successive
moment bounds, give the intermediate boundary
$B'=0.87422125049290208328\ldots$.

In Part~II, complete prime removal is permitted even when a positive
length excess remains. The no-prime moment estimate then controls
the resulting ordinary sums, and the comparison rectangle's short
side may vary. These changes remove the coupled condition on the
remaining prime length and enlarge the allowed norm widths.
The improved detector count and numerator estimate give successive
proved bounds converging to $B_{\rm ex}=0.87407284766682790777\ldots$.
We prove optimality for this specified direct, detector and
fourth-moment comparison system, retaining its geometric length
inequality while allowing the sum of the length exponents to vary.

In Part~III, selected unit primes of the additional prime product are
not extended. On the unit locus they enter the Gauss sums as a moving
cubic character, and the first length condition of the enlarged norm
becomes $A_{\max}+(4-\rho)W<1$ for $p=6\kappa\in[112/25,9/2]$
and $0\le\rho<\rho_{\max}(p)$. The twist
enlarges the returned sums. An extension of the enlarged norm to a
moving radical, with an $S$-arithmetic additive large sieve in its
terminal terms, gives these sums the prime-length bound
$z<(1/p+\alpha)G$ for $0<\alpha<\alpha_{\max}(p)$, which closes the
return estimate. Successive bounds converge to $B_{\rm tw}$, and
$\alpha_{\max}$, $\rho_{\max}$ and $B_{\rm tw}$ are extremal for the
corresponding steps. All three parts use the established theta, moment
and continuation results of the earlier QRH papers and their
general-field formulation.
\end{abstract}
\tableofcontents

\section{Introduction}
\label{nf:introduction}
In this section, we state Theorem~\ref{nf:main}, recall the earlier
bounds in Section~\ref{nf:previous}, and describe the methods of
Parts~\ref{nf:part-one}--\ref{nf:part-three} in
Sections~\ref{nf:idea}--\ref{nf:organization}. We write $\mu_n$ for the group of $n$-th roots of unity and
$\zeta_n=e^{2\pi i/n}$ for its chosen primitive root.

\subsection{The main theorem}
\label{nf:main-section}
In this subsection, we state the zero-free half-plane of
Theorem~\ref{nf:main}. Section~\ref{tw:sec:iteration} proves it
by successive moment estimates and abelian descent.

Let $B_{\rm tw}$ be the unique root in $(0.87405850,0.87405851)$ of
\begin{equation}\label{tw:eq:Bpoly}
\begin{split}
 1473552B^6+30485106B^5+82242441B^4-400709406B^3\\
 {}+471613016B^2-221603468B+36759635=0.
\end{split}
\end{equation}

This polynomial is irreducible over $\mathbb Q$, and
$B_{\rm tw}=0.874058503791859004996886237769767\ldots$.

\begin{theorem}\label{nf:main}
Let $K$ be a number field and let $\chi$ be a finite-order Hecke
character of $K$. Then $L_K(s,\chi)$ has no zeros in
$\Re s>B_{\rm tw}$. The pole of a principal character at $s=1$
is permitted. In particular,
\[
\zeta_K(s)\ne0\qquad(\Re s>B_{\rm tw},\ s\ne1).
\]

The numerical boundary is independent of $K$ and $\chi$; constants
and thresholds may depend on the fixed arithmetic data. No assertion
is made on the line $\Re s=B_{\rm tw}$.
\end{theorem}

The proof is given in Section~\ref{tw:sec:iteration}. It starts from
the boundary $B_{\rm ex}$ of Theorem~\ref{en:main}; the first further
moment step gives $0.8740587907\ldots$, and the successive steps
converge to $B_{\rm tw}$. Theorem~\ref{tw:optimal-theorem} proves
optimality for the unit-twisted comparison system with its retained
geometric length inequality.

\subsection{The exhaustion-range endpoint}
\label{nf:ex-section}
In this subsection, we record the endpoint of
Part~\ref{nf:part-two}, proved in Section~\ref{en:endpoint-section}.
Let $B_{\rm ex}$ be the unique root in $(0.87407284,0.87407285)$ of
\[
178848B^4-507168B^3+522846B^2-231405B+37099=0.
\]

This polynomial is irreducible over $\mathbb Q$, and
$B_{\rm ex}=0.8740728476668279077786693740\ldots$.

\begin{theorem}\label{en:main}
Let $K$ be a number field and let $\chi$ be a finite-order Hecke
character of $K$. Then $L_K(s,\chi)$ has no zeros in
$\Re s>B_{\rm ex}$. The pole of a principal character at $s=1$
is permitted. No assertion is made on the line $\Re s=B_{\rm ex}$.
\end{theorem}

The proof is given in Section~\ref{en:endpoint-section}. Its starting
comparison gives the rational boundary $0.87408$. The first further
moment step already gives a boundary below $0.874073$; the successive
steps converge to $B_{\rm ex}$. Theorem~\ref{en:optimal-theorem}
proves optimality for that comparison system with its retained
geometric length inequality.

\subsection{The intermediate enlarged-count endpoint}
In this subsection, we record the intermediate endpoint proved in
Section~\ref{ec:section}. Let $B'$ be the unique root in
$(0.87422125,0.87422126)$ of
\begin{equation}\label{nf:main-boundary}
 481464B^4-1308150B^3+1274868B^2-525330B+77719=0.
\end{equation}

This polynomial is irreducible over $\mathbb Q$, and
$B'=0.87422125049290208328\ldots$.

\begin{theorem}\label{ec:main}
Let $K$ be a number field and let $\chi$ be a finite-order Hecke
character of $K$. Then $L_K(s,\chi)$ has no zeros in $\Re s>B'$.
The pole of a principal character at $s=1$ is permitted. In particular,
\[
 \zeta_K(s)\ne0\qquad(\Re s>B',\ s\ne1).
\]

The boundary is independent of $K$ and $\chi$. No assertion is made
on the line $\Re s=B'$.
\end{theorem}

We use the earlier results cited in Section~\ref{nf:inputs} as
established theorems. The additional norm estimate and its applications
to the numerator and class count are proved below. Constants and
thresholds may depend on the fixed field $K$, its excluded places
and the fixed character $\chi$, including on $[K:\mathbb Q]$ and
$|D_K|$. The numerical boundary $B'$ is the same for every $K$ and $\chi$.

\indent{\it The fixed-moment endpoint}.
With the numerator-moment parameter fixed at $3/4$, the argument gives
$B_*=0.87446830769353045955\ldots$ (Theorem~\ref{jgf:main}).
This is the optimum of that comparison system
(Corollary~\ref{jgf:optimal}). Its exact definition is as follows.

Let $r_*$ be the unique root in $(9/20,23/50)$ of
\begin{equation}\label{nf:cubic}
 218582r^3-376469r^2-11376r+61560=0.
\end{equation}
Set
\begin{equation}\label{nf:boundary}
 \ell_*=
 \frac{3410r_*^2-7127r_*+2520}{2286r_*^2-5011r_*+1800},
 \qquad B_*=\frac{11}{12}-\frac{\ell_*}{4}.
\end{equation}

The remaining cubic-endpoint parameters and a closed form for $r_*$
are given in Section~\ref{jcg:section}.

\subsection{Earlier bounds and the results used here}
\label{nf:previous}
In this subsection, we recall the bounds preceding
Theorem~\ref{nf:main}. The precise earlier results used in its proof
are stated in Section~\ref{nf:inputs}; their numerical optimization
is not needed as an assumption in the new moment argument.

The cubic-theta argument of OpenAI~\cite{QRH} gives the boundary
$7/8$ over $\mathbb Q(\sqrt{-3})$ and the corresponding Dirichlet
family. Its shorter $11/12$ argument and the cyclotomic construction
are given in~\cite{QRHshort,Artin}.

In the first version of~\cite{LiuArXiv}, by 
varying the length parameters $b,\ell$, the author obtains
\[
 B_{\rm r}=\frac{34999}{40000}=0.874975,\qquad
 B_{\rm alg}=\frac{1507-2\sqrt{921}}{1653}
             =0.874957069799\ldots.
\]
Contemporaneous parameter refinements were reported by
Mermet~\cite{Mermet26}, Wei~\cite{Wei26}, and
Chakhkiev~\cite{Chakhkiev26}; see also~\cite[Section 21]{LiuArXiv}.
The two GitHub repositories report
\[
 B_{\rm MW}=\frac{4374785349}{5000000000}=0.8749570698,
\]
whereas Chakhkiev reports the conditional bound
$10937/12500=0.87496$ under the analytic estimates specified there.
These reports concern the Eisenstein-field and corresponding
Dirichlet setting, rather than arbitrary number fields.

In version 2 of~\cite{LiuArXiv}, also varying
the moment parameter, the author obtains
\[
 B_{\mathrm{new}}=0.874957019420098946\ldots.
\]
Assuming the analytic estimates of~\cite{QRH}, Xu and Sang~\cite{XS26}
replace the pointwise treatment of the reflected numerator by
an amplified average and obtain
\[
 B_{\mathrm{XS}}=\frac{8748867}{10^7}=0.8748867
\]
for the same Eisenstein-field and Dirichlet families. Newton~\cite{Newton26}
studies the associated parameter optimization and gives the certified
boundary
\[
 B_{\mathrm N}=\frac{43744332481}{50000000000}
             =0.87488664962
\]
under the analytic hypotheses and parameter restrictions specified
there. This last result is a refinement of the comparison rather
than a new mean-value estimate.

Cureton and Thorner~\cite{CT26} obtain the boundary $31/32$ for
Dedekind zeta functions and finite-order Hecke $L$-functions over
arbitrary number fields. 
Combining the averaged-numerator method of~\cite{XS26} with the
general-field metaplectic method of~\cite{CT26}, the author
obtains in~\cite{NF3}
\begin{equation}\label{nf:old-bound}
 B_\flat=0.874886647039964\ldots,
\end{equation}
where
\[
 133488B_\flat^4-376596B_\flat^3+384534B_\flat^2
                 -167541B_\flat+26231=0.
\]
Cureton and Thorner~\cite{CT26} use their general-field argument
to descend from $K(\zeta_{12})$ to $K$.
In this paper, we use the corresponding formulation in~\cite[Part III]{NF3}. These field scopes are distinct: a bound over the Eisenstein field alone does not imply the same bound over every number field.

\subsection{The methods in Parts I--III}
\label{nf:idea}
In this subsection, we compare the norm and contour arguments of
Part~\ref{nf:part-one} with the enlarged norm of
Part~\ref{nf:part-two} and its unit twist in Part~\ref{nf:part-three}.
Sections~\ref{nf:comparison}, \ref{en:scalar-section}
and~\ref{tw:sec:comparison} give the corresponding exponent estimates.

All three parts use the same cubic-theta comparison, original prime
factors and previously justified moment parameters.
Part~\ref{nf:part-one} (Sections~\ref{nf:gauss}--\ref{ec:section})
uses the fixed comparison
\[
 (m,m)\longmapsto(1/4,\,2m-1/4)
\]
and retains enough prime length for restoration after every fixing.
The amplified norm and contour displacement first give $B_*$;
successive moment bounds give $B_\natural$, and joint prime
selection in the detector gives $B'$.
Part~\ref{nf:part-two}
(Sections~\ref{en:enlarged-norm}--\ref{en:optimal}) removes the
coupling between remaining prime length and length excess, and permits
a variable comparison
\[
 (m,m)\longmapsto(t,\,2m-t).
\]

The no-prime moment controls the resulting ordinary sums even when
a positive M2 length excess remains after all prime factors have been
removed. In Part~\ref{nf:part-one}, exhaustion occurs only after the
coupled length inequality has made this excess nonpositive.
The parameter $t$ is chosen within
the reflection and exceptional-term margins. These changes enlarge
the norm domain; applying it to the detector and numerator then
gives $B_{\rm ex}$. We describe the common comparison and the two
successive norm ranges below, and then the unit twist of
Part~\ref{nf:part-three}.

Let $Z>1$ be the main scale parameter. In the smoothed cubic-theta
average $I_\eta(X,Y,Z)$ of~\cite[Section 13.2]{NF3},
$\eta$ is the fixed target Hecke character, and $X,Y$
are the two averaging lengths; $Z$ sets the smoothed norm scale
of the indices in the cubic-theta sum. We write
\[
 X=Z^{l_x},\qquad Y=Z^{l_y}.
\]

The subscripts $x,y$ refer to $X,Y$, respectively. The total
prime-product length exponent $\ell$ and balancing parameter $b$ satisfy
\[
 l_x+l_y+\ell=1,\qquad b=l_y-l_x.
\]
Write $U=Z^d$, $d>0$, for the scale of the character parameter
and $D=U^m$ for the length of an ordinary dyadic sum.
The balanced length exponents are
\[
 \begin{gathered}
 l_x=\frac{1-b-\ell}{2},\qquad
 l_y=\frac{1+b-\ell}{2},\\
 h=\frac{1+b+3\ell}{2},\qquad
 B(\ell)=\frac{11}{12}-\frac\ell4.
 \end{gathered}
\]

The endpoint character-parameter scale is $U=Z^h$.
With the other class data fixed, $\mathscr B$ groups character
parameters with fixed detector and prime-sum amplitude ranges.
If $a_{\rm det}$ is the real-part parameter in the zero-detecting
decomposition, write $\delta=2a_{\rm det}-1>0$; this parameter
is denoted by $a$ in the cited comparison.
For prime-sum factors of lengths $U^{\lambda_i}$, let $g_i$ be their
logarithmic amplitude exponents, as in Lemma~\ref{jem:amplitude}. Put
\[
 \begin{gathered}
 \sum_i\lambda_i=\mathscr L=\ell/d,\qquad 0\le g_i\le\delta/2,\\
 g=\mathscr L^{-1}\sum_i\lambda_i g_i=\delta x,\qquad0\le x\le1/2.
 \end{gathered}
\]

Thus $\delta$ describes the detector range and $x$ the normalized
mean prime-sum amplitude. The contour shift $\theta$ specifies the
numerator line $\Re w=1/2-\theta$. For the initial moment parameter
$\kappa_m=3/4$, the reference shift is $\theta_0=2\delta x/9$.
Let $\mathcal E_{\theta,\gamma}(d,m)$ be the full comparison exponent
when the contour is displaced to $\theta$ and the selected moment
saves $U^{-\gamma}$. The simultaneous estimate is
\begin{equation}\label{nf:additive-idea}
 \mathcal E_{\theta,\gamma}(d,m)-\mathcal E_{\theta_0,0}(d,m)
 =(\theta-\theta_0)\{d(1-m)-l_y\}-d\gamma.
\end{equation}

Both terms use the same dyadic sum and original prime coefficients.
The prime-product lower bounds precede differentiation of the smooth
weights.

For the fixed-moment comparison $\kappa_m=3/4$, retain the coefficient
and smooth-weight hypotheses of Theorem~\ref{jcn:norm}. On the selected
classes of Lemma~\ref{jca:taper}, assume
\[
 \frac3{10}\le\delta\le\frac35,\qquad \frac25\le x\le\frac12,
 \qquad \mathscr L\ge\frac{21}{100},\qquad
 \frac{57}{100}\le\frac{l_y}{h}\le\frac{11}{19}.
\]

Let $Q_0$ be the initial prime product and $Q_W$ a disjoint additional
prime product. For $3/8<m<1/2$, write $W>0$ for an upper bound on
the length exponent of $Q_W$ relative to $U$. The enlarged norm permits,
with strict inequalities,
\begin{equation}\label{nf:width-idea}
 W<\frac7{54}(1-2m),\qquad W<\frac{8m-3}{9}.
\end{equation}

The unused prime product has lower mean
\[
 a(\delta,x)=\delta\frac{189x-25}{139},
 \qquad 0<\gamma<\frac{a(\delta,x)W}{2}.
\]

The limiting upper length $W_{\rm cap}(m)$ and the contour are chosen
separately for each dyadic sum:
\[
 \begin{gathered}
 W_{\rm cap}(m)=\min\left\{\frac7{54}(1-2m),\frac{8m-3}{9}\right\},
 \qquad m_\theta=1-\frac{l_y}{h},\\
 \theta_*(m)=
 \begin{cases}0,&m\le m_\theta,\\ \delta/2,&m>m_\theta.\end{cases}
 \end{gathered}
\]
Under these class and geometry hypotheses, Section~\ref{nf:comparison} proves
\[
 \inf_{3/8\le m\le1/2}
 \left\{\frac{aW_{\rm cap}(m)}2+
             (\theta_*(m)-\theta_0)(m-m_\theta)\right\}
 =\Gamma_N=\frac7{108}a(\delta,x)(2l_y/h-1).
\]
Here $\Gamma_N$ is the limiting normalized gain at $m=m_\theta$.
These are limiting scalar values; the analytic estimates use strict
interior lengths. At the critical length,
\[
 d=h,\quad m=m_\theta
 \quad\Longrightarrow\quad
 h(1-m_\theta)-l_y=0,\qquad
 \mathcal E_{\theta,\gamma}-\mathcal E_{\theta_0,0}=-h\gamma.
\]

Thus the enlarged moment supplies the saving at $m_\theta$, and the
contour displacement controls the remaining lengths.

\indent{\it Origin of the limiting parameters}.
The parameters in~\eqref{nf:boundary} and~\eqref{nf:limiting-parameters}
are determined by the class for which the comparison is sharp.
With $E_\kappa$ as in~\eqref{v2:E}, define
\[
 \mathcal Q_{\kappa,b,\ell}(\delta,x)
 =E_\kappa(\delta,x)-\frac7{108}a(\delta,x)(2l_y-h).
\]

The contour contribution vanishes at $m_\theta=1-l_y/h$. The extreme amplitude is $x=1/2$. At the limiting
parameters the comparison has a double zero in $\delta$, and its
coefficient of the balancing parameter vanishes:
\begin{equation}\label{nf:critical-system}
\begin{gathered}
 \mathcal Q_{\kappa_*,b_*,\ell_*}(r_*,1/2)=0,\qquad
 \partial_\delta \mathcal Q_{\kappa_*,b_*,\ell_*}(r_*,1/2)=0,\\
 \partial_b \mathcal Q_{\kappa_*,b_*,\ell_*}(r_*,1/2)=0,\qquad
 \kappa_*=\frac56-\frac{\ell_*}{2}.
\end{gathered}
\end{equation}
Eliminating $b_*$ and $\kappa_*$ gives the cubic
\eqref{nf:cubic} and the rational formula for $\ell_*$. The
stationarity equation in $\delta$ then determines $b_*$.
Section~\ref{jcg:section} proves these identities and verifies that
all the other classes satisfy the required inequality.

The count iteration is used only to reach this boundary from strict
interior estimates. Let $B_{\rm seed}=0.874558$ denote the rational
starting bound of Theorem~\ref{jcp:theorem}. Its first combined step gives
\[
 B_1=B_*+\frac{2B_{\rm seed}-1-\kappa_*}{100}
       <B_*+1.8\cdot10^{-6}.
\]

The additional moment and contour saving supplies the principal
improvement; the subsequent iteration removes this residual gap.

Through Section~\ref{nf:fields}, the unamplified numerator moment
remains at $\kappa_m=3/4$,
supplied by the earlier $7/8$ bound. The class count may use a
separate parameter $\kappa_c$. Starting from a strict rational
bound, the iteration in Section~\ref{nf:scalar} satisfies
\[
 \kappa_c' =\kappa_*+\frac{\kappa_c-\kappa_*}{50},
 \qquad \kappa_*=2B_*-1.
\]

Every finite step has positive margins. Taking the decreasing
sequence of proved boundaries yields~\eqref{nf:boundary}.

\indent{\it Successive moment bounds}.
Fix a number field $F\supset\mu_{12}$, and let $\beta_*(F)$ be the
zero supremum defined in Section~\ref{nf:inputs}.
For $13/18\le\kappa_m\le1$, under the coefficient, exclusion,
mesh and length hypotheses of~\cite[Theorem 12.16 and Lemma 12.7]{NF3},
the zero-free hypothesis of M2 is $\beta_*(F)\le(1+\kappa_m)/2$.
Section~\ref{nf:bootstrap} therefore
puts $\kappa_m=\kappa_c=2B_n-1$, where $B_n$ is the $n$-th proved
boundary and $B_0=B_*$. With $c=1/(6\kappa_m)$,
\[
 z_0(m)=c(1-2m),\qquad \theta_0=c\,\delta x,\qquad
 W_{\rm cap}(m)=\min\Bigl\{\frac{(1-c)(1-2m)}6,\frac{8m-3}{12\kappa_m}\Bigr\}.
\]

At the extreme amplitude $x=1/2$, with $\kappa_c,b,\ell,\delta$ fixed,
the dependence of the moment contribution on $\kappa_m$ is
\[
 \frac\delta2\Bigl(\frac h2-l_y\Bigr)\frac{1+5c}{6},
 \qquad \frac h2-l_y<0 ,
\]
which decreases as $\kappa_m$ decreases. The resulting iteration
satisfies $\kappa_{n+1}-\kappa_\natural=(\kappa_n-\kappa_\natural)/50$,
and its limit is the quartic endpoint~\eqref{nf:boundary-natural}.

\indent{\it The enlarged class count}.
The preceding numerator argument leaves the earlier M2 count in place.
Section~\ref{ec:section} also inserts an additional prime product into
the counting detector. At moment parameter $\kappa$, the joint
selection of complete original factors gives
\[
 |Q_0Q_W|^2\ge U^{2g(z_S+w)-o(1)},\qquad
 z_S=\frac{1-2m}{6\kappa},\quad w<W_{\rm cap}(m;\kappa).
\]

The enlarged norm therefore replaces
\[
 A_S(m)=1-2\delta m-2gz_S(m)
 \quad\text{by}\quad
 A'_S(m)=A_S(m)-2gW_{\rm cap}(m;\kappa)_+.
\]
Balancing with M1 and the long count gives $R'_\kappa\le R_\kappa$.
At a fixed numerator moment estimate, H\"older supplies the additional
saving
\[
 \Delta_U=\frac34(R_\kappa-R'_\kappa)
 \quad\text{in the $U$-exponent},\qquad
 \Delta_Z(d)=d\Delta_U
 \quad(U=Z^d).
\]

At $d=h$, $\Delta_Z(h)=3h(R_\kappa-R'_\kappa)/4$.
The parameters of
\eqref{ec:parameters} yield
\[
 B_\natural=0.87446749650084027305\ldots,\qquad
 B'=0.87422125049290208328\ldots,
\]
and the iteration starts at $B_\natural$ with
$B_n-B'=50^{-n}(B_\natural-B')$.

\indent{\it Part II: prime exhaustion and variable comparison}.
The Part~I enlarged count above uses the width
$W_1(m)=(1-1/p)(1-2m)/6$, with $p=6\kappa$, and a comparison
short length $1/4$. Section~\ref{en:enlarged-norm} also applies
the no-prime branch of M2 when complete prime removal leaves a
positive length excess. Together with a variable comparison rectangle,
this permits
\[
\begin{gathered}
 W_o(m)=\frac{1-1/p}{5}(1-2m),\qquad
 W_j(m)=\frac{1/2+(1-3/p)(1-2m)}{p+12},\\
 W_d(m)=\min\{W_o(m),W_j(m)\}.
\end{gathered}
\]

The same joint selection is used in the detector. Its count and the
numerator gain now give $0.87408$ at fixed rational parameters.
The moment iteration of Section~\ref{en:endpoint-section} gives
$B_{\rm ex}$. Thus Part~II enlarges the allowed norm widths by
changing the restoration and comparison rectangle; the theta
identity, moment estimates and detector mechanism are retained.

\indent{\it Part III: cubic unit twists}.
Part~\ref{nf:part-three} keeps the comparison of Part~II and enlarges
the origin width of Theorem~\ref{en:variable-rectangle-norm}. For a
unit prime product $a$ with $(n,a)=1$,
\[
 \mathcal G(n,a^4h)=\overline{\chi_n(a)^4}\mathcal G(n,h)
 =\chi_n(a)^2\mathcal G(n,h).
\]
In Part~II every unit prime of $Q_W$ is extended. Instead, we keep unit
primes of total width $s$ as the cubic twist $\chi_n(a)^2$ of the
common moving character. The completed parameters and exponents change
by
\[
\begin{gathered}
 K\mapsto K-4s,\quad m_*\mapsto m_*+4s,\quad
 q_*\mapsto q_*+s,\quad M_*\mapsto M_*+5s,\\
 \mathcal R_{\rm loc}\mapsto\mathcal R_{\rm loc}+2s,\qquad
 \mathcal O_{\rm total}\mapsto\mathcal O_{\rm total}-3s.
\end{gathered}
\]
With $s=\rho w/3+\vartheta_{\rm sel}$, where
$0\le\vartheta_{\rm sel}\le\nu/1000$ is the whole-factor overshoot
of~\eqref{tw:eq:select}, the first length condition becomes
\[
 A_{\max}+4W<1\ \longrightarrow\ A_{\max}+(4-\rho)W<1 .
\]

The twist joins the moving radical of every returned sum and enlarges
its width by $5s$. With $\lambda=1+p\alpha$, the coefficient of $w$ in
the return estimate is
\[
 E_\alpha(p,\rho)=\frac{(7-5p\alpha)\rho}{18}
 -\frac{p\alpha(6-p-p\rho)}{6(p-1)} .
\]
Lemma~\ref{en:exhaustion} allows the prime width $z<G/p$, that is
$\alpha=0$, and $E_0(p,\rho)=7\rho/18>0$. Thus the twist needs a larger
prime-length bound. Appendices~\ref{tw:app:moving}--\ref{tw:app:variants}
extend Theorem~\ref{en:variable-rectangle-norm} to a moving radical,
bound its terminal terms by an $S$-arithmetic additive large sieve, and
split the returned sums by their relative gap $\gamma$ between the
centered and uncentered norms. This gives
\[
\begin{gathered}
 z<\Bigl(\frac1p+\alpha\Bigr)G\qquad
 \Bigl(\alpha<\alpha_{\max}(p)=\frac{4p-6}{p(p+24)}\Bigr),\\
 E_{\alpha_{\max}}(p,\rho)\le0\iff
 \rho\le\rho_{\max}(p)=\frac{6(p-6)(2p-3)}{p^2-193p+198}.
\end{gathered}
\]
An absolute margin from the strict first condition closes the estimate
where $E_\alpha$ vanishes.

In the comparison, only the origin width changes:
\[
\begin{gathered}
 W_o(m)=\frac{1-1/p}{5}(1-2m)\ \longrightarrow\
 \frac{1-1/p}{5-\rho}(1-2m),\\
 C(p)=\frac{p+4}{20p}\ \longrightarrow\
 \widetilde C(p)=\frac{p+4-\rho_{\max}(p)}{4p(5-\rho_{\max}(p))}.
\end{gathered}
\]
The successive bounds converge to $B_{\rm tw}$.
Lemmas~\ref{tw:lem:alpha-extremal} and~\ref{tw:lem:supremum} show that
$\alpha_{\max}$ and $\rho_{\max}$ are extremal, and
Theorem~\ref{tw:optimal-theorem} proves the optimality of $B_{\rm tw}$.
As the width constant tends to $1/4$, the boundary of this comparison
tends to $13/15$ (Section~\ref{tw:sec:proportional}).

\subsection{Optimality and organization of the proof}
\label{nf:organization}
In this subsection, we specify the optimality statements for the
successive comparison systems in Sections~\ref{nf:scalar},
\ref{nf:bootstrap}, \ref{en:optimal} and~\ref{tw:sec:optimality}, and
summarize the three parts leading to Theorem~\ref{nf:main}.

At the ordinary length $m_\theta=1-l_y/h$, the contour term vanishes:
\[
 h(1-m_\theta)-l_y=0.
\]

At $x=1/2$ one has $a(\delta,1/2)=\delta/2$. The amplitude bound and
the allowed norm width then give
\[
 h\gamma\le\frac{7\delta}{216}(2l_y-h)\qquad(x=1/2).
\]

At the critical class $(\delta,x)=(r_*,1/2)$, this is exactly the
limiting obstruction. It proves optimality for the comparison with
the stated norm domain, count estimate and moment parameter $3/4$.
It does not assert the best possible zero-free region for a field.

Section~\ref{nf:bootstrap} leaves this system: there $\kappa_m<3/4$
and the initial prime product is longer. If instead
$\kappa_c,\kappa_m\ge2B_n-1$ and the norm of Lemma~\ref{kb:norm} is used,
the same obstruction at $(\delta,x)=(r_\natural,1/2)$ gives, for the
comparison function~\eqref{kb:Q} and every $b$,
\[
 \mathcal Q_{\kappa_\natural,\kappa_\natural,b,\ell}(r_\natural,\tfrac12)
 =e_\natural(\ell-\ell_\natural),\qquad e_\natural>1,
\]
and $B_\natural$ is optimal in that system
(Theorem~\ref{kb:optimal-natural}). This statement fixes the earlier
count of Proposition~\ref{jdc:count}. The enlarged count of
Proposition~\ref{ec:count} changes that input. No optimality assertion
is made here for this intermediate enlarged-count system.
Section~\ref{en:optimal} proves the optimality of $B_{\rm ex}$ for
the exhaustion-norm comparison of Part~\ref{nf:part-two}, retaining
the geometric length inequality~\eqref{en:retained-geometry}.
Section~\ref{tw:sec:optimality} proves the optimality of $B_{\rm tw}$
for the unit-twisted comparison of Part~\ref{nf:part-three}, with the
same inequality.

Section~\ref{nf:inputs} states the common arithmetic conventions and
earlier inputs. Part~\ref{nf:part-one} consists of
Sections~\ref{nf:gauss}--\ref{ec:section}.
Sections~\ref{nf:gauss}--\ref{nf:norm} develop the local arithmetic
and amplified norm. Sections~\ref{nf:profiles}--\ref{nf:comparison} treat
the contours, class counts and combined saving.
Section~\ref{nf:scalar} gives the endpoint and its stated optimality;
Section~\ref{nf:fields} proves the boundary $B_*$ over arbitrary
fields. Section~\ref{nf:bootstrap} proves the starting boundary
$B_\natural$ and its optimality with the earlier count.
Section~\ref{ec:section} proves the enlarged count, its endpoint
inequalities and Theorem~\ref{ec:main}.

Part~\ref{nf:part-two} consists of
Sections~\ref{en:enlarged-norm}--\ref{en:optimal}.
Sections~\ref{en:enlarged-norm}--\ref{en:scalar-section} prove the
exhaustion norm, detector count and rational starting bound.
Section~\ref{en:endpoint-section} proves Theorem~\ref{en:main}, and
Section~\ref{en:optimal} proves its stated optimality.

Part~\ref{nf:part-three} consists of
Sections~\ref{tw:sec:setup}--\ref{tw:sec:proportional}.
Sections~\ref{tw:sec:setup}--\ref{tw:sec:uniform} prove the
unit-twisted norm, Theorem~\ref{tw:thm:norm}, with the bound for
returned sums of
Appendices~\ref{tw:app:moving}--\ref{tw:app:variants}.
Sections~\ref{tw:sec:comparison}--\ref{tw:sec:iteration} give the
modified comparison, its endpoint and Theorem~\ref{nf:main};
Section~\ref{tw:sec:optimality} proves Theorem~\ref{tw:optimal-theorem},
and Section~\ref{tw:sec:proportional} records the limit of the method.
Appendix~\ref{tw:app:exact} contains the exact inequalities of
Part~\ref{nf:part-three}.

\subsection*{Acknowledgments}
OpenAI Codex (GPT 6.1 Sol Medium-Ultra) and Anthropic Claude
(Opus 5.5 Medium) assisted with drafting, checking
references, the search for improved bounds, and auditing. The Lean formalization is in progress, based on the Lean files in \cite{LeanExtension} and in \cite{CTLean}.

\section{Arithmetic notation and the earlier comparison theorems}
\label{nf:inputs}
In this section, we fix the notation used in
Sections~\ref{nf:gauss}--\ref{nf:comparison} and state precisely
which earlier results are used. The new amplified norm is proved
in Section~\ref{nf:norm}; it is not included among the cited inputs.

Fix a number field $F\supset\mu_{12}$, hence totally complex, a sufficiently large finite
set $S$ of places containing the archimedean places, and let
$\OO_{F,S}$ be the ring of $S$-integers, written $\OO$, with $\OO$ principal and
self-dual for the chosen trace character. Put
\[
 q_{\mathfrak a}=N\mathfrak a,\qquad
 U_S=\OO^\times,\qquad \Gamma=U_S^6,\qquad r_F=[F:\mathbb Q]/2.
\]
Here $N\mathfrak a$ is the absolute ideal norm. For a nonzero
allowed generator $a$, $q_a$ denotes the norm of its exterior ideal,
with the factors at $S$ omitted. We use
\[
 t_+=\max\{t,0\},\qquad
 \operatorname{rad}(\mathfrak a)=\prod_{p\mid\mathfrak a}p,\qquad
 \tau(\mathfrak a)=\#\{\mathfrak d:\mathfrak d\mid\mathfrak a\}.
\]

The valuation $v_p(a)$ is the exponent of $p$ in the exterior ideal
of $a$. Elements are taken modulo $\Gamma$ with the allowed-generator and
finite-ray conventions of~\cite[Part III]{NF3}. A subscript $p$
denotes a prime ideal outside $S$. All local characters retain their
zero extensions at nonunits. Let $\Theta$ be the fixed finite group
of finite-order Hecke characters, unramified outside $S$, used in
the moment estimates. It contains all initial finite coefficient
characters and the group $\Upsilon_S$ generated by the finite
characters in the allowed-generator unit decomposition. Thus
\[
 \psi\in\Theta\ \Longleftrightarrow\ \psi\upsilon\in\Theta
 \quad(\upsilon\in\Upsilon_S),\qquad \overline\Theta=\Theta.
\]

Exceptional inducing characters are those belonging to $\Theta$.
The symbol $\mathcal U$ denotes the sixth-power-free nonunit parameters
whose associated primitive characters lie outside $\Theta$.

Sums over the arithmetic parameters retain their multiplicities.
The theta parameters are $k,u$; the dual Gauss frequencies are $h,j$.
Their norm ranges are distinct from primitive-character conductor ranges.

Length exponents are related by
\[
 U=Z^d,\qquad U^t=Z^{dt}.
\]
We write $S_{m,i}$ for an ordinary centrally normalized sum of length $U^m$,
$Q_0$ for the initial prime product, and $Q_W$ for a disjoint additional
prime product. Their exact coefficients, finite twists and independent
smooth weights are those in the moment families of~\cite{NF3}.
The canonical comparison has the same prime factors and smooth weights:
\[
 P=S_{m,1}S_{m,2}Q_0,\qquad P_c=P-P_{\rm cmp},\qquad
 (m,m)\longmapsto(1/4,2m-1/4).
\]

For the actual ordinary scales, $X_1X_2=X_{1,\rm cmp}X_{2,\rm cmp}$ exactly.
For a nonnegative weight $\mathcal W$ on the summation parameters,
$\mathfrak S_J(\mathcal W)$ denotes the finite weighted Sobolev
seminorm in the Poisson formula of~\cite[Section 8]{NF3}. The complete
Fourier measure is retained on both sides of each centered norm.
The index $J$ in $\mathfrak S_J$ is a finite derivative order;
$H\ge0$ bounds the external height and norm-twist parameters.
The local length expression also denoted by $J$ is defined in
Section~\ref{cnr:section}.

Put
\[
 \begin{aligned}
 \mathcal Z_F&=\bigcup_{\chi\ \mathrm{primitive,\ finite\ order\ over}\ F}
       \{\rho:L_F(\rho,\chi)=0,\ \rho\text{ nontrivial}\},\\
 \beta_*(F)&=\sup\bigl(\{1/2\}\cup\{\Re\rho:\rho\in\mathcal Z_F\}\bigr).
 \end{aligned}
\]
Principal poles are excluded. We use the following earlier results:
\begin{enumerate}
\item The cubic-theta coefficient formulas, reciprocal-$L$ identity,
continuation criterion for the original integral and initial $7/8$ bound
of~\cite{QRH,Artin,NF3}.
\item The inverse and ordinary moment estimates M1 and M2, together
with their full Gauss-sum form, compact-quotient Poisson formula,
reflection, common coprimality restrictions on the coefficient variables and exceptional
means, as assembled in~\cite[Sections
6--13]{NF3}.
The quadratic and cubic sieve estimates are~\cite{GL,BGL}; the
metaplectic construction is~\cite{KP,KPerr}, with the global Fourier
normalizations of~\cite{Weil64}.
\item The averaged-numerator comparison of~\cite[Section 14]{NF3}, with
\[
 \beta_*(F)\le\frac{1+\kappa}{2}\ \Longrightarrow\ \kappa_c=\kappa,
 \qquad
 \beta_*(F)\le\frac78\ \Longrightarrow\ \kappa_m=\frac34
 \quad\text{for unamplified M2}.
\]
\item The direct estimate with $B(\ell)=11/12-\ell/4$ for
$1/6\le\ell\le1/5$, the principal correction, and the final
continuation argument of~\cite{NF3}. A strict upper bound for every
remaining amplitude class gives the corresponding bound for $\beta_*(F)$.
\item The general-field transfer of the moment and continuation
arguments in~\cite[Theorem 18.2]{NF3}, and abelian descent
in~\cite[Proposition 19.1]{NF3}. All results numbered in the
cyclotomic part of that paper are used with this transfer to
$F\supset\mu_{12}$; constants may depend on the fixed field.
\end{enumerate}

\clearpage
\indent{\it The additional analytic estimates}.
The following table separates the cited estimates from the extensions
proved in this paper. The enlarged norm and contour range are
conclusions of the indicated results, rather than additional
hypotheses attributed to~\cite{NF3}.
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{.22\textwidth}>{\raggedright\arraybackslash}p{.36\textwidth}>{\raggedright\arraybackslash}p{.34\textwidth}@{}}
\toprule
Estimate & Earlier result used & Extension proved here\\\midrule
\endfirsthead
\toprule
Estimate & Earlier result used & Extension proved here\\\midrule
\endhead
\bottomrule\endfoot
Amplified norm & Full Gauss and M2 formulas,
\cite[Sections 12.7--12.8 and Appendix C.4]{NF3}
& Propositions~\ref{jtf:terminal},~\ref{jdr:return} and
Theorem~\ref{jcn:norm}: direct and complementary Poisson estimates;
Theorem~\ref{en:variable-rectangle-norm}: variable comparison lengths
and an empty remaining prime product.\\
AFE contour & The holomorphic region of~\cite[Lemma 13.10]{NF3}
& Lemmas~\ref{jwa:profiles}--\ref{jwa:contours}:
compact-strip smooth weights and $0\le\theta\le\delta/2$.\\
Smallest amplitudes & The lowest-amplitude estimate in~\cite[Proposition 14.6]{NF3}
& Lemma~\ref{jfm:floor}: the margin $1/125$ in Part~\ref{nf:part-one};
Section~\ref{en:scalar-section}: the margin $1/250$ in
Part~\ref{nf:part-two}.\\
Class count & The count and numerator average
in~\cite[Section 13.4 and Proposition 14.3]{NF3}
& Proposition~\ref{jdc:count} and
Corollaries~\ref{jdc:endpoint},~\ref{nf:count-admissions}:
separate parameters and explicit compatibility bounds;
Proposition~\ref{ec:count}: the enlarged norm in zero detection;
Proposition~\ref{en:joint-detector}: simultaneous selection in the
exhaustion range.\\
\end{longtable}

The exact full Gauss sums and the exceptional means in item (2)
are used, with their original coefficient restrictions.

\indent{\it Local estimates}.
For each norm estimate with fixed $F,S,\Theta$ and fixed arithmetic
conventions, choose the subsidiary parameters within its numerical
strict margins. Fix the required smooth-weight and Fourier orders
before the external height cutoffs and the eventual threshold.
The constants and orders may depend on these fixed arithmetic data.

\indent{\it Global continuation}.
For each finite comparison step, use the order
\[
 \begin{aligned}
 &(F,\kappa_c,\kappa_m,b,\ell,\text{strict margins})\\
 &\quad\longrightarrow
       (\text{numerical losses, steps and meshes})\\
 &\quad\longrightarrow(N_{\rm pr},\ell_i,\text{buffer }e)\\
 &\quad\longrightarrow
       (\eta,\text{final }S,\Theta,\text{arithmetic data and tests})\\
 &\quad\longrightarrow\text{internal derivative and Fourier orders}\\
 &\quad\longrightarrow
       \text{height powers, external cutoffs, tail orders and thresholds}.
 \end{aligned}
\]
Here $\eta$ is the target character and $N_{\rm pr}$ is the number of original
prime ranges. This is the order of~\cite[Remark 3.2 and Lemma 12.17]{NF3}.
In particular, the prime-length mesh is chosen independently of the
subsequent target-dependent arithmetic data.

For the step $\sigma>0$ of Section~\ref{dnu:section} and prescribed
loss $\epsilon_{\rm num}>0$, choose
\[
 0<\eta_{\rm mesh}<
 \min\left\{\eta_{\rm M2},\,\frac{\sigma}{6},
                    \frac{\epsilon_{\rm num}}{C_{\rm num}}\right\},
\]
where $\eta_{\rm M2}>0$ is the arithmetic-independent mesh of the
cited lemma and $C_{\rm num}>0$ bounds the numerical coefficients
in the selection and length-restoration losses.

The choice depends only on these losses and bounded scalar parameters.
Later sections impose further upper bounds on this same $\eta_{\rm mesh}$;
it is taken below all of them.
Take $d_{\min}=1/100$. For $U=Z^d$, $d\ge d_{\min}$, require
\[
 \max_i\ell_i\le d_{\min}\eta_{\rm mesh}
 \quad\Longrightarrow\quad
 \max_i\frac{\ell_i}{d}\le\eta_{\rm mesh}.
\]
For $d<d_{\min}$, use the small-parameter estimate
of~\cite[Section 13.5]{NF3}. After fixing the arithmetic data and
original factors, retain their weight seminorms.
For $H_N,\epsilon_N>0$ with $|\theta_N|\le H_N/\log U$,
\[
 Z\ge\exp\!\left(\frac{H_N}{d_{\min}\epsilon_N}\right)
 \ \Longrightarrow\ |\theta_N|\le\epsilon_N.
\]
Thus the fixed mesh and prime lengths suffice; the threshold may
depend on the target and finite comparison step.

For an exterior modulus $u$, the full normalized Gauss sum is
\[
 \mathcal G(u,h)=q_u^{-1/2}\sum_{a\bmod u}\chi_u(a)e(ha/u),
 \qquad \mathcal G(1,h)=1.
\]
Here $e$ is the fixed trace additive character and $\chi_u$ is the
zero-extended sextic residue character. The imprimitive local factors
and the correlation formulas are those of~\cite[Lemmas 12.9--12.10]{NF3};
in particular they are not replaced by their primitive-unit values.
Local lengths such as $c_C,d_D$ always mean logarithms of actual
ideal norms to base $U$. In the Gauss calculations, $x_{\rm aux}$ denotes the auxiliary
length removed from the initial prime product.
In the amplified norm, this auxiliary length is zero; the initial prime product is retained.

\indent{\it Local Gauss notation}.
The local and global uses of these letters are distinguished by their sections:
\[
 \begin{array}{c|c|c}
 &\text{Sections }\ref{nf:gauss}\text{--}\ref{nf:norm}
 &\text{Sections }\ref{nf:profiles}\text{--}\ref{nf:scalar}\\\hline
 h&\text{Gauss frequency}&(1+b+3\ell)/2\\
 a,b&\text{local amplifier lengths}&a(\delta,x),\ \text{balancing }b\\
 w&\text{additional prime-product exponent}&\text{complex numerator variable}\\
 T,S&\text{local principal lengths}&\text{unamplified slope }S.
 \end{array}
\]
The fixed convolution ideals $C,D$ satisfy
\[
\begin{gathered}
 \operatorname{rad}(C)=\operatorname{rad}(D)=\operatorname{rad}(CD),\\
 c_C=\log_Uq_C,\quad d_D=\log_Uq_D,\quad
 \mu_{\rm com}=\min(c_C,d_D),\qquad 0\le R+E_0\le\mu_{\rm com}.
\end{gathered}
\]
Their prime-power multiplicities may differ. Here $s$ is the fixed inner
divisor and $m_{\rm cut}$ an ordinary-length cutoff; $R$ is the primitive
common-character modulus exponent and $E_0$ the squarefree-divisor exponent
in the complementary coprimality expansion.
In the global comparisons, $R$ denotes a class-count exponent;
for the earlier count with fixed $\kappa$, $R=R_\kappa(\delta,x)$.
The symbol $D$ in $(C,D)$ denotes an ideal, whereas $D=U^m$
is an ordinary summation length. The local length excess in
Section~\ref{dnu:section} is $D_{\rm loc}$; other excesses include
$D_{\rm free}$ and the M2 excess $D$ of Lemma~\ref{en:exhaustion}.

For later use, put
\begin{equation}\label{v2:geometry}
 l_y=\frac{1+b-\ell}{2},\quad h=\frac{1+b+3\ell}{2},\quad
 l_x=\frac{1-b-\ell}{2},\quad U=Z^d,\quad
 C_0=-\frac14+\frac b6+\frac{5\ell}{4}.
\end{equation}

If $R_\kappa(\delta,x)$ is the class-count exponent defined in
Section~\ref{jdc:section}, the endpoint of the unamplified character-sum
comparison at $d=h$ is
\begin{equation}\label{v2:E}
 E_\kappa(\delta,x)=C_0+\frac\delta2+
 \delta x\left\{\ell+\frac49\left(\frac h4-\frac{l_y}{2}\right)\right\}
 -\frac{3h}{4}(1-R_\kappa(\delta,x)).
\end{equation}

When $\kappa$ is fixed, the global comparison abbreviates
$R=R_\kappa(\delta,x)$ and $E=E_\kappa(\delta,x)$.
Away from $d=h$, the full comparison exponent is affine in $d$, with slope
\[
 S=\frac{3R_\kappa+1}{4}+\frac{\theta_0}{2}-\frac{17}{50}.
\]

For $0\le m\le1/2$, the reference initial length and actual
prime-product exponent satisfy
\[
 z_0(m)=2(1-2m)/9,\qquad 0\le z\le z_0(m).
\]

For $m>1/2$, use the unamplified moment without selected prime
factors, so $z=0$. The available
prime width is $\mathscr L=\ell/d$. A numerator saving $U^{-\gamma}$
subtracts $d\gamma$ from the full exponent.

\clearpage
\part{The amplified norm and the enlarged class count}
\label{nf:part-one}

\section{Local Gauss estimates and the prime products}
\label{nf:gauss}
In this section, we prove the local estimates used in the amplified norm of Section~\ref{nf:norm}. We first count nonunit prime choices at the original frequency, then treat fixed unit primes and the common-support terms.

\subsection{A divisor bound for nonunit prime contributions}
In this subsection, we apply Cauchy before dividing the original Gauss frequency. The resulting divisor estimate is used in the local decomposition in Section~\ref{zpb:section}.

\label{dnu:section}
The labels `good' and `bad' in the local formulas denote the unit and
nonunit cases, respectively. Every prime with a nonunit Gauss contribution divides the original nonzero Gauss frequency. Counting its possible choices before dividing that frequency gives the following improvement.
The frequency $h=0$ is excluded throughout this argument.  Its
separate compact-quotient origin remains estimated by the earlier
powerful-product count; no divisor bound is applied to zero.

We retain the full normalized Gauss sums, allowed generators modulo
$\Gamma=U_S^6$, fixed finite ray-class data, Fourier measure for the complete centered coefficient sums and uniform orders of derivatives and height bounds of
\cite{NF3}.

The Gauss norms with fixed arithmetic parameters are evaluated by the
length-restoration argument of~\cite[Sections 12.7--12.8]{NF3}: the auxiliary ordinary sums
are placed in the allowed length range before M2 is applied.  No Gauss mean outside the established length range is assumed.

The length notation for prime-factor removal is
\[
\begin{array}{c|l}
 u&\text{total freely removed prime length}\\
 v&\text{actual nonunit-prime length}\\
 c&\text{fifth-power-correction length}\\
 L&\text{ordinary power-removal length}\\
 T,S&\text{principal upper/lower lengths}\\
 D_{\rm loc}&\text{length excess before restoration}.
\end{array}
\]
In particular,
\[
 0\le v\le u,\qquad L\ge v+4T,\qquad c,T,S\ge0.
\]
For the original product and the auxiliary moment, respectively, write
\[
\begin{gathered}
 z=\operatorname{length}(Q_0),\quad w=\operatorname{length}(Q_W),\quad
 A_t=2m_{\rm ord}+z+w,\\
 A=\text{coefficient-length exponent},\quad
 m=\text{parameter-range exponent},\\
 q=\text{displayed character-support exponent},\qquad M=m+q.
\end{gathered}
\]
Here $q$ includes canceled factors, and the auxiliary $m$ differs from
the ordinary length $m_{\rm ord}$ in $S_{m_{\rm ord},i}$.
The common-support contribution and inner-divisor exponents are
\[
 \begin{gathered}
 \widetilde q=q+R+E_0,\qquad B_C=(3c_C-5d_D-R)_+/6,\\
 B_D=(3d_D-5c_C-R)_+/6,\\
 s_0=\log_Uq_s,\qquad s'_0=\log_Uq_{s'},
 \end{gathered}
\]
where $s'$ is the inner divisor after the local prime removals.
Starred symbols
$A_*,M_*,q_*,m_*$ denote the resulting parameters after the local
identities; their updates are given in Section~\ref{ush:section}.
The total freely removed unit-prime length is $g_{\rm good}=u-v-c$;
the fixed valuation-zero primes have the separate length $f_0$.
The actual frequency annulus has exponent $K$, while $K_0$ is its
nominal cutoff exponent; $\delta_1\ge0$ is the support buffer and
$\Delta=K_0-K\ge-\delta_1$ records the
cutoff discrepancy. The auxiliary lengths $J,g$ are specified in
Section~\ref{cnr:section}.
The positive parameters $\sigma,\xi$ control the auxiliary step and
support margins, and $\eta_{\rm mesh}>0$ is the prime-length mesh.
The total dyadic-support error is written $\theta_N=O(1/\log U)$.

The symbol $D_{\rm loc}$ never includes a second use of the favorable
$-d_D$ term already included in the earlier argument's $J,g$ inequality.

\subsubsection{Cauchy's inequality with a divisor bound}
\label{dnu:cauchy-sub}
In this subsubsection, we prove the finite Cauchy inequality of
Lemma~\ref{dnu:graph} and apply it to nonunit-prime divisors. The
resulting divisor bound is used for the local Gauss sums in
Section~\ref{dnu:local-sub}.

\begin{lemma}[Cauchy's inequality for restricted finite sums]\label{dnu:graph}
Let $\mathcal H,\mathcal B$ be finite sets, let
$\mathcal B(h)\subset\mathcal B$ satisfy
$\#\mathcal B(h)\le N_{\mathcal B}$, and let $c_b,Z_b(h)$ be arbitrary
complex numbers.  Then
\begin{equation}\label{dnu:graph-ineq}
 \sum_{h\in\mathcal H}
   \left|\sum_{b\in\mathcal B(h)}c_bZ_b(h)\right|^2
 \le N_{\mathcal B}\sum_{b\in\mathcal B}|c_b|^2
       \sum_{\substack{h\in\mathcal H\\b\in\mathcal B(h)}}|Z_b(h)|^2.
\end{equation}
No common function $Z_b$ or common change of variable across $b$
is required.
\end{lemma}
\begin{proof}
For each original $h$, Cauchy's inequality gives
\[
 \left|\sum_{b\in\mathcal B(h)}c_bZ_b(h)\right|^2
 \le\#\mathcal B(h)\sum_{b\in\mathcal B(h)}|c_bZ_b(h)|^2
 \le N_{\mathcal B}\sum_{b\in\mathcal B(h)}|c_b|^2|Z_b(h)|^2.
\]
Sum over $h$ and interchange the finite sums:
\[
 \sum_h\sum_{b\in\mathcal B(h)}|c_b|^2|Z_b(h)|^2
 =\sum_b|c_b|^2\sum_{h:\,b\in\mathcal B(h)}|Z_b(h)|^2.
\]
\end{proof}

The order is
\[
 \text{Cauchy at fixed }h\quad\longrightarrow\quad
 \sum_{h,b}\quad\longrightarrow\quad\text{frequency division}.
\]
The coefficient squares therefore carry no unrestricted count of $b$.

\begin{lemma}[Divisor bound for the nonunit prime choices]
\label{dnu:divisors}
Fix the removed factor positions and their unit, nonunit and fifth-power-correction
pattern.  On the original bounded frequency range, the
number of actual nonunit-prime tuples and their allowed ordinary
valuation/allocation data is at most
\[
 \tau(\mathfrak h)^{C_N}(1+\log q_h)^{C_N}
       \ll_\eps U^\eps(1+H)^C.
\]
Here $\mathfrak h$ is the exterior ideal of the original nonzero
frequency $h$, $N$ is the number of factors in the fixed original list, and all
constants have the uniformity and order of choices specified in Section~\ref{nf:inputs}.
\end{lemma}
\begin{proof}
For each actual nonunit prime, $p\mid\mathfrak h$. The full local table gives
\[
 \begin{array}{c|c}
 \text{local character}&\text{ordinary multiplicity}\\\hline
 \text{nonprincipal or lower principal}&r=v_p(h)\ge1\\
 \text{upper principal}&r+1\le v_p(h),\quad r\equiv5\pmod6.
 \end{array}
\]
Disjoint prime ranges determine the factor positions. Allocating each
$r$ between the two ordinary factors therefore gives, for fixed $N$,
\[
 \#\{\text{bad-prime tuples and allocations at }h\}
 \ll_N\tau(\mathfrak h)^{C_N}(1+\log q_h)^{C_N}.
\]

The fixed generator and unit classes change only the constant.
Whole frequency dyads are retained before logarithmic Fourier separation,
as in~\cite[Section 12.7.1]{NF3}. Their cutoff satisfies
\[
 q_h\ll T_{\rm sec}U^{\xi/2}
 \ll U^{C_{\rm cut}}(1+H)^{A_{\rm cut}},
\]
where $T_{\rm sec}$ is the supremum of the nominal frequency scale
in the fixed outer sector, and $C_{\rm cut},A_{\rm cut}$ are fixed independently of
the later Fourier coordinate. The ideal divisor bound, with a
sufficiently small exponent, therefore gives
\[
 \tau(\mathfrak h)^{C_N}(1+\log q_h)^{C_N}
 \ll_\epsilon U^\epsilon(1+H)^C.
\]

For the weighted Fourier estimates one may also use the larger
frequency majorant, where $\boldsymbol\nu$ is the Fourier coordinate
and $K_*,B$ are fixed polynomial-growth exponents,
\[
 q_h\ll U^{K_*}(1+\|\boldsymbol\nu\|)^B(1+H)^B
 \quad\Longrightarrow\quad
 \tau(\mathfrak h)^{C_N}(1+\log q_h)^{C_N}
 \ll_\epsilon U^\epsilon(1+\|\boldsymbol\nu\|)^{C_\epsilon}(1+H)^{C_\epsilon}.
\]

Choose the small divisor exponent after fixing $N$, and the required
weighted Fourier order before integration and external heights.
This preserves the original weighted measure; no uniform unweighted
bound over all $\boldsymbol\nu$ is required.
\end{proof}

\subsubsection{Local Gauss sums and the Fourier measure}
\label{dnu:local-sub}
In this subsubsection, we apply the divisor estimate of
Section~\ref{dnu:cauchy-sub} before changing the nonunit-prime
frequency. The resulting exponent is computed in
Section~\ref{dnu:exponent-sub}.

Fix the original common $C,D,s$, finite ray components and Fourier
coordinates for the complete coefficient sums before extracting
primes. First process every removed $p\mid s$ with its divisor
bound; the remaining base condition is $s'\mid n$. If that step
divides the frequency by $B_s$, write $h=h_{\rm initial}/B_s$.
The free nonunit primes avoid $B_s$, so
\[
 p\text{ free bad}\quad\Longrightarrow\quad
 p\mid h\ \Longleftrightarrow\ p\mid h_{\rm initial}.
\]
Classify the remaining free positions as unit, nonunit or fifth-power
correction positions. Fix correction indices first; their $P^{-1}$
weights have absolute coefficient mass $\ll U^\epsilon$.
No nonunit-prime-dependent frequency division precedes Cauchy.

For an actual nonunit prime put $r=v_p(n)$. The full local table is
\[
\begin{array}{c|c|c|c}
\text{branch}&\text{condition at }h&\text{division}&
 \text{relative squared factor}\\\hline
6\nmid r+1&r\ge1,\ v_p(h)=r&p^r&1\\
6\mid r+1&v_p(h)=r&p^r&q_p^{-1}\\
6\mid r+1&v_p(h)\ge r+1&p^{r+1}&q_p(1-q_p^{-1})^2\le q_p.
\end{array}
\]

Thus $p\mid h$ in every case, and $r\ge5$ in the principal cases.
Their moving exponents are $r+2$ and, in the upper case,
$r+1\equiv0\pmod6$. Retain the full natural-zero radical even
when the active exponent is zero.

For the $i$-th prime range $\mathcal P_i$, let $P_i$ be its norm
scale, $V_i$ its smooth weight and $c_i(p)$ its allowed finite-group
coefficient. For a fixed nonunit-prime tuple $b$, let $B_b$ be its
frequency divisor and $\zeta_b$ the bounded scalar from the fixed
local factors. Put
\[
 c_b=\prod_{i\text{ bad}}P_i^{-1/2}c_i(p_i)V_i(q_{p_i}/P_i)\,\zeta_b,
 \qquad |\zeta_b|\le1,\qquad q_{B_b}=U^{L+T+o(1)}.
\]
Frequency-dependent phases belong to $Z_b(h)$ below. The actual
finite-group coefficients satisfy $|c_i(p)|\le C_i$, with no
unit-modulus assumption. Prime-ideal counting gives
\[
 \sum_{p\in\mathcal P_i}
 |P_i^{-1/2}c_i(p)V_i(q_p/P_i)|^2
 \le P_i^{-1}C_i^2\|V_i\|_\infty^2\#\mathcal P_i
 \ll C_i^2\|V_i\|_\infty^2,
\]
and therefore
\[
 \sum_b|c_b|^2\ll_\epsilon
 U^\epsilon\mathfrak S_J(\mathcal W)(1+H)^C.
\]

The ordinary and prime normalizations give
\[
 q_p^{-r/2}q_p^{r/2}=1,\qquad P_i^{-1/2}\asymp q_p^{-1/2}
\]
on the fixed list. The principal contribution is
$U^{T-S+o(1)}$, separate from the coefficient energy.

For a free unit prime $p\nmid h$, extending the residual sum
from $(n,p)=1$ introduces only $v_p(n)=5$: the full local Gauss
formula gives
\[
 \left|\mathcal G(p^i,hp^4)\right|=
 \begin{cases}q_p^2,&i=5,\\0,&i\ge1,\ i\ne5.\end{cases}
\]

Thus the correction, including ordinary extraction and the removed
prime normalization, has weight
\[
 q_p^2\,q_p^{-5/2}\,P_i^{-1/2}=q_p^{-1/2}P_i^{-1/2}\asymp P_i^{-1}.
\]
Fix these correction primes first. Multiplicativity of the retained
finite-component coefficients then leaves the same residual Gauss
polynomial for all remaining unit-prime choices.

Let $a$ index the unit-prime choices. For fixed $b$, $F_b$ is the
residual Gauss polynomial, common to all $a$; $e_{a,b}$ are the
remaining unit-prime coefficients and $\omega_{a,b}(h)$ the phase
factors, with their prescribed zeros. The factor $\alpha_b(h)$
contains the remaining principal Gauss-sum factors. On the sum with the exact
divisibility conditions, retaining all Gauss phases,
\[
 Z_b(h)=\alpha_b(h)\sum_a e_{a,b}\omega_{a,b}(h)
                   F_b\bigl((h/B_b)a^4\bigr),
 \qquad |\alpha_b(h)|^2\le U^{T-S+o(1)}.
\]

Apply Lemmas~\ref{dnu:graph}--\ref{dnu:divisors} at this $h$,
then interchange the positive sums over $h,b$, and only then set
$h=B_bh'$. For fixed $b$,
\[
 q_{h'}\ll U^{K-L-T+o(1)},\qquad
 (a,B_b)=1,\qquad j=h'a^4.
\]
Disjoint prime ranges preserve the unit-prime unit conditions.
Write $\mathcal N_{\rm pattern}$ for this fixed prime-type
contribution to the normalized Gauss norm. The orbit-sum argument,
using the same polynomial $F_b$ for all unit-prime choices $a$, gives
\begin{equation}\label{dnu:weighted-norm}
 \mathcal N_{\rm pattern}
 \ll U^{T-S+\epsilon}(1+H)^C
       \sum_b|c_b|^2
       \sum_{q_j\ll U^{K-L-T+4g_{\rm good}+o(1)}}|F_b(j)|^2.
\end{equation}
Its good coefficient energy satisfies, uniformly in $b$,
\[
 \sum_a|e_{a,b}|^2\ll_\epsilon
 U^\epsilon\mathfrak S_J(\mathcal W)(1+H)^C.
\]
Unit-locus phases have modulus one; the natural zeros restrict the
energy and the smooth weights remain fixed. Divisor Cauchy precedes
the enlarged balls. For each $b$, use the same scale bounds, moving
presentation and natural zeros, in the order
\[
 \text{single restoration}\ \longrightarrow\
 \text{length and inhomogeneous-term bounds}\ \longrightarrow\
 \mathrm{M2}\text{ on ordinary sums}.
\]
The displayed coefficient energy then gives~\eqref{dnu:weighted-norm}.

For a real Mellin frequency $t$, the change of variable gives
\[
 q_h^{it}=q_{B_b}^{it}q_{h'}^{it},\qquad |q_{B_b}^{it}|=1.
\]
Other unitary Mellin coordinates factor in the same way.
Integrate polynomial derivative and height factors in the original
common weighted Fourier measure at sufficiently high finite order.
The original $C,D,s$ count is included once. All coefficient coprimality
restrictions remain; positivity is used only after the original
complete signed coefficient sum has been formed.

\subsubsection{The resulting Gauss-norm exponent}
\label{dnu:exponent-sub}
In this subsubsection, we compute the one-sided exponent after the
divisor estimate of Section~\ref{dnu:local-sub}. The resulting
criterion is Proposition~\ref{dnu:criterion}; fixed primes dividing
$s$ are treated in Section~\ref{ush:section}.

The auxiliary arithmetic data $A_*,M_*,q_*$, the actual $K_0-K$,
the earlier $J,g$, and the additional length excess
$D_{\rm loc}+3u/2-5v-T$ are unchanged.  Only the unrestricted count of nonunit prime choices $U^v$ has disappeared.  Consequently the homogeneous
relative exponent is now
\begin{equation}\label{dnu:budget}
 C_{\rm new}=-u-L+v-4c+T-S
       +\frac{(D_{\rm loc}+3u/2-5v-T)_+}{6}.
\end{equation}

Thus $C_{\rm new}=C_{\rm old}-v$, where $C_{\rm old}$ is the exponent
of the earlier argument, which retains the count $U^v$. The remaining $+v$ counts the
displayed moving radical and stays in the exponent.

\begin{proposition}[Improved criterion for removing additional prime factors]
\label{dnu:criterion}
Retain the fixed coefficient formulas and analytic hypotheses above.
For the nonunit-prime contribution in~\eqref{dnu:budget},
\[
 \begin{aligned}
 D_{\rm loc}\le9u/2&\quad\Longrightarrow\quad C_{\rm new}\le-5v/6\le0,\\
 D_{\rm loc}\le7u/2&\quad\Longrightarrow\quad C_{\rm new}\le-(u+5v)/6.
 \end{aligned}
\]

The inhomogeneous terms in the one-sided Gauss norm retain their
separate estimates.
\end{proposition}
\begin{proof}
Put $e=L-v-4T\ge0$.  If the positive part is active, the
exponent in \eqref{dnu:budget} equals
\[
 -\frac34u+\frac{D_{\rm loc}}6-\frac56v-\frac{19}{6}T-4c-S-e.
\]

If it is inactive, the exponent is
$-u-3T-4c-S-e\le-u$.

Thus, on the active branch,
\[
 \begin{array}{c|c}
 D_{\rm loc}\le9u/2&C_{\rm new}\le-5v/6\\
 D_{\rm loc}\le7u/2&C_{\rm new}\le-(u+5v)/6.
 \end{array}
\]
On the inactive branch, $0\le v\le u$ gives
$-u\le-(u+5v)/6\le-5v/6$.
\end{proof}

The corresponding changes are
\[
 \begin{array}{c|c|c}
 &\text{free-prime term}&\text{retained upper bound}\\\hline
 \text{second origin}&-3v\longmapsto-4v&A_t-1+4u\\
 \text{centered exceptional term}&-13v/6\longmapsto-19v/6&A_t-1+3u.
 \end{array}
\]
Length conditions, exact annular scales, empty or subunit ranges and
prime restoration are checked as before. The improvement changes
the prefactor, with the same Gauss mean estimate and $\kappa$.

\subsection{A frequency change for fixed primes dividing \texorpdfstring{$s$}{s}}
In this subsection, we rewrite the Gauss frequency for fixed unit primes. The common coprimality restrictions are retained for the norm in Section~\ref{nf:norm}.

\label{ush:section}
We now fix a removed prime $p\mid s$ before varying the remaining frequency, and treat its valuation-zero contribution. This case requires a frequency identity rather than the divisor estimate of Section~\ref{dnu:section}.

\subsubsection{The exact fixed-prime norm comparison}
\label{ush:identity-sub}
In this subsubsection, we prove the frequency identity~\eqref{ush:identity}
for a fixed prime. Section~\ref{ush:coprime-sub} retains the
coprimality conditions in this identity.

For $p\nmid h$ and $(p,n)=1$, the full Gauss CRT formula gives
\begin{equation}\label{ush:identity}
 \mathcal G(pn,h)=\mathcal G(p,h)\mathcal G(n,hp^4).
\end{equation}
Retain the finite ray and allowed-generator components. The exact
valuation-zero allocation keeps $(p,n)=1$, so no fifth-power
correction occurs. Let $A(n)$ be the canonical centered convolution
and, after fixing a character component and the Fourier parameters,
let $\tau_{\rm coef}(n)$ be its common multiplicative character presentation,
including its zero extension. Thus
\[
 \tau_{\rm coef}(ab)=\tau_{\rm coef}(a)\tau_{\rm coef}(b),\qquad |\tau_{\rm coef}(n)|\le1.
\]

This coefficient is distinct from the ideal divisor function
$\tau(\mathfrak a)$ of Section~\ref{nf:inputs}.
Let $H_0>0$ denote the retained
frequency-norm cutoff. For fixed $p$, put
\[
 c_p=P_i^{-1/2}c_i(p)V_i(q_p/P_i),\qquad
 |\tau_{\rm coef}(p)\mathcal G(p,h)|\le1\quad(p\nmid h).
\]
Consequently
\begin{align}
 &\sum_{\substack{q_h\le H_0\\p\nmid h}}
 \left|c_p\sum_{(n,p)=1}
       A(n)\tau_{\rm coef}(pn)\mathcal G(pn,h)\right|^2\notag\\
 &\qquad\le |c_p|^2
       \sum_{q_j\le H_0q_p^4}
       \left|\sum_{(n,p)=1}A(n)\tau_{\rm coef}(n)\mathcal G(n,j)\right|^2.
       \label{ush:fixed-frame}
\end{align}

The change $j=hp^4$ is injective on actual $\Gamma$-orbits:
\[
 q_h\le H_0,\ p\nmid h
 \quad\Longrightarrow\quad q_j\le H_0q_p^4,\ v_p(j)=4.
\]
Drop the image condition only in the positive norm; retain $(n,p)=1$.
All scales and cutoffs are actual, with a single prescribed
$O(1/\log U)$ annular loss.

Since $p\mid s$, divisor counting retains the squared normalization:
\[
 \sum_{\substack{p\in\mathcal P_i\\p\mid s}}|c_p|^2
 \ll_\epsilon U^\epsilon P_i^{-1}C_i^2\|V_i\|_\infty^2.
\]

For a varying unit-prime index $a$, the condition $(n,a)=1$ would instead
change the function in the orbit sum. Here $p$ is fixed before the
frequency varies.

\subsubsection{Preservation of the coprimality conditions}
\label{ush:coprime-sub}
In this subsubsection, we carry the common coprimality restriction
through both Poisson formulas of Section~\ref{ush:identity-sub}.

Let $\mathfrak r_*$ be the fixed modulus recording the retained
coprimality restrictions on the coefficient variable. The residual
polynomial and the enlarged coprimality modulus are
\[
 F_p(j)=\sum_n A(n)\tau_{\rm coef}(n)1_{(n,p)=1}\mathcal G(n,j),
 \qquad \mathfrak r_*\longmapsto \mathfrak r_*p.
\]
Here $p$ is fixed before $j$ varies and $q_{\mathfrak r_*p}$ is polynomially
bounded. The indicator comes directly from the valuation-zero
allocation; no moving factor $\chi_p(n)^2$ has been introduced.

The common-coefficient identity of~\cite[Section 12.1 and Lemma 12.8]{NF3}
retains this indicator in both factors, both rectangles and every
remaining prime factor. Its treatment is
\[
 \begin{array}{c|l}
 \text{stage}&1_{(n,p)=1}\\\hline
 \text{both Poisson formulas}&\text{retained in the full Gauss polynomial}\\
 \text{ordinary nonexceptional sum}&\text{expanded by~\cite[Lemma 12.5]{NF3}}\\
 \text{fixed-character exceptional term}&\text{retained in both matching means}.
 \end{array}
\]

The ordinary expansion is used only after the finite Gauss
coefficient has disappeared, before M2 or reflection.

The retained support implies $p\nmid n$ for every transformed
coefficient variable. Hence $p$ cannot enter the genuine new
supports $D_2,E_2$ or their fixed active factor. An artificial
divisor allocation selecting $p$ vanishes before positivity.
In the final ordinary expansion, $\psi_{h'}$ denotes the resulting
ordinary character with its fixed twists. The factor $\psi_{h'}(p)$ is a bounded
parameter factor with its original zero; its coefficient mass
has arbitrarily small power growth.

Equation~\eqref{ush:identity} uses the unfactored Gauss sum. The
frequency is $j$ with its full natural zeros, and its enlarged range
is counted below. A canceled displayed moving factor cannot be
reclassified as an extra coprimality condition: choosing a
presentation containing $\chi_p(n)^2$ would require retaining it.

\subsubsection{Changes in the length exponents}
\label{ush:lengths-sub}
In this subsubsection, we compute the changes in the fixed-prime lengths
produced by the identity of Section~\ref{ush:identity-sub}; the
resulting criterion is Corollary~\ref{ush:criterion}.

Write $\lambda_p=\log_U q_p$ up to the prescribed annular error.
The fixed-prime frequency comparison has
\[
 A\mapsto A-\lambda_p,\quad K\mapsto K+4\lambda_p,\quad
 M\mapsto M-6\lambda_p,\quad q\mapsto q,\quad
 s_0\mapsto s_0-\lambda_p.
\]
Consequently
\[
 (A-\lambda_p)+q+B_C-(s_0-\lambda_p)=A+q+B_C-s_0,
 \qquad K_0-K\text{ is unchanged}.
\]

The fixed squared coefficient contributes $-\lambda_p$ and the
global affine defect increases by $3\lambda_p/2$. The original
$J,g$ calculation uses its favorable $-d_D$ once.

Let $w_f$ be the length of additional primes fixed in the first
common support, and $z_{C,\rm old}$ the corresponding length from
$Q_0$. The unused initial length is measured by
$e_z=(9/2)(z_0(m)-z)\ge0$.
For primes dividing $s$ with zero ordinary valuation and total width $f_0=x_{\rm aux}+w$, with no newly fixed common factors and no free removed positions, the homogeneous exponent
is therefore bounded by
\begin{equation}\label{ush:all-hit}
 -f_0+\frac{(\tfrac92w+\tfrac32f_0)_+}{6}
       =-\frac34x_{\rm aux}
 \qquad(x_{\rm aux},w\ge0).
\end{equation}

In particular this presentation makes the case of primes dividing $s$ with zero ordinary valuation neutral at $x_{\rm aux}=0$, rather than leave the excess in the earlier local estimate
$w/6$.  This is a statement about this fixed-prime comparison,
not a global theorem eliminating the initial prime product.

For reference, let $f_1,L_1,T_1,S_1$ denote the data for the remaining fixed primes dividing $s$; their ordinary valuations are positive. Here $f_1$ is their
total prime length, $L_1$ the ordinary power-removal length, and
$T_1,S_1$ their upper and lower principal lengths, respectively.
Then $L_1\ge f_1+4T_1$.  The combined fixed-stage data given by
these exact comparisons are
\[
 A_1=A_t-f_0-f_1-L_1,\qquad
 M_1=1-6f_0-f_1-L_1+T_1,\qquad q_1=f_1,
\]
with normalized coefficient exponent
$-f_0-L_1+T_1-S_1$.
After this fixed stage, perform the free unit, nonunit and fifth-power-correction
partition afresh at its current frequency on the enlarged
Gauss family.  The divisor Cauchy is applied there before any
free nonunit-prime division; it is applied to the newly obtained
frequency sum.

Adding the divisor-Cauchy free stage gives the following upper bound for the normalization exponent when the positive part is nonzero:
\[
 -\frac34x_{\rm aux}+\frac{w_f}{6}
 -\frac56(f_1+v)-\frac{19}{6}(T_1+T)
 -\frac7{12}z_{C,\rm old}-\frac{e_z}{6}-4c-S_1-S,
\]
after dropping further nonpositive ordinary-removal terms.
The case in which the positive part vanishes has a nonpositive exponent.  More precisely, put
$e_1=L_1-f_1-4T_1\ge0$ and $e=L-v-4T\ge0$.
Its normalized exponent is
\[
 -f_0-f_1-u-3(T_1+T)-4c-S_1-S-e_1-e\le0.
\]

\begin{corollary}[A nonpositive contribution to the norm exponent]
\label{ush:criterion}
Retain the length conditions, centered-weight, common-measure and
length-restoration hypotheses of Section~\ref{dnu:section}, together
with the fixed-unit comparison above. Then
\[
 0\le w_f\le w,\qquad x_{\rm aux}\ge2w_f/9
 \quad\Longrightarrow\quad \mathcal C_{\rm act},\mathcal C_{\rm inact}\le0.
\]

In particular, $x_{\rm aux}\ge2w/9$ suffices for every $w_f\le w$.
For a prescribed discretization margin $\rho_{\rm step}>0$,
\[
 \begin{gathered}
 x_{\rm req}\ge2w/9+\rho_{\rm step},\qquad
 \eta_{\rm mesh}\le\rho_{\rm step}/3,\qquad
 x_{\rm aux}\ge x_{\rm req}-\eta_{\rm mesh}\\
 \Longrightarrow\qquad \mathcal C_{\rm act}\le-\rho_{\rm step}/2,
 \end{gathered}
\]
before the smaller subsidiary errors. Here $\mathcal C_{\rm act}$
and $\mathcal C_{\rm inact}$ denote the contributions with nonzero
and zero positive part, respectively.
\end{corollary}
\begin{proof}
The active and inactive contributions satisfy, respectively,
\[
 \begin{aligned}
 \mathcal C_{\rm act}&\le-3x_{\rm aux}/4+w_f/6\le0
       &&(x_{\rm aux}\ge2w_f/9),\\
 \mathcal C_{\rm inact}
 &=-f_0-f_1-u-3(T_1+T)-4c-S_1-S-e_1-e\le0.
 \end{aligned}
\]

Since $w_f\le w$, the stronger condition $x_{\rm aux}\ge2w/9$ suffices.
For a complete-factor choice $x_{\rm aux}\ge x_{\rm req}-\eta_{\rm mesh}$,
\[
 \mathcal C_{\rm act}
 \le-\frac34\left(\frac{2w}{9}+\rho_{\rm step}
                        -\eta_{\rm mesh}\right)+\frac w6
 \le-\frac34\rho_{\rm step}+\frac14\rho_{\rm step}
 =-\frac12\rho_{\rm step}.
\]

At $u=0$, retain the full fixed coefficient exponent
$-f_0-L_1+T_1-S_1$ and the single restoration loss. No condition restricted to the free primes, such as $D_{\rm loc}\le9u/2$, is imposed on this fixed contribution.
\end{proof}

This criterion bounds the normalization exponent. Its other length hypotheses remain necessary when $x_{\rm aux},w$ vary.
The case in which every additional prime lies in the common support is not sufficient by itself: when $w_f=w$ and
$x_{\rm aux}=e_z=z_{C,\rm old}=f_1=v=0$, necessarily $f_0=u=0$,
and this upper bound for the exponent is $w/6$.
This is not an arithmetic lower bound, but it prevents a uniform
$x_{\rm aux}=0$ conclusion from these bounds alone.

\subsubsection{The remaining prime length}
\label{ush:remaining-sub}
In this subsubsection, we compare the remaining prime length with the
transformed length excess of Section~\ref{ush:lengths-sub}.

Let $D_{\rm free}^{\rm old}$ denote the remaining length excess in
the preceding fixed-$s$ table, evaluated at the same actual allocation.
The fixed-unit change gives
$D_{\rm free}^{\rm new}=D_{\rm free}^{\rm old}+5f_0$.
After substituting $u=x_{\rm aux}+w-w_f-f_0-f_1$, its exact value is
\[
 D_{\rm free}^{\rm new}
 =\frac32x_{\rm aux}+6w-e_z-\frac72z_{C,\rm old}
       -5w_f-5f_1-T_1-5v-T.
\]
Here $z_0=z_0(m)$, and $z_{0,\min}$ below denotes its minimum over
the chosen ordinary-length interval. Write $z=z_0-2e_z/9$ and
$z_{\rm init}=z-z_{C,\rm old}-x_{\rm aux}$ for the remaining original
prime width.  Then
\begin{align}\label{ush:coupled-reserve}
 \frac72z_{\rm init}-D_{\rm free}^{\rm new}
 &=\frac72z_0-5x_{\rm aux}-6w+\frac29e_z
       +5w_f+5f_1+T_1+5v+T\notag\\
 &\ge\frac72z_{0,\min}-5x_{\rm aux}-6w.
\end{align}

The $f_0$ term cancels. For example,
\[
 z_{0,\min}=2/75,\quad x_{\rm aux}=9/5000,\quad w=3/500
 \quad\Longrightarrow\quad
 \frac72z_{0,\min}-5x_{\rm aux}-6w=\frac{29}{600}.
\]
Decreasing $x_{\rm aux}$ increases the margin. Genuine and final-divisor
fixing of widths $b_g,b_d$ reduce the defect by at least
$7b_g/2+9b_d/2$. Thus restoration, including exhaustion, remains
valid when~\eqref{ush:coupled-reserve} exceeds the mesh and amplifier
errors, with the used prime widths subtracted at each stage.

\subsubsection{Ordinary summation lengths and exceptional terms}
\label{ush:ordinary-sub}
In this subsubsection, we compute the actual summation lengths and the
origin and exceptional exponents for the allocation of
Section~\ref{ush:remaining-sub}. Section~\ref{cnr:section} then
retains the common-support length.

Put $t=f_0+u$ and $a=f_1+t\le x_{\rm aux}+w$.  After all fixed and free
local comparisons the auxiliary global parameters are
\begin{align*}
 A_*&=A_t-f_1-t-L_1-L-5c,\\
 M_*&=1-6t-f_1-L_1-L-5c+T_1+5v+T,\\
 q_*&=f_1+v+c,\qquad m_*=M_*-q_*.
\end{align*}
All nonunit and correction natural support restrictions remain in the displayed
$q_*$; only the unfactored fixed unit primes are in the common
extra radical.  If $D_{\rm ord}=L_1+L+5c\le2m+o(1)$, these give
\[
 M_*\ge1-2m-6a-o(1),\qquad
 m_*\ge1-2m-7a-o(1),\qquad
 A_*-m_*\le A_t-1+6a+o(1).
\]

The last estimate follows also from the exact identity
$A_*-m_*=A_t-1+5t+f_1-T_1-4v+c-T$.
For nonempty common supports,
\[
 c_C\le A_*+o(1),\quad R+E_0\le d_D
 \quad\Longrightarrow\quad
 m_*-c_C+d_D-R-E_0\ge m_*-A_*-o(1)>0
\]
whenever $m_*-A_*$ has a fixed positive margin. The ordinary mean
estimate is applied only after this verification of the length conditions.
The actual frequency shift is
\[
 K_0^*=K_0+4(f_0+g_{\rm good})-L_1-T_1-L-T,
 \qquad g_{\rm good}=u-v-c.
\]
It agrees with the formal length identity, so $K_0-K$ and the original
earlier $J,g$ restoration calculation remain unchanged.

After including all normalized fixed coefficients, the
second-origin excess is exactly
\[
 A_t-1+4t-L_1-S_1-L-4v-4c-S\le A_t-1+4t.
\]

The corresponding centered exceptional excess is
\begin{align*}
 &A_t-\frac56-\frac{f_1}{6}-\frac76(L_1+L)
       +\frac{T_1+T}{6}-S_1-S+3t-\frac{19}{6}v
       -\frac{29}{6}c\\
 &\hspace{25mm}
       -\frac23\bigl(\tfrac14-L_1-L-5c\bigr)_+
       \le A_t-1+3t.
\end{align*}
Indeed, write $L_{\rm tot}=L_1+L$ and let $\mathcal X$ denote the preceding
exceptional excess. Since $L_1\ge f_1+4T_1$ and $L\ge v+4T$,
one has $T_1+T\le L_{\rm tot}/4$. Hence
\[
 \begin{aligned}
 \mathcal X-(A_t-1+3t)
 &\le\frac16-\frac{9L_{\rm tot}}{8}-\frac{29c}{6}
                  -\frac23(1/4-L_{\rm tot}-5c)_+\\
 &\le\begin{cases}
       -11L_{\rm tot}/24-3c/2,&L_{\rm tot}+5c\le1/4,\\
       1/6-2(L_{\rm tot}+5c)/3,&L_{\rm tot}+5c\ge1/4
      \end{cases}\le0.
 \end{aligned}
\]

Thus the same parameter regions, or smaller $x_{\rm aux}$ within them,
retain the length, origin and exceptional margins. Exact annular
scales, independent smooth weights, the common explicit ideal-norm
Mellin twist and canonical centering remain those of the cited theorem; the stated zero-free boundaries
are unchanged.

\subsection{Retaining the common-support length}
In this subsection, we retain the common ideal length in the restoration inequality. This gives the homogeneous estimate used in Section~\ref{zpb:section}.

\label{cnr:section}
The first paired common-support term need not save a power at
a prime occurring to the first power in both ordinary factors.  The exact restoration expression,
however, retains a favorable common length that its earlier coarse
upper bound discarded.  We use its full common-length term in the following estimate.

\subsubsection{The common-support normalization}
\label{cnr:normal-sub}
In this subsubsection, we compare the paired common-support term with
the restoration term. The result, Lemma~\ref{cnr:sharp}, is inserted
in the length excess in Section~\ref{cnr:excess-sub}.

In the notation of the paired common-support comparison, put
$c_C=\log_Uq_C$, $d_D=\log_Uq_D$ and
$p=\log_Uq_{\operatorname{rad}(CD)}$.
The paired normalization is
\[
 M+\tfrac12\{B_C+B_D-(c_C+d_D-2p-R)\},\qquad
 B_C=(3c_C-5d_D-R)_+/6.
\]
A new $C$-fixed prime may divide the other ordinary factor with
multiplicities $(1,1)$. At that prime,
\[
 (3-5)_+=0,\qquad 1+1-2=0,\qquad q_p^{-1}q_p=1,
\]
where the last factors are the paired central normalization and
the single radical-family count. Prime sparsity gives logarithms;
this term alone gives no saving proportional to the new common width.

Write $a$ for the earlier amplifier extraction length $w$ and
$b$ for its new-radical length $w_o$, to distinguish them from
the new length of the original prime-ideal range.  The choices in the cited formula are
\[
 \Delta=K_0-K\ge-\delta_1,\quad
 J=d_D-c_C+\Delta-2a+b,\quad
 g=J_++O(\sigma),\quad 0\le b\le a.
\]
They are the unchanged quantities of
\cite[Sections 12.7.2 and 12.8.1]{NF3}.

\begin{lemma}[Common-support saving in length restoration]
\label{cnr:sharp}
Suppose
\[
 \begin{gathered}
 c_C,d_D\ge0,\qquad\delta_1\ge0,\qquad
 \Delta\ge-\delta_1,\qquad0\le b\le a,\\
 J=d_D-c_C+\Delta-2a+b,\qquad
 \mu_{\rm com}=\min(c_C,d_D).
 \end{gathered}
\]
Then
\begin{align}
 -d_D-\Delta-b+J_+
 &=\max\{-d_D-\Delta-b,-c_C-2a\}\notag\\
 &\le-\mu_{\rm com}+\delta_1.
 \label{cnr:max}
\end{align}
\end{lemma}
\begin{proof}
Put $X=-d_D-\Delta-b$. Then
\[
 \begin{aligned}
 X+J_+&=\max\{X,X+J\}
       =\max\{-d_D-\Delta-b,-c_C-2a\}\\
 &\le\max\{-d_D+\delta_1,-c_C\}
 \le-\min(c_C,d_D)+\delta_1,
 \end{aligned}
\]
using $\Delta\ge-\delta_1$, $a,b\ge0$.
\end{proof}

This replaces the earlier argument's coarse bound of this entire expression
by $\delta_1$.  It is not a second use of the favorable $-d_D$.
For example, when $c_C=d_D=\lambda_{\rm com}>0$ and
$\Delta=a=b=0$, the first common-support term can be zero while
\eqref{cnr:max} is exactly $-\lambda_{\rm com}$.  The two coarse equalities
cannot be attained simultaneously on such a common support.

\subsubsection{The transformed length excess}
\label{cnr:excess-sub}
In this subsubsection, we insert the common-length inequality of
Lemma~\ref{cnr:sharp} into the transformed length excess
of~\cite[Section 12.8.1]{NF3}.

Before its coarse $J$ substitution, \cite[Section 12.8.1]{NF3} bounds
the transformed length defect by
\[
 a-d_D-(K_0-K)-b+g+2\theta_N.
\]

The earlier formal reconstruction of ordinary summation lengths adds its global length excess
and the common-fixed-prime term $-(7/2)z_C$.  All its local
comparisons shift actual $K$ and formal $K_0$ identically;
$K_0-K$, $C,D$, the earlier $J,g$, and the single paired arithmetic count are unchanged.  Lemma~\ref{cnr:sharp} therefore lowers the
additional free defect by $ \mu_{\rm com}$, using the same substitution
exactly once.  More explicitly the full transformed length defect
is at most
\[
 D_{\rm free}- \mu_{\rm com}+a+(g-J_+)+\delta_1+2\theta_N.
\]

The earlier-amplifier contribution satisfies
\[
 a+(g-J_+)\le6(a+\ell),\qquad
 \begin{cases}
 a=0,\ g-J_+=2\sigma=6\ell,&\text{main term},\\
 \ell=0,\ g-J_+=\sigma,\ a+\sigma\le6a,&\text{amplifier error}.
 \end{cases}
\]
Using $(X+Y)_+\le X_++Y$ for $Y\ge0$, the squared loss is at most
\[
 \frac{(D_{\rm free}- \mu_{\rm com})_+}{6}
       +a+\ell+\frac{\delta_1+2\theta_N}{6}+\eta_{\rm mesh}.
\]

The earlier exponent allowance for the auxiliary sum $\Delta'\ge a+\ell$ absorbs its
contribution from the original amplifier.  The additional squared loss of restoring the lengths
is therefore at most
\begin{equation}\label{cnr:price}
 \frac{(D_{\rm free}- \mu_{\rm com})_+}{6}
\end{equation}
apart from the already prescribed dyadic, support and mesh errors.

The original amplifier estimate still accounts for its own contribution.  The exponent allowance for the auxiliary sum remains
$\Delta'=b_2-p_2+a+B_C+\ell$; none of these terms is reused.

Here $b_2=(c_2+d_2)/2$, where $c_2,d_2$ are the two full
common-support lengths in the second Poisson formula, and $p_2$
is the length of their radical. Write $g_2$ for the length of
their greatest common divisor. After dividing the frequency by this
divisor, the primes with equal multiplicities not divisible by six
split into unit and nonunit sets: $t_2$ is the radical length of the
unit set, and $V$ the length of the product of the nonunit primes.
All these lengths are relative to $U$; see Section~\ref{jdr:section}.

Lowering the defect improves the previously verified coupled
remaining-prime margin.  Every later genuine or final-divisor
fixing is counted in that same length-restoration argument for all prime factors.  When no prime factor remains, the cited estimate for arbitrary ordinary
lengths applies with the same order of parameter choices.  In particular
\eqref{cnr:price} is derived using ordinary sums allowed for M2,
rather than assumed for a Gauss sum outside the established length range.

\subsubsection{The nonpositive normalization exponent}
\label{cnr:nonpositive-sub}
In this subsubsection, we prove that the full homogeneous exponent is
nonpositive (Corollary~\ref{cnr:homogeneous}). This estimate is used
in the amplified norm of Section~\ref{zpb:section}.

Retain the fixed-unit rewriting and original-frequency divisor
Cauchy of the preceding sections.  Let $f_0$ denote fixed unit
primes dividing $s$, $f_1,L_1,T_1,S_1$ the other data for fixed primes dividing $s$,
$z_{C,\rm old}$ the initial first-common-support prime length, and
$w_f$ the corresponding new width.  All widths and nonnegative
local losses have their earlier meanings.  Thus
\[
 u=x_{\rm aux}+w-w_f-f_0-f_1\ge0,\quad
 L_1\ge f_1+4T_1,\quad L\ge v+4T,
\]
and
\[
 D_f=\frac92w-e_z-\frac72(z_{C,\rm old}+w_f)
        +\frac32f_0-\frac72f_1-T_1.
\]
Write $c_{\rm cor}$ for the free correction width, distinct from
$c_C$, and put
$e_1=L_1-f_1-4T_1\ge0$, $e=L-v-4T\ge0$.

\begin{corollary}[A nonpositive exponent with the initial prime product retained]
\label{cnr:homogeneous}
Let the local widths and losses defined above be nonnegative, with
\[
 \begin{gathered}
 u=x_{\rm aux}+w-w_f-f_0-f_1\ge0,\qquad
 L_1\ge f_1+4T_1,\qquad L\ge v+4T,\\
 D_f=\frac92w-e_z-\frac72(z_{C,\rm old}+w_f)
          +\frac32f_0-\frac72f_1-T_1,\\
 \mu_{\rm com}=\min(c_C,d_D)\ge w_f.
 \end{gathered}
\]
Then, on actual ideal scales,
\begin{align}
 \mathcal C={}&-f_0-L_1+T_1-S_1-u-L+v-4c_{\rm cor}+T-S
       \notag\\
 &+\frac{(D_f+3u/2-5v-T-\mu_{\rm com})_+}{6}\le0.
 \label{cnr:mixed}
\end{align}

This algebraic inequality requires neither $x_{\rm aux}\ge2w_f/9$ nor
positivity of the formal summation length.
\end{corollary}
\begin{proof}
Put $\mathcal D=D_f+3u/2-5v-T-\mu_{\rm com}$ and
\[
 \mathcal C_{\rm hom}=-f_0-f_1-u-3(T_1+T)-4c_{\rm cor}
                -S_1-S-e_1-e.
\]
Substitute $w=u-x_{\rm aux}+w_f+f_0+f_1$ into $D_f$. Then
\[
 \mathcal D=6u-\frac92x_{\rm aux}+w_f+6f_0+f_1
 -\frac72z_{C,\rm old}-e_z-T_1-5v-T-\mu_{\rm com},
\]
and $L_1=f_1+4T_1+e_1$, $L=v+4T+e$ give
\[
 \mathcal C=\mathcal C_{\rm hom}+\mathcal D_+/6
           =\max\{\mathcal C_{\rm hom},\mathcal C_{\rm hom}+\mathcal D/6\}.
\]

The two entries satisfy
\begin{align*}
 \mathcal C_{\rm hom}
 &=-f_0-f_1-u-3(T_1+T)-4c_{\rm cor}-S_1-S-e_1-e\le0,\\
 \mathcal C_{\rm hom}+\mathcal D/6
 &=-\frac34x_{\rm aux}+\frac{w_f-\mu_{\rm com}}6
   -\frac56(f_1+v)-\frac{19}{6}(T_1+T)\\
 &\qquad-\frac7{12}z_{C,\rm old}-\frac{e_z}6
   -4c_{\rm cor}-S_1-S-e_1-e\le0.
\end{align*}
Here $x_{\rm aux}\ge0$, $\mu_{\rm com}\ge w_f$, and all remaining widths
and losses are nonnegative. The calculation also holds at $u=0$:
it uses the full coefficient exponent and the single restoration
loss, with no additional free-prime condition.
\end{proof}
Its analytic length-restoration application retains the cited moment
hypotheses, positive global and formal lengths, full local support and
coprimality conditions, exact centered weights and equal scale
products, common Fourier measure, and remaining-prime-length
conditions, including the case with no remaining prime factor.

Distinct new first-common primes divide $\operatorname{rad}(CD)$,
and the original prime ranges are disjoint. Hence
\[
 w_{f,\rm actual}\le p\le\min(c_C,d_D)=\mu_{\rm com},\qquad
 w_f\le\mu_{\rm com}+\theta_N.
\]

The nominal homogeneous exponent is at most $\theta_N/6$; together with
the original $\delta_1/6$ and edge losses it is counted once, not
once per prime factor. For the requested positive loss, let $C_*>0$ be the fixed constant
controlling the accumulated support errors, and choose
\[
 0<\sigma\ \text{inside the fixed margins},\qquad
 C_*\xi<\sigma/2,\qquad\eta_{\rm mesh}<\sigma/6.
\]

The unchanged $J,g$ give auxiliary-length decrease at least $\sigma/2$.
Every M2 application remains in the established allowed family.
Retain the fixed field, coefficient and unit classes, natural zeros,
and weighted derivative/Fourier conventions of Section~\ref{nf:inputs}.
Fix the finite positive-length prime list and tests, then the weighted
orders, before external heights. Exact annular extractions and equal
scale products are preserved; absorb the single vanishing aggregate
support error after the fixed threshold. Zero-length bounded-mass
factors contribute no removed positive width.

We now apply this homogeneous estimate together with the decomposition into all local prime cases.

\indent{\it From the local estimates to the amplified norm}.
The preceding result is a local restoration statement. The following subsection combines these estimates to prove the amplified norm on the stated parameter region. Throughout, $x_{\rm aux}=0$ means no auxiliary removal of a subproduct of the initial prime product; the original $Q_0$ remains in the polynomial.

\subsection{An amplified norm retaining the initial prime product}
In this subsection, we prove the amplified norm with the initial prime product retained. We separate the additional prime factors according to their divisibility and valuation conditions, verify the resulting length bounds, and then apply the ordinary second-moment estimate M2 recalled in Section~\ref{nf:inputs}. Section~\ref{jem:section} extends the argument to variable lengths.

\label{zpb:section}
Throughout, $x_{\rm aux}=0$: the auxiliary comparison removes no part of
$Q_0$. Retain the common-support decomposition and ordinary-length
restoration. For every sign of the intermediate length excess, the order is
\[
 \text{all local identities for }Q_W\quad\longrightarrow\quad\mathrm{M2}.
\]

\indent{\it The moment and its arithmetic data}.
We use the following coefficient families and length ranges.

Retain the fixed field, excluded places, finite coefficient families and unit-class data, Fourier conventions for the complete coefficient sums and the earlier
bound $\beta_*(F)\le7/8$, which permits $\kappa=3/4$.
Assume precisely the same full Gauss-sum, compact-quotient Poisson, M2,
reflection, common-coefficient, centered-mean and weighted
smooth-weight and Fourier results as in Section~\ref{nf:inputs}.
These are the established results cited in Section~\ref{nf:inputs}.
First consider the parameter range
\[
 0.4\le m\le0.443,\quad 0.4\le\delta\le0.55,\quad
 0.48\le x_{\rm amp}\le0.5,\quad 0.21\le\mathscr L\le0.22.
\]

Let $P=S_{m,1}S_{m,2}Q_0$ be the original unrestricted product,
$z\le z_0=2(1-2m)/9$ the nominal length exponent of the initial prime product, and $Q_W$ a disjoint original product of length
$0\le w\le1/100$.  All positive-length prime ranges are mutually disjoint. For each
independent smooth-weight tuple, use the same two tests and set
\[
 (m,m)\longmapsto(1/4,2m-1/4),\qquad
 P_{\rm c}=P-P_{\rm cmp},\qquad
 X_1X_2=X_{1,\rm cmp}X_{2,\rm cmp}.
\]

Fix the comparison before differentiation; retain exact norms,
powers, weight arguments and the scale-product equality above.
Only the affine length formulas incur the single aggregate error
$\theta_N=O(1/\log U)$ over the finite allocations.

\begin{theorem}[Amplified norm with the initial prime product retained]
\label{zpb:theorem}
Under the hypotheses above, for every required finite independent
derivative family and every $\epsilon>0$,
\begin{align}
 \sum_k\mathcal W(q_k/U)|P_{\rm c}(k)Q_W(k)|^2
 &\ll U^{1+\epsilon}\mathfrak S_J(\mathcal W)(1+H)^C,
       \label{zpb:centered}\\
 \sum_{k\in\mathcal U}\mathcal W(q_k/U)|P(k)Q_W(k)|^2
 &\ll U^{1+\epsilon}\mathfrak S_J(\mathcal W)(1+H)^C.
       \label{zpb:original}
\end{align}

The centered norm is taken over the unrestricted positive sum in the comparison;
$\mathcal U$ is the original sixth-power-free nonunit family
inducing outside $\Theta$.  No auxiliary subproduct is removed from the initial prime product: $x_{\rm aux}=0$ throughout.
The amplitude selection is treated separately in Section~\ref{jem:section}.
\end{theorem}
\begin{proof}
\indent{\it Step 1. Divisibility and valuation cases for the additional primes}.
We first separate the factors of $Q_W$ according to common support,
divisibility by $s$, and their valuations in the ordinary coefficient
variables. We apply M2 only after all these factors have been treated
and the resulting lengths have been checked in Steps 2 and 3.

First write $Q_W=Q_{W,0}Q_{W,+}$, $Q_0=Q_{00}Q_{0,+}$, where the subscript
$0$ denotes zero nominal length.
For each fixed derivative tuple,
\[
 P=Q_{00}P_+,\qquad P_{\rm c}=Q_{00}P_{{\rm c},+},
\]
and the character factors have modulus at most one. Hence
\begin{equation}\label{nf:zero-length-mass}
 |Q_{W,0}(k)Q_{00}(k)|
 \le\|c_{Q_{W,0}}\|_{\ell^1}\|c_{Q_{00}}\|_{\ell^1}.
\end{equation}

Apply this bound to both positive norms before Poisson. Its bounded
coefficient mass belongs to the retained seminorm and height factor.
Relabel $Q_{W,+},Q_{0,+}$ as $Q_W,Q_0$; their lengths are still $w,z$.
Only positive-length factors enter the following valuations.
The selected extra factors also have positive amplitude.

Fix the original $C,D,s$, finite components and common Fourier
coordinates in the order of Section~\ref{nf:inputs}. Put
\[
 c_C=\log_Uq_C,\quad d_D=\log_Uq_D,\quad
 \mu_{\rm com}=\min(c_C,d_D),\quad z_C=z_{C,\rm old}+w_f.
\]

Each new first-common prime divides both $C,D$. Thus
\[
 w_{f,\rm actual}\le\mu_{\rm com},\qquad
 w_f\le\mu_{\rm com}+\theta_N,\quad\theta_N=O(1/\log U).
\]
Split every remaining extra prime according to $p\mid s$ or $p\nmid s$,
before Gauss evaluation or positivity. For $p\mid s$, fix $p$ as a
divisor of $s$, retain its coefficient and use
\[
 1_{s\mid pn}=1_{(s/p)\mid n}.
\]

The complete valuation allocation has two cases:
\[
 \begin{array}{c|c|c}
 \text{ordinary valuation}&\text{total width}&\text{identity or bound}\\\hline
 0&f_0&\mathcal G(pn,h)=\mathcal G(p,h)\mathcal G(n,hp^4)\\
 >0&f_1&L_1\ge f_1+4T_1.
 \end{array}
\]

The first identity requires $(p,n)=1$ and, on nonzero terms, $p\nmid h$.
For the whole fixed valuation-zero product $a_0$, impose these
conditions simultaneously, then change $h\mapsto ha_0^4$ injectively,
before positive enlargement. Positive-valuation divisions use disjoint
primes and preserve the unit conditions. The scalar has modulus at
most one; its squared coefficient retains $q_{a_0}^{-1}$.
Keep $(n,a_0)=1$ in both centered rectangles as a fixed extra radical,
until an allowed ordinary M2 application or the matching means.
The full nonunit table retains every principal and zero branch.
The fixed-divisor contribution and resulting parameters are
\[
 \begin{gathered}
 -f_0-L_1+T_1-S_1,\qquad A_t=2m+z+w,\\
 A_1=A_t-f_0-f_1-L_1,\quad
 M_1=1-6f_0-f_1-L_1+T_1,\quad q_1=f_1.
 \end{gathered}
\]

The remaining free index avoids the reduced $s$. Disjoint original
prime ranges make its base condition $s'\mid n$ and fixed common
supports independent of that index. Apply the full free identity,
including the fifth-power correction, to every remaining position:
\[
 \begin{gathered}
 u=w-w_f-f_0-f_1=g_{\rm good}+v+c_{\rm cor}\ge0,\\
 L\ge v+4T,\qquad
 \text{free coefficient exponent}=-u-L+v-4c_{\rm cor}+T-S.
 \end{gathered}
\]
Retain the correction weights $q_p^{-1}$. After the fixed-unit
enlargement, every actual nonunit prime still divides the current
$h\ne0$. Apply divisor Cauchy before dividing $h$, with squared
coefficient energy. For fixed nonunit-prime data,
\[
 F_b\text{ is common to all unit-prime choices }a,\qquad a^4\mid j.
\]
The divisor bounds for fixed-divisor, nonunit-prime and correction
choices contribute arbitrarily small power losses.

The classification is exhaustive:
\[
 w=w_f+f_0+f_1+g_{\rm good}+v+c_{\rm cor}.
\]
It is completed for either sign of every intermediate length excess,
including $u=0$, before M2. The original $Q_0$ retains all annuli,
coprimality conditions and its whole-product divisor condition.

\indent{\it Step 2. The coefficient contribution and length restoration}.
We combine the local coefficient bounds with
Corollary~\ref{cnr:homogeneous}.

Put $e_z=(9/2)(z_0-z)\ge0$. The allocation gives
\[
 \begin{aligned}
 D_f&=\frac92w-e_z-\frac72(z_{C,\rm old}+w_f)
           +\frac32f_0-\frac72f_1-T_1,\\
 D_{\rm free}&=D_f+\frac32u-5v-T,\\
 \mathcal R_{\rm loc}&=-f_0-L_1+T_1-S_1-u-L+v-4c_{\rm cor}+T-S.
 \end{aligned}
\]

Both actual and formal frequency changes equal
\[
 4(f_0+g_{\rm good})-L_1-T_1-L-T,
 \qquad K_0^*-K^*=K_0-K.
\]
Retain all displayed radicals, including canceled natural-zero
factors. The original $C,D,J,g$, structural count and weighted
Fourier measure are unchanged. Lemma~\ref{cnr:sharp} uses its
$-d_D$ only in the original $J$ bracket and gives
\[
 \text{additional squared restoration loss}
 \le\frac{(D_{\rm free}-\mu_{\rm com})_+}{6}.
\]

The original amplifier contribution is included once. Applying
Corollary~\ref{cnr:homogeneous} at $x_{\rm aux}=0$ gives
\[
 \mathcal R_{\rm loc}+\frac{(D_{\rm free}-\mu_{\rm com})_+}{6}
 \le\begin{cases}0,&\text{actual scales},\\
                  \theta_N/6,&\text{nominal annuli}.
     \end{cases}
\]
Neither a positive intermediate defect nor $u>0$ is required.

\indent{\it Step 3. Verification of the length hypotheses for M2}.
We check the available prime length and the resulting ordinary
summation lengths before applying M2.

The partition of the prime factors and the exact coupled identity give
\[
 z_{\rm init}=z+w-z_C-f_0-f_1-u=z-z_{C,\rm old}\ge0,
\]
\begin{align*}
 \frac72z_{\rm init}-D_{\rm free}
 &=\frac72z_0-6w+\frac29e_z+5w_f+5f_1+T_1+5v+T\\
 &\ge\frac72\frac{19}{750}-6\frac1{100}
   =\frac{43}{1500}>0.
\end{align*}

Choose $0<\sigma<10^{-6}$ and smaller edges so that
\[
 D_{\rm temp}\le D_{\rm free}-\mu_{\rm com}+\frac3{125000},
 \qquad \frac72z_{\rm init}-D_{\rm temp}
 >\frac{43}{1500}-\frac3{125000}>0.
\]
Genuine and final-divisor fixing of widths $b_g,b_d$ reduce the
defect by at least $7b_g/2$ and $9b_d/2$, respectively; retain
$-c_2+g_2-t_2\le0$. With $b=b_g+b_d\le z_{\rm init}$,
\[
 \frac92(z_{\rm init}-b)-(D_{\rm temp}-7b/2)
 \ge\frac72z_{\rm init}-D_{\rm temp}>0.
\]

Thus a positive defect has sufficient remaining length of the initial prime product.
For $z_{\rm init}>0$, the auxiliary prime ranges for the amplifier avoid the original
ranges; the amplifier error powers are assigned only to ordinary factors. At
exhaustion, including $z=0$, use
\[
 z_{\rm init}=0\Longrightarrow D_{\rm free}-\mu_{\rm com}
 \le-43/1500,\qquad g=J_++\sigma,\quad\ell=0.
\]
No amplifier prime factor is extracted and no average over auxiliary primes is taken. The strict
margin absorbs $\sigma$ and the subsidiary edges. This also covers
the cases in which all additional primes lie in the common support and $w=0$.

For nonempty coefficients put $t=f_0+u$, $a=f_1+t\le w\le1/100$.
The completed parameters are
\[
 \begin{aligned}
 A_*&=A_t-f_1-t-L_1-L-5c_{\rm cor},\\
 M_*&=1-6t-f_1-L_1-L-5c_{\rm cor}+T_1+5v+T,\\
 q_*&=f_1+v+c_{\rm cor},\qquad m_*=M_*-q_*.
 \end{aligned}
\]
All natural-zero supports remain in $q_*$. Fixed unit primes stay
in the polynomially bounded extra coprimality radical. Ordinary
removal is at most $2m+o(1)$, and $A_t\le691/750$. Hence
\begin{align}
 M_*&\ge1-2m-6a-o(1)\ge27/500-o(1),\notag\\
 m_*&\ge1-2m-7a-o(1)\ge11/250-o(1),\notag\\
 A_*-m_*&=A_t-1+5t+f_1-T_1-4v+c_{\rm cor}-T\notag\\
 &\le A_t-1+6a\le-7/375+o(1).
 \label{zpb:admission}
\end{align}

The same bounds hold at intermediate fixed stages, with M2 only
after classification. Nonempty coefficient and frequency supports give
\[
 \begin{gathered}
 c_C\le A_*+o(1),\qquad R+E_0\le\min(c_C,d_D),\\
 -o(1)\le K\le K_0^*+o(1),\qquad
 K_0^*=2A_*-c_C-d_D+R+E_0-m_*.
 \end{gathered}
\]

Consequently both the global and formal lengths are allowed:
\[
 \begin{aligned}
 d_D&\le2A_*-m_*+o(1)\le A_*-7/375+o(1),\\
 m_*-c_C+d_D-R-E_0&\ge m_*-c_C\ge7/375-o(1)>0.
 \end{aligned}
\]

For the comparison product retain
$L_{\rm ref}=(1/4-L_1-L-5c_{\rm cor})_+$ and its volume branch.
The origin and centered-exceptional ceilings satisfy
\[
 A_t+4t\le721/750<1,\qquad A_t+3t\le1427/1500<1.
\]
These follow from the same full local formulas, with nonpositive
terms discarded only in the upper-bound direction. Keep the original
powerful-product count for the first zero-frequency term. Discard tails on the genuine
coprime expression in the order of Section~\ref{nf:inputs}.
Exact scale products, common support restrictions and both matching
fixed-character means are retained through principal cancellation.

\indent{\it Step 4. Integration and the uncentered norm}.
We integrate the two estimates against the original Fourier measure
and recover the norm on $\mathcal U$.

For each original $C,D,s$ and Fourier tuple, both the estimate with the stated ordering and the estimate with the ordinary factors interchanged fit
\[
 A_t-c_C+\widetilde q+B_C-s_0.
\]
Integrate them in the same original weighted measure, including the paired arithmetic count once and retaining the nonpositive first paired term. The resulting integrated estimate gives~\eqref{zpb:centered}.

On $\mathcal U$, reflection of the longer comparison factor gives
\[
 \text{total reflected length}\le\frac52-4(0.4)+\frac92(0.01)
 =\frac{189}{200}<1.
\]

Apply the original M2 theorem to $P_{\rm cmp}Q_W$. In the positive
norms with weight $\mathcal W(q_k/U)$,
\[
 \begin{aligned}
 \|PQ_W\|_{2,\mathcal U}^2
 &\le2\|P_{\rm c}Q_W\|_{2,\mathcal U}^2
       +2\|P_{\rm cmp}Q_W\|_{2,\mathcal U}^2\\
 &\le2\|P_{\rm c}Q_W\|_{2,\mathrm{lift}}^2
       +2\|P_{\rm cmp}Q_W\|_{2,\mathcal U}^2\\
 &\ll U^{1+\epsilon}\mathfrak S_J(\mathcal W)(1+H)^C.
 \end{aligned}
\]

This proves~\eqref{zpb:original}; the uncentered family still excludes
parameters inducing principal characters.

For a requested $\epsilon>0$, choose the positive step inside the
strict margins, then subsidiary edges, and require
\[
 C_*\xi<\sigma/2,\qquad\eta_{\rm mesh}<\sigma/6,\qquad
 \eta_{\rm mesh}\le10^{-7}\quad\text{for the selected estimate}.
\]
Next fix the original finite prime-range and test-function list,
request sufficiently small divisor, valuation and allocation losses,
and fix the internal weighted derivative/Fourier orders, then the
external height exponent and tail orders, and finally the threshold. The unchanged $J,g$ give
auxiliary-length decrease at least $\sigma/2$; every ordinary sum
is already in the established allowed M2 family. A nonpositive
homogeneous exponent needs only the requested positive loss. Absorb
the single total $\theta_N$ after the fixed large-$U$ threshold
and take the finite maximum over allocation patterns. Constants
remain independent of extracted ideals and integrated Fourier labels.
For $U=Z^d$, retain the fixed positive compact $d$ range and check
$\mathscr L=\ell/d\in[0.21,0.22]$ separately.
\end{proof}

\section{The enlarged amplified norm}
\label{nf:norm}
In this section, we prove the additional amplified norm. The classification of Section~\ref{nf:gauss} gives the homogeneous estimates; a direct bound for small formal summation lengths and the complementary Gauss calculation give the larger domain used in Section~\ref{nf:comparison}.

\subsection{An amplified norm with variable lengths}
In this subsection, we prove a parameter-dependent amplified norm from the classification of Section~\ref{nf:gauss}. We then estimate the unused prime amplitudes for the selection in Section~\ref{nf:comparison}.

\label{jem:section}

This section retains the established cited results and the earlier
bound $\beta_*(F)\le7/8$, which permits $\kappa=3/4$.  The classification of Theorem~\ref{zpb:theorem} is independent of its numerical parameter range. We now give parameter-dependent sufficient inequalities; the comparison follows in Section~\ref{nf:comparison}.  All powers below are
relative to the actual scale of the character parameter $U$.

\begin{theorem}[Amplified norm with variable lengths]
\label{jem:norm}
Retain the arithmetic and analytic conventions of
Theorem~\ref{zpb:theorem} and Section~\ref{nf:inputs}. Fix
$3/8<m_-\le r<1/2$ and $W\ge0$ with
\begin{equation}\label{jem:tau}
 \tau=1-2r-9W>0,\qquad
 C_{\rm add}=\frac52-4m_-+\frac92W<1.
\end{equation}

For disjoint products $Q_0,Q_W$ of complete prime-sum factors with
length exponents $z,w$, put
\[
 \begin{gathered}
 m\in[m_-,r],\qquad 0\le z\le z_0(m)=2(1-2m)/9,\qquad
 0\le w\le W,\\
 P=S_{m,1}S_{m,2}Q_0,\qquad P_{\rm c}=P-P_{\rm cmp}.
 \end{gathered}
\]

Use the canonical equal-product comparison and retain $Q_0$ with
auxiliary removal length $x_{\rm aux}=0$. Then, for every $\epsilon>0$,
\begin{align}
 \sum_k\mathcal W(q_k/U)|P_{\rm c}(k)Q_W(k)|^2
 &\ll U^{1+\epsilon}\mathfrak S_J(\mathcal W)(1+H)^C,
 \label{jem:centered}\\
 \sum_{k\in\mathcal U}\mathcal W(q_k/U)|P(k)Q_W(k)|^2
 &\ll U^{1+\epsilon}\mathfrak S_J(\mathcal W)(1+H)^C.
 \label{jem:original}
\end{align}

The centered sum is unrestricted; $\mathcal U$ is the prescribed
nonexceptional sixth-power-free nonunit family. The bounds hold
for every required finite independent family of smooth weights and
derivatives, with the original Fourier measure, zero and support
conditions, and order of choices. Steps, meshes and internal losses
are chosen inside the fixed strict margins.
\end{theorem}

\begin{proof}
Repeat the exact classification of Theorem~\ref{zpb:theorem} with
the original $C,D,s$ and weighted Fourier measure. Bound zero-length
factors before Poisson, retain every coprimality and natural-zero
factor, and classify all extra positions before M2. The local
identities do not depend on the earlier parameter range.

All homogeneous identities are unchanged.  In particular, with the
notation of the proof using all local prime cases,
\[
 D_{\rm free}=6w-e_z-\frac72z_{C,\rm old}
                  -5w_f-5f_1-T_1-5v-T,
 \qquad  \mu_{\rm com}=\min(c_C,d_D)\ge w_{f,\rm actual},
\]
and the additional loss of restoring the lengths is
$(D_{\rm free}- \mu_{\rm com})_+/6$.  Corollary~\ref{cnr:homogeneous}
makes the complete coefficient exponent plus this loss nonpositive
on actual scales, with the same total $O(1/\log U)$
conversion discrepancy on nominal annuli.  No second use of $-d_D$
or extra structural-family count is made.

The new numerical length conditions are as follows. Put
\[
 F_\tau=\frac79\tau,\qquad
 z_{0,\min}=\frac29(1-2r),\qquad
 A_{\max}=2r+z_{0,\min}=\frac{14r+2}{9}.
\]

The exact coupled remaining-prime margin is bounded below by
\begin{align*}
 \frac72z_{\rm init}-D_{\rm free}
 &=\frac72z_0-6w+\frac29e_z+5w_f+5f_1+T_1+5v+T\\
 &\ge\frac79(1-2r)-6W=F_\tau+W>0.
\end{align*}

Put $D_{\rm sharp}=D_{\rm free}-\mu_{\rm com}$ and choose the
amplifier and edge allowance so that
$D_{\rm temp}-D_{\rm sharp}<F_\tau+W$.
Genuine and final-divisor fixing reduce the defect by at least
$7/2$ and $9/2$ times their respective widths. Hence, for
$0\le b\le z_{\rm init}$,
\[
 \frac92(z_{\rm init}-b)-(D_{\rm temp}-7b/2)
 \ge\frac72z_{\rm init}-D_{\rm temp}>0.
\]

At exhaustion,
\[
 z_{\rm init}=0\Longrightarrow D_{\rm sharp}\le-(F_\tau+W)<0,
 \qquad g=J_++\sigma,\quad\ell=0.
\]

Use the case with no remaining prime factor, without averaging over auxiliary primes.

For $t=f_0+u$ and $a=f_1+t\le w$, the unchanged auxiliary estimate
formulas and ordinary-removal bound
$L_1+L+5c_{\rm cor}\le2m+o(1)$ give
\begin{align*}
 M_*&\ge1-2r-6W-o(1)=\tau+3W-o(1),\\
 m_*&\ge1-2r-7W-o(1)=\tau+2W-o(1),\\
 A_*-m_*&\le A_{\max}+7W-1+o(1)=-F_\tau+o(1).
\end{align*}

For nonempty supports,
\[
 c_C\le A_*+o(1),\qquad R+E_0\le\min(c_C,d_D),\qquad
 -o(1)\le K\le2A_*-d_D-m_*+o(1).
\]

Together with $A_*-m_*\le-F_\tau+o(1)$, this gives
\[
 d_D\le A_*-F_\tau+o(1),\qquad
 m_*-c_C+d_D-R-E_0\ge F_\tau-o(1)>0.
\]

The same conservative bounds hold at each exact comparison stage,
and no M2 estimate precedes the completed classification.

The second-origin and centered-exceptional ceilings, including the
volume reference branch, are respectively
\[
 A_{\max}+5W=1-F_\tau-2W<1,
 \qquad A_{\max}+4W=1-F_\tau-3W<1.
\]

The original zero-frequency term in the first Poisson formula, powerful-product count, tails and exact
equal-product mean cancellations are handled in the order of choices in Section~\ref{nf:inputs}.
The two current-side estimates fit the same Gauss-norm targets, are
integrated in the same weighted Fourier measure and incur
their paired structural count once.  This proves
\eqref{jem:centered}.

For the restoration of the comparison product in the uncentered norm on $\mathcal U$, the reflected total length exponent is at most
\[
 \frac52-4m_-+\frac92W=C_{\rm add}<1.
\]

The initial four ordinary scales have exponent at least $1/4$:
$m_->3/8>1/4$ and $2m_--1/4>1/2$.
Also $W<1/45$, by the exact identity
\[
 1-45W=4\tau+2(1-C_{\rm add})+8(r-m_-)>0.
\]

Thus the original M2 theorem and the triangle inequality give
\eqref{jem:original}.  No parameter inducing a principal character is added back.
The fixed-unit coprimality restrictions are partial products of the original list and
have norm at most $U^{W+o(1)}$; the retained polynomially uniform
common-extra-radical result treats them in the same fixed data.

Choose a positive step, subsidiary edges, mesh for the prime-product lengths
and requested losses inside $F_\tau$, $F_\tau+W$, the positive lower bounds for the summation lengths,
the origin margins and the margin for restoring the comparison product.  Then fix the
original finite list of prime ranges and test functions, finite allocation maximum,
weighted internal orders, then the external height exponent and tail
orders, and finally the threshold.  The strict decrease in the auxiliary summation length and a single total
annular discrepancy are exactly those of the earlier proof.  None
depends on an extracted ideal or subsequent Fourier label.  This
establishes all uniformities asserted above.
\end{proof}

\begin{lemma}[Mean amplitude of the remaining prime factors]
\label{jem:amplitude}
Let $Q_i$ be a finite family of original prime-sum factors on
mutually disjoint prime-ideal ranges, with length exponents
$\lambda_i\ge0$ and amplitude exponents $g_i$ on $\mathscr B$.
Retain the original lower bounds
\[
 |Q_i(k)|\ge U^{\lambda_i g_i-o(1)}
 \qquad(k\in\mathscr B,\ g_i>0).
\]
Suppose
\[
 \begin{gathered}
 \delta>0,\qquad 0\le x\le1/2,\qquad
 0\le g_i\le\delta/2,\\
 \sum_i\lambda_i=\mathscr L\ge L_0>z_0(m),\qquad
 \sum_i\lambda_i g_i=\delta x\mathscr L.
 \end{gathered}
\]
Remove an initial prime product of length at most $z_0(m)$.
If
\begin{equation}\label{jem:aclass}
 a(\delta,x,m)
 =\delta\left\{\frac12-
       \frac{(1/2-x)L_0}{L_0-z_0(m)}\right\}
 =\delta\frac{xL_0-z_0(m)/2}{L_0-z_0(m)}>0,
\end{equation}
the remaining positive-amplitude prime ranges have mean amplitude
at least $a(\delta,x,m)$ and total length at least
\begin{equation}\label{jem:positivewidth}
 P(\delta,x,m)=2xL_0-z_0(m).
\end{equation}

For $0<W<P(\delta,x,m)$ and $\eta_{\rm mesh}$ sufficiently small, with
$\max_i\lambda_i\le\eta_{\rm mesh}$,
selection in decreasing amplitude gives a disjoint product $Q_W$ of
length exponent $w_{\rm sel}$ with
\[
 \begin{gathered}
 W-\eta_{\rm mesh}\le w_{\rm sel}\le W,\\
 |Q_W(k)|^2\ge U^{2a(\delta,x,m)(W-\eta_{\rm mesh})-o(1)}
 \qquad(k\in\mathscr B).
 \end{gathered}
\]
\end{lemma}

\begin{proof}
Write $z\le z_0(m)$ for the removed length and
$D_{\rm amp}=\delta(1/2-x)\mathscr L$ for the total deficit from maximal amplitude.
The remaining mean $\overline g$ satisfies
\[
 \overline g\ge\frac\delta2-\frac{D_{\rm amp}}{\mathscr L-z}
 \ge\frac\delta2-
       \frac{\delta(1/2-x)L_0}{L_0-z_0(m)}
 =a(\delta,x,m).
\]
Here
\[
 \frac{\partial}{\partial z}
 \left(\frac\delta2-\frac{D_{\rm amp}}{\mathscr L-z}\right)\le0,
 \qquad
 \frac{d}{d\mathscr L}\frac{\mathscr L}{\mathscr L-z_0(m)}\le0.
\]

The original zero-amplitude length is at most
$2D_{\rm amp}/\delta=(1-2x)\mathscr L$. Thus the unused positive
length is at least
\[
 \mathscr L-z-(1-2x)\mathscr L
 =2x\mathscr L-z\ge2xL_0-z_0(m).
\]
Removing zero amplitudes increases a positive mean. Since
$\lambda_i\ge0$ and $\max_i\lambda_i\le\eta_{\rm mesh}$, selection of complete
factors in decreasing amplitude gives length in $[W-\eta_{\rm mesh},W]$ and
\[
 \log_U|Q_W(k)|^2\ge2a(\delta,x,m)(W-\eta_{\rm mesh})-o(1).
\]

Apply the original amplitude lower bounds before differentiating weights.
\end{proof}

The lower bound in \eqref{jem:aclass} is sharp given only the
upper amplitude bound, the total mean and the removed length of the initial prime product.  At
$\mathscr L=L_0$ take an initial prime product of width $z_0(m)$ and
amplitude $\delta/2$, and give every remaining position the common
amplitude $a(\delta,x,m)$.  Its weighted total is exactly
$\delta xL_0$, the decreasing-amplitude rule removes the factors of maximal amplitude first, and every unused subproduct has that same mean.
This is a sharpness statement for the scalar amplitude data; it
does not assert that such a formal amplitude class is nonempty
arithmetically.

\begin{corollary}[A norm bound on amplitude classes and the resulting saving]
\label{jem:selected}
Under Theorem~\ref{jem:norm}, fix an amplitude class $\mathscr B$ with
\[
 a=a(\delta,x,m)>0,\qquad
 0<W<\min\{(1-2m)/9,\ (8m-3)/9,\ 2xL_0-z_0(m)\}.
\]
Then
\[
 s<2aW\quad\Longrightarrow\quad
 \sum_{k\in\mathscr B}\mathcal W(q_k/U)|P(k)|^2
 \ll U^{1-s+\epsilon}\mathfrak S_J(\mathcal W)(1+H)^C.
\]
After separately extracting the initial prime-product saving, the
reflected fourth moment and H\"older inequality give any additional
first-moment saving
\begin{equation}\label{jem:gamma}
 0<\gamma(\delta,x,m)<\frac{a(\delta,x,m)W}{2}.
\end{equation}
Uniformity on parameter families
requires positive lower bounds for the retained length and selection
margins and for
\[
 2aW-s,\qquad aW/2-\gamma.
\]
\end{corollary}

\begin{proof}
For any $0<\gamma<aW/2$, choose $s$ and then the mesh and
internal loss so that
\[
 4\gamma<s<2a(W-\eta_{\rm mesh})-o(1)<2aW.
\]
On the original selected class,
\[
 |Q_W(k)|^2\ge U^{s-o(1)}
 \quad\Longrightarrow\quad
 \sum_{k\in\mathscr B}\mathcal W(q_k/U)|P(k)|^2
 \ll U^{-s+\epsilon}
       \sum_{k\in\mathcal U}\mathcal W(q_k/U)|P(k)Q_W(k)|^2.
\]
Equation~\eqref{jem:original} gives the claimed norm bound.
H\"older of order four then gives
\[
 \gamma<s/4,\qquad s<2aW
 \quad\Longrightarrow\quad 0<\gamma<aW/2.
\]

The amplitude bound precedes Sobolev and derivative expansion.
Choose products from the original class data, then fix derivative
weights and Fourier orders. Uniform positive gaps in the length,
selection and gain inequalities make these choices uniform.
\end{proof}
These bounds use the original norm, independently of any older
restricted-remainder error term.

For a rectangle $\delta\in[d_0,d_1]$, $x\in[x_0,1/2]$,
$m\in[m_-,r]$, a uniform lower mean is
\[
 a_{\rm box}=d_0\left\{\frac12-
 \frac{(1/2-x_0)L_0}{L_0-z_0(m_-)}\right\}>0,
\]
and available length of positive-amplitude prime factors is at least $2x_0L_0-z_0(m_-)$.
The upper endpoint $d_1$ does not enter this sharper amplitude bound:
the amplitude bound and its deficit have the same factor $\delta$.  For
$d_0=2/5$, $x_0=12/25$, $L_0=21/100$, $m_-=2/5$, one obtains
$a_{\rm box}=3536/18625$. Bounding the deficit instead by the separate
maxima $\delta\le11/20$ and $\mathscr L\le11/50$ of the box of
Theorem~\ref{zpb:theorem} gives only
\[
 \frac{d_0}2-\frac{(11/20)(1/2-x_0)(11/50)}{L_0-z_0(m_-)}
 =\frac15-\frac{1089}{74500}=\frac{13811}{74500}<a_{\rm box}.
\]

The theorem also permits a requested prime-product length depending on the ordinary length $W(m)$, provided
$1-2m-9W(m)$ and the selected margin in the available positive-amplitude prime length have uniform
positive lower bounds on the chosen compact band.  At the level of
these sufficient length conditions, the limiting pointwise gain is
\[
 \gamma_{\rm lim}(\delta,x,m)
 =\frac{a(\delta,x,m)}2
 \min\left\{\frac{1-2m}{9},\frac{8m-3}{9},\ 2xL_0-z_0(m)\right\}.
\]

This is a supremum for this particular norm-and-selection exponent calculation;
its strict boundary is not asserted attainable and it is not an
optimality theorem for other analytic estimates or zero-free methods.

\begin{lemma}[An allowed choice for each amplitude class]
\label{jem:balance}
On a compact amplitude-class set $\mathcal K$, suppose
\[
 \begin{gathered}
 \tau>0,\qquad m_->3/8,\qquad m_-\le m_0<(1-\tau)/2,\\
 a_0(\delta,x)=a(\delta,x,m_-)>0,\qquad
 t\in C(\mathcal K;(0,\infty)).
 \end{gathered}
\]
Set
\begin{align*}
 r(\delta,x)&=\frac{a_0(1-\tau)/18+t m_0}{a_0/9+t},\\
 W(\delta,x)&=\frac{1-2r(\delta,x)-\tau}{9}.
\end{align*}
Then
\[
 \begin{gathered}
 m_-\le r<(1-\tau)/2,\qquad W>0,\\
 1-2r-9W=\tau,\qquad a_0W/2=t(r-m_0).
 \end{gathered}
\]
If, uniformly on this set,
\[
 W<\min\{(8m_--3)/9,\ 2xL_0-z_0(m_-)\}
\]
with a positive gap, the norm on $m\in[m_-,r(\delta,x)]$ supplies
every gain satisfying
\[
 \gamma(\delta,x)>0,\qquad
 \inf_{\mathcal K}\{a_0W/2-\gamma\}>0,
\]
with uniform positive loss margins. The finite class selections may
therefore use these class-dependent endpoints and lengths. For a
fixed finite class set, all strict margins are made uniform by
taking their finite minimum.
\end{lemma}

\begin{proof}
Put $A=a_0/9>0$ and $M=(1-\tau)/2$. Then
\[
 r=\frac{AM+t m_0}{A+t},\qquad
 r-m_0=\frac{A(M-m_0)}{A+t}>0,\qquad
 M-r=\frac{t(M-m_0)}{A+t}>0.
\]
Consequently
\[
 m_-\le m_0<r<M,\qquad
 W=\frac{2(M-r)}9>0,\qquad
 1-2r-9W=\tau,\qquad
 \frac{a_0W}{2}=t(r-m_0).
\]

For $m\ge m_-$, Lemma~\ref{jem:amplitude} gives $a(\delta,x,m)\ge a_0$.
Theorem~\ref{jem:norm} and Corollary~\ref{jem:selected} apply with
formal margin $7\tau/9$ and the stated remaining strict gaps.
Continuity on $\mathcal K$ and the prescribed gain gap give
\[
 \inf_{\mathcal K}t>0,\qquad \inf_{\mathcal K}W>0,\qquad
 \inf_{\mathcal K}(a_0W/2-\gamma)>0.
\]

Together with the assumed upper-length gaps, these bounds permit
common positive steps, meshes, orders and thresholds. All choices
precede derivatives and Fourier integration; the separate contour
conditions on $t$ still have to be checked.
\end{proof}

\subsection{A direct estimate for small transformed length exponents}
In this subsection, we bound the actual Gauss polynomial when its formal summation-length exponent is small. The complementary range is treated in Section~\ref{jdr:section}.

\label{jtf:section}

\indent{\it The length exponent and the frequency cutoff}.
We distinguish the transformed summation-length exponent from the Fourier-frequency cutoff.

Write $A=A_*$, $m=m_*$, $q=q_*$ for the completed auxiliary parameters,
$c=c_C$, $d=d_D$, and $u=R+E_0$.  These identities are numerical
exponent notation for the actual completed norm even when a formal
ordinary moment family would not be allowed.  Put
\[
 \alpha=A-c,\qquad t=d-u\ge0,\qquad
 m_{\rm f}=m-c+t,\qquad \nu=-m_{\rm f}.
\]

The exact cutoff identity is
\[
 K_0^*=2A-c-d+u-m=2\alpha+\nu.
\]

Thus a negative formal exponent $m_{\rm f}$ does not imply an empty
actual frequency annulus.  For example, $\alpha=0$ leaves a possible
constant Gauss polynomial $\mathcal G(1,h)=1$ and a nonempty actual
frequency range of exponent $\nu>0$.  It is the true $h$ cutoff,
not $m_{\rm f}$, that controls counting of the actual frequencies.

\begin{lemma}[A direct bound for the Gauss polynomial]
\label{jtf:raw}
Retain the common support, divisor parameters, coefficient families
and Fourier coordinates of the local decomposition.
The factor $\vartheta(n)$ below is the fixed coefficient factor
in the cited Gauss polynomial, with its prescribed zeros; it is
independent of the frequency $h$. Put
\[
 \Phi(h)=U^{-\alpha/2}\sum_n B(n)\vartheta(n)
             1_{s'\mid n}1_{(n,\mathfrak r_*)=1}\mathcal G(n,h),\qquad
 s'_0=\log_Uq_{s'}.
\]
Here $q_n\asymp U^\alpha$ on the two equal-product rectangles;
$B(n)$ is the original finite convolution of smooth weights and
fixed finite-group prime coefficients. Retain all support and
zero-extension conditions. After extracting the fixed weight
seminorms, let $0\le\omega(h)\le1$ be the normalized frequency cutoff.
Then, for every retained frequency range of exponent $K$,
\[
 \sum_{0<q_h\ll U^K}\omega(h)|\Phi(h)|^2
 \ll U^{K_++2\alpha-2s'_0+\epsilon}
       \mathfrak S_J(\mathcal W)(1+H)^C,
 \qquad K_+=\max(K,0).
\]

The positive loss includes all dyadic-scale discrepancies; the
Fourier orders are those of the original weighted estimate.
\end{lemma}

\begin{proof}
For fixed factor count the coefficients satisfy an ideal-divisor
bound, uniformly in the fixed arithmetic labels. With the original
weight seminorms and height factors understood,
\[
 |\mathcal G(n,h)|\le q_n^{1/2},\qquad
 \sum_{\substack{q_n\asymp U^\alpha\\s'\mid n}}|B(n)|
 \ll U^{\alpha-s'_0+\epsilon}.
\]

The two centered products have the same scale. Hence
\[
 \begin{aligned}
 |\Phi(h)|
 &\le U^{-\alpha/2}
       \sum_{\substack{q_n\asymp U^\alpha\\s'\mid n}}
          |B(n)|q_n^{1/2}\\
 &\ll U^{\alpha-s'_0+\epsilon}
       \mathfrak S_J(\mathcal W)^{1/2}(1+H)^C.
 \end{aligned}
\]
A nonempty product has $s'_0\le\alpha+O(1/\log U)$. The actual nonzero
frequency orbits, including bounded unit frequencies, satisfy
\[
 \#\{h:0<q_h\ll U^K\}\ll U^{K_++\epsilon}.
\]
Squaring the pointwise bound and summing proves the assertion.
The zero-frequency term in the first Poisson formula is separate. Keep all natural zeros and
support restrictions in the polynomial; only their absolute values
are bounded by one. Integrate the polynomial Fourier-height factors
in the original measure after fixing a sufficiently high order.
No additional restricted moment family or family count is introduced.
\end{proof}

\begin{proposition}[Direct estimate for small transformed length exponents]
\label{jtf:terminal}
Retain the actual coefficient-square bounds for all local prime cases and
natural-zero conventions.  Fix $\rho_{\rm term}=1/100$ and suppose
$m_{\rm f}\le\rho_{\rm term}$.  Let the class parameters obey
\[
 \frac38<m_-\le r<\frac12,\qquad
 \eta_{3/4}=\frac79(1-2r)-6W>0,\qquad
 C_{\rm add}=\frac52-4m_-+\frac92W<1,
\]
with actual extra length $w\le W$. Then, relative to the original
one-sided Gauss target, this branch has exponent less than
\[
 -\frac{7249}{18600}<-\frac38,
\]
before arbitrarily small requested losses.
\end{proposition}

\begin{proof}
Put $B_C=(3c-5d-R)_+/6$.
The original one-sided exponent, before the local prime removals, is
\begin{equation}\label{nf:incoming-target}
 \Lambda_{\rm in}=A_t-c+u+B_C-s_0,\qquad u=R+E_0,
\end{equation}
where $A_t=2m_{\rm ord}+z+w$ is the original product length,
$m_{\rm ord}$ is its ordinary length before classification, and
$s_0$ is the original inner divisor length. The $m$ in the completed
Gauss parameters is instead the residual length $m_*$. This is the allowance
of~\cite[equation (12.3)]{NF3} at the
original fixed $C,D$ data. For the completed polynomial,
\[
 s'_0=s_0-f_0-f_1,\qquad
 \Lambda_*=(A-c)+q+u+B_C-s'_0.
\]

Consequently the exact change in the allowance is
\[
 \Lambda_*-\Lambda_{\rm in}=A-A_t+q+f_0+f_1.
\]

This notation does not assume a moment theorem at that target.
The actual frequency cutoff gives
\[
 \begin{gathered}
 K\le2\alpha+\nu+o(1),\qquad
 \nu\ge-\rho_{\rm term},\quad\alpha\ge-o(1),\\
 K_+\le2\alpha+\nu+\rho_{\rm term}+o(1).
 \end{gathered}
\]
Subtracting $\Lambda_*$ from Lemma~\ref{jtf:raw} gives at most
\[
 3\alpha+\nu-s'_0-q-u-B_C+\rho_{\rm term}+o(1).
\]

The local coefficient contribution after classification, including the difference between
this affine target and the given target, is
\[
 \mathcal R_{\rm loc}=
 -f_0-L_1+T_1-S_1-u_{\rm free}-L+v-4c_{\rm cor}+T-S.
\]

The length $u_{\rm free}=g_{\rm good}+v+c_{\rm cor}$ is the freely
removed length denoted by $u$ in Sections~\ref{nf:gauss}
and~\ref{jem:section}. It is distinct from the common-support
quantity $u=R+E_0$ used here.
The actual squared coefficient exponent and the allowance change give
\[
 \begin{aligned}
 &(-f_0-f_1+T_1-S_1+T-S)
                  +(\Lambda_*-\Lambda_{\rm in})\\
 &\qquad=A-A_t+q+T_1-S_1+T-S=\mathcal R_{\rm loc}.
 \end{aligned}
\]
Here $s'_0=s_0-f_0-f_1$; the fixed-data coefficient energy is retained.

Since $R\le u$ and $d=u+t$,
\[
 u+B_C\ge u+\left(\frac c2-u-\frac{5t}{6}\right)_+
             \ge\frac c2-\frac{5t}{6}.
\]
Also $c\ge m+t-\rho_{\rm term}$.  Dropping the favorable $-s'_0$ shows
that the complete relative exponent is at most
\begin{align*}
 &\mathcal R_{\rm loc}+3(A-c)+(c-m-t)-q-u-B_C+\rho_{\rm term}\notag\\
 &\qquad\le\mathcal R_{\rm loc}+3A-\frac72m-q
                    -\frac83t+\frac72\rho_{\rm term}\notag\\
 &\qquad\le\mathcal R_{\rm loc}+3A-\frac72m-q
                    +\frac72\rho_{\rm term}.
\end{align*}

Put $L_1=f_1+4T_1+e_1$ and $L=v+4T+e$, with $e_1,e\ge0$.
The exact completed expressions give the identity
\begin{align*}
 \mathcal R_{\rm loc}+3A-\frac72m-q
 ={}&3A_t-\frac72+17f_0+\frac52f_1+17g_{\rm good}
       +\frac52v+18c_{\rm cor}\\
 &-\frac92(T_1+T)-S_1-S-\frac{e_1+e}{2}\notag\\
 \le{}&3A_t-\frac72+18w.
\end{align*}
All variables here refer to the same completed allocation, before
the direct bound is inserted.  The fixed prime dividing $s$ choices satisfy a divisor bound;
actual nonunit-prime indices were already treated by original-frequency divisor
Cauchy, with their squared coefficient energy retained; correction
indices retain their absolute coefficient mass of arbitrarily small power growth.  The direct
bound is uniform in those fixed data and introduces no new count.

The length constraint for the amplitude class gives
\[
 A_t\le\frac{14r+2}{9}+W=1-5W-\eta_{3/4}.
\]
Moreover
\[
 1-\frac{279}{7}W
 =\frac{36}{7}\eta_{3/4}+2(1-C_{\rm add})+8(r-m_-)>0,
\]
so $W<7/279$.  The total exponent is consequently less than
\[
 -\frac12+3W-3\eta_{3/4}+\frac72\rho_{\rm term}
 <-\frac{7249}{18600}<-\frac38,
\]
before sufficiently small requested losses.  It fits the original
one-sided target with a fixed strict margin.  This proof uses no
earlier Gauss norm estimate on a family with a negative formal summation-length exponent.
\end{proof}
Here $\eta_{3/4}$ is $\eta_\kappa$ of Section~\ref{nf:bootstrap} at
$\kappa_m=3/4$. No ordinary
sum of positive formal length is reconstructed.

For $m_{\rm f}>\rho_{\rm term}$, we use the direct Gauss calculation of Proposition~\ref{jdr:return}. Lemma~\ref{jdr:benchmark} supplies a numerical comparison while retaining the actual outer ideal. These estimates are combined in Theorem~\ref{jcn:norm}.

\subsection{The complementary Poisson estimate}
In this subsection, we prove the complementary one-sided Gauss estimate. Together with Section~\ref{jtf:section}, it gives the norm domain in Section~\ref{jcn:section}.

\label{jdr:section}

This subsection concerns a Gauss norm already obtained by the actual
first transform and the exact local Gauss-sum decompositions.
It does not apply the original first-Poisson estimate to an invented
ordinary family.  In particular the original outer ideal $D$ is
retained as a fixed label, not reconstructed as a new factor
in the shorter completed coefficient sum.

\begin{lemma}[An auxiliary outer-length parameter]
\label{jdr:benchmark}
For the completed Gauss norm above, assume
$c\le A$ and $R+E_0\le\min(c,d)$. Set
\[
 \widehat d=\min(d,A),\qquad
 \widehat K_0=K_0+d-\widehat d,\qquad
 \widehat\Delta=\widehat K_0-K.
\]
Then
\begin{gather*}
 \widehat d\le A,\qquad R+E_0\le\min(c,\widehat d),\qquad
 K\le\widehat K_0+\delta_1,\\
 B_C(\widehat d)=B_C(d),\qquad
 \min(c,\widehat d)=\min(c,d),\\
 \widehat K_0=2A-c-\widehat d+R+E_0-m,\qquad
 \widehat d+\widehat\Delta=d+(K_0-K).
\end{gather*}

The local exceptional-character savings are denoted by
$F_1^{\rm loc},F_2^{\rm loc}$. The first is given
in~\eqref{nf:return-dependence-4}; the second is the saving
of~\cite[Section 12.8.2]{NF3}, bounded below in the proof of
Proposition~\ref{jdr:return}. This numerical replacement preserves the
$J,g,F_1^{\rm loc}$ formulas, origin
and length-restoration exponents, prime lengths and target exponent.
It changes neither the polynomial, the actual cutoff and fixed ideal
$D$, nor its character factors, outer measure and previously discarded tails.
With $\widehat m_{\rm f}=m-c+\widehat d-R-E_0$,
\[
 \begin{array}{ll}
 \widehat m_{\rm f}\le\rho_{\rm term}:&
 \text{Proposition~\ref{jtf:terminal} applies with the same target},\\
 \widehat m_{\rm f}>\rho_{\rm term}:&
 \widehat m_{\rm f}>0,\quad\widehat d\le A.
 \end{array}
\]
No new coefficient family or ideal of norm $U^{\widehat d}$ is introduced.
\end{lemma}

\begin{proof}
The case $d\le A$ is unchanged. If $d>A$, then
\[
 \widehat d=A,\qquad
 3c-5\widehat d-R\le-2A-R\le0,\qquad
 R+E_0\le c\le A=\widehat d.
\]

Thus both positive parts defining $B_C$ vanish, and
\[
 B_C(\widehat d)=B_C(d)=0,\qquad
 \min(c,\widehat d)=\min(c,d)=c,\qquad
 \widehat d+\widehat K_0-K=d+K_0-K.
\]
These are precisely the outer-length invariants in the formulas
below; $\widehat K_0\ge K_0$ preserves the actual cutoff.
The direct estimate uses the same cutoff bound, target and
common-support inequalities. The polynomial, ideal $D$, kernels
and discarded tails are unchanged. At nominal endpoints use the
support-envelope construction below.
\end{proof}

\indent{\it Dependence on the outer length in the cited Gauss calculation}.
Set $D_0=d+K_0-K$. The formulas below are the
corresponding expressions in~\cite[Sections 12.7.1--12.8.3 and
Appendix C.4]{NF3}, with its amplifier lengths $w,w_o$ written here
as $a,a_o$. Its amplifier density $\ell$ is written $\ell_a$ to
separate it from the global prime length.
\begin{align}
 J&=D_0-c-2a+a_o,
 &\Lambda_a&=A-c+\widetilde q+a_o+B_C-s'_0,
                                      \label{nf:return-dependence-1}\\
 M'&=M+J-g-g_2+t_2,
 &\Delta'&=b_2-p_2+a+B_C+\ell_a,
                                      \label{nf:return-dependence-2}\\
 \mathcal D_{\rm ret}&\le a-D_0-a_o+g+2\theta_N,
 &\mathcal O_{\rm ret}&=A-M-D_0-a_o-B_C+g-\ell_a,
                                      \label{nf:return-dependence-3}\\
 F_1^{\rm loc}&=\frac c6+\frac{5D_0}{6}+\frac a3+
       \frac{\widetilde q}{6}+a_o+B_C-\frac{5g}{6}+\ell_a.
                                      \label{nf:return-dependence-4}
\end{align}
Here $\mathcal D_{\rm ret}$ is the length excess before prime
restoration and $\mathcal O_{\rm ret}$ is the excess for the zero-frequency term in the second Poisson formula before the local coefficient contribution. The first line is
\cite[equations (12.3)--(12.4)]{NF3}; the transformed width and its
normalization are~\cite[equation (12.6) and Appendix C.4]{NF3}.
The last two lines are the pre-restoration expression
of~\cite[Section 12.8.1]{NF3} and the origin and exceptional
expressions of~\cite[Sections 12.7.3 and 12.8.2]{NF3}.

Under Lemma~\ref{jdr:benchmark},
\[
 \widehat d+\widehat K_0-K=D_0,\qquad
 B_C(\widehat d)=B_C(d),\qquad
 \min(c,\widehat d)=\mu_{\rm com}.
\]
Thus~\eqref{nf:return-dependence-1}--\eqref{nf:return-dependence-4}
are invariant. The $F_2^{\rm loc}$ terms in~\cite[Section 12.8.2]{NF3}
use only the new second common support; the centered mean
in~\cite[Section 12.8.3]{NF3} uses the unchanged actual equal-product
rectangles. The original outer $D$-sum and its weight stay fixed.
Tails are estimated from actual kernels and cutoffs before this
numerical replacement; no outer count is recomputed at $\widehat d$.

\indent{\it Dyadic length exponents and support errors}.
For nonempty nominal supports choose the single total
$\theta_N=O(1/\log U)$ so that
\[
 c\le\overline A:=A+\theta_N,\qquad\overline A\ge0,\qquad
 \widehat d_N=\min(d,\overline A),\quad
 \widehat K_{0,N}=K_0+d-\widehat d_N.
\]

The common-support saving and the target exponent are preserved exactly:
\[
 \begin{array}{c|c|c}
 &B_C(d)=B_C(\widehat d_N)&\min(c,d)=\min(c,\widehat d_N)\\\hline
 d>\overline A&0&c\\
 d\le\overline A&B_C(d)&\min(c,d).
 \end{array}
\]
Also $\widehat d_N\le A+\theta_N$; relative to the idealized
comparison, the numerical change is at most $\theta_N$ wherever
the ideal lengths are nonnegative. Include it in the total support error.
The envelope changes no ordinary test, normalization, smooth-weight
argument or exact centered product.

If a nonempty endpoint has negative nominal $A$ or $\alpha=A-c$,
its negative part is $O(\theta_N)$. In a nonempty regular branch,
\[
 m_{\rm f}>\rho_{\rm term},\quad K\ge-o(1),\quad
 K\le2\alpha-\rho_{\rm term}+O(\theta_N)
 \quad\Longrightarrow\quad
 \alpha\ge\rho_{\rm term}/2-o(1).
\]
Bounded coefficient-support endpoints therefore use the direct
estimate, whose fixed saving absorbs the same support error. Actual centers
and product identities are preserved.

\begin{proposition}[The complementary Gauss-norm bound]
\label{jdr:return}
Retain the Gauss-sum, correlation-Poisson, weight, common-coefficient,
zero-extension, exceptional-mean and M2 hypotheses of
Section~\ref{nf:inputs}, with $\kappa_m=3/4$. For a completed positive
Gauss norm with fixed outer parameters $C,D,s$, put
\[
 \alpha=A-c,\qquad \widetilde q=q+R+E_0,\qquad M=m+q,\qquad
 K_0=2A-c-d+R+E_0-m.
\]
Here $c=\log_Uq_C$ and $d=\log_Uq_D$, or the auxiliary numerical
value of Lemma~\ref{jdr:benchmark}. Assume
\[
 \begin{gathered}
 R+E_0\le\min(c,d),\qquad c\le A+o(1),\qquad
 K\le K_0+\delta_1,\quad0\le\delta_1<\xi,\\
 m-c+d-R-E_0>\rho_{\rm term}>0.
 \end{gathered}
\]

The actual global lengths are uniformly positive; all length exponents
and fixed support norms lie in the original bounded polynomial ranges.
Retain the exact coefficients and equal-product scales, the comparison
factor after prime-power removal, and the full remaining-prime-length margin.
For the original length $A_t$ and removed length $t_{\rm loc}$
of~\eqref{nf:local-absorbed-width}, also retain uniform strict margins
\[ A_t+4t_{\rm loc}<1,\qquad A_t+3t_{\rm loc}<1.\]
Then the one-sided Poisson estimate has target
\[
 \Lambda=\alpha+\widetilde q+B_C-s'_0,\qquad
 B_C=(3c-5d-R)_+/6.
\]

For every prescribed $\varepsilon_{\rm loc}>0$, the additional
squared length-restoration loss is at most
\[
 \frac{(D_{\rm free}-\min(c,d))_+}{6}+\varepsilon_{\rm loc}.
\]

The steps, support errors and complete-factor excesses are chosen
inside this loss and the fixed strict margins, in the order of
Section~\ref{nf:inputs}.
The origin and exceptional-term estimates and weighted orders are
unchanged. M2 is applied only to auxiliary ordinary sums satisfying the moment length conditions;
the inequality $d\le A$ is not required.
\end{proposition}

\begin{proof}
Use the actual normalized Gauss polynomial of Lemma~\ref{jtf:raw}.
The positive formal length selects this branch; an ordinary moment
is used only on sums formed after the second Poisson transform.
For each fixed tuple, the convolution coefficients and their
multiplicative presentation are independent of $h$. Only the Gauss
coefficient and an already bounded scalar depend on $h$; all natural
zeros remain in the Gauss polynomial. Thus this is the same common
polynomial for the fixed-divisor and unit-prime arguments.

\emph{The frequency sum and the amplifier.}
Keep the original bounded sum over $h$ through the sixth-power amplifier
identity, averaging over allowed auxiliary primes and Jensen's inequality. With $R_{\rm fix}$
the product of the other fixed supports, the pool exclusions satisfy
\[
 \#\{\mathfrak p\text{ in the pool}:\mathfrak p\mid hs'CDR_{\rm fix}\}
 \ll\log U,
\]
since all these supports have bounded polynomial norms. The pool
lies beyond the remaining original prime ranges, after the step
and mesh are fixed. Representation multiplicity uses the actual
bounded frequency range and positive pool step.

Use $a$ for an extraction from the original amplifier and $a_o\le a$ for
its new radical, reserving the letter $w$ for the original extra
product.  Set
\[
 a_0=A-c-a,\quad
 J=d-c+(K_0-K)-2a+a_o.
\]

When prime-sum factors remain, use~\cite[Section 12.7.2]{NF3}:
\[
 \begin{array}{c|c|c|c}
 & (a,a_o)&\ell_a&g\\\hline
 \text{amplified main term}&(0,0)&\sigma/3&J_++2\sigma\\
 \text{fixed amplifier error}&\text{original }(a,a_o)&0&J_++\sigma.
 \end{array}
\]

If no prime-sum factor remains, use instead
\begin{equation}\label{nf:no-prime-choice}
 a=a_o=\ell_a=0,\qquad g=J_++\sigma.
\end{equation}
There is then no average over auxiliary primes or density factor. The identity
$g-J_+=\sigma$ retains the strict decrease in the transformed summation length;
the origin and exceptional allowances are no worse than for the
prime-bearing choice. This is also the choice used when the
available length of the initial prime product is exhausted, as in
Theorem~\ref{jcn:norm}.

The corresponding normalizations, with no averaging in the no-prime case, give the allowance
\[
 \Lambda_a=a_0+\widetilde q+a_o+a+B_C-s'_0.
\]
These are identities for the original expression and amplifier errors;
they require no second ordinary coefficient sum of length exponent $A$.

\emph{Second Poisson and ordinary sums after the second Poisson transform.}
Restore the complete sums before squaring.  The full finite
correlation identity gives the earlier second-Poisson formula,
with prefactor $U^{K+g-\ell_a-a_0}$ and its inverse roots.
Retain every fixed common coprimality restriction.  Estimate high-frequency tails
on this genuine expression before any artificial coprime extension.
The common Fourier boxes are chosen before the new remaining
labels, exactly as in the earlier proof with the original weighted seminorms.
All smooth weights here are the actual transformed smooth weights, whose
orders are uniform on bounded polynomial ranges.

For its genuine second common support use the earlier variables
$b_2,p_2,g_2,t_2,V$, with their actual valuations and zero branches.
The nonzero summation parameters after the second Poisson transform have
\begin{align*}
 m'&=2a_0-K-g-g_2-V,\\
 q'&=\widetilde q+a_o+t_2+V,\\
 M'&=m'+q'=M+J-g-g_2+t_2\le M-\sigma.
\end{align*}
Substitute $K_0$ in the equality. For the decrease,
\[
 J-g\le-\sigma,\quad t_2-g_2\le0
 \quad\Longrightarrow\quad M'\le M-\sigma.
\]

The nonzero frequency annulus is empty if its cutoff lies below
the minimum exterior norm. At a bounded endpoint include the edge
$0\le\delta_2<\xi$ before declaring its summation range:
\[
 \text{nonempty}\Longrightarrow m'+\delta_2\ge0,\qquad
 M'_{\rm act}\le M'+\delta_2<M-\sigma+\xi.
\]

The exact second normalization is
\[
 \lambda_0=K+g-\ell_a-a_0+p_2-s'_0+g_2-t_2-b_2,
 \qquad \Lambda_a-\lambda_0=M'+\Delta',
\]
where $\Delta'=b_2-p_2+a+B_C+\ell_a\ge a+\ell_a$.
The complete last-divisor allocation keeps unrestricted quotients,
both actual rectangle products and all surviving prime annuli.
Its paired weight and count are the original weighted measures with arbitrarily small power growth.  Original fixed $D$ is not summed again here; only the
genuine new second common support is counted once.
The restored ordinary sums have the radical in the original character formula, including canceled factors.  Their exceptional split
is made only after the final character has been formed.  The
established M2 theorem, rather than an induction hypothesis for
the new amplified family, bounds each allowed auxiliary sum.

\emph{Length restoration.}
Before its coarse substitution, the earlier length defect is
\[
 a-d-(K_0-K)-a_o+g+2\theta_N.
\]
Its exact common-length maximum is
\[
 -d-(K_0-K)-a_o+J_+
 =\max\{-d-(K_0-K)-a_o,-c-2a\}
 \le-\min(c,d)+\delta_1.
\]
Only $c,d,a,a_o\ge0$ and $K_0-K\ge-\delta_1$ are used.
The same extra global defect $D_{\rm free}$ from the actual
full local decomposition therefore gives the additional squared
loss at most $(D_{\rm free}-\min(c,d))_+/6+\varepsilon_{\rm loc}$.

For the prescribed $\varepsilon_{\rm loc}>0$, choose the positive
steps and subordinate support and mesh losses so that the prescribed
exponent losses, including the excess from one complete factor,
sum to less than $\varepsilon_{\rm loc}$. After fixing the finite
prime-factor list, take $U$ sufficiently large to absorb
$\theta_N=O(1/\log U)$ in this same loss.

The original amplifier estimate accounts for its own $a+\ell_a$ portion
once.  The unchanged coupled remaining-prime identity justifies
every restoration of allowed lengths; prime exhaustion uses the cited estimate for arbitrary ordinary lengths with no remaining prime factor in the earlier order.
No given Gauss estimate outside the established length range is assumed.

\indent{\it The total length removed by the local identities}.
In the origin and exceptional estimates below, put
\begin{equation}\label{nf:local-absorbed-width}
\begin{split}
 u_{\rm free}&=g_{\rm good}+v+c_{\rm cor},\\
 t_{\rm loc}&=f_0+u_{\rm free}=w-w_f-f_1,
 \qquad 0\le t_{\rm loc}\le w\le W.
\end{split}
\end{equation}

This is the quantity denoted by $t$ in the decomposition into all local prime cases
of Section~\ref{zpb:section}. Here $u_{\rm free}$ is the removed
prime width; it is distinct from the common-support length $u=R+E_0$
in Section~\ref{jtf:section}. The displayed identity follows from
the partition $w=w_f+f_0+f_1+u_{\rm free}$.

\emph{The zero-frequency term in the second Poisson formula.}
Its length excess in the cited Poisson formula before the local coefficient contribution is
\[
 A-M-d-(K_0-K)-a_o-B_C+g-\ell_a+O(\theta_N).
\]

The exact maximum and $g-J_+\le2\sigma$ give
\[
 \begin{aligned}
 \mathcal O_{\rm ret}
 &\le A-M-\min(c,d)+\delta_1-B_C+2\sigma-\ell_a
       +O(\theta_N)\\
 &\le A-M+O(\sigma+\xi+\theta_N).
 \end{aligned}
\]
Adding the original local coefficient contribution yields
\[
 \mathcal O_{\rm total}\le A_t-1+4t_{\rm loc}
                         +O(\sigma+\xi+\theta_N).
\]

This uses the existing full origin formula.

\emph{Sparse exceptional character parameters and their means.}
The earlier local correlation table and natural zeros force the
same prescribed exterior sixth-power-free part.  All earlier
supports of the fixed character factors and the additional restrictions still impose coprimality, so
they cannot cancel a newly forced exponent two.  The sparse
count applies on the enlarged actual frequency range.
Its first saving is
\begin{align*}
 F_1^{\rm loc}={}&c/6+5(d+K_0-K)/6+a/3+\widetilde q/6+a_o+B_C
                       -5g/6+\ell_a.
\end{align*}

The original amplifier data satisfy
\[
 0\le a_o\le a\le7\sigma/3,\qquad
 \sigma\le g-J_+\le2\sigma,\qquad \ell_a\ge0.
\]

Put $D_0=d+K_0-K\ge d-\delta_1$. The common-support bound gives
\[
 B_C+\widetilde q/6\ge(3c-5D_0)_+/6-5\delta_1/6.
\]
Hence
\[
 F_1^{\rm loc}\ge
 \begin{cases}
 c+2a+\widetilde q/6+a_o/6+B_C+\ell_a-5\sigma/3,
       &J\ge0,\\
 2c/3+a/3-5\sigma/3-5\delta_1/6,&J<0.
 \end{cases}
\]
In both cases,
\[
 F_1^{\rm loc}\ge\frac{2(c+a)}3-\frac{22\sigma}{9}-\frac{5\delta_1}{6}
 >\frac{2(c+a)}3-3\sigma-\frac{5\xi}{6}.
\]

The extraction bound is the one for the original amplifier errors;
it is not an estimate for arbitrary independent $a$.
The second local saving $F_2^{\rm loc}\ge2b_2/3$ concerns only genuine
new second common support, so it has no original $d$ condition.

Apply the retained fixed-character mean to the actual centered
rectangles, with the comparison factor after prime-power removal
$(1/4-L_1-L-5c_{\rm cor})_+$ and its volume branch.
The same character, fixed coprimality restriction and whole-product Mellin twist occur
on both sides, so their leading products cancel exactly at the
actual equal product.  After the actual local coefficient contribution, the
exceptional ceiling is $A_t-1+3t_{\rm loc}$, as in the
calculation including all local prime cases.  This argument does not
replace the comparison factor after prime-power removal by a formal $M/4$, and it does
not require a larger-width moment theorem.

\emph{Uniformity and integration.}
Retain the original Fourier measures and paired normalizations for
the diagonal, sparse exceptional, amplifier-error and auxiliary
ordinary terms. The positive formal/global length, origin,
exceptional and coupled-length margins permit the same ordered
choices of step, edges, mesh and finite orders. Integrate fixed
$C,D$ and the remaining parameters in the original outer measure,
with its original $D$ count. This proves the one-sided Poisson bound
throughout the stated range of $d$.
\end{proof}

\subsection{The enlarged length range}
In this subsection, we combine the two Gauss estimates to obtain the sufficient length inequalities used in Section~\ref{nf:comparison}.

\label{jcn:section}

The allowed width changes as follows:
\[
 \begin{array}{c|c}
 \text{Theorem~\ref{jem:norm}}&W<(1-2r)/9\\
 \text{Theorem~\ref{jcn:norm}}&W<7(1-2r)/54
 \end{array}
 \qquad C_{\rm add}=\frac52-4m_-+\frac92W<1.
\]

The common condition $C_{\rm add}<1$ restores the comparison product.
The larger bound of Theorem~\ref{jcn:norm} supplies the extra
prime-product saving used
in Lemma~\ref{jca:additive}.

\begin{theorem}[Amplified norm under the coupled length constraints]
\label{jcn:norm}
Retain the arithmetic data, coefficient families, summation domains
and exact equal-product comparison of Theorem~\ref{jem:norm}, with
$\kappa_m=3/4$ and the initial prime product $Q_0$ retained. Suppose
\[
 3/8<m_-\le r<1/2,\qquad W\ge0,
\]
and
\begin{equation}\label{jcn:domain}
 \eta_{3/4}=\frac79(1-2r)-6W>0,\qquad
 C_{\rm add}=\frac52-4m_-+\frac92W<1.
\end{equation}

For complete, disjoint prime-sum factors with
\[
 m\in[m_-,r],\qquad 0\le z\le z_0(m)=2(1-2m)/9,\qquad
 0\le w\le W,
\]
one has, for every $\epsilon>0$,
\begin{align}
 \sum_k\mathcal W(q_k/U)|P_{\rm c}(k)Q_W(k)|^2
 &\ll U^{1+\epsilon}\mathfrak S_J(\mathcal W)(1+H)^C,
 \label{jcn:centered}\\
 \sum_{k\in\mathcal U}\mathcal W(q_k/U)|P(k)Q_W(k)|^2
 &\ll U^{1+\epsilon}\mathfrak S_J(\mathcal W)(1+H)^C.
 \label{jcn:original}
\end{align}

The two summation domains, finite independent smooth-weight and
derivative families, and order of choices are those of
Theorem~\ref{jem:norm} and Section~\ref{nf:inputs}.
\end{theorem}

\begin{proof}
Use the exact classification of Theorem~\ref{zpb:theorem}, with
zero-length factors bounded before Poisson and every extra position
classified before M2. Keep $C,D,s$, natural zeros and the original
Fourier measure. The algebraic inequality of
Corollary~\ref{cnr:homogeneous} gives the nonpositive normalization
exponent and one $O(1/\log U)$ discrepancy. This use of the
algebraic inequality requires no positive formal length; the
analytic M2 applications occur only after the split below.
The length identities yield
\[
 \frac72z_{\rm init}-D_{\rm free}
 \ge\frac79(1-2r)-6W=\eta_{3/4}>0,\qquad
 z_{\rm init}=0\Longrightarrow D_{\rm free}\le-\eta_{3/4}.
\]

Thus the original restoration remains valid, including the no-prime
choice~\eqref{nf:no-prime-choice}. The global lengths satisfy
\[
 \begin{aligned}
 A_t&\le(14r+2)/9+W=1-5W-\eta_{3/4},\\
 M_*&\ge(12W+9\eta_{3/4})/7-o(1)>0,\\
 m_*&\ge(5W+9\eta_{3/4})/7-o(1)>0.
 \end{aligned}
\]
Retain the actual outer ideal $D$. Lemma~\ref{jdr:benchmark} replaces
only its numerical exponent by
$\widehat d=\min(d_D,A_*)$, using $A_*+\theta_N$ at nominal endpoints.
For the actual Gauss polynomial set
\[
 m_{\rm f}=m_*-c_C+\widehat d-R-E_0.
\]

The complete range is
\[
 \begin{array}{c|c}
 m_{\rm f}\le1/100&
   \text{Proposition~\ref{jtf:terminal}: saving greater than }3/8\\
 m_{\rm f}>1/100&
   \text{Proposition~\ref{jdr:return}: ordinary restored sums}.
 \end{array}
\]

The first case includes negative exponents and bounded unit frequencies.
In the second, $R+E_0\le\min(c_C,\widehat d)$ and
$\widehat d\le A_*+O(\theta_N)$. Neither case changes the actual
frequency cutoff, outer ideal, coefficients or discarded tails.
Every M2 application is on a formed ordinary sum with its full radical.
In Proposition~\ref{jdr:return}, request
\[
 0<\varepsilon_{\rm loc}<
 \min\{\epsilon/4,\eta_{3/4}/100,(1-C_{\rm add})/100,1/100\}.
\]

This local loss is included in the final $\epsilon$ and remains
inside all the strict length and origin margins.

By~\eqref{nf:local-absorbed-width}, $t_{\rm loc}\le W$, so
\[
 A_t+4t_{\rm loc}\le1-W-\eta_{3/4}<1,\qquad
 A_t+3t_{\rm loc}\le1-2W-\eta_{3/4}<1.
\]
Retain the volume reference branch and both matching fixed-character
means at the exact equal product. The zero-frequency term in the first Poisson formula and high-frequency
tails use their original expressions. Both one-sided estimates
therefore fit the same Gauss allowance; integrate them in the same
measure and count the common support once. This proves
\eqref{jcn:centered}.

Reflection of the comparison product on $\mathcal U$ has total
length exponent $C_{\rm add}<1$. The earlier M2 theorem applies, and,
in the weighted $\ell^2$ norms with weight $\mathcal W(q_k/U)$,
\[
 \|PQ_W\|_{2,\mathcal W,\mathcal U}
 \le\|P_cQ_W\|_{2,\mathcal W}
     +\|P_{\rm cmp}Q_W\|_{2,\mathcal W,\mathcal U}.
\]

This gives~\eqref{jcn:original} without principal character parameters.
Moreover,
\[
 1-\frac{279}{7}W
 =\frac{36}{7}\eta_{3/4}+2(1-C_{\rm add})+8(r-m_-)>0.
\]

Thus $W<7/279$ and all support norms remain polynomially bounded.
Choose steps, support edges, mesh and losses inside the positive
length and origin margins, then fix the finite weight families,
weighted orders, then external heights and tail orders, and finally
the threshold. The original
strict decrease in auxiliary length is retained, uniformly in the
later extracted ideals and Fourier variables.
\end{proof}

\begin{corollary}[The amplitude-class saving in the enlarged length range]
\label{jcn:selected}
Under Theorem~\ref{jcn:norm}, let $a=a(\delta,x,m)>0$ be given by
Lemma~\ref{jem:amplitude}. Suppose the remaining positive-amplitude
prime length exceeds $W$ with a uniform margin. Then
\[
 s<2aW,\qquad0<\gamma<aW/2
\]
are allowed squared-norm and first-moment savings, respectively,
with the original order of smooth weights and derivatives.
For fixed $m_-$ and class-dependent $(r,W)$, the norm conditions are
\[
 W<\frac7{54}(1-2r),\qquad W<\frac{8m_--3}{9}.
\]

For uniformity on parameter families, all retained length and
selection margins and the gaps $2aW-s$, $aW/2-\gamma$ have positive
lower bounds.
\end{corollary}

\begin{proof}
Apply Lemma~\ref{jem:amplitude} to the original factors, before
derivative expansion. The conditions $\eta_{3/4}>0$ and $C_{\rm add}<1$
of~\eqref{jcn:domain} are equivalent to
\[
 W<\frac7{54}(1-2r),\qquad
 W<\frac{8m_--3}{9}.
\]
Equation~\eqref{jcn:original} and the proof of
Corollary~\ref{jem:selected} give
\[
 0<\gamma<aW/2\quad\Longrightarrow\quad
 \exists s:\quad4\gamma<s<2aW.
\]

Choose the mesh and internal losses within the strict gaps, and use
\[
 \gamma<s/4.
\]

The stated uniform positive gaps permit common choices of the mesh
and internal losses. The same finite independent weight families
and order of choices apply.
\end{proof}
Compared with Corollary~\ref{jem:selected},
\[
 \frac{1-2r}9\ \longrightarrow\ \frac{7(1-2r)}{54};
\]
the zero-free boundary requires the comparison of
Section~\ref{nf:comparison}.

\section{The approximate functional equation and its contours}
\label{nf:profiles}
In this section, we prove uniform estimates for the test functions on a compact positive strip. These estimates permit the contour displacements combined with the amplified norm in Section~\ref{nf:comparison}.

\subsection{Smooth weights beyond the \texorpdfstring{$1/10$}{1/10} contour shift}
In this subsection, we bound the AFE test functions on a compact positive strip. This supplies the full contour range used in Section~\ref{nf:comparison}.

\label{jwa:section}

The earlier restriction to shifts of size at most $1/10$ came from the strip chosen in the lemma on smooth weights for the approximate functional equation; the holomorphic region for the correction factors permits a larger shift of the original numerator contour.

\begin{lemma}[Smooth weights on compact substrips]
\label{jwa:profiles}
Fix $0<\sigma_0<1/2$. For a primitive nonprincipal finite-order
Hecke character over the fixed totally complex field $F$, use the
original approximate functional equation with
\[
 V_w(v)=\frac1{2\pi i}\int_{(2)}e^{\xi^2}
 \left(\frac{\Gamma(w+\xi)}{\Gamma(w)}\right)^{r_F}
 v^{-\xi}\frac{d\xi}{\xi},\qquad
 T_w=(1+|\Im w|)^{r_F},\quad v>0.
\]
Uniformly for $\sigma_0\le\Re w\le1-\sigma_0$ and fixed $j,N\ge0$,
\[
 |(v\partial_v)^jV_w(v)|
 \ll_{F,\sigma_0,j,N}(1+v/T_w)^{-N}.
\]

For $w=1/2+\theta+it$, $0\le\theta\le1/2-\sigma_0$, put
\[
 \widetilde V_w(v)=
 \left(\frac{\Gamma(1-w)}{\Gamma(w)}\right)^{r_F}
 v^{2\theta}V_{1-w}(v).
\]
After increasing the tail order by one, the same derivative bound
holds for $\widetilde V_w$. Before contour displacement use
\[
 H_w(v)=v^{2w-1}
 \left(\frac{\Gamma(1-w)}{\Gamma(w)}\right)^{r_F}V_{1-w}(v),
 \qquad H_w(v)=v^{2it}\widetilde V_w(v)
 \quad(w=1/2+\theta+it),
\]
with the real logarithm of $v$. Here $\Re w=1/2+\theta\ge1/2$, so
$\Re(1-w)=1/2-\theta$. The functions $V_w,H_w$ are
holomorphic on $0<\Re w<1$; the real-line factorization is used
only after displacement. Their dyadic expansions converge normally
on compact substrips for each fixed finite annulus of character parameters.
\end{lemma}
\begin{proof}
Put $T=(1+|\Im w|)^{r_F}$. Euler differentiation inserts powers
of $\xi$ in the defining integral. For $v\ge T$, shift to any fixed
line $\Re\xi=B>0$. Stirling's formula and the Gaussian
$e^{\xi^2}$ give
\[
 |(v\partial_v)^jV_w(v)|\ll_{F,\sigma_0,j,B}(T/v)^B.
\]

For $v\le T$, shift to $\Re\xi=-\sigma_0/2$. Then
\[
 \Re(w+\xi)\ge\sigma_0/2>0,\qquad
 (v\partial_v)^jV_w(v)
 =\mathbf1_{j=0}+O_{F,\sigma_0,j}((v/T)^{\sigma_0/2}).
\]
Only $\xi=0$ is crossed. These two estimates prove the required
bound for every fixed $j,N$.

The completed nonprincipal function is entire, so its functional
equation gives the same two exact AFE halves on the enlarged strip.
For $w=1/2+\theta+it$, Stirling gives
\[
 \left|\frac{\Gamma(1-w)}{\Gamma(w)}\right|^{r_F}
 \ll T^{-2\theta},\qquad 0\le2\theta\le1-2\sigma_0<1.
\]

Hence the normalized dual factor is bounded using
\[
 (v/T)^{2\theta}(1+v/T)^{-N-1}\le(1+v/T)^{-N}.
\]
Fixed Euler derivatives obey the same bounds. Before the contour
move use the holomorphic factor $v^{2w-1}$; afterwards its unitary
part is included in the Mellin twist. The exact conductor and gamma
factors are retained, and the large-$v$ bounds give normal
convergence of the dyadic tails on compact substrips.
\end{proof}

\begin{lemma}[Extended contours for the dyadic sums]
\label{jwa:contours}
Retain the nonprincipal family, correction/reflection identities and
unamplified M2 with $\kappa_m=3/4$. Fix $z$ with $\Re z=17/50$,
then assign the amplitude classes; keep $z$ fixed thereafter.
For $3/10\le\delta\le3/5$, every dyadic sum in
the approximate functional equation admits each fixed classwise shift
\[
 0\le\theta\le\delta/2,\qquad\Re w=1/2-\theta,
 \qquad\theta_-=0,\quad\theta_+=\delta/2.
\]
Keep $s$ on its initial right-hand line and move the whole dyadic
integrand before the local $s$-contour displacement, absolute
values, conductor separation and conjugation of dual weights.
Retain the prescribed positive separation margins. The M2 exponent changes by
\[
 (\theta-\theta_0)\{d(1-m)-l_y\},\qquad\theta_0=2\delta x/9,
\]
with the same central-line moment, initial prime product and prime-sum
coefficients.
\end{lemma}
\begin{proof}
Here $a=(1+\delta)/2=a_{\rm det}$ is the detector parameter, and
$s,w,z$ are the contour variables of~\cite[Lemma 13.10]{NF3}; this $z$
is not the length exponent of $Q_0$, and this $s$ is not the inner
divisor of Section~\ref{nf:gauss}.
The entire swept range satisfies
\[
 0\le\theta\le\delta/2,\qquad
 1/5\le\Re w=1/2-\theta\le1/2,\qquad
 1/2\le\Re(1-w)\le4/5.
\]
Lemma~\ref{jwa:profiles} applies with $\sigma_0=1/6$.
The connecting region of~\cite[Lemma 13.10]{NF3} contains
\[
 \Re s\ge a+16e,\quad \Re w\ge1-a-6e,\quad \Re z\ge17/50.
\]
On the final local contours,
\[
 \Re w\ge1-a\quad\Longrightarrow\quad\Re(s+w)\ge1+16e.
\]

Thus the correction holomorphy and the original unit- and nonunit-prime
bounds hold throughout. For each strict tuple,
\[
 q_p^\theta q_p^{-(j_p-1)\theta}
 =q_p^{-(j_p-2)\theta}\le1
 \qquad(j_p\ge2,\ \theta\ge0);
\]
nonstrict errors retain their positive $e$ margins. If $S_{\rm fin}$
denotes the finite places of $S$, the fixed-place majorant is summable:
\[
 \sum_{\substack{\mathfrak a\ \mathrm{integral}\\
                   \operatorname{supp}(\mathfrak a)\subset S_{\rm fin}}}
       q_{\mathfrak a}^{-1/6}
 =\prod_{p\in S_{\rm fin}}(1-q_p^{-1/6})^{-1}<\infty.
\]

The independent AFE weights and derivatives therefore remain in
the original M2 families with fixed polynomial height dependence.

Keep finite character and dyadic cutoffs. With $s$ first on its
original right-hand line, perform the contour moves in this order:
\[
 \begin{array}{c|c}
 \text{unsplit numerator}&\Re w:\ c_w\longrightarrow1/2\\
 \text{exact two-part AFE}&\text{insert on }\Re w=1/2\\
 \text{each holomorphic dyadic sum}&\Re w:\ 1/2\longrightarrow1/2-\theta\\
 \text{local }s\text{-contour}&\Re s\ge a+16e.
 \end{array}
\]
Here $c_w$ is the initial right-hand line. The first move is valid
because the numerator is entire, the reciprocal factor is independent
of $w$, and the cited region contains the path. Mellin decay removes
horizontal joins; locally uniform bounds permit removal of the cutoffs in the original
weighted height order. Only then conjugate the dual half as a whole.
Keep each actual conductor, root number and gamma ratio.

The amplitude partition depends only on the character parameter and
the already fixed $z$; it is unchanged during the $w$- and local
$s$-contour displacements. Thus its prime coefficients remain fixed,
and the change of
factor is
\[
 q_u^{\theta-\theta_0}D^{-(\theta-\theta_0)}
       Y^{-(\theta-\theta_0)}.
\]
With $q_u\asymp U=Z^d$, $D=U^m$ and $Y=Z^{l_y}$, its exponent
change is the one stated, with the bounded annular ratios in the
original smooth weights.
\end{proof}

The wider contour range is combined with the amplified norm in
Section~\ref{nf:comparison}. Section~\ref{nf:scalar} verifies the
resulting comparison inequalities and obtains the endpoint $B_*$.

\section{Amplitude-class counts and short summation ranges}
\label{nf:counts}
In this section, we sharpen the amplitude-dependent class count and separate its parameter from that of the numerator moment. We also record the lowest-amplitude estimate needed for the comparison in Section~\ref{nf:scalar}.

\subsection{Amplitude-dependent bounds for small-amplitude classes}
In this subsection, we sharpen the small-amplitude count by retaining its amplitude dependence. The improvement is used in the short-range comparisons of Section~\ref{nf:scalar}.

\label{jsb:section}
The earlier count is retained at the allowed value
$\kappa=3/4$. This section sharpens a scalar consequence of that count;
it introduces no new arithmetic moment hypothesis.

\begin{lemma}[Sharp linear amplitude correction]\label{jsb:count}
For $0\le\delta\le5/6$ and $0\le x\le1/2$, put
\[
 A=5/6-\delta,\quad D=3-17x/9,\quad
 P=(2-8x/9)(1-x),\quad J=AD+\delta P,
 \qquad R=1-\delta+\frac{A\delta P}{2J}.
\]
In the notation of Proposition~\ref{jdc:count} and Lemma~\ref{jdc:monotone},
\[
 A=A_\delta,\qquad
 (D,P,J,R)=(D_{3/4},P_{3/4},J_{3/4},R_{3/4}).
\]
Then $J>0$ and
\[
 R\le1-\frac{2\delta}{3}-\frac{22}{81}\delta x.
\]

The coefficient $22/81$ is the largest constant $\alpha$ for which
$R\le1-2\delta/3-\alpha\delta x$ holds on this whole rectangle.
\end{lemma}
\begin{proof}
Since $D,P>0$,
\[
 J=\begin{cases}
 (5/6)D>0,&\delta=0,\\
 (5/6-\delta)D+\delta P>0,&0<\delta<5/6,\\
 (5/6)P>0,&\delta=5/6.
 \end{cases}
\]

Put $y=1/2-x$. The exact identity
\[
 2J-3AP-\frac{44}{27}xJ
 =\frac{250x^2}{729}
  +\frac{\delta}{243}
      (352y^3+948y^2+984y+199)
\]
is nonnegative. Since
\[
 (1-R)-\frac{2\delta}{3}
   =\frac{\delta}{6J}(2J-3AP),
\]
the claimed inequality follows, including $\delta=0$ by continuity.
For optimality take $x>0$ and let $\delta\downarrow0$:
\[
 \lim_{\delta\downarrow0}
 \frac{(1-R)-2\delta/3}{\delta x}
  =\frac{2D-3P}{6Dx}
  =\frac{22-12x}{81-51x}.
\]
Letting $x\downarrow0$ forces $\alpha\le22/81$.
This proves optimality only for the stated uniform linear count bound.
\end{proof}

\begin{proposition}[An improved comparison for small amplitudes]\label{jsb:comparison}
Use the earlier refined full exponent and the small-amplitude shift
$\theta=g\min\{\ell/d,1/(6\kappa)\}$, with
$g=\delta x$ and $\kappa=3/4$. Suppose the balanced geometry has
$0<\ell/h<2/9$, $h<1$ and the earlier monotonicity hypotheses hold.
Set
\[
 C_0=-1/4+b/6+5\ell/4,\qquad
 Q_{\rm sm}=\ell(1/2+2\ell/h)-11h/54.
\]

For $0\le\delta\le1/8$, the exact endpoint obeys
\[
 E_{\rm small}(\delta,x)
 \le C_0+\delta\{(1-h)/2+Q_{\rm sm}x\}
 \le C_0+\frac{1-h+\max\{0,Q_{\rm sm}\}}{16}.
\]

In particular, if $Q_{\rm sm}\le0$, a sufficient condition is
\[
 C_0+\frac{1-h}{16}<-\frac1{250}.
\]

The same original $1/250$ margin is retained: if
$C_0+(1-h+\max\{0,Q_{\rm sm}\})/16<-1/250$ and $\zeta>0$ is a buffer
with $2\zeta<1/1000$, then the extension to $d\le h+\zeta$ satisfies
$E_{\rm small}+2\zeta<-3/1000$.
\end{proposition}
\begin{proof}
Lemma~\ref{jsb:count} gives
\[
 \begin{aligned}
 E_{\rm small}
 &=C_0+\frac\delta2
   +\ell\delta x(1/2+2\ell/h)-\frac{3h}{4}(1-R)\\
 &\le C_0+\delta\left\{\frac{1-h}{2}+Q_{\rm sm}x\right\}\\
 &\le C_0+\frac{1-h+\max(0,Q_{\rm sm})}{16}.
 \end{aligned}
\]

The last step uses $0\le x\le1/2$, $0\le\delta\le1/8$ and $h<1$.
The earlier monotonicity gives the extension to $d\le h+\zeta$.
Under the stated $-1/250$ condition,
\[
 E_{\rm small}+2\zeta<-\frac1{250}+\frac1{1000}
 =-\frac3{1000}.
\]

The original count, shift and height argument are unchanged.
\end{proof}

\subsection{The lowest-amplitude classes}
In this subsection, we verify the sufficient lowest-amplitude margin required by the parameters of Section~\ref{jcg:section}.

\label{jfm:section}
\begin{lemma}[Lowest-amplitude estimate with a $1/125$ threshold]
\label{jfm:floor}
Retain the earlier direct, principal, detector, correction, moment,
height and contour estimates, with their order of choices for
nonprincipal characters. Suppose
\[
 C_0+(1/2+3\ell/2)/50<-1/125,\qquad
 2\zeta<1/1000,\qquad0<\varepsilon_{\rm cls}\le1/1000.
\]
Then the lowest-amplitude contribution has exponent
\[
 \mathcal E_{\rm low}(d)<-7/1000<-\varepsilon_{\rm cls}
 \qquad(d\le h+\zeta),
\]
before the prescribed subsidiary losses. It therefore satisfies the
same character-sum remainder estimate with those losses chosen
inside this strict margin.
\end{lemma}
\begin{proof}
Write $\mathcal E_{\rm low}$ for the exponent in the cited
lowest-amplitude estimate, and $\bar g$ for the weighted mean
prime-sum amplitude in that class. Then
\[
 R=1,\qquad \bar g\le1/100,\qquad
 \mathcal E_{\rm low}(h)\le C_0+(1/2+3\ell/2)/50<-1/125.
\]
Its extension to $d\le h+\zeta$ loses at most $2\zeta$. Therefore
\[
 \mathcal E_{\rm low}(d)<-\frac1{125}+2\zeta
 <-\frac1{125}+\frac1{1000}
 =-\frac7{1000}<-\varepsilon_{\rm cls}.
\]

This is the proof of~\cite[Proposition 14.6]{NF3} with the weaker
sufficient threshold and the same classification and contour identities.
Choose the remaining nonprincipal losses inside the strict margin.
The principal, small-norm and height/trace estimates retain their
original hypotheses.
\end{proof}

\subsection{Separate parameters for the class count and the numerator moment}
In this subsection, we apply the class count with a separately established parameter. The numerator moment remains fixed, as required in Section~\ref{nf:norm}.

\label{jdc:section}

Retain the enlarged original norm at $\kappa_{\rm m}=3/4$, justified
by $7/8$. A separately proved global bound supplies the count
parameter $\kappa_{\rm c}$ below; the numerator norm, selected
initial prime product, length constraints, amplitude bounds and
Gauss restoration remain fixed.

\begin{proposition}[The class-count parameter from an earlier zero-free bound]
\label{jdc:count}
Suppose an already proved global bound is $\beta_*(F)\le B_{\rm seed}$.
Fix
\[
 \frac{13}{18}\le\kappa_{\rm c}\le\frac34,
 \qquad 2B_{\rm seed}-1\le\kappa_{\rm c}.
\]

For the original detected amplitude classes with
$0<\delta\le5/6$, $0\le x\le1/2$, and available length of the original prime product
$\mathscr L>1/5$, the earlier count is
\[
 \#\mathscr B\ll U^{R_{\kappa_{\rm c}}(\delta,x)+\epsilon}
 (1+H)^C,
\]
where
\begin{align*}
 c_{\rm cnt}(\kappa)&=\frac1{3\kappa},\\
 D_\kappa&=3-(1+2c_{\rm cnt}(\kappa))x,\\
 P_\kappa&=(2-2c_{\rm cnt}(\kappa) x)(1-x),\\
 J_\kappa&=(5/6-\delta)D_\kappa+\delta P_\kappa,\\
 R_\kappa&=1-\delta+
       \frac{(5/6-\delta)\delta P_\kappa}{2J_\kappa}.
\end{align*}

The numerator moment parameter may simultaneously remain
$\kappa_{\rm m}=3/4$, justified by the earlier $7/8$ theorem.
\end{proposition}

\begin{proof}
Use the three counts of~\cite[Section 13.4]{NF3}. Their parameter is
\[
 \widetilde c=2c_{\rm cnt}(\kappa_{\rm c})=\frac2{3\kappa_{\rm c}},\qquad
 \frac{13}{18}\le\kappa_{\rm c}\le1
 \quad\Longleftrightarrow\quad
 \frac23\le\widetilde c\le\frac{12}{13}.
\]
Here, as in~\cite[Section 13.4]{NF3}, $r$ is the length exponent of
the inverse moment M1 and $m=t-r$. The crossing lengths satisfy
\[
 \begin{array}{c|c|c}
 \text{estimate}&\text{requested prime length}&\text{crossing upper bound}\\\hline
 {\rm M1}&(1-r)/2&5/26<1/5\\
 {\rm M2}&(1-2m)/(6\kappa_{\rm c})
    &\widetilde c/12+o(1)\le1/13+o(1)<1/5.
 \end{array}
\]

Thus $\mathscr L>1/5$ permits the original decrements and mesh.
Keep the original finite-group coefficients, detector weights and
fourth-power amplitude bound in M2. The count-side hypothesis is
\[
 \beta_*(F)\le B_{\rm seed}\le(1+\kappa_{\rm c})/2,
\]
while the numerator uses $\kappa_m=3/4$. Balancing the three counts
gives $R_{\kappa_{\rm c}}$ by~\cite[equation (13.16)]{NF3}.
The restriction $\kappa\ge7497/10000$ of
\cite[Remark 14.1(1)]{NF3} does not enter this count calculation.
\end{proof}

\begin{lemma}[Monotonicity of the count]
\label{jdc:monotone}
For the preceding domain, $J_\kappa>0$ and
\begin{equation}\label{jdc:derivative}
 \frac{\partial R_\kappa}{\partial\kappa}
 =\frac{\delta x(5/6-\delta)^2(1-x)^2}
             {3\kappa^2J_\kappa^2}\ge0.
\end{equation}

In particular $R_{\kappa_{\rm c}}\le R_{3/4}$ whenever
$\kappa_{\rm c}\le3/4$.
\end{lemma}

\begin{proof}
Both $D_\kappa$ and $P_\kappa$ are positive on
$13/18\le\kappa\le3/4$, $0\le x\le1/2$.  At
$\delta=5/6$, $J_\kappa=\delta P_\kappa>0$; elsewhere it is
a positive sum.  Differentiate the rational expression for $R$.
Since
\[
 (\partial_\kappa P_\kappa)D_\kappa
 -P_\kappa(\partial_\kappa D_\kappa)
 =\frac{2x(1-x)^2}{3\kappa^2},
\]
with $A_\delta=5/6-\delta$ one obtains
\[
 \partial_\kappa R
 =\frac{A_\delta\delta}{2J_\kappa^2}
       \{(\partial_\kappa P_\kappa)J_\kappa
                           -P_\kappa\partial_\kappa J_\kappa\}
 =\frac{A_\delta^2\delta x(1-x)^2}{3\kappa^2J_\kappa^2}\ge0.
\]

This is~\eqref{jdc:derivative}.
\end{proof}

\begin{corollary}[Separate parameters in the numerator estimate]
\label{jdc:endpoint}
Use the count of Proposition~\ref{jdc:count} and retain
\[
 \kappa_{\rm m}=3/4,\qquad
 \theta_0=\frac{\delta x}{6\kappa_{\rm m}},\qquad
 z_0(m)=\frac{1-2m}{6\kappa_{\rm m}},\qquad R=R_{\kappa_{\rm c}}.
\]

The numerator exponent and its amplified version are
\[
 N=\frac{3R_{\kappa_{\rm c}}+1}{4}-\frac{\theta_0}{2},
 \qquad N_{\rm amp}=N-\gamma.
\]

The character-sum comparison at its endpoint is
\begin{align*}
 E_{\rm dec}(\delta,x)
 ={}&C_0+\frac\delta2+
 \delta x\left\{\ell+\frac{h/2-l_y}{6\kappa_{\rm m}}\right\}
 -\frac{3h}{4}(1-R_{\kappa_{\rm c}}),\\
 C_0={}&-\frac14+\frac b6+\frac{5\ell}{4},
 \qquad E_{\rm dec}\le E_{b,\ell,3/4}.
\end{align*}

The earlier small-amplitude comparisons using $R\le1-2\delta/3$
remain valid with the smaller count $R_{\kappa_{\rm c}}$.
\end{corollary}

\begin{proof}
Proposition 14.3 of~\cite{NF3} accepts the class-count exponent
separately from the numerator moment parameter. Lemma~\ref{jdc:monotone}
gives
\[
 R_{\kappa_{\rm c}}\le R_{3/4},\qquad
 R_{\kappa_{\rm c}}\le(6\kappa_m-2\delta x)\mathscr L
 \quad\text{whenever}\quad
 R_{3/4}\le(6\kappa_m-2\delta x)\mathscr L.
\]
Keep $\kappa_m=3/4$, $\theta_0$ and $z_0$ fixed. In the earlier
full exponent~\cite[equation (14.7)]{NF3}, substitution gives
\[
 \begin{aligned}
 N&=\frac{3R_{\kappa_{\rm c}}+1}{4}-\frac{\theta_0}{2},\\
 E_{\rm dec}-E_{b,\ell,3/4}
 &=\frac{3h}{4}\bigl(R_{\kappa_{\rm c}}-R_{3/4}\bigr)\le0.
 \end{aligned}
\]

Both AFE halves, all independent derivatives and the enlarged norm
retain their original moment-side parameters and length constraints.
The coarse count inequalities therefore remain valid.
\end{proof}

\begin{corollary}[Available prime-product length and the separated parameters]
\label{nf:count-admissions}
Under Proposition~\ref{jdc:count}, retain $\kappa_{\rm m}=3/4$.
Suppose
\[
 \frac7{20}\le\delta\le\frac35,\qquad
 \frac25\le x\le\frac12,\qquad
 \mathscr L\ge\frac{21}{100}.
\]
Then the prime-length condition for the numerator estimate has the uniform margin
\begin{equation}\label{nf:explicit-supply}
 (6\kappa_{\rm m}-2\delta x)\mathscr L
       -R_{\kappa_{\rm c}}(\delta,x)
 \ge\frac{24683}{162000}>0.
\end{equation}

The unamplified affine slope in the scale exponent $d$ of Section~\ref{nf:inputs} satisfies
\begin{equation}\label{nf:explicit-slope}
 S=\frac{3R_{\kappa_{\rm c}}+1}{4}
       +\frac{\theta_0}{2}-\frac{17}{50}
 \le\frac{52}{75}<1.
\end{equation}
\end{corollary}
\begin{proof}
By Lemmas~\ref{jdc:monotone} and~\ref{jsb:count},
\[
 R_{\kappa_{\rm c}}\le R_{3/4}
 \le1-\frac{2\delta}{3}-\frac{22}{81}\delta x\le1.
\]

Since $6\kappa_{\rm m}-2\delta x>0$, the left side of
\eqref{nf:explicit-supply} is at least
\[
 \left(\frac92-2\delta x\right)\frac{21}{100}
 -1+\frac{2\delta}{3}+\frac{22}{81}\delta x
 =-\frac{11}{200}+\delta\left(\frac23-\frac{601x}{4050}\right).
\]

The last expression increases with $\delta$ and decreases with $x$
on the displayed rectangle. At $(\delta,x)=(7/20,1/2)$ it equals
$24683/162000$. Finally, $\theta_0=2\delta x/9\le1/15$, so
\[
 S\le1+\frac1{30}-\frac{17}{50}=\frac{52}{75}.
\]
\end{proof}

The sufficient restriction $\kappa\ge7497/10000$ in the earlier
numerator comparison is thus not imposed on $\kappa_{\rm c}$.
The numerator moment, initial prime product and contour parameter continue to use
$\kappa_{\rm m}=3/4>7497/10000$. The class count uses its full
proved interval, while~\eqref{nf:explicit-supply}--
\eqref{nf:explicit-slope} verify these two compatibility conditions
directly on the class rectangle where the new estimate is applied.
In Section~\ref{nf:bootstrap}, where $\kappa_m<7497/10000$, the uses
of this restriction are replaced as in Remark~\ref{kb:scalar-corr}(b).
The complementary amplitude-class and parameter-range comparisons are treated separately
in Section~\ref{nf:scalar}.

\section{Adding the moment and contour savings}
\label{nf:comparison}
In this section, we apply the norm of Section~\ref{nf:norm} on the contours of Section~\ref{nf:profiles}. A prime-product length chosen separately for each dyadic sum gives a common saving over all ordinary lengths; Section~\ref{nf:scalar} uses that saving in the full comparison.

\subsection{Combining the moment bound and contour displacement}
In this subsection, we apply the selected moment on the displaced contour and minimize the resulting gain over ordinary lengths. Section~\ref{jcg:section} uses this common gain.

\label{jca:section}

Theorem~\ref{jcn:norm} is uniform over the independent AFE weights
on every contour of Lemma~\ref{jwa:contours}. That lemma moves the
whole integrand before absolute values. The selected-moment saving
therefore remains available on the displaced contour with the same
initial prime product and original coefficients.

\begin{lemma}[The combined exponent on a dyadic sum]
\label{jca:additive}
Retain Theorem~\ref{jcn:norm}, the class-count exponent $R$, the
initial prime product $Q_0$, and a disjoint product with selected
first-moment saving $\gamma>0$. Put
\[
 g=\delta x,\quad\kappa_m=3/4,\quad
 \theta_0=\frac{g}{6\kappa_m}=\frac{2\delta x}{9},\quad
 z_0(m)=\frac{1-2m}{6\kappa_m},\quad\mathcal K=\frac{3R+1}{4}.
\]

For a dyadic sum of length $D=U^m$, $m<1/2$, and every allowed
shift $0\le\theta\le\delta/2$, the full comparison exponent is
\begin{equation}\label{jca:full}
 \mathcal E_0(d)
 +(\theta-\theta_0)\{d(1-m)-l_y\}-d\gamma,
\end{equation}
where $\mathcal E_0(d)$ is the unamplified reference exponent.
This holds for both halves of the approximate functional equation,
with the actual conductors, fixed-place factors and simultaneous
strict-error parameters retained. Neither the choice nor the length
constraint of $Q_0$ changes.
\end{lemma}

\begin{proof}
Lemmas~\ref{jwa:profiles}--\ref{jwa:contours} keep the two AFE
weights and their independent derivatives in the norm family of
Theorem~\ref{jcn:norm}. Fix the original amplitude class, initial
prime product and extra product before differentiating these weights.
Their lower bounds are independent of the contour displacement.

The selected fourth moment saves $2gz_0+4\gamma$ in its exponent.
H\"older with the class count gives the first-moment exponent
\begin{align*}
 \frac{3R}{4}+\frac{1-2gz_0-4\gamma}{4}-\theta m
 &=\mathcal K-\frac{gz_0}{2}-\gamma-\theta m\\
 &=\mathcal K-\frac{\theta_0}{2}
       -(\theta-\theta_0)m-\gamma,
 \qquad \frac{gz_0}{2}=\frac{\theta_0(1-2m)}2.
\end{align*}
Arbitrarily small exponent losses and the fixed seminorm and height
factors are understood. For $U=Z^d$, $D=U^m$ and $Y=Z^{l_y}$,
the functional equation, AFE coefficients and outer Mellin factor
therefore give the relative factor
\begin{align*}
 U^{\theta-\theta_0}D^{-(\theta-\theta_0)}
       Y^{-(\theta-\theta_0)}U^{-\gamma}
 &=Z^{(\theta-\theta_0)\{d(1-m)-l_y\}-d\gamma}.
\end{align*}

This proves~\eqref{jca:full} for the first half.

Move the holomorphic dual expression before whole-dual conjugation.
Lemma~\ref{jwa:profiles} gives the same $D^{-\theta}$ and the character
of the original prime coefficients. Retain the actual conductor and
one simultaneous strict-error tuple. Its finite prime set
$\mathcal P_{\rm str}$ contributes
\[
 \prod_{\mathfrak p\in\mathcal P_{\rm str}}
       \bigl(q_{\mathfrak p}^{\theta}
          q_{\mathfrak p}^{-(j_{\mathfrak p}-1)\theta}\bigr)
 =\prod_{\mathfrak p\in\mathcal P_{\rm str}}q_{\mathfrak p}^{-(j_{\mathfrak p}-2)\theta}
 \le1\qquad(j_{\mathfrak p}\ge2,\ \theta\ge0).
\]
Fixed-place factors have finite absolute mass on the enlarged strip.
All contour displacements precede the local $s$-contour displacement,
absolute values and conductor separation. The same positive norm
controls the later derivatives; no amplitude lower bound is required
of a differentiated weight.
\end{proof}

\begin{lemma}[An ideal-counting bound for short sums]
\label{jca:short}
Suppose $\kappa_c\le3/4$, so that $R=R_{\kappa_c}$ is bounded by the
count of Lemma~\ref{jsb:count}.  On
$3/10\le\delta\le3/5$, $2/5\le x\le1/2$, put
$N=(3R+1)/4-\theta_0/2$ and $ m_{\rm cut}=3/40$.
For $m\le m_{\rm cut}$, the ideal-count exponent of the reference
estimate is at most
\[
 R+(1/2-\theta_0) m_{\rm cut}\le N-\frac{23}{2700}.
\]

For $m\ge m_{\rm cut}$, the initial prime product required by the unamplified M2 estimate has length at
most $z_0( m_{\rm cut})=17/90<21/100$.
\end{lemma}

\begin{proof}
The ideal-count expression increases with $m$, since
$\theta_0<1/2$.  The sharp count bound gives
\begin{align*}
 N-\{R+(1/2-\theta_0) m_{\rm cut}\}
 &=\frac{1-R}{4}-\frac3{80}-\frac{17\theta_0}{40}\\
 &\ge\frac\delta6-\frac3{80}-\frac{43\delta x}{1620}\\
 &\ge\frac{497\delta}{3240}-\frac3{80}
 \ge\frac{23}{2700}.
\end{align*}
Also
\[
 z_0(3/40)=\frac29\left(1-\frac{6}{40}\right)=\frac{17}{90}.
\]

At exhaustion, the earlier selection rule and $z_0\le\mathscr L$
give total original gain at least $g\mathscr L\ge gz_0$.
\end{proof}

\begin{lemma}[A combined bound with variable prime-product length]
\label{jca:taper}
Retain the balanced lengths and assume
\[
 \frac{57}{100}\le\lambda=\frac{l_y}{h}\le\frac{59}{100},\qquad
 \frac3{10}\le\delta\le\frac35,\qquad\frac25\le x\le\frac12.
\]

At every scale under consideration, assume
\[
 \mathscr L=\ell/d\ge21/100.
\]

Put $m_\theta=1-\lambda$, $m^\sharp=25/62$, and
\[
 W_{\rm cap}(m)=\min\left\{\frac7{54}(1-2m),\frac{8m-3}{9}\right\},
 \qquad3/8\le m\le1/2.
\]

The remaining positive-amplitude factors have mean at least
$a=\delta(189x-25)/139$. Using $\theta=0$ for $m\le m_\theta$ and
$\theta=\delta/2$ for $m\ge m_\theta$, the limiting gain divided by $d$
at $d=h$ is
\[
 \mathcal F(m)=\frac{aW_{\rm cap}(m)}2+
 \begin{cases}
 \theta_0(m_\theta-m),&m\le m_\theta,\\
 (\delta/2-\theta_0)(m-m_\theta),&m\ge m_\theta.
 \end{cases}
\]
Consequently,
\begin{equation}\label{jca:gain}
 \begin{gathered}
 \Gamma(\delta,x)=\min_{3/8\le m\le1/2}\mathcal F(m)
                 =\min\{\Gamma_L,\Gamma_N\},\\
 \Gamma_L=\theta_0(5/8-\lambda),\qquad
 \Gamma_N=\frac{7a(2\lambda-1)}{108}.
 \end{gathered}
\end{equation}
Here $\Gamma_L=\mathcal F(3/8)$ and $\Gamma_N=\mathcal F(m_\theta)$ are the two candidate
minimum values.
Moreover,
\[
 \lambda\le11/19\quad\Longrightarrow\quad
 \Gamma_L\ge\Gamma_N,\qquad\Gamma=\Gamma_N.
\]

At $\lambda=11/19$,
\[
 \begin{gathered}
 b=13\ell/2-1,\qquad h=19\ell/4,\qquad l_y=11\ell/4,\\
 \Gamma_N=\frac{7\delta(189x-25)}{95076},\qquad
 \Gamma_N\big|_{x=1/2}=7\delta/1368.
 \end{gathered}
\]
These are limiting lengths and gains; the norm theorem is applied
only with the strict margins of Proposition~\ref{jca:realize}.
\end{lemma}

\begin{proof}
The largest initial prime product at $m=3/8$ has width $1/18$.
Lemma~\ref{jem:amplitude} with $L_0=21/100$ therefore gives
\[
 a\ge\delta\frac{(21/100)x-1/36}{21/100-1/18}
 =\delta\frac{189x-25}{139}.
\]

The limiting width uses the branch for restoring the comparison product below $m^\sharp$ and the
branch determined by the coupled length constraint above it.  One has
$3/8<m^\sharp<m_\theta<1/2$.  The three successive slopes of $\mathcal F$ are
\[
 \frac{4a}{9}-\theta_0>0,\qquad
 -\frac{7a}{54}-\theta_0<0,\qquad
 \frac\delta2-\theta_0-\frac{7a}{54}>0.
\]

The first sign follows from $239x-50>0$; the last holds uniformly
on the stated $x$ interval, and the middle is immediate.
Thus the only possible minimum points are $m=3/8$ and $m=m_\theta$.
Their gains are respectively
\[
 \Gamma_L=\theta_0(m_\theta-3/8),\qquad
 \Gamma_N=\frac{7a(1-2m_\theta)}{108}.
\]
These are \eqref{jca:gain}.  When $\lambda\le11/19$, put
$y=1/2-x\in[0,1/10]$ and $z=11/19-\lambda\ge0$.  The exact
identity
\[
 \frac{\Gamma_L-\Gamma_N}{\delta}
 =\frac{175y}{47538}
     +z\left(\frac{19}{108}-\frac{997y}{2502}\right)\ge0
\]
gives the stronger assertion.  The right endpoint $m=1/2$
cannot be smaller, by the last positive slope.
\end{proof}

\begin{proposition}[Allowed lengths and contours with a uniform saving]
\label{jca:realize}
Under Lemma~\ref{jca:taper}, suppose
\[
 E(\delta,x)-h\Gamma(\delta,x)\le-\Delta_{\rm cmp}<0
\]
uniformly on the stated class rectangle. Retain strict margins for
the complementary comparisons, geometric inequalities, short-sum
estimate and earlier parameter ranges, and decrease $\Delta_{\rm cmp}$
if necessary to lie inside all these margins. Choose $\zeta>0$ also
so that
\[
 \ell/(h+\zeta)\ge21/100.
\]
Then allowed
prime-product lengths and contours give
\[
 \mathcal E(d)\le-\Delta_{\rm cmp}
       +C\varepsilon+2\zeta+\epsilon_{\rm rem}<0
 \qquad(0<d\le h+\zeta),
\]
after choosing $\varepsilon,\zeta$ and the remaining losses with
$C\varepsilon+2\zeta+\epsilon_{\rm rem}<\Delta_{\rm cmp}$.
The coefficient families and order of analytic operations are unchanged.
\end{proposition}

\begin{proof}
Write $E-h\Gamma\le-\Delta_{\rm cmp}$ for the fixed comparison
margin. Choose $0<\varepsilon<1/1000$ and set
\[
 m_L=3/8+\varepsilon,\qquad
 W_\varepsilon(m)=(1-\varepsilon)W_{\rm cap}(m),
 \qquad m_L\le m\le9/20.
\]

Apply the norm with $m_-=r=m$. Since
$W_{\rm cap}(m)\ge8\varepsilon/9$,
\[
 \begin{aligned}
 \frac79(1-2m)-6W_\varepsilon(m)
     &\ge6\varepsilon W_{\rm cap}(m)\ge16\varepsilon^2/3,\\
 1-\left(\frac52-4m+\frac92W_\varepsilon(m)\right)
     &\ge\frac92\varepsilon W_{\rm cap}(m)\ge4\varepsilon^2.
 \end{aligned}
\]

Every selected product fits, because
\[
 W_{\rm cap}(m)\le7/279
 <2(2/5)(21/100)-1/18.
\]

Use
\[
\begin{array}{c|c}
 m<3/40&\text{ideal counting}\\
 3/40\le m<m_L&\text{central unamplified M2}\\
 m_L\le m\le9/20&\text{selected norm on retained pieces}\\
 m>9/20&\text{outer unamplified M2}.
\end{array}
\]
The selection and lower-edge losses satisfy
\[
 \Delta_{\rm sel}\le a\varepsilon W_{\rm cap}/2,\qquad
 \Delta_{\rm edge}\le\theta_0\varepsilon.
\]
At the upper endpoint the excess over $\Gamma_N$ is at least
$7\delta/2160$: with
$y=1/2-x\ge0$, $z=\lambda-57/100\ge0$,
\begin{equation}\label{nf:outer-reserve}
\begin{split}
 &(1/2-2x/9)(\lambda-11/20)
 -\frac{7(189x-25)(2\lambda-1)}{108\cdot139}-\frac7{2160}\\
 &\hspace{12mm}=\frac{997}{2502}yz+\frac{4199}{250200}y
                         +\frac{35}{108}z\ge0.
\end{split}
\end{equation}

This holds on the full stated rectangle and $\lambda$ interval.

Lemma~\ref{jca:additive} applies on both sides of $m_\theta$. For each
fixed selected dyadic sum, $S>1/5$ and $\gamma<1/250$ give
\[
 \begin{aligned}
 S-\theta_0(1-m)-\gamma
    &>\frac15-\frac1{15}\frac58-\frac1{250}>\frac3{20},\\
 S+(\delta/2-\theta_0)(1-m)-\gamma
    &>\frac15-\frac1{250}>\frac{19}{100}.
 \end{aligned}
\]

Both slopes are below $2$, so
\[
 d\le h+\zeta\quad\Longrightarrow\quad
 \mathcal E(d)\le\mathcal E(h)+2\zeta.
\]

At $m_\theta$ apply this separately to both contours; their slopes need
not match. The unamplified ranges use their finite endpoint bounds,
the dominating affine extension and normally convergent tails.
For $d<d_{\min}$, use the small-parameter estimate
recalled in Section~\ref{nf:inputs}.

All losses can be chosen to satisfy
\[
 C\varepsilon+2\zeta+\epsilon_{\rm rem}<\Delta_{\rm cmp},
\]
where $C$ depends on the fixed compact data and $\epsilon_{\rm rem}$
collects the remaining positive exponent losses, including the local
loss of Proposition~\ref{jdr:return}. Choose the step,
mesh, finite allocation bound and weighted orders before later
Fourier labels and external heights. Original prime lower bounds
precede differentiation. Count the logarithmically many dyadic sums
inside the prescribed loss and remove tails in the original order.
This proves the full parameter-dependent estimate without
continuity across a fixed lower band in $d$.
\end{proof}

\section{The algebraic boundary and the successive count bounds}
\label{nf:scalar}
In this section, we first obtain a strict rational bound from the earlier $7/8$ result. We then prove the algebraic endpoint by successive count improvements, and determine the optimum of the comparison system. Section~\ref{nf:fields} gives the resulting theorem over arbitrary fields.

\subsection{An explicit rational bound}
In this subsection, we obtain the rational bound that starts the successive count improvements in Section~\ref{jcg:section}.

\label{jcp:section}
Here the ideal-count cutoff is $m_{\rm seed}=1/10$.
The final comparison of Section~\ref{jca:section} uses the smaller
cutoff $m_{\rm cut}=3/40$ in order to obtain its uniform
$23/2700$ margin on the larger class rectangle. Both fit the available prime length:
\[
 z_0(1/10)=8/45<21/100,\qquad
 z_0(3/40)=17/90<21/100.
\]
Appendix~\ref{nf:certificates} verifies their separate complete-sum inequalities.

Before passing to the algebraic limit, we give an explicit interior example.
It splits according to the direct-estimate range and uses the original theta detector.
Keep $\kappa_c=\kappa_m=3/4$ and set
\begin{gather*}
 B_{\rm seed}=\frac{437279}{500000}=0.874558,\quad b=\frac{167}{2500},\quad
 \ell=\frac{63163}{375000},\quad h=\frac{196513}{250000},\quad
 l_y=\frac{336887}{750000},\\
 m_L=\frac{393}{1000},\quad m_R=\frac{1097}{2500},\quad
 W=\frac{317}{20000},\quad
 \varepsilon_c=10^{-4},\quad\varepsilon_{\rm amp}=10^{-6},\quad\varepsilon_{\rm cmp}=10^{-7}.
\end{gather*}

The actual norm length conditions are
\[
 \frac79(1-2m_R)-6W=\frac1{10000},\qquad
 1-\left(\frac52-4m_L+\frac92W\right)
     =\frac{27}{40000}.
\]
Here
\[
 1-2m_R-9W=-81/4000<0.
\]
Theorem~\ref{jcn:norm} therefore uses the direct and complementary
Poisson estimates, with the actual outer $D$ retained, in place
of that earlier sufficient length condition.

Use
\[
 \mathcal R=[7/20,3/5]\times[9/20,1/2],\qquad
 \theta_0=2\delta x/9,\qquad
 \theta_-=\varepsilon_c,\quad\theta_+=\delta/2-\varepsilon_c.
\]

Put $t_-=\theta_0-\varepsilon_c$ and
$t_+=\delta/2-\varepsilon_c-\theta_0$. With
$z_L=2(1-2m_L)/9$, put
\[
 a=\delta\left\{\frac12-
       \frac{(1/2-x)(21/100)}{21/100-z_L}\right\},
 \qquad\gamma=aW/2-\varepsilon_{\rm amp}.
\]

Appendix~\ref{nf:certificates} proves the strict rational
inequalities for these parameters. They include available length of the additional prime product and restoration of the comparison product; the complete left,
middle and right comparisons on $\mathcal R$; the earlier comparison
on its three complementary rectangles; both endpoints of every
near-$h$ affine comparison exponent; the short ideal-count comparison;
and all remaining comparison geometry. The lowest-amplitude margin $1/100$
and the small-norm margin $1/20$ hold, and the small-amplitude calculation
keeps the threshold $1/250$.

\begin{theorem}[An explicit boundary from the enlarged norm]\label{jcp:theorem}
The finite-order Hecke family over the fixed field $F$ satisfies
\[
 \beta_*(F)\le\frac{437279}{500000}=0.874558.
\]
\end{theorem}
\begin{proof}
Theorem~\ref{jcn:norm} and Lemma~\ref{jwa:contours} supply the
analytic estimates. The completed Gauss sums are covered by
\[
 \begin{cases}
 m_{\rm f}\le1/100:&\text{Proposition~\ref{jtf:terminal}},\\
 m_{\rm f}>1/100:&\text{Proposition~\ref{jdr:return}}.
 \end{cases}
\]

Take $\zeta=10^{-8}$ as in Appendix~\ref{nf:seed-signs}. For these parameters,
\[
 0<\zeta\le1/2000\quad\Longrightarrow\quad
 \frac{\ell}{h+\zeta}\ge\frac{63163}{294957}>\frac{21}{100}.
\]

Thus Lemma~\ref{jem:amplitude} applies with $L_0=21/100$.
Use ideal counting for $m\le1/10$, unamplified M2 on the two
outer ranges, and the selected norm on $[m_L,m_R]$. Write
$\mathcal E_{\rm chosen}$ for the full corrected exponent. The exact
checks of Appendix~\ref{nf:certificates} give
\[
 \begin{gathered}
 \mathcal E_{\rm chosen}(h)<-\varepsilon_{\rm cmp},\qquad
 0<\partial_d\mathcal E_{\rm chosen}<2,\qquad S>1/5,\\
 \frac1{5\cdot80}-\frac1{500}>\varepsilon_{\rm cmp},\qquad
 2\zeta<\varepsilon_{\rm cmp}/2.
 \end{gathered}
\]

Hence the two endpoints of the near-$h$ band and $d\le h-1/80$
have strict negative exponents. Apply prime lower bounds before
derivatives, retaining both actual-conductor AFE halves and strict
tuples. Choose all subsidiary losses within these strict margins.
The earlier direct estimate and nonvanishing principal correction
then give
\[
 \beta_*(F)\le B(\ell)=B_{\rm seed}.
\]

The $7/8$ bound justifies both moment parameters used in this
interior construction.
\end{proof}

\subsection{The algebraic endpoint}
In this subsection, we determine the algebraic limiting parameters and prove the resulting bound. The field descent is given in Section~\ref{nf:fields}.

\label{jcg:section}
The amplified norm and contour displacement apply to the same ordinary dyadic sum. We insert their sum in the full comparison of Section~\ref{nf:inputs}.

\begin{definition}[The combined algebraic endpoint]\label{jcg:root}
Let $r_*$ be the unique root in $(9/20,23/50)$ of
\[
 218582r^3-376469r^2-11376r+61560=0.
\]
Put
\[
 \ell_*=\frac{3410r_*^2-7127r_*+2520}{2286r_*^2-5011r_*+1800},
 \qquad \kappa_*=\frac56-\frac{\ell_*}{2},\qquad
 B_*=\frac{11}{12}-\frac{\ell_*}{4}.
\]
To define $b_*$, use independent variables $r,k$ and
\[
\begin{split}
 n_b={}&-6858kr^2+15033kr-5400k+600r^2-1837r+720,\\
 n_e={}&-702kr^2+34995kr-40500k-408r^2-3775r+5400,\\
 n_0={}&4806kr^2-10887kr+8100k-696r^2+1403r-1080.
\end{split}
\]
Set
\[
 b_*=-\frac{\ell_*\partial_rn_e(r_*,\kappa_*)
                   +\partial_rn_0(r_*,\kappa_*)}
                  {\partial_rn_b(r_*,\kappa_*)},
\]
where the partial derivatives hold $k$ fixed. Numerically,
\[
\begin{split}
 r_*&=0.45057074672406073136\ldots,\\
 \ell_*&=0.16879343589254482845\ldots,\\
 b_*&=0.09179235229895088958\ldots,\\
 \kappa_*&=0.74893661538706091910\ldots,\\
 B_*&=0.87446830769353045955\ldots.
\end{split}
\]

In particular $\kappa_*=2B_*-1$ exactly.
\end{definition}

The parameters also admit the explicit formulas
\begin{equation}\label{nf:limiting-parameters}
\begin{split}
 b_*&=
 \frac{\ell_*^2(11665-468r_*)+\ell_*(4528r_*-20554)+5113-4412r_*}
      {\ell_*(4572r_*-5011)+7127-6820r_*},\\
 \kappa_*&=\frac56-\frac{\ell_*}{2}=2B_*-1.
\end{split}
\end{equation}
Here $\ell_*$ is the prime-product length parameter, $b_*$ balances
$l_y$ and $h$ (see below), and $\kappa_*$ is the limiting class-count parameter.
In Sections~\ref{nf:inputs}--\ref{nf:fields}, $\kappa_m=3/4$ is the
parameter in the numerator moment estimate; $\kappa_c$ denotes the independent class-count parameter.
The parameter $r_*$ is the critical value of the detector coordinate
$\delta$ in the class $(\delta,x)$ defined in
Section~\ref{nf:idea}.

A closed form for the root is obtained by putting
$\Delta=149188674457$:
\begin{equation}\label{nf:root-closed}
 r_*=\frac{376469+2\sqrt\Delta\cos\!\left(
 \frac13\arccos\frac{17862636423556205}{\Delta^{3/2}}
                   -\frac{2\pi}{3}\right)}{655746},
\end{equation}
where $\arccos$ takes values in $[0,\pi]$. The triple-angle identity gives
\eqref{nf:root-closed}, and
\[
 \ell_*,b_*,\kappa_*,B_*\in\mathbb Q(r_*),\qquad
 [\mathbb Q(r_*):\mathbb Q]=3.
\]
The derivative formula for $b_*$ gives~\eqref{nf:limiting-parameters}.

\begin{lemma}[The comparison inequality and its strict margins]
\label{jcg:ideal}
Put
\[
 \mathcal Q_{\kappa,b,\ell}(\delta,x)
 =E_\kappa(\delta,x)-\frac7{108}a(\delta,x)(2l_y-h),\qquad
 \mathcal R_*=[7/20,3/5]\times[2/5,1/2].
\]

For the parameters of Definition~\ref{jcg:root},
\[
 \begin{gathered}
 \mathcal Q_{\kappa_*,b_*,\ell_*}\le0\quad\text{on }\mathcal R_*,\\
 \mathcal Q_{\kappa_*,b_*,\ell_*}(\delta,x)=0
 \quad\Longleftrightarrow\quad(\delta,x)=(r_*,1/2).
 \end{gathered}
\]
Uniformly on $\mathcal R_*$ and
\[
 \begin{gathered}
 0.7489\le\kappa\le0.7495,\qquad 0.16876\le\ell\le0.16880,\\
 0.0917923522\le b\le0.0917923524,
 \end{gathered}
\]
one has
\[
 \partial_\ell \mathcal Q>3/4,\qquad0\le\partial_\kappa \mathcal Q<1/100.
\]

The remaining geometric, complementary-class, ordinary-sum and
short-sum comparisons have uniform strict margins on this family.
\end{lemma}
\begin{proof}
Write $\mathcal R_*=[7/20,3/5]\times[2/5,1/2]$ and use the intervals
$I_b,I_\ell,I_\kappa$ of Appendix~\ref{nf:algebraic-signs}.
At $x=1/2$,
\[
 \mathcal Q_{k,b,\ell}(\delta,1/2)
 =\frac{b n_b(\delta,k)+\ell n_e(\delta,k)+n_0(\delta,k)}
        {432(54k\delta-75k-6\delta+10)}.
\]
Polynomial division by~\eqref{nf:cubic} gives
\[
 n_b(r_*,\kappa_*)=0,\qquad
 \ell_*n_e(r_*,\kappa_*)+n_0(r_*,\kappa_*)=0.
\]

Put $N_*(\delta)=b_*n_b(\delta,\kappa_*)+
\ell_*n_e(\delta,\kappa_*)+n_0(\delta,\kappa_*)$. Definition~\ref{jcg:root}
and the exact interval signs give
\[
 \begin{gathered}
 N_*(r_*)=N_*'(r_*)=0,\qquad N_*(\delta)=A_{\mathcal Q}(\delta-r_*)^2,\\
 \begin{aligned}
 A_{\mathcal Q}&=(-6858\kappa_*+600)b_*+(-702\kappa_*-408)\ell_*\\
    &\qquad+4806\kappa_*-696>0,
 \end{aligned}\\
 54k\delta-75k-6\delta+10<0
 \quad(\delta\in[7/20,3/5],\ k\in I_\kappa).
 \end{gathered}
\]

Hence $\mathcal Q_*(\delta,1/2)\le0$, with equality only at $\delta=r_*$.
The exact root isolation is
\[
 \begin{gathered}
 0.450570746724060730<r_*<0.450570746724060733,\\
 0.87446830769352<B_*<0.87446830769355.
 \end{gathered}
\]

Appendix~\ref{nf:certificates} proves the following rational signs:
\[
 \begin{array}{c|c}
 \text{quantity}&\text{parameter domain}\\\hline
 \partial_x\mathcal Q>0&
 \mathcal R_*\times[0.7489366153,0.7489366155]\times I_b\times I_\ell\\
 \partial_\ell \mathcal Q>3/4&
 \mathcal R_*\times\{.7489\}\times I_b\times I_\ell .
 \end{array}
\]
Here each cleared numerator is affine in $(b,\ell)$; its four corners
suffice. Exact Bernstein coefficients and rational subdivisions
retain the full $\kappa$ coordinate. In particular,
\[
 x<1/2\quad\Longrightarrow\quad
 \mathcal Q_*(\delta,x)<\mathcal Q_*(\delta,1/2)\le0.
\]

For the larger count interval,
\[
 \partial_\kappa\partial_\ell \mathcal Q
 =\frac98\partial_\kappa R\ge0
 \quad\Longrightarrow\quad \partial_\ell \mathcal Q>3/4,
\]
and
\[
 0\le\partial_\kappa \mathcal Q
 =\frac{h(5/6-\delta)^2\delta x(1-x)^2}{4\kappa^2J^2}
 <\frac{25600}{2686321}<\frac1{100},
\]
\[
 h\le\frac{1+0.0917923524+3(0.16880)}2<\frac45.
\]

With
$\mathcal G=[1/8,5/6]\times[0,1/2]$, the complementary rectangles are
\[
 \begin{aligned}
 \mathcal C_1&=[1/8,5/6]\times[0,2/5],\\
 \mathcal C_2&=[1/8,7/20]\times[2/5,1/2],\\
 \mathcal C_3&=[3/5,5/6]\times[2/5,1/2].
 \end{aligned}
\]

The same exact tests, at the adverse count endpoints, give
\[
 \begin{array}{c|c}
 \mathcal G&E<1/500\\
 \bigcup_i\mathcal C_i&E<-10^{-5}\\
 \mathcal R_*&S>1/5,\quad E+h\Delta_{\rm short}<-10^{-5}.
 \end{array}
\]

The ratio $\ell/(h+\zeta)=2\ell/(1+b+3\ell+2\zeta)$ increases
with $\ell$ and decreases with $b,\zeta$. On $I_b\times I_\ell$,
\[
 0<\zeta\le1/2000\quad\Longrightarrow\quad
 \frac{\ell}{h+\zeta}
 \ge\frac{843800000}{3997680881}>\frac{21}{100}.
\]

This verifies the prime-length hypothesis of Lemma~\ref{jca:taper}
and Proposition~\ref{jca:realize} throughout the parameter family.
The ordinary-gain and prime-length conditions are
\[
 \begin{gathered}
 a>0,\quad 4a/9-\theta_0>0,\quad
 \delta/2-\theta_0-7a/54>0,\quad \Gamma_L>\Gamma_N,\\
 2x(21/100)-1/18>7/279,\qquad
 57/100<l_y/h<59/100,\quad l_y/h<11/19.
 \end{gathered}
\]

For $m_{\rm cut}=3/40$,
\[
 N-\{R+(1/2-\theta_0)m_{\rm cut}\}
 \ge\delta(1/6-43x/1620)-3/80\ge23/2700,\qquad
 z_0(m_{\rm cut})=17/90<21/100.
\]

The last lower bound holds already for $\delta\ge3/10$.
The remaining geometric, principal and small-amplitude conditions are
the explicit inequalities of Appendix~\ref{nf:certificates}, using
the $1/125$ threshold of Lemma~\ref{jfm:floor}.
Their analytic application is Lemma~\ref{jca:additive} and
Proposition~\ref{jca:realize}.
\end{proof}

\begin{theorem}[The algebraic zero-free boundary]
\label{jcg:theorem}
Retain the established inputs of Section~\ref{nf:inputs}, the
amplified norm of Theorem~\ref{jcn:norm} and the contours of
Lemma~\ref{jwa:contours}. The $7/8$ bound and
Theorem~\ref{jcp:theorem} give
\[
 \beta_*(F)\le B_{\rm seed}=0.874558
 \quad\Longrightarrow\quad
 \boxed{\beta_*(F)\le B_*=0.87446830769353045955\ldots.}
\]
\end{theorem}
\begin{proof}
Put $\kappa_0=187279/250000=2B_{\rm seed}-1$ and fix
$b=b_*$. For $\kappa\in(\kappa_*,\kappa_0]$, set
\[
 \ell(\kappa)=\ell_*-\frac{\kappa-\kappa_*}{25}.
\]

This segment lies in the family of Lemma~\ref{jcg:ideal}, and
\[
 \frac{d}{d\kappa}\mathcal Q_{\kappa,b_*,\ell(\kappa)}
 =\partial_\kappa \mathcal Q-\frac1{25}\partial_\ell \mathcal Q
 <-\frac1{100}.
\]

Together with $\mathcal Q_{\kappa_*,b_*,\ell_*}\le0$, this gives, uniformly
on the complete class rectangle,
\[
 \mathcal Q_{\kappa,b_*,\ell(\kappa)}
 <-\nu_\kappa,
 \qquad \nu_\kappa=\frac{\kappa-\kappa_*}{100}>0.
\]

Let $\epsilon_{\rm rem}$ collect the remaining positive exponent losses.
Choose the losses, in the order of Proposition~\ref{jca:realize}, so that
\[
 0<\varepsilon<1/1000,\qquad
 C\varepsilon+2\zeta+\epsilon_{\rm rem}<\nu_\kappa.
\]

Put $m_a=3/8+\varepsilon$, $m_b=9/20$. Here $C$ depends only on the
fixed compact data.
The choice of lengths and contours in Proposition~\ref{jca:realize} uses
\[
 \begin{array}{c|l}
 \text{ordinary length exponent}&\text{estimate}\\\hline
 m<3/40&\text{ideal counting}\\
 3/40\le m<m_a&\text{unamplified M2 on the central contour}\\
 m_a\le m\le m_b&\text{selected moment and contour saving}\\
 m>m_b&\text{unamplified M2 on the outer contour}.
 \end{array}
\]
On the selected interval take $m_-=r=m$ and
$W(m)=(1-\varepsilon)W_{\rm cap}(m)$. Then
\[
 \frac79(1-2m)-6W(m)\ge\frac7{90}\varepsilon>0,
 \qquad
 1-\left(\frac52-4m+\frac92W(m)\right)
       \ge4\varepsilon^2>0.
\]

The ideal gain changes by $O(\varepsilon)$; the outer range has
the strict margin of Proposition~\ref{jca:realize}. On each selected
dyadic sum, the slopes of the full comparison exponent satisfy
\[
 \begin{aligned}
 S-\theta_0(1-m)-\gamma
 &>\frac15-\frac1{15}\frac{37}{40}
              -\frac3{10}\frac{7}{279}\frac12>\frac18,\\
 S+(\delta/2-\theta_0)(1-m)-\gamma
 &>\frac15-\frac3{10}\frac{7}{279}\frac12>\frac18.
 \end{aligned}
\]

Both slopes are below $2$. Hence the extension to $d\le h+\zeta$
loses at most $2\zeta$. Choose $\varepsilon$, then the mesh,
smooth-weight, height and $\zeta$ losses inside $\nu_\kappa$.
Apply the norm before differentiation and retain both actual-conductor
AFE halves. Proposition~\ref{jca:realize} handles the complementary
length ranges and tails; the earlier estimates apply for
$d\le h-1/80$. The lowest-amplitude, principal and direct comparisons
retain their checked hypotheses.

The continuation argument now gives
\[
 \beta_*(F)\le B(\kappa)
 =B_*+\frac{\kappa-\kappa_*}{100},
 \qquad
 2B(\kappa)-1-\kappa_*=\frac{\kappa-\kappa_*}{50}.
\]
Starting from $B_0=B_{\rm seed}$ and setting $\kappa_n=2B_n-1$,
\[
 \beta_*(F)\le B_n
 \ \Longrightarrow\
 \beta_*(F)\le B_{n+1},
 \qquad
 B_n-B_*=50^{-n}(B_{\rm seed}-B_*)\longrightarrow0.
\]

Every finite step has strictly positive margins and its own
threshold, while $\kappa_m=3/4$ remains justified by $7/8$.
Taking the infimum over $n$ proves the theorem.
\end{proof}

\begin{theorem}[Optimality under the coupled norm length constraints]
\label{jcg:optimal}
Fix the detector, class count, balanced-length hypotheses and direct
theta estimate used above, and the norm of Theorem~\ref{jcn:norm}.
On each amplitude class, allow dyadic-sum-dependent prime lengths
and contours satisfying
\[
 \begin{gathered}
 \kappa_m=3/4,\qquad
 0\le W(m)\le\frac7{54}(1-2m),\qquad
 0\le\theta(m)\le\delta/2,\\
 1/6\le\ell\le1/5,\qquad B(\ell)=11/12-\ell/4.
 \end{gathered}
\]

Every allowed sequence of count improvements in this comparison system,
starting at $B_0=B_{\rm seed}$, with
\[
 13/18\le\kappa_n\le3/4,\qquad\kappa_n\ge2B_n-1,
\]
satisfies
\[
 B_n\ge B_*\quad(n\ge0),\qquad \liminf_{n\to\infty}B_n\ge B_*.
\]

The sequence of Theorem~\ref{jcg:theorem} has
$B_n-B_*=50^{-n}(B_{\rm seed}-B_*)\to0$. This optimality
keeps the detector, moment estimates, moment parameter and
allowed norm lengths fixed.
\end{theorem}
\begin{proof}
Consider a first step below $B_*$. Its preceding bound $X\ge B_*$ gives
\[
 \kappa\ge2X-1\ge\kappa_*,\qquad \ell>\ell_*.
\]

The retained geometry gives
\[
 0<b<\frac{3(1-3\ell)}8\le\frac3{16},\qquad
 m_\theta=\frac{4\ell}{1+b+3\ell}>\frac{32}{81}>\frac38,\qquad
 \frac12-m_\theta=\frac{1+b-5\ell}{2(1+b+3\ell)}>0.
\]

At the critical class $(\delta,x)=(r_*,1/2)$,
\[
 h(1-m_\theta)-l_y=0,\qquad
 \gamma\le\frac{\delta W}{4},\qquad
 h\gamma\le\frac{7\delta}{216}(2l_y-h).
\]

Put $r=r_*$, $R=R_\kappa(r_*,1/2)$ and
$R_*=R_{\kappa_*}(r_*,1/2)$. The buffered pointwise estimate and the
optimistic amplified fourth-moment estimate have exponents
\begin{equation}\label{jcg:pointwise-exponents}
 P_{\rm pt}(m;R)=R+\frac{rm}{2},\qquad
 P_4(m;R,A)=\frac{3R+1}{4}-Ar(1-2m),\qquad A=A_0:=\frac{19}{216}.
\end{equation}
Count monotonicity gives $R\ge R_*$. Therefore
\[
 P_{\rm pt}(m;R)-P_4(m;R,A_0)
 \ge\frac{35r_*}{108}(m-\mu_*),\qquad
 \mu_*:=\frac{54(1-R_*)-19r_*}{70r_*}.
\]
The retained geometry also gives
\begin{equation}\label{jcg:geometric-length}
 m_\theta>g(\ell):=\frac{32\ell}{11+15\ell},\qquad
 g'(\ell)=\frac{352}{(11+15\ell)^2}>0.
\end{equation}
The rational bounds~\eqref{kb:pointwise-separation} yield
\[
 \mu_*<\frac{399035}{10^6}<\frac{399159}{10^6}<g(\ell_*)<m_\theta.
\]
Thus $P_{\rm pt}(m_\theta;R)>P_4(m_\theta;R,A_0)$. Absolute ideal counting gives
$R+m_\theta/2\ge P_{\rm pt}(m_\theta;R)$, and the unamplified moment omits the
nonnegative selected saving. At $m_\theta$ the full contour term vanishes.
Hence the buffered pointwise estimate, absolute ideal counting and the
unamplified moment do not improve this optimistic amplified comparison
at $m_\theta$, and $\mathcal Q_{\kappa,b,\ell}(r_*,1/2)\le0$ is necessary.
By the proof of Lemma~\ref{jcg:ideal}, $n_b(r_*,\kappa_*)=0$ and
$\ell_*n_e(r_*,\kappa_*)+n_0(r_*,\kappa_*)=0$. Hence the coefficient of
$b$ vanishes at $\kappa=\kappa_*$, and
\[
 \mathcal Q_{\kappa_*,b,\ell}(r_*,1/2)=e_*(\ell-\ell_*),
 \qquad e_*=\frac{n_e(r_*,\kappa_*)}{432L_*},\quad
 L_*=54\kappa_*r_*-75\kappa_*-6r_*+10 .
\]
On $[4505,4506]\times[7489,7490]\cdot10^{-4}\ni(r_*,\kappa_*)$, termwise
bounds give $n_e<-15000$ and $-31<L_*<-30$. Thus
\[
 e_*>\frac{15000}{432\cdot31}=\frac{15000}{13392}>1,
 \qquad e_*=1.13381952498716284524\ldots .
\]

Since $\partial_\kappa \mathcal Q=(3h/4)\partial_\kappa R\ge0$,
\[
 \kappa\ge\kappa_*,\quad \ell>\ell_*
 \quad\Longrightarrow\quad \mathcal Q_{\kappa,b,\ell}(r_*,1/2)>0.
\]

This contradicts the necessary condition $\mathcal Q_{\kappa,b,\ell}(r_*,1/2)\le0$.
Hence no step goes below $B_*$, and every finite iterate and its lower
limit are at least $B_*$.
Theorem~\ref{jcg:theorem} attains this infimum.
\end{proof}

\section{Arbitrary number fields and the boundary \texorpdfstring{$B_*$}{B*}}
\label{nf:fields}
In this section, we verify that the new estimates apply over every fixed field containing $\mu_{12}$. We then descend from $K(\zeta_{12})$ to $K$ and prove the boundary $B_*$ for every number field.
The estimates are checked in Section~\ref{jgf:transport-section}, and the
descent is given in Section~\ref{jgf:descent-section}.

\subsection{The estimates over fields containing the twelfth roots of unity}
\label{jgf:transport-section}
In this subsection, we check the norm and contour estimates of
Sections~\ref{nf:gauss}--\ref{nf:comparison} over a fixed field
containing $\mu_{12}$.

The general-field arithmetic is supplied by~\cite[Part III]{NF3}. We verify that every new estimate above uses only that arithmetic and fixed-field estimates.

\begin{proposition}[The combined comparison over number fields]
\label{jgf:transfer}
For every fixed $F\supset\mu_{12}$, the norm, smooth-weight,
contour and combined-comparison estimates used in
Theorem~\ref{jcg:theorem} hold with the same numerical exponents
and length inequalities. Consequently,
\[
 \beta_*(F)\le B_*=0.87446830769353045955\ldots,
\]
with $B_*$ as in Definition~\ref{jcg:root}. Constants, derivative
orders and thresholds may depend on $F$ and its fixed arithmetic data.
\end{proposition}

\begin{proof}
Fix $F\supset\mu_{12}$ and the arithmetic data of
\cite[Theorem 18.2]{NF3}. Enlarge $S$ to contain the places above
$6$, the different and the fixed exceptional local data. All constants below may
depend on these fixed choices.

\indent{\it Local arithmetic and summation lengths}.
For $\mathfrak p\notin S$,
\[
 \mu_{12}\hookrightarrow(\mathcal O_F/\mathfrak p)^\times,
 \qquad 12\mid(q_{\mathfrak p}-1),
 \qquad
 \left(\frac{x}{\mathfrak p}\right)_n
 \equiv x^{(q_{\mathfrak p}-1)/n}\pmod{\mathfrak p}
 \quad(n=2,3,6),
\]
for $x\notin\mathfrak p$, with value zero at $x\in\mathfrak p$.
Thus the full local Gauss identities and natural zeros used in
Sections~\ref{nf:gauss}--\ref{nf:norm} are unchanged. Put
$F_0=\mathbb Q(\omega)$, where $\omega=\zeta_3=e^{2\pi i/3}$.
Write $\Lambda_F$ for the unitary Eisenstein coefficient character
denoted by $\Lambda$ in~\cite[Lemma 4.2]{NF3}. It is given by
\[
 \Lambda_{F_0}(\mathfrak a)
 =\frac{\jmath(\pi_+(\mathfrak a))}
        {|\jmath(\pi_+(\mathfrak a))|},
 \qquad
 \Lambda_F=\Lambda_{F_0}\circ N_{F/F_0}.
\]
Here $\mathfrak a$ is an integral $F_0$-ideal prime to $3$,
$\pi_+(\mathfrak a)\equiv1\pmod3$ is its primary generator,
and $\jmath:F_0\hookrightarrow\mathbb C$ is the fixed embedding
used for the cubic residue character and Jacobi sums.
The map $N_{F/F_0}$ is the ideal norm.
The character $\Lambda_F$ need not have finite order.

The theta character is
\[
 \chi_{\theta,\eta}=\overline{\Lambda_F}\,\overline{G_0}\eta,
\]
with $G_0$ the finite-order coefficient character of the cited lemma.
These constructions require no normality of $F/F_0$.
The fixed unit and ray-class sets contribute constants. For the ideal-divisor
function $\tau_F$ and fixed $A$,
\[
 \tau_F(\mathfrak a)^A
 \ll_{F,A,\epsilon}(N\mathfrak a)^\epsilon.
\]

Apply the proofs of Theorems~\ref{jem:norm} and~\ref{jcn:norm}
using these identities and the transferred Poisson and M2 estimates.
Keep the actual frequency domain in Proposition~\ref{jtf:terminal},
and the actual outer ideal and Fourier measure in
Proposition~\ref{jdr:return}. Their length conditions remain
\[
 \eta_{3/4}=\frac79(1-2r)-6W>0,\qquad
 C_{\rm add}=\frac52-4m_-+\frac92W<1.
\]
Write $\mathcal N_{F,c}$ and $\mathcal N_{F,\mathcal U}$ for the
left sides of~\eqref{jcn:centered}--\eqref{jcn:original}. Then
\[
 \max\{\mathcal N_{F,c},\mathcal N_{F,\mathcal U}\}
 \ll_{F,\epsilon} U^{1+\epsilon}\mathfrak S_J(\mathcal W)(1+H)^C,
\]
with the same nonexceptional character parameters, centered means
and exact equal-product comparison. No additional principal
character parameters occur.

\indent{\it Smooth weights and contours}.
The field $F$ is totally complex, and its finite-order characters
have trivial infinity type. With $r_F=[F:\mathbb Q]/2$, the
gamma ratios in Lemma~\ref{jwa:profiles} are
\[
 \left(\frac{\Gamma(w+\xi)}{\Gamma(w)}\right)^{r_F},
 \qquad
 \left(\frac{\Gamma(1-w)}{\Gamma(w)}\right)^{r_F}.
\]

For fixed $j,N$ and $1/6\le\Re w\le5/6$, that lemma gives
\[
 |(v\partial_v)^jV_w(v)|
 \ll_{F,j,N}
 \left(1+\frac{v}{(1+|\Im w|)^{r_F}}\right)^{-N}.
\]

The original and reflected contours satisfy
\[
 \frac15\le\Re w\le\frac12,
 \qquad \frac12\le\Re(1-w)\le\frac45,
 \qquad q_{\mathfrak p}^{-(j_{\mathfrak p}-2)\theta}\le1
 \quad(j_{\mathfrak p}\ge2,\ \theta\ge0).
\]
Retain the actual conductors and fixed-$S$ factors. The
M2 estimate for arbitrary bounded length exponents of~\cite[Theorem 18.2]{NF3} handles
the degree-dependent long AFE sums; the short and selected ranges
keep their original numerical cutoffs. Thus the dependence on
$r_F$ changes constants and height powers, rather than powers of $U$.

\indent{\it Selection and successive bounds}.
Prime ideals in the fixed ray classes supply the original ranges.
After fixing the field data, the same selection and mesh choices give
\[
 \theta_0=\frac{2\delta x}{9},\qquad
 \mathcal E_{\theta,\gamma}-\mathcal E_{\theta_0,0}
 =(\theta-\theta_0)\{d(1-m)-l_y\}-d\gamma.
\]

The scalar estimates of Section~\ref{nf:scalar} therefore remain
unchanged. The transferred $7/8$ theorem supplies
$\kappa_m=3/4$; Theorem~\ref{jcp:theorem}, applied over $F$,
gives $B_0=B_{\rm seed}$. The finite-step implication is
\[
 \beta_*(F)\le B_n,\quad \kappa_n=2B_n-1
 \quad\Longrightarrow\quad
 \beta_*(F)\le B_{n+1}
 =B_*+\frac{\kappa_n-\kappa_*}{100}.
\]

Since $\kappa_*=2B_*-1$,
\[
 B_n-B_*=\frac{B_{\rm seed}-B_*}{50^n}
 \longrightarrow0,
 \qquad \beta_*(F)\le\inf_n B_n=B_*.
\]

Each finite step uses its own strictly positive margins and
threshold; no threshold uniform in $n$ or $F$ is required.
\end{proof}

\subsection{Descent to an arbitrary number field}
In this subsection, we descend through $K(\zeta_{12})$ using abelian factorization. Section~\ref{nf:bootstrap} applies the same descent to $B_\natural$.

\label{jgf:descent-section}
\begin{theorem}[The zero-free half-plane over every number field]
\label{jgf:main}
For every number field $K$ and every finite-order Hecke character
$\chi$ of $K$, the full Hecke $L$-function has no zeros in
\[
 \boxed{\Re s>B_*=0.87446830769353045955\ldots.}
\]

The principal pole at $s=1$ is permitted. In particular, for every
number field $K$,
\[
 \zeta_K(s)\ne0\qquad(\Re s>B_*,\ s\ne1).
\]

The numerical boundary is independent of $K$ and $\chi$. No assertion
is made on the line $\Re s=B_*$. 
\end{theorem}

\begin{proof}
For primitive $\chi$ of order $d$, let $M/K$ be its cyclic class-field
extension and put $F=K(\zeta_{12})$, $E=MF$. Restriction gives
\[
 \operatorname{Gal}(E/F)\hookrightarrow\operatorname{Gal}(M/K),
 \qquad
 \operatorname{Gal}(E/M)\hookrightarrow(\mathbb Z/12\mathbb Z)^\times.
\]

For a finite abelian group $G$, write
$\widehat G=\operatorname{Hom}(G,\mathbb C^\times)$.
Both extensions are abelian. Proposition~\ref{jgf:transfer} and
class-field factorization~\cite{MilneCFT}, as in
\cite[Proposition 19.1]{NF3}, give
\[
 \begin{aligned}
 \zeta_E(s)
 &=\prod_{\psi\in\widehat{\operatorname{Gal}(E/F)}}L_F(s,\psi)\\
 &=\zeta_M(s)
   \prod_{\substack{\omega\in\widehat{\operatorname{Gal}(E/M)}\\\omega\ne1}}
           L_M(s,\omega),\\
 \zeta_M(s)&=\prod_{j=0}^{d-1}L_K(s,\chi^j).
 \end{aligned}
\]

For $\Re s>B_*$, $s\ne1$, the first product is nonzero and every
complementary nonprincipal factor is entire. Hence
\[
 \zeta_E(s)\ne0\quad\Longrightarrow\quad
 \zeta_M(s)\ne0\quad\Longrightarrow\quad L_K(s,\chi)\ne0.
\]

At $s=1$, for $d>1$,
\[
 \prod_{j=1}^{d-1}L_K(1,\chi^j)
 =\frac{\operatorname*{Res}_{s=1}\zeta_M(s)}
        {\operatorname*{Res}_{s=1}\zeta_K(s)}>0.
\]

Thus each nonprincipal factor is nonzero; $d=1$ permits the principal
pole. An omitted Euler factor satisfies
\[
 1-\alpha q_{\mathfrak p}^{-s}=0,\quad |\alpha|=1
 \quad\Longrightarrow\quad\Re s=0.
\]

If $\alpha=0$ the factor is one. This handles imprimitive functions.
The full factorizations include ramified places and finite-order
sign characters at real places of $K$.
\end{proof}

Section~\ref{nf:bootstrap} lowers the boundary of
Theorem~\ref{jgf:main} to $B_\natural$. Section~\ref{ec:section}
then proves Theorem~\ref{ec:main} with the enlarged count.

\begin{corollary}[Optimality within the stated comparison system]
\label{jgf:optimal}
Let $F\supset\mu_{12}$ be fixed. Every sequence of
Theorem~\ref{jcg:optimal} over $F$ satisfies
\[
 B_n\ge B_*\quad(n\ge0),\qquad\liminf_{n\to\infty}B_n\ge B_*
 \qquad(\kappa_m=3/4),
\]
and Proposition~\ref{jgf:transfer} gives $\beta_*(F)\le B_*$. The
descent of Theorem~\ref{jgf:main} preserves $\Re s>B_*$.
\end{corollary}
\begin{proof}
For every fixed $F\supset\mu_{12}$, at the critical class
$(\delta,x)=(r_*,1/2)$,
\[
 h(1-m_\theta)-l_y=0,\qquad
 h\gamma\le\frac{7\delta}{216}(2l_y-h).
\]
Proposition~\ref{jgf:transfer} preserves these quantities and the
critical class; Theorem~\ref{jcg:optimal} gives the same scalar
optimum. The descent in Theorem~\ref{jgf:main} preserves the strict
half-plane exactly.
\end{proof}

\section{The successive moment bounds with the earlier count}
\label{nf:bootstrap}
In this section, we let the numerator-moment parameter follow the
successive zero-free bounds. We prove the amplified norm of
Theorem~\ref{jcn:norm} for every allowed $\kappa_m<3/4$, solve the
resulting comparison system, obtain the starting boundary
$B_\natural$ for Section~\ref{ec:section}, and prove its optimality
when the class count remains that of Proposition~\ref{jdc:count}.

The auxiliary parameters for the boundary $B_\natural$
of~\eqref{nf:boundary-natural} are defined as follows.
Let $r_\natural$ be the unique root in
$(9/20,23/50)$ of
\begin{equation}\label{nf:quartic}
 q_\natural(r)=615108r^4-3239236r^3+4106021r^2-506420r-334400 .
\end{equation}

The polynomial $q_\natural$ is irreducible over $\mathbb Q$. Set
\begin{equation}\label{nf:boundary-natural}
\begin{gathered}
 \ell_\natural=-\frac{252833046}{2942707225}r_\natural^3
        +\frac{2932032572}{2942707225}r_\natural^2
       -\frac{159506318657}{76510387850}r_\natural
        +\frac{6990506117}{7651038785},\\
 \kappa_\natural=\frac56-\frac{\ell_\natural}{2}=2B_\natural-1,\qquad
 B_\natural=\frac{11}{12}-\frac{\ell_\natural}{4}.
\end{gathered}
\end{equation}

The numbers $\ell_\natural$ and $B_\natural$ are algebraic of degree
four:
\begin{equation}\label{nf:minpoly-natural}
\begin{gathered}
 2229\ell_\natural^4-7370\ell_\natural^3+5771\ell_\natural^2
   +410\ell_\natural-200=0,\\
 1925856B_\natural^4-5469552B_\natural^3+5643378B_\natural^2
   -2497497B_\natural+399857=0 .
\end{gathered}
\end{equation}
Thus
\[
 r_\natural=0.45053392487884345250\ldots,\qquad
 \ell_\natural=0.16879668066330557444\ldots,
\]
\[
 \kappa_\natural=0.74893499300168054611\ldots,\qquad
 B_\natural=0.87446749650084027305\ldots,
\]
\[
 B_*-B_\natural=8.1119269018\ldots\cdot10^{-7}.
\]

The balancing parameter $b_\natural=0.09180139495752472774\ldots$ is
defined in~\eqref{kb:bN}.

\subsection{The variable numerator-moment parameter}
\label{kb:change}
In this subsection, we isolate the only source of $\kappa_m$, the
estimate M2, and record the scalar data which depend on it. The
corresponding norm is proved in Section~\ref{kb:norm-section}.

The class count already uses $\kappa_c=2B_n-1$
(Proposition~\ref{jdc:count}). The numerator moment uses
$\kappa_m=3/4$, justified by $\beta_*(F)\le7/8$. The change is
\begin{equation}\label{kb:change-eq}
 \kappa_m=\frac34\quad\longrightarrow\quad
 \kappa_m=\kappa_c=\kappa_n=2B_n-1 .
\end{equation}

Let $A$ be the total length exponent of a product, including its
prime-sum lengths, $M$ its modulus exponent and $z_{\rm pr}=z$ its
prime-sum length; with plain lengths $n_1,n_2$,
$A+(6\kappa-1)z\le M\iff n_1+n_2+6\kappa z\le M$.
On arithmetic parameters inducing outside $\Theta$,
\cite[Theorem 12.16 and Lemma 12.7]{NF3} gives, for
$13/18\le\kappa\le1$,
\begin{equation}\label{kb:M2}
 \beta_*(F)\le\frac{1+\kappa}2\ \ (\kappa<1)
 \quad\Longrightarrow\quad
 \Bigl\{A+(6\kappa-1)z\le M\ \Rightarrow\ \text{M2 holds};\quad
 |Q_k|^2\ll U^{\kappa z+\epsilon}\Bigr\}.
\end{equation}

The hypothesis is used only iteratively:
\begin{equation}\label{kb:premise}
 \beta_*(F)\le B_n
 \quad\Longrightarrow\quad
 \beta_*(F)\le\frac{1+\kappa_n}{2}
 \quad\Longrightarrow\quad
 \eqref{kb:M2}\ \text{at}\ \kappa=\kappa_n .
\end{equation}

Every M2 application in the iteration of this section uses
$\kappa>\kappa_\natural$, with $\kappa_\natural$ defined
in~\eqref{nf:boundary-natural}.

Write $\kappa_m=\kappa$ and
\begin{equation}\label{kb:c}
 c_\kappa=\frac1{6\kappa},\qquad k_6=6\kappa .
\end{equation}

Thus $c_{\rm cnt}(\kappa)=2c_\kappa$, where $c_{\rm cnt}$ is
the count coefficient in Proposition~\ref{jdc:count}.
The letter $c_\kappa$ is distinct from the local lengths $c$,
$c_{\rm cor}$ and $c_C$ of
Sections~\ref{nf:gauss}--\ref{nf:norm}. The $\kappa_m$-dependent
scalar data become
\begin{equation}\label{kb:scalar-data}
\begin{gathered}
 z_0(m)=c_\kappa(1-2m),\qquad
 \theta_0=c_\kappa\delta x,\qquad
 z_L=z_0(3/8)=\frac1{24\kappa},\\
 a(\delta,x)=\delta\,\frac{21x/100-z_L/2}{21/100-z_L},\qquad
 W_{\rm cap}(m;\kappa)=\min\Bigl\{\frac{(1-c_\kappa)(1-2m)}6,
                          \frac{8m-3}{12\kappa}\Bigr\}.
\end{gathered}
\end{equation}

At $\kappa=3/4$,
\[
\begin{gathered}
 c_\kappa=\frac29,\quad z_0=\frac{2(1-2m)}9,\quad
 \theta_0=\frac{2\delta x}9,\quad z_L=\frac1{18},\\
 a=\delta\frac{189x-25}{139},\quad
 W_{\rm cap}=\min\Bigl\{\frac7{54}(1-2m),\frac{8m-3}9\Bigr\},
\end{gathered}
\]
as in~\eqref{v2:E}, \eqref{nf:width-idea} and Lemma~\ref{jca:taper}.

\subsection{The amplified norm for a variable moment parameter}
\label{kb:norm-section}
In this subsection, we prove Theorem~\ref{jcn:norm} with $\kappa_m$
replaced by any $\kappa$ between the limiting value and $3/4$.
Section~\ref{kb:endpoint-section} applies this norm to the comparison.

\begin{lemma}[Amplified norm for a variable moment parameter]
\label{kb:norm}
Let $\kappa_\natural\le\kappa\le3/4$ and assume
$\beta_*(F)\le(1+\kappa)/2$. Retain the arithmetic data, coefficient
families, summation domains, smooth-weight families, order of choices
and exact equal-product comparison of Theorem~\ref{jem:norm}, with
$\kappa_m=\kappa$ and the initial prime product $Q_0$ retained.
Suppose $3/8<m_-\le r<1/2$, $W\ge0$ and
\begin{equation}\label{kb:domain}
 \eta_\kappa=(1-c_\kappa)(1-2r)-6W>0,\qquad
 C_{\rm add}=\frac52-4m_-+6\kappa W<1 .
\end{equation}

For complete disjoint prime-sum factors with
\[
 m\in[m_-,r],\qquad 0\le z\le z_0(m)=c_\kappa(1-2m),\qquad
 0\le w\le W,
\]
the estimates~\eqref{jcn:centered} and~\eqref{jcn:original} hold for
every $\epsilon>0$. In particular, for $m_-=r=m$,
\begin{equation}\label{kb:Wcap}
 0\le W<W_{\rm cap}(m;\kappa)
 \quad\Longrightarrow\quad
 \eqref{kb:domain}.
\end{equation}

At $\kappa=3/4$ this is Theorem~\ref{jcn:norm}.
\end{lemma}

The implication~\eqref{kb:Wcap} follows from
\[
 \eta_\kappa>0\iff W<\frac{(1-c_\kappa)(1-2m)}6,\qquad
 C_{\rm add}<1\iff 6\kappa W<4m-\frac32\iff W<\frac{8m-3}{12\kappa}.
\]

\begin{proof}
We follow the proof of Theorem~\ref{jcn:norm} and its inputs,
Theorem~\ref{zpb:theorem}, Proposition~\ref{dnu:criterion},
Corollaries~\ref{ush:criterion} and~\ref{cnr:homogeneous},
Propositions~\ref{jtf:terminal} and~\ref{jdr:return}, and
Lemmas~\ref{jdr:benchmark} and~\ref{jwa:contours}. We show that the
substitutions of Table~\ref{kb:constants} are the only changes.

\indent{\it Step 1: the single source of $\kappa$.} Put
\begin{equation}\label{kb:defect}
 \mathrm{Def}=A+(k_6-1)z_{\rm pr}-M .
\end{equation}
By~\eqref{kb:M2}, M2 applies if $\mathrm{Def}\le0$. If
$\mathrm{Def}>0$, remove prime length $\mathrm{Def}/k_6$, plus one
mesh step. By the prime-length bound in~\eqref{kb:M2},
\begin{equation}\label{kb:restoration}
 \text{squared loss}=\kappa\cdot\frac{\mathrm{Def}}{k_6}
 =\frac{\mathrm{Def}}{6}.
\end{equation}

Hence every restoration loss $(\cdot)_+/6$ in
Sections~\ref{nf:inputs}--\ref{nf:profiles} is independent of $\kappa$.
Every application of M2 there (the restorations in
Theorems~\ref{zpb:theorem}, \ref{jem:norm} and~\ref{jcn:norm}; the
ordinary sums after the second Poisson formula in
Proposition~\ref{jdr:return}; the reflection in $C_{\rm add}$; the
unamplified M2 in Lemma~\ref{jwa:contours}) uses the single parameter
$\kappa_m$, and no other estimate fixed at $\kappa_m=3/4$ occurs. The
reflection of~\cite[Theorem 12.16]{NF3} requires $6\kappa-1\ge10/3$,
and $6\kappa_\natural-1=3.4936\ldots$.

\indent{\it Step 2: changes of the length excess.} The length
calculations of Sections~\ref{dnu:section}--\ref{zpb:section} give the
following changes of $\mathrm{Def}$:
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{.5\textwidth}
                >{\raggedright\arraybackslash}p{.24\textwidth}
                >{\raggedright\arraybackslash}p{.18\textwidth}@{}}
\toprule
operation & $\Delta\mathrm{Def}$ & at $\kappa=3/4$\\\midrule
initial family $A=2m+z+w$, $M=1$ (Sections~\ref{ush:section}, \ref{zpb:section})
  & $\mathrm{Def}=k_6w-e_z$, $e_z=k_6(z_0-z)$ & $\tfrac92w-e_z$\\
fixed prime $f_0$:
  $(A,K,M,z_{\rm pr})\mapsto(A-\lambda_p,K+4\lambda_p,M-6\lambda_p,z_{\rm pr}-\lambda_p)$
  (Section~\ref{ush:section})
  & $(6-k_6)\lambda_p$ & $\tfrac32\lambda_p$\\
fixed prime $f_1$ of positive valuation (Sections~\ref{ush:section}, \ref{zpb:section})
  & $-(k_6-1)f_1-T_1$ & $-\tfrac72f_1-T_1$\\
free stage (Sections~\ref{dnu:section}, \ref{ush:section})
  & $(6-k_6)u-5v-T$ & $\tfrac32u-5v-T$\\
common fixing (Section~\ref{cnr:section})
  & $-(k_6-1)z_C$ & $-\tfrac72z_C$\\
genuine and final-divisor fixing (Section~\ref{ush:section})
  & $-(k_6-1)b_g$, $-k_6b_d$ & $-\tfrac72b_g$, $-\tfrac92b_d$\\
\bottomrule
\end{longtable}
\noindent For the fixed prime $f_0$,
$\Delta\mathrm{Def}=-\lambda_p+6\lambda_p-(k_6-1)\lambda_p=(6-k_6)\lambda_p$.

\indent{\it Step 3: the length identities.} Summing the changes of
Step~2 with $u=x_{\rm aux}+w-w_f-f_0-f_1$ gives, in place of the display
preceding~\eqref{ush:coupled-reserve},
\begin{equation}\label{kb:Dfree}
 D_{\rm free}=(6-k_6)x_{\rm aux}+6w-e_z-(k_6-1)z_{C,\rm old}
             -5w_f-5f_1-T_1-5v-T .
\end{equation}
With $z=z_0-e_z/k_6$, $z_{\rm init}=z-z_{C,\rm old}-x_{\rm aux}$ and
$(k_6-1)z_0=(1-c_\kappa)(1-2m)$,
\begin{align}
 (k_6-1)z_{\rm init}-D_{\rm free}
 &=(1-c_\kappa)(1-2m)-5x_{\rm aux}-6w+\frac{e_z}{k_6}
   +5w_f+5f_1+T_1+5v+T\notag\\
 &\ge(1-c_\kappa)(1-2m)-5x_{\rm aux}-6w .\label{kb:reserve}
\end{align}

The coefficients $6,5,5,5$ do not depend on $\kappa$:
\[
 6=k_6+(6-k_6),\qquad 5=(k_6-1)+(6-k_6),
\]
and the terms in $f_0$ cancel. In the amplified norm $x_{\rm aux}=0$, so
\[
 (k_6-1)z_{\rm init}-D_{\rm free}\ge(1-c_\kappa)(1-2r)-6W=\eta_\kappa,
 \qquad z_{\rm init}=0\Longrightarrow D_{\rm free}\le-\eta_\kappa .
\]

This replaces the first display in the proof of
Theorem~\ref{jcn:norm}. The remaining local identities become
\begin{align}
 &-f_0+\frac{(k_6w+(6-k_6)f_0)_+}6=-\kappa x_{\rm aux}
   \qquad(f_0=x_{\rm aux}+w;\ \text{see }\eqref{ush:all-hit}),\label{kb:allhit}\\
 &\mathcal C_{\rm hom}+\frac{\mathcal D}6=-\kappa x_{\rm aux}+\frac{w_f-\mu_{\rm com}}6-\frac56(f_1+v)
   -\frac{19}6(T_1+T)-\frac{k_6-1}6z_{C,\rm old}-\frac{e_z}6
   \notag\\
 &\qquad\qquad-4c_{\rm cor}-S_1-S-e_1-e\le0
   \qquad(\text{Corollary~\ref{cnr:homogeneous}}),\label{kb:cnr}\\
 &C_{\rm new}=-\kappa u+\frac D6-\frac56v-\frac{19}6T-4c-S-e
   \qquad(\text{see }\eqref{dnu:budget},\ \text{active branch}).\label{kb:dnu}
\end{align}
By~\eqref{kb:dnu},
\begin{equation}\label{kb:dnu-crit}
 D\le k_6u\ \Longrightarrow\ C_{\rm new}\le-\frac{5v}6,\qquad
 D\le(k_6-1)u\ \Longrightarrow\ C_{\rm new}\le-\frac{u+5v}6,
\end{equation}
which is Proposition~\ref{dnu:criterion} with $9/2\to k_6$ and
$7/2\to k_6-1$.

The identity in the proof of Proposition~\ref{jtf:terminal}, with
coefficients $17f_0$, $\tfrac52f_1$, $18c_{\rm cor}$,
$-\tfrac92(T_1+T)$ and $-\tfrac72m$, uses only $A_*,M_*,q_*$ and the
Gauss exponents of $B_C$; it does not depend on $\kappa$. Its only
dependence on $\kappa$ is through $A_t\le2r+z_0(r)+W$. With
\[
 A_{\max}=2r+z_0(r)=1-(1-c_\kappa)(1-2r),
\]
\begin{equation}\label{kb:jcn-domain}
\begin{gathered}
 A_{\max}+W=1-5W-\eta_\kappa,\qquad
 M_*\ge\frac{\eta_\kappa+6c_\kappa W}{1-c_\kappa}-o(1),\qquad
 m_*\ge\frac{\eta_\kappa+(7c_\kappa-1)W}{1-c_\kappa}-o(1),\\
 C_{\rm add}=\frac52-4m_-+k_6W .
\end{gathered}
\end{equation}

The last identity follows from the reflected comparison
\[
 A+(k_6-1)(z+w)=\frac32-2m+k_6(z+w),\qquad k_6z_0(m)=1-2m .
\]

At $\kappa=3/4$, \eqref{kb:jcn-domain} gives the lower bounds
$(12W+9\eta_{3/4})/7$ and $(5W+9\eta_{3/4})/7$ in the proof of
Theorem~\ref{jcn:norm}.

\indent{\it Step 4: restoration with fixings.} With $b_{\rm fix}=b_g+b_d$,
\begin{equation}\label{kb:fix}
 k_6(z_{\rm init}-b_{\rm fix})-\bigl(D-(k_6-1)b_g-k_6b_d\bigr)
 -\bigl((k_6-1)z_{\rm init}-D\bigr)=z_{\rm init}-b_g\ge0 .
\end{equation}
Hence
\[
 (k_6-1)z_{\rm init}\ge D
 \quad\Longrightarrow\quad
 k_6(z_{\rm init}-b_{\rm fix})\ge D-(k_6-1)b_g-k_6b_d ,
\]
and the converse holds for $b_g=z_{\rm init}$. Thus the
coefficient $1-c_\kappa$ is necessary for this restoration argument
when it imposes the inequality $(k_6-1)z_{\rm init}\ge D$ at every
fixing. Lemma~\ref{en:exhaustion} applies the ordinary estimate M2
when all remaining prime factors have been removed;
Theorem~\ref{en:variable-rectangle-norm}
therefore has the larger width domain. No necessity for that
enlarged argument is asserted here.

\indent{\it Step 5: the width and the margins.} The strict conditions
\eqref{kb:domain} and $r\ge m_-$ give
\begin{equation}\label{kb:Wmax}
 1-\frac{W}{W_{\max}(\kappa)}
 =\frac{4\eta_\kappa}{1-c_\kappa}+2(1-C_{\rm add})+8(r-m_-)>0,
 \qquad
 W_{\max}(\kappa)=\frac{6\kappa-1}{12\kappa(6\kappa+11)} .
\end{equation}

At $\kappa=3/4$ this is the identity
$1-\tfrac{279}7W=\tfrac{36}7\eta_{3/4}+2(1-C_{\rm add})+8(r-m_-)$ in the
proofs of Proposition~\ref{jtf:terminal} and Theorem~\ref{jcn:norm}.
For $\kappa\in[\kappa_\natural,3/4]$, by exact rational bounds
monotone in $\kappa$,
\begin{equation}\label{kb:margins}
\begin{gathered}
 1-c_\kappa\ge0.77746177,\qquad 7c_\kappa-1\ge\tfrac59,\qquad
 W_{\max}(\kappa)\le0.0250897556,\\
 A_t+4t_{\rm loc}\le1-W-\eta_\kappa<1,\qquad
 A_t+3t_{\rm loc}\le1-2W-\eta_\kappa<1,\\
 -\frac12+3W-3\eta_\kappa+\frac72\rho_{\rm term}
 <-\frac12+3W_{\max}(\kappa)+\frac7{200}\le-0.3897307<-\frac38,\\
 (k_6-1)z_0(0.443)-\tfrac6{100}\ge0.0286306,\qquad
 \tfrac52-1.6+\tfrac{k_6}{100}\le0.945<1,\\
 \tfrac{21}{100}>z_L=\tfrac1{24\kappa},\qquad
 2x\tfrac{21}{100}-z_L-W_{\max}(\kappa)\ge0.08727\quad(x\ge2/5).
\end{gathered}
\end{equation}
Here $W_{\max}(\kappa)=W_{\rm cap}(m^\sharp;\kappa)$, where
$m^\sharp=(k_6+8)/(2k_6+22)$ is the crossing point of the two
branches. The contour region of Lemma~\ref{jwa:contours}, with
$\Re z\ge17/50$ and $\sigma_0=1/6$, does not depend on $\kappa$; there
$\theta_0=c_\kappa\delta x$.

\indent{\it Order of choices.} Fix $\kappa=\kappa_n$ and the
hypothesis~\eqref{kb:premise}; then the strict margins~\eqref{kb:domain}
and~\eqref{kb:margins}; then the steps of the proof of
Theorem~\ref{jcn:norm} in their original order: the classification of
Theorem~\ref{zpb:theorem} before M2, the inequality~\eqref{kb:cnr},
and the split of Lemma~\ref{jdr:benchmark} between
Propositions~\ref{jtf:terminal} and~\ref{jdr:return}. Every displayed
exponent has the $\kappa$-dependence specified in
Table~\ref{kb:constants} and Remark~\ref{kb:literal}, and every strict
inequality keeps a positive margin by~\eqref{kb:margins}.
\end{proof}

\begin{longtable}{@{}>{\raggedright\arraybackslash}p{.24\textwidth}
                >{\raggedright\arraybackslash}p{.27\textwidth}
                >{\raggedright\arraybackslash}p{.41\textwidth}@{}}
\caption{Dependence on $\kappa$ of the norm constants in
Sections~\ref{nf:inputs}--\ref{nf:profiles}.}\label{kb:constants}\\
\toprule
value at $\kappa=3/4$ & value for general $\kappa$ & occurrence\\\midrule
\endfirsthead
\toprule
value at $\kappa=3/4$ & value for general $\kappa$ & occurrence\\\midrule
\endhead
\bottomrule\endfoot
\multicolumn{3}{@{}l}{\emph{Functions of $6\kappa$}}\\
$9/2$ & $6\kappa$ & $z_0$, $e_z$, $D$, final-divisor fixing,
  $C_{\rm add}$, $9u/2$ in Proposition~\ref{dnu:criterion}\\
$7/2$ & $6\kappa-1$ & $z_C$, $f_1$, fixed primes dividing $s$,
  genuine fixing, allowance $\tfrac72z_{\rm init}$,
  $7u/2$ in Proposition~\ref{dnu:criterion}\\
$3/2$ & $6-6\kappa$ & $3u/2$, $3f_0/2$ in Section~\ref{ush:section}\\
$2/9$ & $c_\kappa$ & $z=z_0-e_z/(6\kappa)$, $\theta_0=c_\kappa\delta x$\\
$7/9$ & $1-c_\kappa$ & $\eta_{3/4}\to\eta_\kappa$, $A_{\max}=1-(1-c_\kappa)(1-2r)$\\
$7/12$, $3/4$ & $(6\kappa-1)/6$, $\kappa$ & coefficients of
  $z_{C,\rm old}$ and $x_{\rm aux}$ in~\eqref{kb:cnr}, \eqref{kb:allhit}\\
$7/54$, $(8m-3)/9$ & $(1-c_\kappa)/6$, $(8m-3)/(12\kappa)$ & $W_{\rm cap}$\\
$7/279$ & $W_{\max}(\kappa)$ & Proposition~\ref{jtf:terminal},
  Theorem~\ref{jcn:norm}\\
$4/9$ in~\eqref{v2:E} & $2c_\kappa$ & $E_\kappa$\\
\midrule
\multicolumn{3}{@{}p{.95\textwidth}@{}}{\emph{Independent of $\kappa$}:
$6w$, $5w_f$, $5f_1$, $5x_{\rm aux}$, $5v$, $19/6$, $5/6$, $4c$, $4c_{\rm cor}$, the
restoration loss $1/6$, $M_*$, $A_*$, $q_*$, $6a$, $7a$, $4t$, $3t$,
$B_C=(3c-5d-R)_+/6$, the identity of
Proposition~\ref{jtf:terminal} ($17f_0$, $\tfrac52f_1$, $17g$,
$18c_{\rm cor}$, $-\tfrac92(T_1+T)$, $\tfrac72m$),
$F_1^{\rm loc},F_2^{\rm loc},J,g,\Lambda_a,M',\Delta',\mathcal O_{\rm ret}$,
$5/2-4m=(3/2-2m)+6\kappa z_0$, and the contour data $17/50$, $1/6$.}\\
\midrule
\multicolumn{3}{@{}p{.95\textwidth}@{}}{\emph{Chosen margins,
unchanged}: $\rho_{\rm term}=1/100$, $\sigma<10^{-6}$, $3/125000$,
$\rho_{\rm step}$.}\\
\multicolumn{3}{@{}p{.95\textwidth}@{}}{The $7/2$ in $-\tfrac72m$ is a
Gauss frequency exponent, not $6\kappa-1$, and $-9/2$ in the identity
of Proposition~\ref{jtf:terminal} is not $6\kappa$.}\\
\end{longtable}

\begin{remark}[Constants in the variable-moment norm]
\label{kb:literal}
The proof of the variable-moment norm uses the constants of
Table~\ref{kb:constants} in the following forms.
\begin{enumerate}
\item[(a)] Proposition~\ref{jtf:terminal} and Theorem~\ref{jcn:norm}:
 the width satisfies $W<W_{\max}(\kappa)$, and the terminal exponent is at most
 $-\tfrac12+3W_{\max}(\kappa)+\tfrac7{200}\le-0.3897307<-\tfrac38$.
\item[(b)] Corollary~\ref{ush:criterion}, used only for $x_{\rm aux}>0$:
 the sufficient length condition is
 \[
  x_{\rm aux}\ge\frac{w_f}{6\kappa},\qquad
  x_{\rm req}\ge\frac{w}{6\kappa}+\rho_{\rm step},\qquad
  \eta_{\rm mesh}\le\frac{\rho_{\rm step}}4.
 \]
 Indeed, for $w_f\le w$ and $x_{\rm aux}\ge x_{\rm req}-\eta_{\rm mesh}$,
 \[
  \mathcal C_{\rm act}\le-\kappa x_{\rm aux}+\frac{w_f}{6}
  \le-\kappa(\rho_{\rm step}-\eta_{\rm mesh})
  \le-\frac{3\kappa}{4}\rho_{\rm step}
  \le-\frac{\rho_{\rm step}}2\qquad(\kappa\ge\tfrac23).
 \]
 At $\kappa=3/4$, $1/(6\kappa)=2/9$ recovers the original length
 condition. The stronger mesh restriction is needed because
 \[
  -\frac{2\kappa_\natural}3\rho_{\rm step}=-0.49929\ldots\rho_{\rm step}
  >-\frac{\rho_{\rm step}}2,
  \qquad -\frac{3\kappa}4\rho_{\rm step}\le-\frac{\rho_{\rm step}}2
  \quad(\kappa\ge\tfrac23).
 \]
\item[(c)] The margin in Theorem~\ref{jem:norm} is
 $F_\kappa=(1-c_\kappa)(1-2r)-7W$, and $A_*-m_*\le W-\eta_\kappa+o(1)=-F_\kappa+o(1)$. The hypothesis
 $\tau=1-2r-9W>0$ alone gives only
 \[
  F_\kappa>(1-2r)\Bigl(\frac29-c_\kappa\Bigr)
  \ge-3.2\cdot10^{-4}(1-2r)\qquad(\kappa\ge\kappa_\natural),
 \]
 which does not give $A_*<m_*$. Theorem~\ref{jcn:norm} uses
 Theorem~\ref{jem:norm} only for its arithmetic data and
 Corollary~\ref{jem:selected} only for the H\"older step.
\item[(d)] The numerical bounds in Theorem~\ref{zpb:theorem}, with the
 worst case on $[\kappa_\natural,3/4]$:
 \[
 \begin{array}{cccccc}
  \frac{43}{1500}&\frac{691}{750}&-\frac7{375}&\frac{721}{750}
   &\frac{1427}{1500}&\frac{189}{200}\\[2pt]
  \downarrow&\downarrow&\downarrow&\downarrow&\downarrow&\downarrow\\[2pt]
  0.0286306&0.9213694&-0.0186306&0.9613694&0.9513694
   &\frac52-1.6+\frac{6\kappa}{100}\le0.945
 \end{array}
 \]
\item[(e)] Corollary~\ref{jem:selected}, Lemma~\ref{jem:balance}, the
 identity $1-45W=4\tau+\cdots$ and the example following
 \eqref{ush:coupled-reserve} are specific to $\kappa=3/4$. The hypothesis
 $\beta_*(F)\le7/8$ in Sections~\ref{zpb:section}, \ref{jem:section},
 \ref{jdr:section}, \ref{jcn:section} and in
 Lemma~\ref{jwa:contours} has the form $\beta_*(F)\le(1+\kappa)/2$.
\end{enumerate}
\end{remark}

\subsection{The comparison system and its endpoint}
\label{kb:endpoint-section}
In this subsection, we solve the comparison of
Lemma~\ref{jcg:ideal} with independent count and moment parameters.

With $\kappa_m$ variable, \eqref{v2:E}, Lemma~\ref{jca:taper} and
Lemma~\ref{jcg:ideal} become, with $c=c_{\kappa_m}$,
\begin{align}
 E_{\kappa_c,\kappa_m}(\delta,x)&=C_0+\frac\delta2
   +\delta x\Bigl\{\ell+c\Bigl(\frac h2-l_y\Bigr)\Bigr\}
   -\frac{3h}4\bigl(1-R_{\kappa_c}(\delta,x)\bigr),\label{kb:E}\\
 h\Gamma_N&=\frac{1-c}{12}\,a(\delta,x)(2l_y-h),\label{kb:GammaN}\\
 \mathcal Q_{\kappa_c,\kappa_m,b,\ell}(\delta,x)
   &=E_{\kappa_c,\kappa_m}(\delta,x)-\frac{1-c}{12}\,a(\delta,x)(2l_y-h),
   \label{kb:Q}
\end{align}
with $R_\kappa$ of Proposition~\ref{jdc:count}, $m_\theta=1-l_y/h$ and $a$
as in~\eqref{kb:scalar-data}. For $a\ge0$ and $3/8\le m_\theta<1/2$,
\[
 \frac{ah}{2}W_{\rm cap}(m_\theta;\kappa_m)\le h\Gamma_N,
 \qquad \text{equality if }m_\theta\ge m^\sharp
       =\frac{6\kappa_m+8}{12\kappa_m+22}.
\]
Table~\ref{kb:side} verifies this equality throughout the constructive
parameter family. Outside that family, $h\Gamma_N$ remains an upper
bound on the permitted selected saving, as used in
Theorem~\ref{kb:optimal-natural}. Thus
$\mathcal Q_{\kappa,b,\ell}=\mathcal Q_{\kappa,3/4,b,\ell}$, since
$c_{3/4}(h/2-l_y)=\tfrac49(h/4-l_y/2)$ and $(1-c_{3/4})/12=7/108$.

At $x=1/2$, $a(\delta,1/2)=\delta/2$ for every $z_L$, and
\begin{equation}\label{kb:collapse}
 \mathcal Q_{\kappa_c,\kappa_m,b,\ell}(\delta,\tfrac12)
 -\mathcal Q_{\kappa_c,b,\ell}(\delta,\tfrac12)
 =\frac\delta2\Bigl(\frac h2-l_y\Bigr)\Bigl(\frac{1+5c}6-\frac{19}{54}\Bigr),
 \qquad \frac h2-l_y=\frac{5\ell-1-b}4<0 .
\end{equation}
Hence
\[
 \kappa_m<\frac34\iff c>\frac29\iff
 \mathcal Q_{\kappa_c,\kappa_m,b,\ell}(\delta,\tfrac12)<\mathcal Q_{\kappa_c,b,\ell}(\delta,\tfrac12).
\]

For $\kappa_m<3/4$,
\[
\begin{gathered}
 z_0(m)-\frac29(1-2m)=\left(c-\frac29\right)(1-2m),\qquad
 \theta_0-\frac{2\delta x}{9}=\left(c-\frac29\right)\delta x,\\
 c>\frac29,\qquad\frac{1-c}{6}<\frac7{54}.
\end{gathered}
\]
Thus the gain uses the longer initial product of Lemma~\ref{kb:norm}.
Changing only the M2 parameter, with the norm of
Theorem~\ref{jcn:norm} retained, leaves $\mathcal Q(\cdot,1/2)$ identically unchanged.

\begin{proposition}[The endpoint system and its quartic]
\label{kb:endpoint}
Put $\kappa_c=\kappa_m=5/6-\ell/2$, write
$\mathcal Q=\mathcal Q_{\kappa_c,\kappa_m,b,\ell}$, and put
\begin{equation}\label{kb:Dn}
 D_\natural(\delta,\ell)=-48(3\ell-5)(18\ell\delta-25\ell-26\delta+35).
\end{equation}
\begin{enumerate}
\item[(i)] $D_\natural\,\mathcal Q(\delta,1/2)=b\,p_b(\delta,\ell)+p_0(\delta,\ell)$,
where
\begin{align*}
 p_b={}&(702\ell^2-2310\ell+1880)\delta^2
      +(-1587\ell^2+5029\ell-3940)\delta\\
      &+600\ell^2-1840\ell+1400,\\
 p_0={}&(378\ell^3-1428\ell^2+2162\ell-1240)\delta^2
      +(-4305\ell^3+14068\ell^2-13351\ell+2860)\delta\\
      &+4500\ell^3-14700\ell^2+13260\ell-2100.
\end{align*}
\item[(ii)] At $(\delta,x)=(r,1/2)$, with $r$ the critical value of $\delta$, the equations
$\mathcal Q=\partial_\delta \mathcal Q=\partial_b\mathcal Q=0$ are equivalent to
\[
 p_b(r,\ell)=p_0(r,\ell)=0,\qquad
 b\,\partial_\delta p_b(r,\ell)+\partial_\delta p_0(r,\ell)=0,
\]
and
\[
 \operatorname{Res}_\ell\bigl(p_b(r,\ell),p_0(r,\ell)\bigr)
 =11520\,r^2(3r-5)(6r-5)^3\,q_\natural(r).
\]

The factors $r^2(3r-5)(6r-5)^3$ have no root in $(9/20,23/50)$, and
\[
 p_b(r,\ell_\natural(r))\equiv p_0(r,\ell_\natural(r))\equiv0
 \pmod{q_\natural(r)},
\]
where $\ell_\natural(r)$ is the cubic in~\eqref{nf:boundary-natural}.
Put
\begin{equation}\label{kb:bN}
 b_\natural=-\frac{\partial_\delta p_0}{\partial_\delta p_b}
            (r_\natural,\ell_\natural).
\end{equation}
\item[(iii)] At $(b,\ell)=(b_\natural,\ell_\natural)$,
\begin{equation}\label{kb:certificate}
 \mathcal Q(\delta,1/2)=\frac{A_\natural\,(\delta-r_\natural)^2}
                    {D_\natural(\delta,\ell_\natural)},\qquad
 A_\natural\in[-775.30309,-775.30308],
\end{equation}
\[
 D_\natural(7/20,\ell_\natural)=4905.62\ldots,\qquad
 D_\natural(3/5,\ell_\natural)=3667.45\ldots,
\]
and $D_\natural(\cdot,\ell_\natural)$ is affine. Hence
\[
 \mathcal Q(\delta,1/2)\le0\quad(7/20\le\delta\le3/5),\qquad
 \mathcal Q(\delta,1/2)=0\iff\delta=r_\natural .
\]
\item[(iv)] $\partial_x\mathcal Q>0$ on $\mathcal R_*$ at the endpoint parameters.
Hence $\mathcal Q_{\kappa_\natural,\kappa_\natural,b_\natural,\ell_\natural}\le0$
on $\mathcal R_*$, with equality only at $(r_\natural,1/2)$.
\item[(v)] The conditions of Table~\ref{kb:side} hold on the parameter
boxes stated there.
\end{enumerate}
At $\kappa_m=3/4$ the same elimination gives
$432\,r(6r-5)^2(218582r^3-376469r^2-11376r+61560)$, that is, the
cubic~\eqref{nf:cubic} and $B_*$.
\end{proposition}

\begin{proof}
Parts (i)--(ii) are polynomial identities. Near the endpoint,
\[
\begin{gathered}
 D_\natural\ne0,\qquad
 \mathcal Q=\partial_b\mathcal Q=0\ \Longleftrightarrow\ p_b=p_0=0,\\
 p_b=p_0=0\ \Longrightarrow\
 \left(\partial_\delta \mathcal Q=0\ \Longleftrightarrow\
 b\,\partial_\delta p_b+\partial_\delta p_0=0\right).
\end{gathered}
\]
Section~\ref{kb:computations} gives
$\partial_\delta p_b(r_\natural,\ell_\natural)\ne0$, defining~\eqref{kb:bN}.
For (iii), the quadratic numerator has a double root at $r_\natural$;
its leading coefficient is $A_\natural$, and the affine denominator
is positive at both endpoints. For (iv), Table~\ref{kb:side} gives
\[
 \mathcal Q(\delta,x)=\mathcal Q(\delta,1/2)-\int_x^{1/2}\partial_x\mathcal Q(\delta,t)\,dt
 \le \mathcal Q(\delta,1/2)-2.67\cdot10^{-4}(1/2-x).
\]

Together with (iii), this proves (iv), including its equality claim.
Part (v) is
Table~\ref{kb:side}. The computations are described in
Section~\ref{kb:computations}.
\end{proof}

For Table~\ref{kb:side}, define
\begin{equation}\label{kb:parameter-sets}
\begin{gathered}
 \mathcal P_{\natural,0}
 =\{(\kappa_\natural,\kappa_\natural,\ell_\natural,b_\natural)\},\\
 \mathcal P_\natural=\left\{(\kappa_c,\kappa_m,\ell,b):
 \begin{aligned}
 &\kappa_c,\kappa_m\in[\kappa_\natural,\kappa_*],\\
 &\ell\in[\ell_\natural-(\kappa_*-\kappa_\natural)/25,\ell_\natural],\\
 &|b-b_\natural|\le10^{-30}
 \end{aligned}\right\}.
\end{gathered}
\end{equation}
Let $\mathcal P_{\natural,3/4}$ denote the same family with the
upper endpoint for $\kappa_m$ extended to $3/4$.

\clearpage
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{.47\textwidth}
                >{\raggedright\arraybackslash}p{.21\textwidth}
                >{\raggedright\arraybackslash}p{.24\textwidth}@{}}
\caption{Conditions for the endpoint parameters. Entries with inequality
signs are rigorous bounds; entries without inequality signs are decimal
approximations. The parameter sets are defined in~\eqref{kb:parameter-sets};
entries without an indicated set hold on $\mathcal P_\natural$.
On $\mathcal R_*$, $\theta_0\le3/(60\kappa_m)<0.06681$.
Here $\gamma_{\max}=a\,W_{\max}(\kappa_m)/2$,
$I_{\rm short}=R+(1/2-\theta_0)m_{\rm cut}$ with $m_{\rm cut}=3/40$
as in Lemma~\ref{jca:short}, and $Q_{\rm sm}$ is defined in
Appendix~\ref{nf:certificates}.}\label{kb:side}\\
\toprule
condition & used in & bound or approximation\\\midrule
\endfirsthead
\toprule
condition & used in & bound or approximation\\\midrule
\endhead
\bottomrule\endfoot
$\partial_x\mathcal Q>0$ on $\mathcal R_*$ ($\mathcal P_{\natural,0}$) & Appendix~\ref{nf:algebraic-signs} & $\ge2.67\cdot10^{-4}$\\
$\partial_{\kappa_c}\mathcal Q+\partial_{\kappa_m}\mathcal Q-\tfrac1{25}\partial_\ell \mathcal Q<-\tfrac1{100}$ on $\mathcal R_*$ & Theorem~\ref{jcg:theorem} & $\le-0.01247$\\
$\partial_\ell \mathcal Q>3/4$ on $\mathcal R_*$ & Lemma~\ref{jcg:ideal} & $\ge0.7932$\\
$\partial_{\kappa_c}\mathcal Q\ge0$, $\partial_{\kappa_m}\mathcal Q\ge0$ on $\mathcal R_*$ & --- & $\ge4.3\cdot10^{-6}$, $\ge9.8\cdot10^{-4}$\\
$J>0$ on $\mathcal G$ ($\mathcal P_{\natural,3/4}$) & Lemma~\ref{jcg:ideal} & $\ge0.0971$\\
$E<1/500$ on $\mathcal G$ ($\mathcal P_{\natural,3/4}$) & Appendix~\ref{nf:algebraic-signs} & $\le0.00199999$\\
$E<-10^{-5}$ on $\mathcal C_1,\mathcal C_2,\mathcal C_3$ ($\mathcal P_{\natural,3/4}$) & Appendix~\ref{nf:algebraic-signs} & $\le-1.002$, $-1.064$, $-4.47$ (all $\times10^{-5}$)\\
$S>1/5$ on $\mathcal R_*$; $S<1$ on $\mathcal G$ & Corollary~\ref{nf:count-admissions} & $\ge0.2397$; $\le0.9412$\\
$(6\kappa_m-2\delta x)\tfrac{21}{100}-R_{\kappa_c}>0$ on $\mathcal R_*$; on $\mathcal G$ & \eqref{nf:explicit-supply} & $\ge0.0816$; $\ge8.1\cdot10^{-5}$\\
$\tfrac{21}{100}(6\kappa_m-\delta)-(1-\tfrac{2\delta}3)>0$, $\tfrac18\le\delta\le\tfrac56$ & \cite[Proposition 14.6]{NF3} & $\ge7.41\cdot10^{-4}$\\
$a>0$; $\tfrac{a}{3\kappa_m}-\theta_0>0$; $\tfrac\delta2-\theta_0-\tfrac{a(1-c)}6>0$ & Lemma~\ref{jca:taper} & $0.127$; $3.8\cdot10^{-3}$; $0.0694$\\
$\Gamma_L-\Gamma_N>0$; $(\tfrac\delta2-\theta_0)(\lambda-\tfrac{11}{20})-\Gamma_N>0$ & Lemma~\ref{jca:taper}, Proposition~\ref{jca:realize} & $\ge1.9\cdot10^{-7}$; $\ge9.7\cdot10^{-4}$\\
$2x\tfrac{21}{100}-z_L-W_{\max}>0$; $\gamma_{\max}<\tfrac1{250}$ & Lemma~\ref{jem:amplitude}, Proposition~\ref{jca:realize} & $\ge0.08727$; $<0.0037635$\\
$\tfrac38<m^\sharp<m_\theta$, $\tfrac{25}{62}<m_\theta<\tfrac9{20}$, $\tfrac{57}{100}<\lambda<\tfrac{11}{19}$ & Lemma~\ref{jca:taper} & $0.403186$, $0.422469$, $0.577531$\\
$N-I_{\rm short}\ge\tfrac{23}{2700}$; $E+h\Delta_{\rm short}<-10^{-5}$ & Lemma~\ref{jca:short} & $8.87\cdot10^{-3}$; $\le-5.9\cdot10^{-4}$\\
$S+\Delta_{\rm short}>0$ & Lemma~\ref{jca:short} & $\ge0.1452$\\
$z_0(\tfrac3{40}),z_0(\tfrac1{10}),z_L<\tfrac{21}{100}$ & Lemma~\ref{jca:short} & $0.189157$, $0.178030$, $0.05563$\\
$S-\tfrac{37}{40}\theta_0-\gamma_{\max}>\tfrac18$; $S-\gamma_{\max}>\tfrac18$; slope $<2$ & Theorem~\ref{jcg:theorem} & $\ge0.1920$; $\ge0.2360$; $\le0.6997$\\
$6\kappa_m\ell>3/4$; $\tfrac92\ell>\tfrac34$ & \cite[Remark 14.1]{NF3} & $0.75851$; $0.7596$\\
$l_x>\ell$; $l_y-\ell-\tfrac{11b}6>0$; $l_y<\tfrac12$; $h<2l_y$ & Lemma~\ref{jcg:ideal} & $0.2009$; $0.1244$; $0.4615$\\
$\tfrac{\ell}{h+1/2000}>\tfrac{21}{100}$; $\tfrac{\ell}{h-1/80}<\tfrac2{9}$; $\tfrac\ell h<\tfrac1{6\kappa_m}$ & Proposition~\ref{jdc:count}, Lemma~\ref{jca:taper} & $0.211102$; $0.214591$; via $\tfrac{\ell}{h-1/80}<\tfrac29\le\tfrac1{6\kappa_m}$\\
$Q_{\rm sm}<0$; $C_0+\tfrac{1-h}{16}<-\tfrac1{250}$ & Proposition~\ref{jsb:comparison} & $-7.07\cdot10^{-3}$; $-0.011147$\\
$C_0+\tfrac{1/2+3\ell/2}{50}<-\tfrac1{125}$ & Lemma~\ref{jfm:floor} & $-0.0086400$\\
$\tfrac{13h}{75}-\tfrac{l_y}2+\tfrac1{50}<-\tfrac1{20}$ & Appendix~\ref{nf:certificates} & $-0.07224$\\
\end{longtable}

\begin{remark}[Scalar bounds for the variable moment parameter]
\label{kb:scalar-corr}
The scalar estimates used below satisfy the following bounds on the
parameter sets of Table~\ref{kb:side}.
\begin{enumerate}
\item[(a)] On $\mathcal R_*$, the contour parameter satisfies
 $\theta_0=\delta x/(6\kappa_m)\le3/(60\kappa_m)<0.06681$ in
 Corollary~\ref{nf:count-admissions}, Proposition~\ref{jca:realize}
 and the slope display in the proof of Theorem~\ref{jcg:theorem}.
\item[(b)] The three requirements of~\cite[Remark 14.1(1)]{NF3}
 hold as follows: the crude supply of~\cite[Proposition 14.6]{NF3}
 holds for $\kappa_m>2263/3024=0.74834\ldots$; the slopes
 in~\cite[Lemma 14.5]{NF3} are below $1$ for $\kappa\ge13/18$ (bounds
 $0.7081$ and $0.7399$ for $\ell\ge1/6$; $0.7064$ and $0.7324$ on
 $\mathcal P_\natural$); and $6\kappa\ell>3/4$.
\item[(c)] The constants in Lemmas~\ref{jca:taper}, \ref{jca:short},
 \ref{jcg:ideal}, Proposition~\ref{jca:realize} and
 Appendix~\ref{nf:algebraic-signs} are
\[
 \frac{1-c}6,\quad W_{\max}(\kappa_m),\quad
 \frac a{3\kappa_m},\quad\frac{a(1-c)}6,\quad
 \frac1{24\kappa_m},\quad\frac{17c}{20},\quad\frac{4c}5,\quad c.
\]
\item[(d)] The norm conditions in Proposition~\ref{jca:realize} are
 $(1-c)(1-2m)-6W>0$ and $1-(\tfrac52-4m+6\kappa_mW)>0$,
 as in~\eqref{kb:domain}.
\item[(e)] The critical-length bound in Theorem~\ref{jcg:optimal} is
 $h\gamma\le\tfrac{1-c}{12}a(2l_y-h)$ with $a=\delta/2$; this
 is~\eqref{kb:GammaN}.
\end{enumerate}
The small-amplitude and lowest-amplitude estimates follow from
Proposition~\ref{jsb:comparison} and Lemma~\ref{jfm:floor}, with
the bounds of Table~\ref{kb:side}. For
$\delta<1/8$ one may keep $\kappa_m=3/4$, since
Proposition~\ref{jsb:comparison} uses
$\ell/h<2/9=1/(6\cdot3/4)$ and $R_{\kappa_c}\le R_{3/4}$.
\end{remark}

\subsection{The starting boundary for the enlarged count}
\label{kb:proof}
In this subsection, we iterate the comparison from $B_*$ over fields
containing $\mu_{12}$ (Proposition~\ref{kb:field}), then descend to
arbitrary number fields (Corollary~\ref{kb:global}). We also prove
the optimality of $B_\natural$ in this comparison system
(Theorem~\ref{kb:optimal-natural}).

\begin{proposition}[The boundary over fields containing $\mu_{12}$]
\label{kb:field}
For every number field $F\supset\mu_{12}$,
\[
 \beta_*(F)\le B_\natural=0.87446749650084027305\ldots .
\]
\end{proposition}

\begin{proof}
Fix $F\supset\mu_{12}$. The verification in the proof of
Proposition~\ref{jgf:transfer} concerns the Gauss identities, natural
zeros and summation lengths over $F$. It does not involve the value of
$\kappa_m$, and Lemma~\ref{kb:norm} is proved by the same steps as
Theorem~\ref{jcn:norm}. Hence Lemma~\ref{kb:norm} holds over $F$.

\indent{\it Step 1: seed.} By Proposition~\ref{jgf:transfer},
\[
 \beta_*(F)\le B_0=B_*,\qquad
 \kappa_0=2B_*-1=\kappa_*\in[\kappa_\natural,3/4].
\]

\indent{\it Step 2: the family.} For
$\kappa\in[\kappa_\natural,\kappa_*]$ put
\begin{equation}\label{kb:family}
 \kappa_c=\kappa_m=\kappa,\qquad
 \ell(\kappa)=\ell_\natural-\frac{\kappa-\kappa_\natural}{25},\qquad
 b=b_\natural,\qquad
 \mathcal Q_\kappa=\mathcal Q_{\kappa,\kappa,b_\natural,\ell(\kappa)} .
\end{equation}

This family lies in $\mathcal P_\natural$. On $\mathcal R_*$, by Table~\ref{kb:side},
\[
 \frac{d}{d\kappa}\mathcal Q_\kappa
 =\partial_{\kappa_c}\mathcal Q+\partial_{\kappa_m}\mathcal Q-\frac1{25}\partial_\ell \mathcal Q
 \le-0.01247<-\frac1{100},
\]
and $\mathcal Q_{\kappa_\natural}\le0$ by
Proposition~\ref{kb:endpoint}(iv). Hence
\begin{equation}\label{kb:nu}
 \mathcal Q_\kappa\le-\nu_\kappa\quad\text{on }\mathcal R_*,\qquad
 \nu_\kappa=\frac{\kappa-\kappa_\natural}{100}.
\end{equation}

\indent{\it Step 3: one step.} Let $n\ge0$ and assume
$\beta_*(F)\le B_n$ with
$\kappa_n=2B_n-1\in(\kappa_\natural,\kappa_*]$. Then
\[
 \beta_*(F)\le\frac{1+\kappa_n}2,\qquad
 2B_n-1\le\kappa_c=\kappa_n,\qquad
 \frac{13}{18}\le\kappa_n\le\frac34 .
\]

Use Proposition~\ref{jdc:count} at $\kappa_c=\kappa_n$ and
Lemma~\ref{kb:norm}, unamplified M2 and Lemma~\ref{jwa:contours}
at $\kappa_m=\kappa_n$. In the continuation argument of
Theorem~\ref{jcg:theorem}, take, using Table~\ref{kb:side},
\[
\begin{gathered}
 c=c_{\kappa_n},\qquad 0<\varepsilon<1/1000,\qquad
 C\varepsilon+2\zeta+\epsilon_{\rm rem}<\nu_{\kappa_n},\\
 m_a=3/8+\varepsilon,\quad m_b=9/20,\quad m_-=r=m,\qquad
 W(m)=(1-\varepsilon)W_{\rm cap}(m;\kappa_n).
\end{gathered}
\]
For $m\in[m_a,m_b]$, $1-2m\ge1/10$ and $8m-3\ge8\varepsilon$, hence
\[
 (1-c)(1-2m)-6W(m)\ge\frac{(1-c)\varepsilon}{10}>0,\qquad
 1-\Bigl(\frac52-4m+6\kappa_nW(m)\Bigr)
 \ge\frac{\varepsilon(8m-3)}2\ge4\varepsilon^2>0,
\]
so~\eqref{kb:Wcap} and Lemma~\ref{kb:norm} apply on every selected
dyadic sum. By Table~\ref{kb:side}, the slopes of the full comparison
exponent satisfy
\[
 S-\theta_0(1-m)-\gamma\ge0.1920>\frac18,\qquad
 S+\Bigl(\frac\delta2-\theta_0\Bigr)(1-m)-\gamma\ge0.2360>\frac18,
\]
and both are at most $0.6997<2$; the extension to $d\le h+\zeta$
loses at most $2\zeta$. The complementary ranges, short sums, lowest
amplitudes and the principal and direct comparisons use the entries of
Table~\ref{kb:side} on $\mathcal P_{\natural,3/4}$. By~\eqref{kb:nu}, the continuation
argument in the proof of Theorem~\ref{jcg:theorem}
and~\cite[Theorem 14.12]{NF3},
\begin{equation}\label{kb:step}
 \beta_*(F)\le B_{n+1}=\frac{11}{12}-\frac{\ell(\kappa_n)}4
 =B_\natural+\frac{\kappa_n-\kappa_\natural}{100}.
\end{equation}

\indent{\it Step 4: iteration.} By~\eqref{nf:boundary-natural}
and~\eqref{kb:step},
\[
 \kappa_{n+1}-\kappa_\natural=2B_{n+1}-1-\kappa_\natural
 =\frac{\kappa_n-\kappa_\natural}{50},
 \qquad
 B_n-B_\natural=\frac{B_*-B_\natural}{50^n}.
\]

Thus
\[
 \kappa_n\in(\kappa_\natural,\kappa_*],\qquad
 \nu_{\kappa_n}>0\quad(n\ge0),\qquad
 \beta_*(F)\le\inf_nB_n=B_\natural.
\]
Step~3 has its own threshold at each finite $n$.
\end{proof}

\begin{corollary}[The earlier-count boundary over arbitrary fields]
\label{kb:global}
For every number field $K$ and finite-order Hecke character $\chi$,
$L_K(s,\chi)$ has no zeros in $\Re s>B_\natural$.
The principal pole at $s=1$ is permitted.
\end{corollary}
\begin{proof}
Apply the proof of Theorem~\ref{jgf:main} with $B_*$ replaced by
$B_\natural$ and Proposition~\ref{jgf:transfer} replaced by
Proposition~\ref{kb:field}. For $F=K(\zeta_{12})$, $E=MF$ and
$\Re s>B_\natural$, $s\ne1$,
\[
 \zeta_E(s)\ne0\quad\Longrightarrow\quad\zeta_M(s)\ne0
 \quad\Longrightarrow\quad L_K(s,\chi)\ne0 .
\]

The nonvanishing at $s=1$ of the nonprincipal factors and the
treatment of imprimitive characters are unchanged.
\end{proof}

\begin{remark}[Relation to Theorem~\ref{jcg:optimal}]
\label{kb:optimal}
Theorem~\ref{jcg:optimal} assumes
\[
 \kappa_m=\frac34,\qquad 0\le W(m)\le\frac7{54}(1-2m),
\]
and its proof uses $h\gamma\le\frac{7\delta}{216}(2l_y-h)$ and
$\theta_0=r_*/9$. The proof of Proposition~\ref{kb:field} uses
$\kappa_m=\kappa_n<3/4$, the initial length $(1-2m)/(6\kappa_n)$ and
the norm of Lemma~\ref{kb:norm}. It lies outside those hypotheses, so
$B_\natural<B_*$ is consistent with Theorem~\ref{jcg:optimal}.
Conversely, by~\eqref{kb:collapse}, changing $\kappa_m$ in M2 alone,
with the norm of Theorem~\ref{jcn:norm}, leaves $\mathcal Q(\cdot,1/2)$
unchanged. Pointwise
$W_{\rm cap}(m;\kappa)\le W_{\rm cap}(m;3/4)$ on the first branch, and
the whole gain $B_*-B_\natural$ comes from
$z_0(m)=(1-2m)/(6\kappa_m)$. Theorem~\ref{kb:optimal-natural} gives
the corresponding optimality of $B_\natural$.
\end{remark}

\begin{theorem}[Optimality with a variable moment parameter]
\label{kb:optimal-natural}
Fix the detector, class count, balanced-length hypotheses and direct
theta estimate used above. On each amplitude class, allow
dyadic-sum-dependent prime lengths and contours, the count of
Proposition~\ref{jdc:count} at $\kappa_c$, and the norm of
Lemma~\ref{kb:norm} at $\kappa_m$ (Theorem~\ref{jcn:norm} if
$\kappa_m=3/4$), with
\[
 \begin{gathered}
 0\le W(m)\le\frac{1-c_{\kappa_m}}6(1-2m),\qquad
 0\le\theta(m)\le\delta/2,\\
 1/6\le\ell\le1/5,\qquad B(\ell)=11/12-\ell/4.
 \end{gathered}
\]

Every allowed sequence of improvements in this comparison system,
starting at $B_0\ge B_\natural$, with
\[
 2B_n-1\le\kappa_{c,n}\le\frac34,\qquad
 2B_n-1\le\kappa_{m,n}\le\frac34,
\]
satisfies
\[
 B_n\ge B_\natural\quad(n\ge0),\qquad
 \liminf_{n\to\infty}B_n\ge B_\natural.
\]

The sequence of Proposition~\ref{kb:field} has
$B_n-B_\natural=50^{-n}(B_*-B_\natural)\to0$. This optimality keeps the detector, moment estimates and allowed norm
lengths fixed. The case $\kappa_m=3/4$ is the system of
Theorem~\ref{jcg:optimal}.
\end{theorem}
\begin{proof}
Suppose a first crossing satisfies $B_n\ge B_\natural$ and
$B_{n+1}=B(\ell)<B_\natural$. Then
\[
 \kappa_c,\kappa_m\ge2B_n-1\ge\kappa_\natural,
 \qquad\ell>\ell_\natural.
\]

The retained geometry of the proof of Theorem~\ref{jcg:optimal} gives
$m_\theta>32/81>3/8$ and $1/2-m_\theta>0$. At the class $(\delta,x)=(r_\natural,1/2)$,
with $c=c_{\kappa_m}$ and $(1-2m_\theta)h=2l_y-h$,
\[
 h(1-m_\theta)-l_y=0,\qquad
 \gamma\le\frac{\delta W}{4},\qquad
 h\gamma\le\frac{1-c}{12}\,\frac\delta2\,(2l_y-h)=h\Gamma_N,
\]
by~\eqref{kb:GammaN}. Use the exponents in~\eqref{jcg:pointwise-exponents}
with
\[
\begin{gathered}
 r=r_\natural,\quad R=R_{\kappa_c}(r_\natural,1/2),\quad
 R_\natural=R_{\kappa_\natural}(r_\natural,1/2),\\
 A=\frac{1+5c_{\kappa_m}}{24}\ge A_0=\frac{19}{216},
 \qquad R\ge R_\natural.
\end{gathered}
\]
For $0\le m\le1/2$,
\[
\begin{aligned}
 P_{\rm pt}(m;R)-P_4(m;R,A)
 &\ge\frac{R_\natural-1}{4}
       +\frac{19r_\natural}{216}(1-2m)+\frac{r_\natural m}{2}\\
 &=\frac{35r_\natural}{108}(m-\mu_\natural),\qquad
 \mu_\natural:=\frac{54(1-R_\natural)-19r_\natural}{70r_\natural}.
\end{aligned}
\]
Equations~\eqref{jcg:geometric-length} and~\eqref{kb:pointwise-separation} give
\[
 \mu_\natural<\frac{399030}{10^6}<\frac{399165}{10^6}
 <g(\ell_\natural)<g(\ell)<m_\theta.
\]
Hence the buffered pointwise estimate, absolute ideal counting and
the unamplified moment do not improve this optimistic amplified
comparison at $m_\theta$. The full contour contribution vanishes there, so
\begin{equation}\label{kb:opt-necessary}
 \mathcal Q_{\kappa_c,\kappa_m,b,\ell}(r_\natural,\tfrac12)\le0
\end{equation}
is necessary.

By~\eqref{kb:E}, \eqref{kb:GammaN}, $a(\delta,1/2)=\delta/2$ and
Lemma~\ref{jdc:monotone},
\[
 \partial_{\kappa_c}\mathcal Q=\frac{3h}4\,\partial_{\kappa_c}R_{\kappa_c}\ge0,\qquad
 \partial_{\kappa_m}\mathcal Q(\delta,\tfrac12)
 =\frac{5\delta(1+b-5\ell)}{288\kappa_m^2}>0 .
\]

At $\kappa_c=\kappa_m=k$,
\[
 \mathcal Q_{k,k,b,\ell}(\delta,\tfrac12)
 =\frac{b\,n^\natural_b(\delta,k)+\ell\,n^\natural_e(\delta,k)
        +n^\natural_0(\delta,k)}
       {288k\,L(\delta,k)},\qquad L=54k\delta-75k-6\delta+10,
\]
with
\[
\begin{split}
 n^\natural_b={}&-4212\delta^2k^2+90\delta^2k+30\delta^2+9522\delta k^2
   -783\delta k-50\delta-3600k^2+480k,\\
 n^\natural_e={}&-2268\delta^2k^2+1278\delta^2k-150\delta^2+25830\delta k^2
   -4725\delta k+250\delta-27000k^2+3600k,\\
 n^\natural_0={}&3564\delta^2k^2-774\delta^2k+30\delta^2-7758\delta k^2
   +1377\delta k-50\delta+5400k^2-720k.
\end{split}
\]
Substitute $\delta=r$, $k=5/6-\ell_\natural(r)/2$ with $\ell_\natural(r)$
the cubic of~\eqref{nf:boundary-natural}. Polynomial division by
$q_\natural(r)$ gives
\[
 n^\natural_b(r_\natural,\kappa_\natural)=0,\qquad
 \ell_\natural n^\natural_e(r_\natural,\kappa_\natural)
   +n^\natural_0(r_\natural,\kappa_\natural)=0 .
\]
Hence, for every $b$,
\[
 \mathcal Q_{\kappa_\natural,\kappa_\natural,b,\ell}(r_\natural,\tfrac12)
 =e_\natural(\ell-\ell_\natural),\qquad
 e_\natural=\frac{n^\natural_e(r_\natural,\kappa_\natural)}
                 {288\kappa_\natural L(r_\natural,\kappa_\natural)} .
\]
On $[4505,4506]\times[7489,7490]\cdot10^{-4}\ni(r_\natural,\kappa_\natural)$,
termwise bounds give $n^\natural_e<-7490$ and $-31<L<-30$. Thus
\[
 e_\natural>\frac{7490}{288\cdot\frac34\cdot31}=\frac{7490}{6696}>1,
 \qquad e_\natural=1.13390680121859172982\ldots .
\]
Therefore
\[
 \kappa_c,\kappa_m\ge\kappa_\natural,\quad\ell>\ell_\natural
 \quad\Longrightarrow\quad
 \mathcal Q_{\kappa_c,\kappa_m,b,\ell}(r_\natural,\tfrac12)
 \ge e_\natural(\ell-\ell_\natural)>0,
\]
contrary to~\eqref{kb:opt-necessary}. If $B_n\ge B_\natural$, then
$\kappa_{c,n},\kappa_{m,n}\ge2B_n-1\ge\kappa_\natural$, so the next step
has $\ell\le\ell_\natural$ and $B_{n+1}=11/12-\ell/4\ge B_\natural$. By
induction $B_n\ge B_\natural$ for every $n$; neither a finite iteration
nor a limit crosses $B_\natural$. The sequence of
Proposition~\ref{kb:field} reaches $B_\natural$.
\end{proof}

\section{The enlarged class count and its algebraic boundary}
\label{ec:section}
In this section, we apply the enlarged amplified norm to the counting
detector. The additional prime product improves the M2 count as well as
the numerator estimate. Starting from Proposition~\ref{kb:field}, we
obtain the boundary $B'$ of Theorem~\ref{ec:main}.

\subsection{The extended moment range}
\label{ec:norm-section}
In this subsection, we extend Lemma~\ref{kb:norm} to
$\kappa_\flat\le\kappa\le3/4$. Lemma~\ref{ec:norm} supplies the
moment estimate used in Section~\ref{ec:count-section}.

Put $\kappa_\flat=1871/2500=0.7484$ and retain
$c_\kappa=1/(6\kappa)$ and $z_S(m)=c_\kappa(1-2m)=z_0(m)$.
Write
\begin{equation}\label{ec:widths}
\begin{gathered}
 W_1(m)=\frac{(1-c_\kappa)(1-2m)}6,\qquad
 W_2(m)=\frac{8m-3}{12\kappa},\qquad
 W_{\rm cap}(m;\kappa)=\min\{W_1(m),W_2(m)\},\\
 m^\sharp=\frac{6\kappa+8}{12\kappa+22},\qquad
 W_{\max}(\kappa)=\frac{6\kappa-1}{12\kappa(6\kappa+11)}.
\end{gathered}
\end{equation}

Thus $W_1(m^\sharp)=W_2(m^\sharp)=W_{\max}$, and $W_2>0$ precisely
when $m>3/8$.

\begin{lemma}[The norm below the earlier endpoint]\label{ec:norm}
Let $\kappa_\flat\le\kappa\le3/4$ and assume
$\beta_*(F)\le(1+\kappa)/2$. Retain the arithmetic, coefficient,
smooth-weight and summation conventions of Lemma~\ref{kb:norm}.
Suppose
\begin{equation}\label{ec:domain}
\begin{gathered}
 3/8<m_-\le r<1/2,\qquad W\ge0,\\
 \eta_\kappa=(1-c_\kappa)(1-2r)-6W>0,\qquad
 C_{\rm add}=\frac52-4m_-+6\kappa W<1.
\end{gathered}
\end{equation}

For $m\in[m_-,r]$, $0\le z\le z_S(m)$, $0\le w\le W$, and
complete disjoint prime products $Q_0,Q_W$ of lengths $z,w$, the
centered and original estimates
\eqref{jcn:centered}--\eqref{jcn:original} hold. In particular,
\begin{equation}\label{ec:norm-bound}
 \sum_{k\in\mathcal U}\mathcal W(q_k/U)
 |S_{m,1}(k)S_{m,2}(k)Q_0(k)Q_W(k)|^2
 \ll U^{1+\epsilon}\mathfrak S_J(\mathcal W)(1+H)^C.
\end{equation}

The conclusion includes the finite independent derivative families
and the order of choices of Theorem~\ref{jcn:norm}.
\end{lemma}
\begin{proof}
Use the proof of Lemma~\ref{kb:norm} with $k_6=6\kappa$.
The estimate M2~\eqref{kb:M2} is valid, since
\[
 \kappa\ge\kappa_\flat>13/18,\qquad
 6\kappa-1\ge3.4904>10/3.
\]

The identities \eqref{kb:Dfree}--\eqref{kb:jcn-domain} and
\eqref{kb:fix} are unchanged. In particular,
\[
\begin{gathered}
 (6\kappa-1)z_{\rm init}-D_{\rm free}\ge\eta_\kappa,\qquad
 z_{\rm init}=0\Longrightarrow D_{\rm free}\le-\eta_\kappa,\\
 M_*\ge\frac{\eta_\kappa+6c_\kappa W}{1-c_\kappa}-o(1),\qquad
 m_*\ge\frac{\eta_\kappa+(7c_\kappa-1)W}{1-c_\kappa}-o(1),\\
 A_t\le1-5W-\eta_\kappa,\qquad
 1-\frac W{W_{\max}}
 =\frac{4\eta_\kappa}{1-c_\kappa}+2(1-C_{\rm add})+8(r-m_-)>0.
\end{gathered}
\]

The restoration, homogeneous coefficient estimate and split between
Propositions~\ref{jtf:terminal} and~\ref{jdr:return} therefore retain
their strict margins. The uniform numerical bounds on this interval
are those of Table~\ref{ec:norm-margins} and the display above. Remark~\ref{kb:literal}(b)
uses only $\kappa\ge2/3$, and Remark~\ref{kb:literal}(c) is not used.
For this table put
\[
 \rho_z(\kappa)=\frac{57}{500}(1-c_\kappa)-\frac3{50}.
\]

Both $1-c_\kappa$ and $\rho_z$ increase with $\kappa$, whereas
$z_L=1/(24\kappa)$ decreases. Moreover,
\[
 W_{\max}'(\kappa)
 =-\frac{36\kappa^2-12\kappa-11}{12\kappa^2(6\kappa+11)^2}<0,
 \qquad 36\kappa_\flat^2-12\kappa_\flat-11=0.18289216>0.
\]
Exact rational evaluation at $\kappa_\flat$ or $3/4$ gives every
entry. The mesh condition in Remark~\ref{kb:literal}(b) uses only
$\kappa\ge2/3$. Fix the strict margins, then the steps, meshes and
local losses, then the finite test families and internal orders,
before the external heights. This is the order of
Lemma~\ref{kb:norm}.
\end{proof}

\clearpage
\begin{longtable}{@{}p{.61\textwidth}p{.31\textwidth}@{}}
\caption{Uniform norm bounds on $[\kappa_\flat,3/4]$.
Terminating decimals are rational bounds.}\label{ec:norm-margins}\\
\toprule quantity & bound\\\midrule\endfirsthead
\toprule quantity & bound\\\midrule\endhead
\bottomrule\endfoot
$1-c_\kappa$; $7c_\kappa-1$ & $\ge0.7773026$; $\ge5/9$\\
$W_{\max}(\kappa)$ & $\le0.0250898199$\\
$-1/2+3W_{\max}+7/200$ & $\le-0.3897305<-3/8$\\
$\rho_z(\kappa)$ & $\ge0.0286125>0$\\
$0.95-\rho_z$; $0.01-\rho_z$ & $\le0.9213875$; $\le-0.0186125$\\
$0.99-\rho_z$; $0.98-\rho_z$ & $\le0.9613875$; $\le0.9513875$\\
$5/2-8/5+6\kappa/100$ & $\le0.945<1$\\
$z_L=1/(24\kappa)$ & $\le0.0556744<21/100$\\
$2x(21/100)-z_L-W_{\max}$, $x\ge2/5$ & $\ge0.0872358>0$\\
$(21/100)(6\kappa-1/8)-11/12$ (crude supply at $\delta=1/8$)
 & $\ge0.0000673>0$\\
$\theta_0\le3/(60\kappa)$ on $\mathcal R_*$ & $<0.06681$\\
\end{longtable}

\subsection{The counting detector and the additional prime product}
\label{ec:count-section}
In this subsection, we insert a disjoint additional prime product
into the zero-detecting polynomial. Lemma~\ref{ec:norm} gives the
improved count used in Section~\ref{ec:endpoint-section}.

Let $\mathscr B$ be a detected amplitude class of
\cite[Section 13.4]{NF3}. Its original prime factors satisfy
\begin{equation}\label{ec:class}
 \sum_i\lambda_i=\mathscr L>\frac15,\qquad
 \sum_i\lambda_i g_i=g\mathscr L,\qquad
 g=\delta x,\quad 0\le g_i\le\delta/2,
\end{equation}
where $0<\delta\le5/6$, $0\le x\le1/2$ and $\lambda_i\le\eta_{\rm mesh}$.
Positive-amplitude factors have their original lower bounds
$|Q_i(k)|\ge U^{\lambda_i g_i-o(1)}$ on the class.

\begin{lemma}[Length conditions of the counting detector]\label{ec:detector}
Assume the hypotheses and lengths of Lemma~\ref{ec:norm}.
Fix a presentation, a detecting dyadic pair and disjoint products
$Q_0,Q_W$ of complete original prime factors. Put
\[
 P_k(\mathbf t)=S_m(k;\mathbf t)^2Q_0(k;\mathbf t)Q_W(k;\mathbf t),
 \qquad\mathbf t\in\mathcal B_T.
\]
Lemma~\ref{ec:norm} applies to every required mixed Sobolev derivative, and
\[
 \sum_{k\in\mathcal U}\mathcal W(q_k/U)
       \sup_{\mathbf t\in\mathcal B_T}|P_k(\mathbf t)|^2
 \ll U^{1+\epsilon}\mathfrak S_J(\mathcal W)(1+H)^C(1+T_{\mathcal B})^A,
\]
where $A,C,J$ depend only on the fixed derivative orders and data.
\end{lemma}
\begin{proof}
By \cite[Lemmas 13.7 and 13.9]{NF3}, after removing the deterministic
scale phase, the centrally normalized weight satisfies
\[
 w_{\sigma,t}(y)=\rho_{\rm ann}(y)y^{-\sigma-it},\qquad
 \partial_\sigma^a\partial_t^b w_{\sigma,t}(y)
 =(-1)^a(-i)^b(\log y)^{a+b}w_{\sigma,t}(y),
\]
with fixed annular cutoff $\rho_{\rm ann}$. Retain the original conductor-dependent
weight families. The fixed group $\Theta$ contains the detector's finite coefficient
group and its conjugates. Conjugate the entire presentation, including both
ordinary weights; retain its original prime coefficients and Mellin frequencies.

Fix the presentation and pair before $\mathcal B_T$. The numbers of
presentations and pairs are $O(1)$ and $O((\log U)^2)$, respectively.
Leibniz's rule gives
\[
 \partial^\alpha P_k
 =\sum_\iota c_{\alpha,\iota}
 S_{m,1}^{(\iota)}(k)S_{m,2}^{(\iota)}(k)Q_0^{(\iota)}(k)Q_W^{(\iota)}(k),
 \qquad\max_{\phi\in\mathbf w_{\alpha,\iota}}\|\phi\|_{C^J}\ll(1+T_{\mathcal B})^{A_J},
\]
where $\mathbf w_{\alpha,\iota}$ consists of independently allowed smooth
weights. Repeated Sobolev gives
\[
 \sum_k\sup_{\mathbf t\in\mathcal B_T}|P_k(\mathbf t)|^2
 \ll\sum_{\alpha\in\{0,1\}^{\dim\mathcal B_T}}
 \int_{\mathcal B_T^+}\sum_k|\partial^\alpha P_k(\mathbf t)|^2\,d\mathbf t.
\]
Insert $\mathcal W(q_k/U)$ and apply~\eqref{ec:norm-bound} inside
each integral. The volume and seminorm loss is $(1+T_{\mathcal B})^A$.

Separate the exceptional bounded unit classes. The remaining parameters
lie in $\mathcal U$. Fix the finite height orders before choosing
$T_{\mathcal B}=Z^{\tau_{\mathcal B}}$ to absorb its polynomial loss into the prescribed power of $U$.
\end{proof}

For $j=0,1,2$ define
\begin{equation}\label{ec:branches}
\begin{gathered}
 \widetilde c=\frac2{3\kappa},\qquad
 (\pi_0,\varpi_0)=(\widetilde c x/2,2-\widetilde c x),\qquad
 (\pi_2,\varpi_2)=(-\widetilde c x/4,2+\widetilde c x),\\
 (\pi_1,\varpi_1)=
 \left(x\left(\frac13+\frac{5\widetilde c}{12}\right),
       2-2x\left(\frac13+\frac{5\widetilde c}{12}\right)\right),\\
 \mathcal J_j=(5/6-\delta)(1-x+\varpi_j)+\delta(1-x)\varpi_j,\\
 t_j=1+\frac{\delta(1-x)(1-\pi_j)}{\mathcal J_j},\qquad
 R^{(j)}_\kappa=1-\delta+(5/6-\delta)(t_j-1),\\
 m^{(j)}_*=\frac{(1-x)t_j+x-\pi_j}{1-x+\varpi_j},\qquad
 R'_\kappa=\max\{R^{(1)}_\kappa,\min(R^{(0)}_\kappa,R^{(2)}_\kappa)\}.
\end{gathered}
\end{equation}
All denominators are positive on the stated class range.

\begin{proposition}[The enlarged class count]\label{ec:count}
Suppose $\beta_*(F)\le B_{\rm seed}$ is already proved and
\[
 \kappa_\flat\le\kappa_c\le3/4,\qquad 2B_{\rm seed}-1\le\kappa_c.
\]

For the classes \eqref{ec:class} and every $\epsilon>0$,
\begin{equation}\label{ec:count-bound}
 \#\mathscr B\ll U^{R'_{\kappa_c}(\delta,x)+\epsilon}(1+H)^C,\qquad
 1-\delta\le R'_{\kappa_c}\le R_{\kappa_c}.
\end{equation}

The M2 count exponent is replaced by
\begin{equation}\label{ec:AS}
 A'_S(m)=1-2\delta m-2gz_S(m)-2gW_{\rm cap}(m;\kappa_c)_+,
 \quad 0\le m\le1/2.
\end{equation}

For $m\le3/8$ this is the old exponent $A_S(m)$.
\end{proposition}
\begin{proof}
Write $\kappa=\kappa_c$. The premise gives
$\beta_*(F)\le(1+\kappa)/2$. Retain the detector, M1 and long
inverse count of \cite[Section 13.4]{NF3}; only M2 changes.

\indent{\it Strict length margins}.
Set aside $r\ge1-\epsilon_c$ and $m\ge1/2-\epsilon_c$; their
estimates are given below after the balancing length is fixed.
Choose $0<\epsilon_1<\epsilon_c/100$ and a finite
grid $\mu_0=3/8+\epsilon_1<\cdots<\mu_N=1/2-\epsilon_c$ of step at most
$\epsilon_1^2$. On $[\mu_{i-1},\mu_i]$, put
\[
 W_i=(1-\epsilon_1)
 \min\left\{\frac{(1-c_\kappa)(1-2\mu_i)}6,
                 \frac{8\mu_{i-1}-3}{12\kappa}\right\}.
\]

For $m_-=\mu_{i-1}$ and $r=\mu_i$,
\[
 \eta_\kappa\ge\epsilon_1\epsilon_c,\qquad
 1-C_{\rm add}\ge4\epsilon_1^2,\qquad
 0\le W_{\rm cap}(m;\kappa)-W_i
 \le W_{\max}\epsilon_1+\epsilon_1^2\left(\frac13+\frac2{3\kappa}\right).
\]

For $m\le3/8+\epsilon_1$ retain the old M2. The enlarged range uses
\[
 z_S(m)+W_i\le\frac1{24\kappa}+W_{\max}(\kappa)
 <0.081<1/5<\mathscr L.
\]

\indent{\it Joint selection}.
Fix the presentation and dyadic pair, and order the positive-amplitude
original factors by decreasing $g_i$. Every such initial segment satisfies
\begin{equation}\label{ec:prefix}
 \sum_{i\in I}\lambda_i g_i\ge g\sum_{i\in I}\lambda_i.
\end{equation}

Put $z=z_S(m)-\epsilon_c/100$, $w=W_i$. If the positive length is
at least $z+w$, take the shortest initial segment of complete factors of length at least
$z+w-\eta_{\rm mesh}$. Split it into a maximal initial run of length
at most $z$, forming $Q_0$, and the remaining factors, forming $Q_W$.
The first length exceeds $z-\eta_{\rm mesh}$; the second is at most
$w+\eta_{\rm mesh}$. Choose $\eta_{\rm mesh}$ after the grid margins,
with $6\eta_{\rm mesh}<\epsilon_1\epsilon_c$ and
$6\kappa\eta_{\rm mesh}<4\epsilon_1^2$, so Lemma~\ref{ec:norm}
applies with $W_i+\eta_{\rm mesh}$. If the positive length is smaller
than $z+w$, retain all positive factors and make the same split. Their
total amplitude is $g\mathscr L\ge g(z+w)$, and their lengths still fit.
In either case,
\[
 |Q_0Q_W|^2\ge U^{2g(z+w)-O(\eta_{\rm mesh})-o(1)}.
\]

This lower bound concerns the joint product; it requires no
separate lower mean for $Q_W$.

The detector gives $|S_m|^4\ge U^{2\delta m-\epsilon_2}$.
Let $\mathscr B_{D,N}\subseteq\mathscr B$ be the part detected with
the fixed presentation and dyadic pair $(D,N)$.
Choose the products before the common supremum and apply
Lemma~\ref{ec:detector}:
\[
 \#\mathscr B_{D,N}\,
 U^{2\delta m+2g(z+w)-O(\eta_{\rm mesh})-\epsilon_2}
 \ll U^{1+\epsilon}\mathfrak S_J(\mathcal W)(1+H)^C(1+T_{\mathcal B})^A.
\]
Sum over the logarithmic number of pairs and absorb the height,
grid and mesh losses to obtain \eqref{ec:AS}.

\indent{\it Balancing the counts}.
Put $f_j(m)=1-\delta(\pi_j+\varpi_jm)$. Then
\[
 f_0=A_S,\quad f_1=A_S-2gW_1,\quad f_2=A_S-2gW_2,\qquad
 A'_S=\max\{f_1,\min(f_0,f_2)\}.
\]

The successive branches on $m\le3/8$, $3/8\le m\le m^\sharp$ and
$m\ge m^\sharp$ are $0,2,1$. Since $\widetilde c\le12/13$,
$\varpi_j>1$, and each branch decreases with $m$.
For fixed $1\le t\le3/2$, use M1 when $r\ge r_*(t)$ and M2 when
$r\le r_*(t)$, where
\[
 A_I(r)=1-\delta\{x+(1-x)r\},\qquad
 A_I(r_*)=A'_S(t-r_*).
\]

The detector constraint $r+m\ge t-O(1/\log U)$ justifies M2 at
$m=t-r_*$. For one branch, crossing also with the long count gives
\[
 r_*=\frac{\pi_j+\varpi_jt-x}{1-x+\varpi_j},\qquad
 A_I(r_*)=1-\delta+(5/6-\delta)(t-1).
\]

The solution is $t=t_j$, $m=m^{(j)}_*$ and count $R^{(j)}_\kappa$.
For fixed $t$, let $C_j(t)$ be this short-count crossing value and put
\[
 C(t)=\max\{C_1(t),\min(C_0(t),C_2(t))\},\qquad
 L(t)=1-\delta+(5/6-\delta)(t-1).
\]

Each $C_j$ decreases strictly with $t$. Crossing the decreasing
$A_I(r)$ with the increasing $f_j(t-r)$ preserves maxima and minima
of the crossing values; hence $C(t)$ is the short-count bound.
For $0<\delta<5/6$, $L$ increases strictly. Its crossing with $C$
is at
\[
 t_*=\max\{t_1,\min(t_0,t_2)\},\qquad
 L(t_*)=\max\{R^{(1)}_\kappa,
                   \min(R^{(0)}_\kappa,R^{(2)}_\kappa)\}=R'_\kappa.
\]
Indeed, the sign of $C_j(t)-L(t)$ is the sign of $t_j-t$.

The lengths are allowed:
\[
 0\le t_j-1\le\frac{1-\pi_j}{\varpi_j}\le\frac12.
\]

At fixed $t$, $A'_S\le A_S$ moves the crossing to larger $r$, and
the old crossing increases with $t$. At $t=1$, with
$\widetilde c\ge2/3$ and $x\le1/2$,
\[
 r_*^{(0)}(1)=\frac{2-x-\widetilde cx/2}{3-x-\widetilde cx}
 \ge\frac{2-4x/3}{3-5x/3}\ge\frac8{13},
\]
since the left quotient increases with $\widetilde c$ and the middle
one decreases with $x$. Thus $r_*\ge8/13$, and the M1 prime length is at most
$(1-r_*)/2\le5/26$, as in the proof of Proposition~\ref{jdc:count}.
When branch $0$ is active, the old crossing has $m_*\ge1/3$ and
$z_S(m_*)\le1/13$; otherwise $m_*\ge3/8$ and the $0.081$ bound
applies. Fix the detector with this $t_*$. The long inverse moment,
with $e(r)=\max\{1,(1+5r)/6\}$, gives
\[
 \begin{aligned}
 r\ge1:\quad e(r)-\delta r
   &=1/6+(5/6-\delta)r\\
   &\le1/6+(5/6-\delta)t_*+o(1)=R'_\kappa+o(1),
 \end{aligned}
\]
since $r\le t_*+O(1/\log U)$. For the two endpoint strips the
unamplified estimates give
\[
 \begin{aligned}
 1-\epsilon_c\le r<1:\quad
     1-\delta r&\le1-\delta+\delta\epsilon_c
                       \le R'_\kappa+\delta\epsilon_c,\\
 m\ge1/2-\epsilon_c:\quad
     1-2\delta m&\le1-\delta+2\delta\epsilon_c
                       \le R'_\kappa+2\delta\epsilon_c.
 \end{aligned}
\]

Thus all three ranges satisfy the required count.
Finally $R^{(0)}_\kappa=R_\kappa$, and $A'_S\le A_S$ gives
$R'_\kappa\le R_\kappa$. At $x=0$ or $\delta=5/6$, the three
$R^{(j)}$ coincide, so the old count gives the conclusion directly.

Fix $\kappa$ and the requested loss, then $\epsilon_c,\epsilon_1$,
the grid and its strict margins, and then the prime mesh. Choose the
detector buffer, finite internal orders and external height exponent
in the order of Lemma~\ref{ec:detector}. All losses are absorbed
into $\epsilon$.
\end{proof}

\subsection{The new comparison and its endpoint}
\label{ec:endpoint-section}
In this subsection, we combine the improved count with the
numerator estimate and determine $B'$. Appendix~\ref{ec:computations}
verifies the identities and signs in Proposition~\ref{ec:endpoint}.

Use $R'_{\kappa_c}$ in the comparison, independently of the moment
parameter $\kappa_m$. With the notation of \eqref{kb:scalar-data}, put
\begin{equation}\label{ec:comparison}
\begin{aligned}
 E'&=C_0+\frac\delta2+
 \delta x\left\{\ell+c\left(\frac h2-l_y\right)\right\}
                    -\frac{3h}{4}(1-R'_{\kappa_c}),\\
 \mathcal Q'&=E'-\frac{1-c}{12}a(\delta,x)(2l_y-h),
 \qquad c=\frac1{6\kappa_m}.
\end{aligned}
\end{equation}
Write $E^{(j)},\mathcal Q^{(j)}$ for these expressions with $R'$ replaced by
$R^{(j)}$. Since $3h/4>0$,
\begin{equation}\label{ec:Qmax}
 \mathcal Q'=\max\{\mathcal Q^{(1)},\min(\mathcal Q^{(0)},\mathcal Q^{(2)})\}
       \le\max\{\mathcal Q^{(1)},\mathcal Q^{(2)}\}.
\end{equation}

The same identity holds for $E'$. The two uses of the enlarged norm
combine by
\[
 \sum_{k\in\mathscr B}|N_k|
 \le(\#\mathscr B)^{3/4}
       \left(\sum_{k\in\mathscr B}|N_k|^4\right)^{1/4}.
\]

The counting and numerator products are chosen separately, each from
the original factors and within its own length inequalities.

\begin{proposition}[The enlarged-count endpoint]\label{ec:endpoint}
Let $\delta'$ be the unique root in $(11/25,23/50)$ of
\begin{equation}\label{ec:quartic}
 q_{\mathrm{ec}}(\delta)=29562\delta^4-277427\delta^3+836708\delta^2
                         -930160\delta+272800.
\end{equation}
Put
\begin{equation}\label{ec:parameters}
\begin{aligned}
 \ell'={}&-\frac{142789387}{222821985}\delta'^3
       +\frac{6250132787}{1336931910}\delta'^2
       -\frac{1789275793}{222821985}\delta'
       +\frac{386361163}{133693191},\\
 \kappa'={}&\frac56-\frac{\ell'}2=2B'-1,\qquad
 B'=\frac{11}{12}-\frac{\ell'}4.
\end{aligned}
\end{equation}

For $\kappa_c=\kappa_m=5/6-\ell/2$ and $x=1/2$, set
\begin{align*}
 D_2&=-48(3\ell-5)(54\delta\ell-102\delta-75\ell+145),\\
 D_1&=-24(3\ell-5)(144\delta\ell-210\delta-195\ell+275),\\
 p_b&=(2106\ell^2-7812\ell+7230)\delta^2
       +(-4761\ell^2+17538\ell-16105)\delta\\
    &\hspace{8mm}+1800\ell^2-6480\ell+5800,\\
 p_0&=(1134\ell^3-4626\ell^2+7302\ell-5010)\delta^2\\
    &\hspace{8mm}+(-12915\ell^3+48309\ell^2-51097\ell+11495)\delta\\
    &\hspace{8mm}+13500\ell^3-51300\ell^2+53220\ell-8700,\\
 b'&=-\frac{\partial_\delta p_0}{\partial_\delta p_b}(\delta',\ell').
\end{align*}
Then $D_2\mathcal Q^{(2)}(\delta,1/2)=bp_b+p_0$,
\[
 \operatorname{Res}_\ell(p_b,p_0)
 =-8398080\delta^2(2\delta-5)(3\delta-5)(6\delta-5)^2q_{\mathrm{ec}}(\delta),
\]
where the factors other than $q_{\mathrm{ec}}$ have no root in $(11/25,23/50)$,
and
\begin{equation}\label{ec:ell-poly}
 6687\ell'^4-25401\ell'^3+23297\ell'^2+2045\ell'-900=0.
\end{equation}

The number $B'$ is the root specified in \eqref{nf:main-boundary}.
Numerically,
\begin{equation}\label{ec:numbers}
\begin{gathered}
 \delta'=0.44878702795803278950\ldots,\qquad
 b'=0.08218969571904572506\ldots,\\
 \ell'=0.16978166469505833354\ldots,\qquad
 \kappa'=0.74844250098580416656\ldots,\\
 B'=0.87422125049290208328\ldots,\qquad
 B_\natural-B'=0.00024624600793818977\ldots.
\end{gathered}
\end{equation}

At $(b',\ell',\kappa',\kappa')$,
\[
 \mathcal Q'(\delta,1/2)\le0\quad(7/20\le\delta\le3/5),\qquad
 \mathcal Q'(\delta,1/2)=0\iff\delta=\delta'.
\]
\end{proposition}
\begin{proof}
The numerator identity and resultant follow by rational polynomial
arithmetic. Substitution of the cubic \eqref{ec:parameters} gives
$p_b(\delta',\ell')=p_0(\delta',\ell')=0$ modulo $q_{\mathrm{ec}}$.
The denominator defining $b'$ is nonzero. Hence the quadratic
$b'p_b(\delta,\ell')+p_0(\delta,\ell')$ has a double zero at $\delta'$:
\begin{equation}\label{ec:tangency}
 \mathcal Q^{(2)}(\delta,1/2)
 =\frac{A'(\delta-\delta')^2}{D_2(\delta,\ell')},
 \qquad -3407.843<A'<-3407.842.
\end{equation}

Both $D_i(\delta,\ell')$ are positive on $[7/20,3/5]$.
The quadratic $D_1\mathcal Q^{(1)}(\delta,1/2)=A_1\delta^2+B_1\delta+C_1$
satisfies
\[
 -2923.884<A_1<-2923.882,\qquad
 -906.675<B_1^2-4A_1C_1<-906.672<0.
\]

Thus $\mathcal Q^{(1)}<0$, $\mathcal Q^{(2)}\le0$, and \eqref{ec:Qmax} applies.
At $\delta=\delta'$, rational interval evaluation gives
\[
 R^{(1)}<R^{(2)}<R^{(0)},\qquad
 0.40249693<m^{(2)}_*<0.40249694<m^\sharp.
\]
Therefore $R'=R^{(2)}$ and equality holds there. Exact root isolation
and the sign certificates are given in Appendix~\ref{ec:computations}.
They also verify that the polynomials defining $\ell'$ and $B'$ are
irreducible of degree four.
\end{proof}

\subsection{The strict comparison inequalities}
\label{ec:sign-section}
In this subsection, we verify strict inequalities for parameters
approaching the endpoint of Proposition~\ref{ec:endpoint}.
Section~\ref{ec:proof} uses these inequalities at each finite
iteration.

For the final iteration use
\begin{equation}\label{ec:family-box}
\begin{gathered}
 \kappa_c,\kappa_m\in[\kappa',\kappa_\natural],\qquad
 \ell\in[\ell'-(\kappa_\natural-\kappa')/25,\ell'],\qquad b=b',\\
 \mathcal R_*=[7/20,3/5]\times[2/5,1/2],\qquad
 \mathcal G=[1/8,5/6]\times[0,1/2],\\
 \mathcal C_1=[1/8,5/6]\times[0,2/5],\quad
 \mathcal C_2=[1/8,7/20]\times[2/5,1/2],\quad
 \mathcal C_3=[3/5,5/6]\times[2/5,1/2].
\end{gathered}
\end{equation}
Call the parameter family in the first line $\mathcal P$, and write
$\mathcal P_{3/4}$ when $\kappa_m$ is allowed up to $3/4$. Put
\begin{equation}\label{ec:side-functions}
\begin{gathered}
 R=R'_{\kappa_c},\quad \theta_0=\frac{\delta x}{6\kappa_m},\quad
 S=\frac{3R+1}{4}+\frac{\theta_0}{2}-\frac{17}{50},\quad
 N=\frac{3R+1}{4}-\frac{\theta_0}{2},\\
 \lambda=\frac{l_y}{h},\quad m_\theta=1-\lambda,\quad
 \Gamma_N=\frac{1-c}{12}a(2\lambda-1),\quad
 \Gamma_L=\theta_0(5/8-\lambda),\\
 \gamma_{\max}=\frac{aW_{\max}(\kappa_m)}2,\qquad
 \Delta_{\rm short}=R+(1/2-\theta_0)\frac3{40}-N.
\end{gathered}
\end{equation}

\begin{lemma}[The comparison margins]\label{ec:signs}
The inequalities in Tables~\ref{ec:side} and~\ref{ec:geometry} hold
on the indicated domains. At the endpoint parameters,
\begin{equation}\label{ec:Q-endpoint}
 \mathcal Q'_{\kappa',\kappa',b',\ell'}(\delta,x)\le0
 \quad\text{on }[7/20,3/5]\times[0,1/2],
\end{equation}
with equality only at $(\delta',1/2)$. Along
\begin{equation}\label{ec:family}
 \kappa_c=\kappa_m=\kappa,\qquad
 \ell(\kappa)=\ell'-\frac{\kappa-\kappa'}{25},\qquad b=b',
\end{equation}
one has, for $\kappa'\le\kappa\le\kappa_\natural$,
\begin{equation}\label{ec:strict-Q}
 \mathcal Q'_\kappa(\delta,x)\le-\frac{\kappa-\kappa'}{100}
 \quad\text{on }\mathcal R_*.
\end{equation}
\end{lemma}
\begin{proof}
The rational interval calculation of Appendix~\ref{ec:computations}
proves the table entries on enclosing rational boxes, treating the
three rational branches separately. At the endpoint,
$\partial_x\mathcal Q^{(j)}>0.009$ for every $j$. Proposition~\ref{ec:endpoint}
and \eqref{ec:Qmax} therefore give \eqref{ec:Q-endpoint}.
On the parameter family,
\[
 \partial_{\kappa_c}\mathcal Q^{(j)}+\partial_{\kappa_m}\mathcal Q^{(j)}
                  -\frac1{25}\partial_\ell \mathcal Q^{(j)}<-\frac1{100}.
\]

For $\kappa_2>\kappa_1$ in the family,
\[
 \mathcal Q^{(j)}_{\kappa_2}-\mathcal Q^{(j)}_{\kappa_1}
 \le-\frac{\kappa_2-\kappa_1}{100}
 \quad\Longrightarrow\quad
 \mathcal Q'_{\kappa_2}-\mathcal Q'_{\kappa_1}
 \le-\frac{\kappa_2-\kappa_1}{100}.
\]
The implication follows from~\eqref{ec:Qmax}; setting $\kappa_1=\kappa'$
proves~\eqref{ec:strict-Q}, including branch changes.
\end{proof}

\clearpage
\begin{longtable}{@{}p{.64\textwidth}p{.28\textwidth}@{}}
\caption{Comparison inequalities with the enlarged count. Unless
otherwise specified, the class domain is $\mathcal R_*$ and the
parameter family is $\mathcal P$. Endpoint means
$(\kappa_c,\kappa_m,b,\ell)=(\kappa',\kappa',b',\ell')$.}
\label{ec:side}\\
\toprule condition & certified bound\\\midrule\endfirsthead
\toprule condition & certified bound\\\midrule\endhead
\bottomrule\endfoot
$\partial_x\mathcal Q^{(j)}$, $j=0,1,2$, endpoint,
$[7/20,3/5]\times[0,1/2]$ & $>0.009$\\
$\partial_{\kappa_c}\mathcal Q^{(j)}+\partial_{\kappa_m}\mathcal Q^{(j)}
 -\partial_\ell \mathcal Q^{(j)}/25$ & $<-0.011<-1/100$\\
$\partial_{\kappa_c}\mathcal Q^{(j)}$; $\partial_{\kappa_m}\mathcal Q^{(j)}$;
$\partial_\ell \mathcal Q^{(j)}$ & $>0$; $>0$; $>3/4$\\
$\mathcal J_j$ on $\mathcal G\times\mathcal P_{3/4}$ & $>0.08$\\
$E'$ on $\mathcal G\times\mathcal P_{3/4}$ & $<1/500$\\
$E'$ on each $\mathcal C_i\times\mathcal P_{3/4}$ & $<-10^{-5}$\\
$S$ on $\mathcal R_*$; $S$ on $\mathcal G\times\mathcal P_{3/4}$
 & $>1/5$; $<1$\\
$(6\kappa_m-2\delta x)(21/100)-R$ on $\mathcal G\times\mathcal P_{3/4}$
 & $>0.019$\\
$(21/100)(6\kappa_m-\delta)-(1-2\delta/3)$,
$1/8\le\delta\le5/6$ & $>0.00012$\\
$a$; $a/(3\kappa_m)-\theta_0$;
$\delta/2-\theta_0-a(1-c)/6$ & $>0.127$; $>0.0127$; $>0.105$\\
$\Gamma_L-\Gamma_N$ & $>0.000033$\\
$(\delta/2-\theta_0)(\lambda-11/20)-\Gamma_N$ & $>0.00116$\\
$2x(21/100)-z_L-W_{\max}$; $\gamma_{\max}$ & $>0.08723$; $<1/250$\\
$N-I_{\rm short}=-\Delta_{\rm short}$ & $>0.0133>23/2700$\\
$E'+h\Delta_{\rm short}$; $S+\Delta_{\rm short}$ & $<-0.0027$; $>0$\\
$S-37\theta_0/40-\gamma_{\max}$;
$S-\gamma_{\max}$; $S+\delta/2-\theta_0$ & $>1/8$; $>1/8$; $<2$\\
\end{longtable}

\begin{longtable}{@{}p{.64\textwidth}p{.28\textwidth}@{}}
\caption{Geometric and complementary inequalities on $\mathcal P$.
Here $Q_{\rm sm}=\ell(1/2+2\ell/h)-11h/54$.}
\label{ec:geometry}\\
\toprule condition & bound\\\midrule\endfirsthead
\toprule condition & bound\\\midrule\endhead
\bottomrule\endfoot
$3/8<m^\sharp<m_\theta$; $25/62<m_\theta<9/20$ & both hold\\
$57/100<\lambda<11/19<59/100$ & holds\\
$z_0(3/40),z_0(1/10),z_L<21/100$ & largest $<0.18929$\\
$6\kappa_m\ell>3/4$; $(9/2)\ell>3/4$ & both hold\\
$l_x>\ell$; $l_y-\ell-11b/6>0$; $l_y<1/2$; $h<2l_y$ & all hold\\
$\ell/(h+1/2000)>21/100$ & $>0.21320$\\
$\ell/(h-1/80)<2/9$ & $<0.21677$\\
$\ell/h<1/(6\kappa_m)$ & gap $<-0.00918$\\
$Q_{\rm sm}<0$; $C_0+(1-h)/16<-1/250$ & both hold\\
$C_0+(1/2+3\ell/2)/50<-1/125$ & $<-0.00898$\\
$13h/75-l_y/2+1/50<-1/20$ & $<-0.07016$\\
$b>0$; $1/6<\ell<1/5$; $B(\ell)>437/500$ & all hold\\
\end{longtable}

\subsection{Iteration and proof of the enlarged-count theorem}
\label{ec:proof}
In this subsection, we iterate the inequalities of
Section~\ref{ec:sign-section} from $B_\natural$ to $B'$. The descent
of Theorem~\ref{jgf:main} then gives Theorem~\ref{ec:main}.

\begin{proposition}[The improved boundary over fields containing $\mu_{12}$]
\label{ec:field}
For every number field $F\supset\mu_{12}$, one has $\beta_*(F)\le B'$.
\end{proposition}
\begin{proof}
Fix $F$. Proposition~\ref{kb:field} supplies
$B_0=B_\natural$, $\kappa_0=2B_0-1=\kappa_\natural$.
The field verification in Proposition~\ref{jgf:transfer} preserves
the arithmetic families of Lemmas~\ref{ec:norm} and~\ref{ec:detector}.

Suppose $\beta_*(F)\le B_n$ and
$\kappa_n=2B_n-1\in(\kappa',\kappa_\natural]$.
Then Proposition~\ref{ec:count} and Lemma~\ref{ec:norm} apply with
$\kappa_c=\kappa_m=\kappa_n$. Put $b=b'$ and
$\ell=\ell(\kappa_n)$ as in \eqref{ec:family}. Lemma~\ref{ec:signs}
gives
\[
 \mathcal Q'_{\kappa_n}\le-\nu_n\quad\text{on }\mathcal R_*,
 \qquad \nu_n=\frac{\kappa_n-\kappa'}{100}>0.
\]
Apply Step~3 of Proposition~\ref{kb:field} with the count of
Proposition~\ref{ec:count}, the norm of Lemma~\ref{ec:norm} and
Tables~\ref{ec:side}--\ref{ec:geometry}. The parameter sets are
$\mathcal P$ and $\mathcal P_{3/4}$, and the strict comparison
margin is~\eqref{ec:strict-Q}. On $\mathcal R_*\times\mathcal P$, use
$\theta_0\le3/(60\kappa_m)<0.06681$.
Its uses in Corollary~\ref{nf:count-admissions},
Proposition~\ref{jca:realize} and the slope display of
Theorem~\ref{jcg:theorem} are the arithmetic parameters
$S<1$, $S-37\theta_0/40-\gamma_{\max}>1/8$ and
$S-\gamma_{\max}>1/8$ of Table~\ref{ec:side}.
On the selected numerator lengths set
\[
 m_a=3/8+\varepsilon,\quad m_b=9/20,\qquad
 W(m)=(1-\varepsilon)W_{\rm cap}(m;\kappa_n).
\]

The norm margins satisfy
\[
 (1-c)(1-2m)-6W(m)\ge(1-c)\varepsilon/10>0,\qquad
 1-C_{\rm add}\ge4\varepsilon^2>0.
\]
Tables~\ref{ec:side}--\ref{ec:geometry} justify the prime supply,
both contour slopes, short sums, complementary classes, lowest
amplitudes, principal remainder and direct comparison.
For $\delta<1/8$ retain the earlier comparison with
$R'_{\kappa_c}\le R_{\kappa_c}\le R_{3/4}$.
Choose the count loss and all remaining losses so that
\[
 C\varepsilon+2\zeta+\epsilon_{\rm rem}<\nu_n,\qquad
 \ell/(h+\zeta)>21/100.
\]

The same continuation argument gives
\[
 \beta_*(F)\le B_{n+1}
 =\frac{11}{12}-\frac{\ell(\kappa_n)}4
 =B'+\frac{\kappa_n-\kappa'}{100}.
\]
Consequently
\[
 \kappa_{n+1}-\kappa'=\frac{\kappa_n-\kappa'}{50},\qquad
 B_n-B'=\frac{B_\natural-B'}{50^n}.
\]

Hence $\kappa_n\in(\kappa',\kappa_\natural]$ for every $n$, and the
step applies at every $n$. Every finite step uses a previously proved
bound, with its own positive margins and threshold. Hence
$\beta_*(F)\le\inf_nB_n=B'$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{ec:main}]
Use the descent of Theorem~\ref{jgf:main} with Proposition~\ref{ec:field}.
For a primitive finite-order character $\chi$ of $K$, let $M/K$ be
its cyclic class-field extension, $F=K(\zeta_{12})$, and $E=MF$.
The abelian factorizations give, for $\Re s>B'$ and $s\ne1$,
\[
 \zeta_E(s)\ne0\quad\Longrightarrow\quad\zeta_M(s)\ne0
                    \quad\Longrightarrow\quad L_K(s,\chi)\ne0.
\]
Nonprincipal factors are nonzero at $s=1$; the principal pole is
permitted. Deleted Euler factors of an imprimitive character have
zeros only on $\Re s=0$, as in the same descent proof.
\end{proof}

\begin{remark}[Scope of the earlier optimality theorem]
Theorem~\ref{kb:optimal-natural} fixes the count of
Proposition~\ref{jdc:count}. Proposition~\ref{ec:count} replaces that
input, so $B'<B_\natural$ is consistent with its conclusion.
No optimality assertion for this intermediate enlarged comparison
system is needed for Theorem~\ref{ec:main}. Section~\ref{en:optimal}
treats the larger exhaustion-norm comparison separately.
\end{remark}

\clearpage
\part{Prime exhaustion and variable comparison rectangles}
\label{nf:part-two}

\section{An enlarged product norm with a variable comparison rectangle}
\label{en:enlarged-norm}

In this section, we prove
Theorem~\ref{en:variable-rectangle-norm} with comparison lengths
$(t,2m-t)$. Lemma~\ref{en:exhaustion} treats the empty prime product.
Section~\ref{en:selection} applies the resulting norm to zero
detection and the numerator.

\subsection{The moment estimates and the norm statement}
In this subsection, we state the length conditions for
Theorem~\ref{en:variable-rectangle-norm}, using the arithmetic
estimates of Section~\ref{nf:inputs}. Lemma~\ref{en:exhaustion}
gives the length-restoration estimate used in its proof.

Retain Section~\ref{nf:inputs} and the moment, reflection, full Gauss,
correlation and fixed-mean formulas of
\cite[Lemmas 12.3, 12.5--12.10, Theorem 12.16,
Sections 12.7--12.8 and Appendix C.4]{NF3}. At $z=0$,
\eqref{kb:M2} permits arbitrary bounded ordinary lengths, with
principal inducing characters excluded. On parameters inducing outside
$\Theta$, a prime product of length $z$ satisfies
\[
 |Q(k)|^2\ll U^{\kappa z+\epsilon}.
\]
Fixed-mean cancellation requires equal products of actual scales,
the same character, coprimality conditions and explicit Mellin twist,
and the two respective smooth weights.

Use Theorem~\ref{zpb:theorem}, Corollary~\ref{cnr:homogeneous},
the common-support inequality~\ref{cnr:sharp}, and
Propositions~\ref{jtf:terminal}
and~\ref{jdr:return}, under the length conditions below. Retain every
moving radical, natural zero and polynomial norm-twist height factor.

Let $S_{v,i}(k)$ be the centrally normalized ordinary polynomial of
length $U^v$ and weight $W_i$, in the common arithmetic parametrization.
Let $Q_0,Q_W$ be products of distinct complete original prime factors
on pairwise disjoint original prime ranges, with
\[
 \operatorname{length}_U(Q_0)=z,\qquad \operatorname{length}_U(Q_W)=w,\qquad
 \operatorname{supp}_{\rm pr}(Q_0)\cap
 \operatorname{supp}_{\rm pr}(Q_W)=\varnothing.
\]
Here $\operatorname{supp}_{\rm pr}$ denotes the original prime ranges.
Their finite-character coefficients belong to the original fixed
coefficient family. Fix the factors
and smooth weights before summation, allowing the required finite
derivative families with one common explicit ideal-norm Mellin twist.
Let $\mathcal U$ be the original nonunit sixth-power-free family
inducing outside $\Theta$. Centered norms use the positive extension to the unrestricted arithmetic sum of~\cite[Lemma 12.1]{NF3}; uncentered norms use
$\mathcal U$.

\begin{theorem}[Enlarged norm with variable comparison]
\label{en:variable-rectangle-norm}
Assume $p=6\kappa\in[112/25,9/2]$ and
$\beta_*(F)\le(1+\kappa)/2$. Fix a compact set of parameters
\[
0<t\le\min(m_-,1/4),\qquad m_-\le r<1/2,\qquad 0\le W\le1/25,
\]
with uniform strict margins in
\begin{align}
A_{\max}+4W&<1, &
A_{\max}&=2r+\frac{1-2r}{p}+W,\label{en:norm-origin}\\
A_{\max}+3W&<\frac56+\frac{2t}{3},\label{en:norm-exception}\\
2+2t-4m_-+pW&<1.\label{en:norm-reflection}
\end{align}

For each
$\epsilon>0$, require $\eta_{\rm mesh}>0$ to be small in terms of the uniform
strict margins, the lower bound for $t$ and the aggregate numerical
length and modulus bounds; this requirement is fixed before the
arithmetic data and the number of prime factors. Require
\[
 \max_i\lambda_i\le\eta_{\rm mesh},\qquad
 m\in[m_-,r],\qquad 0\le z\le\frac{1-2m}{p},\qquad0\le w\le W,
\]
where $\lambda_i$ are the individual original prime-factor widths. Put
\[
P=S_{m,1}S_{m,2}Q_0,\qquad
P_{\rm cmp}=S_{t,1}S_{2m-t,2}Q_0,\qquad P_c=P-P_{\rm cmp}.
\]

Require exact equality of the products of the actual scales in each comparison. Then, for each required finite
family of independently chosen smooth weights and their required derivatives,
\begin{align}
\sum_k\mathcal W(q_k/U)|P_c(k)Q_W(k)|^2
&\ll U^{1+\epsilon}\mathfrak S_J(\mathcal W)(1+H)^C,\label{en:norm-centered}\\
\sum_{k\in\mathcal U}\mathcal W(q_k/U)|P(k)Q_W(k)|^2
&\ll U^{1+\epsilon}\mathfrak S_J(\mathcal W)(1+H)^C.\label{en:norm-ordinary}
\end{align}
Constants and thresholds have the same dependence on the fixed field,
arithmetic data and finite family of smooth weights as the cited estimates. They are uniform on
the indicated compact parameter set and in subsequent extracted
ideals and Fourier labels.
\end{theorem}

The hypotheses give
\[
 \kappa\ge\frac{56}{75}>\frac{13}{18},\qquad p-1\ge\frac{87}{25}>0,\qquad \inf t>0,
\]
and the direct terminal ceilings in the proof do not depend on $p$.

\subsection{Restoration when the prime list is exhausted}
In this subsection, we prove Lemma~\ref{en:exhaustion} by removing
complete prime factors and using the ordinary case of~\eqref{kb:M2}
when none remain. The resulting estimate is used in the proof of
Theorem~\ref{en:variable-rectangle-norm}.

\begin{lemma}[Removing all remaining prime factors]
\label{en:exhaustion}
Let $P'=S_1S_2Q'$ be a product obtained from the families of
Theorem~\ref{en:variable-rectangle-norm} after the second correlation
and complete genuine and final-divisor extraction. Here $S_1,S_2$
are ordinary annular sums and $Q'$ is the surviving prime product,
with $\operatorname{length}_U(Q')=z'$. Retain the original coefficient
measures, full moving radical and inducing character outside $\Theta$.
Write $M_{\rm new}=m_{\rm new}+q_{\rm new}$, where
$q_{h'}\ll U^{m_{\rm new}}$ is the buffered parameter range and
$U^{q_{\rm new}}$ bounds the full displayed moving radical.
Let $n_1,n_2$ be the declared lengths of $S_1,S_2$, and let
\begin{equation}\label{en:M2-excess}
 D=n_1+n_2+pz'-M_{\rm new},\qquad p=6\kappa,
\end{equation}
be the M2 length excess. Suppose every original prime factor has
length at most $\eta_{\rm mesh}$.
Let $\mathcal M_2(P')$ denote the inner transformed squared sum over
these parameters inducing outside $\Theta$, with the original positive
coefficient measure and smooth tests. Then, for every
$\epsilon>0$,
\[
 \mathcal M_2(P')
 \ll U^{M_{\rm new}+D_+/6+\kappa\eta_{\rm mesh}+\epsilon}
       \mathfrak S_J(\mathcal W)(1+H)^C,
\]
where $\mathcal W$ denotes the retained smooth tests. No condition
$D\le pz'$ is required.
\end{lemma}
\begin{proof}
Treat the two one-sided positive Gauss means with their respective
presentations, after the
second correlation and complete genuine and last-divisor allocations.
For fixed extracted data put
\[
 F_*=G_cV_{\rm id},\qquad
 \psi_{h'}(n)=\tau_2(n)\chi_n(F_*h').
\]
By \cite[Lemmas 12.2 and 12.8, Section 12.7.3 and Appendix C.4]{NF3},
each comparison rectangle has two ordinary annular factors and the
surviving complete prime annuli, with the common character $\psi_{h'}$ and one
explicit ideal-norm Mellin twist. Let $c_{\rm corr}(h')$ be the
normalized second-correlation scalar and $c_{\rm ext}(h')$ the product
of extracted character values for the current allocation. On each
part of the retained decomposition,
\[
 |c_{\rm corr}(h')|\le1,\qquad |c_{\rm ext}(h')|\le1.
\]
Their natural zeros remain. Last-divisor extraction divides corresponding
scales by the same exact norm, preserving unrestricted quotients,
original annuli and finite-character prime coefficients. No Gauss
coefficient remains on the ordinary factors.

Expand an additional fixed radical by \cite[Lemma 12.5]{NF3}, keeping
the full moving radical. Only after forming these ordinary products,
split into
\[
 \begin{array}{c|c}
 \chi_{\rm ind}\in\Theta&\text{matching fixed-character means}\\
 \chi_{\rm ind}\notin\Theta&\text{M2 and the factor removal below}.
 \end{array}
\]

The lengths in~\eqref{en:M2-excess} are declared after the chosen
support buffers.
For $D\le0$, apply the appropriate clause of M2 without stripping.
For $D>0$, remove complete factors until their total length $v$ reaches
$D/p$ or the list is exhausted. Then
\[
 0\le v\le\min\{z',D/p+\eta_{\rm mesh}\},\qquad
 pv\ge D\ \ \text{or}\ \ v=z',\qquad
 \kappa v\le D/6+\kappa\eta_{\rm mesh} .
\]

Put $z_{\rm rem}=z'-v$. The two clauses of
\cite[Theorem 12.16]{NF3} give
\[
 \begin{array}{c|c|c}
 &\text{length condition}&\text{moment estimate}\\\hline
 z_{\rm rem}>0&D-pv\le0&\text{prime-bearing M2}\\
 z_{\rm rem}=0&\text{actual bounded ordinary lengths}&\text{no-prime M2}.
 \end{array}
\]
Apply M2 separately to the two ordinary rectangles after genuine and
final-divisor extraction. Their inducing character lies outside
$\Theta\supset\{1\}$; all displayed radicals and natural zeros remain.
The squared loss is at most $D_+/6+\kappa\eta_{\rm mesh}$, and the subsidiary
pointwise and M2 losses are chosen inside the final $\epsilon$ of
Theorem~\ref{en:variable-rectangle-norm}.
\end{proof}

\subsection{Proof of the enlarged norm}
In this subsection, we prove
Theorem~\ref{en:variable-rectangle-norm} from the local identities
of Section~\ref{nf:gauss} and Lemma~\ref{en:exhaustion}.
Section~\ref{en:selection} applies the resulting norm estimate.

\begin{proof}[Proof of Theorem~\ref{en:variable-rectangle-norm}]
\indent{\it First transform and exact local families.}
Use the positive extension of~\cite[Lemma 12.1]{NF3} and apply the first Poisson
formula of~\cite[Section 12.7.1]{NF3} to the complete product coefficients, with their common
Mellin twist. The ordinary factors remain together. The comparison has
\[
 (v_1,v_2)\in\{(m,m),(t,2m-t)\},\qquad
 N_1N_2=N'_1N'_2,\qquad A_t=2m+z+w,
\]
where $N_i,N'_i$ are the actual ordinary scales. At the first dual
origin, the powerful-product condition gives $O(U^{A_t+\epsilon})$
coefficient pairs; paired normalization cancels this count. The origin
is therefore $O(U^{1+\epsilon})$, independently of the particular
comparison short length $t$.

For nonzero frequencies retain each original $C,D,s$, finite component
and common Fourier coordinate. Apply the exact local classification
before any ordinary moment: first-common extra width $w_f$; fixed
unit and nonunit widths $f_0,f_1$; and free unit, nonunit and correction
widths $g_{\rm good},v,c_{\rm cor}$. Write
\[
u_{\rm free}=g_{\rm good}+v+c_{\rm cor},\qquad
w=w_f+f_0+f_1+u_{\rm free},\qquad t_{\rm loc}=f_0+u_{\rm free}.
\]
The width $u_{\rm free}$ is distinct from the common-support
exponent $R+E_0$.

The ordinary power removals satisfy
$L_1\ge f_1+4T_1$ and $L\ge v+4T$; $S_1,S,T_1,T\ge0$.
The exact identities and natural-zero branches are those of the
cited local classification. In particular divisor Cauchy for nonunit
choices is applied at the original frequency before any
support-dependent division; the resulting squared coefficient energy
is retained, without a new unrestricted count of those labels.
Correction coefficients keep their absolute $q_p^{-1}$ mass.
Unit choices use one common polynomial and divisor-bounded fibers.
These operations preserve exact product scales and the same two
smooth weights in their respective columns.

For the completed Gauss polynomial let $A=A_*,M=M_*,q=q_*$ and
$m_*=M-q$. The identities are
\begin{align*}
A&=A_t-f_1-t_{\rm loc}-L_1-L-5c_{\rm cor},\\
M&=1-6t_{\rm loc}-f_1-L_1-L-5c_{\rm cor}+T_1+5v+T,\\
q&=f_1+v+c_{\rm cor},\\
\mathcal R_{\rm loc}
&=-f_0-L_1+T_1-S_1-u_{\rm free}-L+v-4c_{\rm cor}+T-S.
\end{align*}
Here $\mathcal R_{\rm loc}$ includes the change from the completed
one-sided allowance to the original one-sided allowance. It is not
an additional free label count. None of these identities depends on
$p$ or on the chosen comparison short length $t$.

\indent{\it Homogeneous restoration.}
Set $e_z=1-2m-pz\ge0$ and let $z_{C,\rm old}$ be the
initial first-common prime width. The completed defect is
\[
D_f=6w-e_z-(p-1)z_{C,\rm old}
 -5w_f-5f_1-T_1-5v-T.
\]

The exact common-support inequality lowers it by
$\mu=\min(c_C,d_D)\ge w_f$ on actual scales. With
$e_1=L_1-f_1-4T_1\ge0$ and $e=L-v-4T\ge0$, put
\[
\mathcal C_{\rm hom}=-f_0-f_1-u_{\rm free}-3(T_1+T)-4c_{\rm cor}-S_1-S-e_1-e.
\]
Direct substitution gives
\begin{align*}
\mathcal C_{\rm hom}+\frac{D_f-\mu}{6}
={}&\frac{w_f-\mu}{6}-\frac56(f_1+v)-\frac{19}{6}(T_1+T)\\
&-\frac{p-1}{6}z_{C,\rm old}-\frac{e_z}{6}
 -4c_{\rm cor}-S_1-S-e_1-e\le0.
\end{align*}
Also $\mathcal C_{\rm hom}\le0$, so $\mathcal C_{\rm hom}+(D_f-\mu)_+/6\le0$.
After the second Poisson transform, genuine and final-divisor fixing
only reduce the actual length defect. Lemma~\ref{en:exhaustion} pays
for any remaining positive defect even at exhaustion. The original
sixth-power amplifier contribution is still absorbed once by its
allowance $\Delta'\ge a+\ell_a$. Its auxiliary step and mesh losses
are included in $\epsilon$. No additional lower bound on the remaining prime-product length is
needed for this argument.

\indent{\it A direct branch for small global completed length.}
Let $c=c_C$, $d=d_D$, $u=R+E_0$ and
$B_C=(3c-5d-R)_+/6$. The actual Gauss polynomial has coefficient
scale $\alpha=A-c$, inner divisor length $s'_0$, and cutoff
\[
K_0=2A-c-d+u-m_*.
\]
Nonempty coefficient supports have $\alpha\ge-o(1)$. Retain the
fixed frequency cutoff of Lemma~\ref{jtf:raw} and a buffer $\xi>0$. A nonempty nonzero
frequency range satisfies $K_+\le K_0+O(\xi)+o(1)$; otherwise its
cutoff is eventually below the minimum nonzero norm. Bounded unit
frequencies and nominal endpoints are retained with their single
aggregate support discrepancy. Polynomial Fourier-height majorants
remain in the original weighted Fourier measures.
The raw bound of Lemma~\ref{jtf:raw} has exponent
$K_++2\alpha-2s'_0$. Subtract the completed allowance
$\Lambda_*=(A-c)+q+u+B_C-s'_0$ and add $\mathcal R_{\rm loc}$.
The result is at most
\[
\mathcal R_{\rm loc}+3A-2c-d-M-B_C-s'_0+O(\xi)+o(1)
\le\mathcal R_{\rm loc}+3A-M+O(\xi)+o(1).
\]

The exact completed identities give
\begin{align*}
\mathcal R_{\rm loc}+3A-M
={}&3A_t-4+20t_{\rm loc}+4f_1+4c_{\rm cor}
 -3T_1-16v-3T+3m_*-S_1-S.
\end{align*}

For $m_*\le1/100$, use
$c_{\rm cor}\le t_{\rm loc}$, $t_{\rm loc}+f_1\le w\le W$ and
\eqref{en:norm-origin}:
\[
 \mathcal R_{\rm loc}+3A-M
 \le3A_t-4+24W+\frac3{100}
 <-1+12W+\frac3{100}\le-\frac{49}{100}.
\]
Choose $\xi$ and the remaining losses inside this margin. The estimate
applies directly to the actual Gauss polynomial, including negative
formal $m_*$ or $M$.

\indent{\it Formal-length split in the remaining branch.}
Now $m_*>1/100$ and $M>1/100$. The auxiliary outer-length replacement of Lemma~\ref{jdr:benchmark} uses $\widehat d=\min(d,A)$ with its support envelope
and $\widehat K_0=K_0+d-\widehat d$.
It changes no actual ideal, polynomial or frequency cutoff $K$,
preserves $B_C$ and $\min(c,d)$, and satisfies
$\widehat d+\widehat K_0-K=d+K_0-K$. Split by
$m_f=m_*-c+\widehat d-u$. If $m_f\le1/100$, the direct
formal-terminal calculation in Proposition~\ref{jtf:terminal} gives
\[
3A_t-\frac72+18W+\frac7{200}
<-\frac{93}{200}+6W\le-\frac9{40}<-\frac15.
\]
Its exact local identities do not depend on the initial comparison
short length.

If $m_f>1/100$, use the actual complementary Poisson
calculation. Both global and formal lengths are then uniformly
positive. The formulas for $J,g,M',\Delta'$ of Lemma~\ref{jdr:benchmark} and
Proposition~\ref{jdr:return}, and the local sparse-character savings,
are unchanged. Nonempty returned annuli
have nonnegative actual length of the transformed arithmetic sum; the full moving radical remains
in their combined width. A separate fixed polynomial-size extra
coprimality radical is expanded completely using
\cite[Lemma 12.5]{NF3} before a nonexceptional M2 call.
The extracted divisor coefficients and their subpower total mass are
retained; the actual plain lengths and remaining prime width decrease.
This never deletes a displayed moving radical from the combined width.
Exceptional centered terms instead retain the common coprimality condition in their
fixed-character mean. Apply the established ordinary M2 only to
these resulting ordinary sums, using exhaustion as above.

If no prime factor
remains initially, use $a=a_o=\ell_a=0$, $g=J_++\sigma$ with no
auxiliary-prime average. The step still gives strict width decrease.

\indent{\it Second origin and exceptional centered means.}
For the second Poisson origin, \eqref{en:norm-origin} gives
\[
 A_t-1+4t_{\rm loc}\le A_t-1+4W<0.
\]
This positive diagonal is estimated separately from the equal-product
mean cancellation.

For exceptional characters use the sparse-support count of~\cite[Section 12.8.2]{NF3}
and fixed-character means on the actual two rectangles. Every exact
prime extraction divides both respective scales by the same ideal
norm, so product equality survives. The same common character,
coprimality conditions imposed by the character zeros and Mellin twist of the complete product occur on both rectangles.
All four initial ordinary scales are at least $U^t$ because $t\le m$;
after removals use $(t-L_1-L-5c_{\rm cor})_+$ and the original volume
branch when it vanishes.
Writing $L_{\rm tot}=L_1+L$ and using $T_1+T\le L_{\rm tot}/4$, the full local exceptional
upper bound is
\[
A_t-\frac56+3t_{\rm loc}-\frac{9L_{\rm tot}}{8}-\frac{29c_{\rm cor}}6
 -\frac23(t-L_{\rm tot}-5c_{\rm cor})_+.
\]

For $L_{\rm tot},c_{\rm cor}\ge0$,
\[
 \frac{9L_{\rm tot}}{8}+\frac{29c_{\rm cor}}6
    +\frac23(t-L_{\rm tot}-5c_{\rm cor})_+
 \ge\frac23\{L_{\rm tot}+5c_{\rm cor}+(t-L_{\rm tot}-5c_{\rm cor})_+\}
 \ge\frac{2t}{3}.
\]

Hence the exceptional exponent is at most
$A_t-5/6-2t/3+3t_{\rm loc}$.
Condition~\eqref{en:norm-exception} supplies a strict margin.

Differentiation changes only the smooth weights; the common character,
coprimality conditions and explicit Mellin twist are retained.
Thus the leading mean products cancel exactly.

\indent{\it Integration and restoration of the comparison product.}
Integrate both one-sided bounds in the original weighted Fourier
measures, using their original Gauss allowances and the paired
structural count once. The raw bounds are uniform in these labels;
tails are discarded only from the genuine expression with fixed
sufficient Fourier orders. Thus
\[
 \sum_k\mathcal W(q_k/U)|P_c(k)Q_W(k)|^2
 \ll U^{1+\epsilon}\mathfrak S_J(\mathcal W)(1+H)^C,
\]
which is~\eqref{en:norm-centered}.
Condition~\eqref{en:norm-reflection} implies $2m-t>1/2$.
Reflect the long comparison factor with its actual conductor and
natural zeros. Its ordinary length plus prime-bearing cost is at most
\[
t+1-(2m-t)+p(z+w)
\le2+2t-4m_-+pW<1.
\]

For the original detector and numerator presentations this reflection
has only their natural zeros, covered by~\cite[Lemma 12.6]{NF3}.
There is no additional initial coprimality condition with polynomially bounded modulus in these applications.

If a fixed additional coprimality restriction is retained in a comparison product, its
expansion must be treated with its coefficients rather than asserted
to preserve the reflected margin. Put $n=2m-t$, $Z_{\rm pr}=z+w$ and
$C_{\rm refl}=t+1-n+pZ_{\rm pr}<1$. A term removing plain widths $a_1,a_2$
and prime width $v$ has squared coefficient cost
$U^{-a_1-a_2-v+o(1)}$. Reflect the second ordinary factor only when
its surviving length $n-a_2$ exceeds $1/2$. Either choice gives a
declared length at most $1-n+a_2+o(1)$, so the left-hand side of its moment length condition is at most
\[
 C_{\rm refl}+a_2-a_1-pv+\xi.
\]
Its positive defect is at most $(a_2-a_1-pv+\xi)_+$.
Lemma~\ref{en:exhaustion} restores it at squared cost at most that
quantity divided by six, plus the mesh loss. The net exponent is at most
\[
 -a_1-a_2-v+\frac{(a_2-a_1-pv+\xi)_+}{6}
 \le-a_1-\frac56a_2-v+\frac\xi6.
\]

The mesh loss is included in $\epsilon$. Hilbert-space triangle and
subpower divisor sums, with positive exponents at least $5/12$ in
the unsquared coefficients, finish this comparison estimate with these coprimality restrictions.
Nonempty subunit scales receive the single support allowance of~\cite[Section 12.8.1]{NF3}
in $\xi$. Thus the original M2 theorem, with this weighted restoration
when needed, controls the comparison product on $\mathcal U$.

Hilbert-space triangle between $P_cQ_W$ and
$P_{\rm cmp}Q_W$ gives~\eqref{en:norm-ordinary}.

\indent{\it Uniform choices.}
Let $\rho_{\rm unif}>0$ be a uniform lower bound for the three strict margins
and the terminal saving $1/5$. Make the choices in the order
\[
 \begin{aligned}
 (\rho_{\rm unif},\epsilon)
 &\longrightarrow(\text{step, edges, moment losses, complete-factor mesh})\\
 &\longrightarrow(\text{finite prime list, arithmetic data, smooth weights})\\
 &\longrightarrow(\text{internal derivative and Fourier orders})\\
 &\longrightarrow(\text{external heights, tail orders, threshold}).
 \end{aligned}
\]
Use the arithmetic-independent M2 mesh. After fixing the list, the
single aggregate support discrepancy $O(1/\log U)$ is absorbed.
Compactness gives common choices. For varying $t(m),W(m)$, first
make a uniform strict width decrement and then take a finite cover
by small parameter neighborhoods. Each finite iteration has its own
threshold.
\end{proof}

\section{Selecting the original factors and amplifying the detector}
\label{en:selection}
In this section, we select disjoint products of original prime
factors and apply Theorem~\ref{en:variable-rectangle-norm} to the
zero-detecting sums. We derive the count and numerator estimates
used in Section~\ref{en:scalar-section}.

We use $U$ for a dyadic scale of the arithmetic parameter. Fix a detected amplitude class,
a presentation, and a dyadic detector pair before selecting factors.
An original prime polynomial has width $\lambda_i$, meaning that its
prime ideals lie in a dyadic norm range of scale $U^{\lambda_i}$, and amplitude $g_i$ on this class.
For $g_i>0$, the prescribed amplitude-subdivision losses give
$|Q_i(u)|\ge U^{\lambda_i g_i-o(1)}$. We have
\[
 0\le g_i\le\delta/2,\quad
 \sum_i\lambda_i=\mathscr L,\quad
 \sum_i\lambda_i g_i=g\mathscr L,\quad g=\delta x,
 \qquad 0\le x\le\tfrac12.
\]

The notation $o(1)$ throughout this section denotes arbitrarily small
exponent losses fixed before the final threshold, including amplitude-subdivision and mesh
losses. It does not assert uniformity before those choices are made.
For $d\le h+\zeta$, Section~\ref{en:scalar-section} gives
\[
 \mathscr L=\ell/d\ge\ell/(h+\zeta)>21/100.
\]

\begin{lemma}[Simultaneous selection of prime factors]\label{en:joint-selection}
Suppose each original factor has width at most $\eta_{\rm mesh}$, and two
upper length bounds $z,w\ge0$ satisfy $z+w\le\mathscr L$. There are disjoint
products $Q_0,Q_W$ of complete positive-amplitude original factors,
with respective widths at most $z,w$, for which
\[
 |Q_0(u)Q_W(u)|^2
 \ge U^{2g(z+w)-2\delta\eta_{\rm mesh}-o(1)}
\]
throughout the fixed class. The number of factors does not multiply
the displayed mesh loss.
\end{lemma}
\begin{proof}
Order the positive-amplitude factors by decreasing $g_i$. Allowing
a fraction of the last factor, take an initial segment of total
length $z+w$. Its weighted mean is at least $g$. If the positive
factors have smaller total length, retain all of them. In both cases,
the unsquared amplitude exponent satisfies
\[
 A\ge g(z+w),\qquad
 A=\sum_{i\in I}\lambda_i g_i
 \quad\hbox{with a possible fractional endpoint}.
\]
In the second case, this follows from $A=g\mathscr L\ge g(z+w)$.

Split the chosen segment after length $z$, or at its end if it is
shorter. Discard any original factor cut by this division or by the
endpoint of the chosen segment. There are at most two such factors.
Assign the remaining complete factors to $Q_0$ and $Q_W$.
Their respective lengths are at most $z,w$. Since $g_i\le\delta/2$
and $\lambda_i\le\eta_{\rm mesh}$, the discarded unsquared exponent is at most
\[
 2\cdot\frac{\delta\eta_{\rm mesh}}{2}=\delta\eta_{\rm mesh}.
\]

Consequently $|Q_0Q_W|^2\ge U^{2g(z+w)-2\delta\eta_{\rm mesh}-o(1)}$.
The previously fixed amplitude-subdivision loss gives the final
$o(1)$. If the positive factors end before length $z$, take $Q_W=1$.
\end{proof}

The selected lengths may be strictly smaller than the prescribed
upper bounds. The enlarged norm holds for every
\[
 0\le z_{\rm actual}\le z_0,\qquad 0\le w_{\rm actual}\le W.
\]

Thus the argument never requires additional factors when all
positive-amplitude factors have been used. Decrease the prescribed
bounds slightly before applying Lemma~\ref{en:joint-selection}.

\begin{proposition}[Joint amplification of the ordinary detector]
\label{en:joint-detector}
Fix a compact band of ordinary detector lengths $m\in(0,1/2)$.
Suppose the enlarged norm applies with initial upper length bound
$z_0(m)=(1-2m)/p$ and additional upper length bound $W(m)$, with uniform
strict margins in the length hypotheses, and suppose $z_0(m)+W(m)<\mathscr L$ uniformly.
The arithmetic parameters for which the detector of~\cite[Lemma 13.7]{NF3} gives
$|S_m(u)|^2\ge U^{\delta m-o(1)}$ have count
\begin{equation}\label{en:F2-count}
 \#\mathscr B_m\ll
 U^{1-\delta F_2(m)+\epsilon}(1+H)^C,\qquad
 F_2(m)=2m+\frac{2x}{p}(1-2m)+2xW(m).
\end{equation}

The exponent $C$ and the seminorm orders are finite and are fixed
before the external height exponent is chosen.
\end{proposition}
\begin{proof}
Apply Lemma~\ref{en:joint-selection} to the original factors with
upper length bounds $z_0(m)$ and $W(m)$. For the original detector smooth weights,
\[
 |S_m(u)^2Q_0(u)Q_W(u)|^2
 \ge U^{2\delta m+2\delta x(z_0(m)+W(m))-o(1)}.
\]

The enlarged norm therefore gives
\[
 \#\mathscr B_m\,
 U^{2\delta m+2\delta x(z_0(m)+W(m))-o(1)}
 \le\sum_{u\in\mathscr B_m}|S_m(u)^2Q_0(u)Q_W(u)|^2
 \ll U^{1+\epsilon}(1+H)^C,
\]
which is~\eqref{en:F2-count}. The ordinary factor in this squared
norm is $|S_m|^4$.

We justify its use for the actual detector, including its smooth weights depending on the summation parameter. The proof of
\cite[Lemma 13.9]{NF3} first fixes the discrete presentation
and dyadic pair, then applies a common parameter-box Sobolev inequality
\[
 \sum_u\sup_{\mathbf t\in\mathcal B_H}|P_u(\mathbf t)|^2
 \ll\sum_{\alpha\in\{0,1\}^{\dim\mathcal B_H}}
 \int_{\mathcal B_H^+}\sum_u
       |\partial^\alpha P_u(\mathbf t)|^2\,d\mathbf t.
\]
Here replace its $P_u=S_m^2Q_0$ by $S_m^2Q_0Q_W$. Each derivative
is a finite sum of products of the two ordinary factors, with
possibly different smooth weights, and the original prime factors
with differentiated smooth weights. The enlarged norm is uniform for this
finite family. It supplies the same inequality before the smooth-weight parameters giving the lower bound for each index are evaluated. Only the original, undifferentiated
prime products require amplitude lower bounds; none are claimed for
the differentiated factors.

Remove deterministic scale phases before differentiating. The
derivatives then introduce logarithms of normalized annular ratios.
Absorb the difference between the detector frequency and the original
prime Mellin frequency into all prime smooth weights, including those of $Q_W$.
The two ordinary factors retain the common explicit Mellin twist by the ideal norm used in
the signed equal-product means. This does not require a new mean
identity with independent Mellin twists of the ordinary factors. The parameter volume and
the allowed incoming heights cost a fixed polynomial in $H$.

For arithmetic orientation, the whole detected presentation may be
conjugated to $\psi=\psi_0\bar\chi_u$. Its original prime coefficients
are then $\bar\psi_0(\mathfrak p)1_{\mathfrak p\in\mathcal T}$,
expanded in the fixed finite coefficient group as in~\cite[Lemma 13.7]{NF3}.
The factors in $Q_W$ come from the same list with these same
coefficients. Conjugate the entire product if the norm is stated
in the opposite orientation. The fixed group is closed under
conjugation. Exterior ramification of a nonunit sixth-power-free parameter
cannot be canceled by an $S$-supported character, so the inducing
character lies outside the exceptional group. Bounded unit parameters
were separated in~\cite[Lemma 13.7]{NF3}. All natural zeros and actual
deleted Euler factors remain present.

The number of discrete presentations is fixed, and the number of
dyadic pairs is logarithmic. Choose the loss in the moment estimate, factor
decrements and mesh below the desired final exponent loss, then
fix the finite derivative orders, choose the external height exponent
to absorb $(1+H)^C$, and finally choose the threshold. This proves
the stated uniform bound for the detector family of~\cite[Lemma 13.7]{NF3}.
\end{proof}

\subsection{Inverse moment and the long detector count}
In this subsection, we combine Proposition~\ref{en:joint-detector}
with the inverse moment estimate. Section~\ref{en:scalar-section}
chooses a common truncation length before using the resulting count
in the numerator estimate.

For a short inverse length $r\in(1/2,1)$, the unchanged marked inverse
moment uses the prime-product length bound $(1-r)/2$ and gives saving
\[
 F_1(r)=x+(1-x)r.
\]

The long inverse exponent is
\[
 \frac16+\left(\frac56-\delta\right)T,\qquad1\le T\le\frac32.
\]
For each detected parameter, the two polynomial lower bounds hold and
\[
 r+m\ge T-o(1),\qquad m\le\frac12+o(1),\qquad r_\times+m_\times=T
 \ \Longrightarrow\ 
 r\ge r_\times\ \text{or}\ m\ge m_\times-o(1).
\]
Use M1 in the first case and the ordinary norm in the second.
Endpoint strips use the estimates without prime factors; the next
section checks the common cutoff and the junction $m=9/20$.

For each arithmetic parameter, use the inverse or ordinary moment
according to its detecting lengths. The two estimates may select
different subsets of the original prime factors. Their union gives
the count before any estimate for the reflected numerator is used.
Apply this count separately in H\"older's inequality for the numerator.
Both estimates use the previously established moment parameter
$\kappa$ of~\eqref{en:rational-parameters}.

\subsection{The numerator's separate amplification}
In this subsection, we apply the enlarged norm to the numerator
and pass from its fourth moment to its first moment by H\"older's
inequality. Section~\ref{en:scalar-section} combines this gain with
the contour displacement.

Joint selection would give
\[
 \sum_{u\in\mathscr B}|S_m(u)|^4
 \ll U^{1-2g(z_0+W)+\epsilon}(1+H)^C,
\]
and hence for a class of count $U^{R+\epsilon}$,
\[
 \sum_{u\in\mathscr B}|S_m(u)|
 \ll U^{(3R+1)/4-gz_0/2-gW/2+\epsilon}(1+H)^C.
\]

The numerator estimate below uses the weaker, already sufficient
remaining-mean bound $a\le g$ for its additional gain $aW/2$. It does not
need the sharper joint-selection gain there. In either version
the approximate-functional-equation coefficient is treated separately;
the existing baseline $gz_0/2$ is not counted twice.

The Sobolev argument for the actual conductor in~\cite[Proposition 14.3]{NF3} also applies: for each
dyad fix the original prime selection first, introduce the parameter of the conductor-dependent
smooth weight on each of its $O(\log U)$ unit intervals, and
differentiate the two ordinary smooth weights inside the norm. Dual blocks
are wholly conjugated so their characters agree with the prime
factors; root numbers disappear only after taking absolute values.
Dyads above half length use the no-prime fourth moment, and sufficiently
long tails are discarded only after fixing the external derivative
orders. The short, supply-limited blocks and all resulting scalar
inequalities required for their application are included in the next section's checks.

\section{Exact scalar comparison and continuation}
\label{en:scalar-section}
In this section, we use the enlarged norm of Theorem~\ref{en:variable-rectangle-norm},
the simultaneous factor selection of Lemma~\ref{en:joint-selection},
the zero-detecting estimate of Proposition~\ref{en:joint-detector},
and the cited theta/Mellin,
M1, M2, contour and direct estimates. The numerical inequalities are verified by exact rational arithmetic
in Appendix~\ref{en:computations}.

\subsection{Parameters and notation}
In this subsection, we choose rational parameters whose moment
hypothesis follows from Theorem~\ref{jgf:main}. We define the
exponents used in Proposition~\ref{en:scalar-certificate}.

Fix
\begin{equation}\label{en:rational-parameters}
\begin{gathered}
 B=\frac{5463}{6250}=0.87408,\quad
 \ell=\frac{1597}{9375},\quad b=\frac{1913}{20000},\\
 \kappa=\frac{37446831}{50000000}=0.74893662,\quad
 p=6\kappa,\quad \varrho=1-\frac1p.
\end{gathered}
\end{equation}

Thus $B=11/12-\ell/4$. Theorem~\ref{jgf:main} gives
$\beta_*(F)\le B_*<0.87446831=(1+\kappa)/2$, so the moment
premise is already established.
Put
\[
\begin{gathered}
 l_x=\frac{1-b-\ell}{2},\quad
 l_y=\frac{1+b-\ell}{2}=\frac{277591}{600000},\\
 h=\frac{1+b+3\ell}{2}=\frac{160669}{200000},\quad
 C_0=-\frac14+\frac b6+\frac{5\ell}{4},\quad T_y=2l_y-h.
\end{gathered}
\]

The amplitude coordinates are $0<\delta\le5/6$, $0\le x\le1/2$,
and $g=\delta x$. All prime lengths are relative to the scale of the arithmetic parameter
$U=Z^d$. Write $L_0=21/100$ and $\theta_0=\delta x/p$.
For any allowed class-count exponent $R$, define
\begin{align}
 E(R)&=C_0+\frac\delta2+\delta x
  \left\{\ell+\frac{h/2-l_y}{p}\right\}
             -\frac{3h}{4}(1-R),\label{en:E}\\
 S(R)&=\frac{3R+1}{4}+\frac{\theta_0}{2}-\frac{17}{50},\label{en:S}\\
 N(R)&=\frac{3R+1}{4}-\frac{\theta_0}{2},\qquad
 D_{\rm short}(R)=R+(1/2-\theta_0)\frac3{40}-N(R).
\end{align}

For fixed class data the unamplified reference exponent is
$E(R)+(d-h)S(R)$. A selected gain $\gamma$ and a numerator
contour $0\le\theta\le\delta/2$ change this to
\begin{equation}\label{en:full-exponent}
 E(R)+(d-h)S(R)
 +(\theta-\theta_0)\{d(1-m)-l_y\}-d\gamma.
\end{equation}

For $0\le m\le1/2$ this is the simultaneous moment/contour identity
of Lemma~\ref{jca:additive}, with its actual-conductor primal and dual
smooth weights. Longer AFE blocks use the no-prime formula below.

\subsection{Detector widths and a common cutoff}
In this subsection, we choose the prime-product lengths in the
ordinary zero-detecting sum and balance its count with the inverse
estimates of Section~\ref{en:selection}. The resulting count is
used in Proposition~\ref{en:scalar-certificate}.

For $19/50\le m\le9/20$, let
\[
\begin{gathered}
 W_o(m)=\frac\varrho5(1-2m),\qquad
 W_j(m)=\frac{1/2+(1-3/p)(1-2m)}{p+12},\\
 W_d(m)=\min\{W_o(m),W_j(m)\}.
\end{gathered}
\]

The origin bound gives $W\le W_o$. The reflection and exceptional
constraints on the comparison length $t$ are respectively
\[
 t<t_{\rm high}=2m-\frac12-\frac p2W,
 \qquad
 t>t_{\rm low}=6W-\frac32\varrho(1-2m)+\frac14.
\]
The interval is nonempty precisely when
\[
 t_{\rm high}-t_{\rm low}
 =\frac{p+12}{2}(W_j-W)>0.
\]
At $W=W_d$, take $t=\min\{1/4,(t_{\rm low}+t_{\rm high})/2\}$.
The rational inequalities give
\[
 0<t\le1/4<m,\qquad t>5W_d,\qquad W_d<1/25.
\]
For the norm estimate use $W=(1-\epsilon_W)W_d$ with fixed sufficiently
small $\epsilon_W>0$; these auxiliary inequalities remain strict. The prime supply satisfies
\[
 z_0(m)+W_d(m)\le\frac{1-2(19/50)}p+\frac1{25}<L_0.
\]
By Proposition~\ref{en:joint-detector}, the ordinary detector saving is
\[
 F_2(m)=2m+\frac{2x}{p}(1-2m)+2xW_d(m).
\]

The M1 saving for inverse length $r$ is $F_1(r)=x+(1-x)r$;
the long inverse count at total cutoff $T_d$ is
$1/6+(5/6-\delta)T_d$.

Write $W_i(m)=W_i(0)+W_i'm$ for $i=o,j$, with constant slopes $W_i'$, and define
\[
 \alpha_i=\frac{2x}{p}+2xW_i(0),\quad
 \beta_i=2-\frac{4x}{p}+2xW_i',\quad F_i(m)=\alpha_i+\beta_i m,
 \quad A_\delta=\frac56-\delta,\quad H_\delta=\frac{A_\delta}{1-x}+\delta.
\]

Thus $F_2=\min(F_o,F_j)$. On the domain used below $A_\delta,H_\delta>0$.
Set
\begin{equation}\label{en:count-roots}
 m_i=\frac{5/6+A_\delta x/(1-x)-H_\delta\alpha_i}{A_\delta+H_\delta\beta_i},\quad
 R_i=1-\delta F_i(m_i),\quad
 T_i=m_i+\frac{F_i(m_i)-x}{1-x}.
\end{equation}

Every expression is rational with positive certified denominators.

\begin{lemma}[Shared detector cutoff]\label{en:shared-cutoff}
On $\mathcal D=[8/25,3/5]\times[9/25,1/2]$, the valid
amplified class count is
\[
 \#\mathscr B\ll U^{R_d+\epsilon}(1+H)^C,
 \qquad R_d=\max\{R_o,R_j\},
\]
with total detector cutoff $T_d=\max(T_o,T_j)$.
\end{lemma}
\begin{proof}
The balance equation for branch $i$ is
\[
 -\frac56+A_\delta m-\frac{A_\delta x}{1-x}+H_\delta F_i(m)=0.
\]
Its left side is increasing. Therefore the equation with
$\min(F_o,F_j)$ is solved at $m_d=\max(m_o,m_j)$: the
active branch is zero there and the other is nonnegative.
At a branch root,
\[
 F_i(m_i)=\frac{5/6+A_\delta x/(1-x)-A_\delta m_i}{H_\delta}.
\]

Since $A_\delta,H_\delta,\delta>0$,
\[
 m_i\le m_j\ \Longrightarrow\ R_i\le R_j
 \ \Longrightarrow\ T_i\le T_j,
 \qquad T_i=\frac{R_i-1/6}{A_\delta}.
\]
The same branch realizes all three maxima. With $r_d=T_d-m_d$,
\[
 1-\delta F_1(r_d)=1-\delta F_2(m_d)
 =1/6+A_\delta T_d=R_d.
\]

The exact calculations establish, for both branches,
\[
 19/50<m_i<9/20,\qquad 3/5<T_i-m_i<1,\qquad1<T_i<3/2.
\]

For inverse length at least $r_d$, use M1. If the detector presents
an inverse length below $r_d$, its ordinary length is at least
$m_d$ after the arbitrarily small detector losses of~\cite[Lemma 13.7]{NF3}. Both
$F_i$ increase, so the amplified M2 saving suffices through $9/20$.
For larger lengths, the old M2 saving at $9/20$ already exceeds
both $F_i(m_i)$, as certified explicitly; it is increasing thereafter.
The long inverse count handles the remaining detector branch.
The M1 selected-prime length is below $(1-3/5)/2=1/5<L_0$,
and its second length restriction has a strict margin.

Use a finite compact cover of the amplitude classes and dyadic
lengths, then take the detector, prime and width meshes sufficiently
small within these strict margins in the length hypotheses. Replacing limiting widths by
strict interior widths changes the exponents by an arbitrarily
small uniform amount. The original smooth weights and original prime
lower bounds are retained before the common Sobolev step of
Proposition~\ref{en:joint-detector}. This gives the stated count with
any prescribed positive exponent loss.
\end{proof}

\subsection{Numerator gain on every ordinary length}
In this subsection, we combine the numerator moment and contour
displacement to obtain a uniform gain over the ordinary summation
lengths. Proposition~\ref{en:scalar-certificate} then bounds the
exponent in~\eqref{en:full-exponent}.

The numerator uses the fixed comparison length $t_n=23/100$,
with
\[
 m_L=(1+2t_n)/4=73/200,\quad z_L=(1-2m_L)/p,
 \quad a=\delta\frac{L_0x-z_L/2}{L_0-z_L}.
\]

This conservative remaining-amplitude bound is sufficient; the
stronger simultaneous factor selection for the numerator is not needed here.
On $m_L\le m\le9/20$ use the limiting width
\[
 W_n(m)=\min\left\{\frac\varrho5(1-2m),
               \frac{4m-1-2t_n}{p},\frac{59}{2000}\right\}.
\]

The exceptional constraint is redundant on this band: for
$W\le\varrho(1-2m)/5$ and $m\le9/20$,
\[
 t_{\rm low}\le\frac14-\frac3{10}\varrho(1-2m)\le\frac14-\frac{3\varrho}{100}<t_n,
\]
where the last inequality is $\varrho/50>1/6-2t_n/3$. The constant cap is below $0.03$.
Put $m_\theta=1-l_y/h$ and
\[
 G_N=\frac{a\varrho}{10}T_y,\qquad
 G_L=\theta_0\{(1-m_L)h-l_y\}.
\]

Choose $\theta=0$ for $m\le m_\theta$, and $\theta=\delta/2$ for
$m\ge m_\theta$. At $d=h$ the gain in \eqref{en:full-exponent} is $h\mathcal F(m)$, where
\[
 \mathcal F(m)=\frac{aW_n(m)}2+
 \begin{cases}
 \theta_0(m_\theta-m),&m\le m_\theta,\\
 (\delta/2-\theta_0)(m-m_\theta),&m\ge m_\theta,
 \end{cases}
\]
the function of Section~\ref{jca:section} with $W_n$ in place of
$W_{\rm cap}$. On each open branch with $m<m_\theta$,
\[
 \mathcal F'(m)=
 \begin{cases}
  2a/p-\theta_0>0,&\text{reflection branch},\\
  -\theta_0<0,&\text{constant cap},\\
  -\varrho a/5-\theta_0<0,&\text{origin branch}.
 \end{cases}
\]
At $m_\theta$ the origin branch is active and below the constant cap. Where differentiable,
\[
 m>m_\theta\ \Longrightarrow\ 
 \mathcal F'(m)\ge\frac\delta2-\theta_0-\frac{\varrho a}{5}>0.
\]
Thus
\[
 \min_{m_L\le m\le9/20}h\mathcal F(m)=\min\{G_L,G_N\}.
\]
Continuity handles branch crossings. The signs hold on both the main
and bridge domains below.
For $3/40\le m<m_L$, the central-contour unamplified estimate has
gain at least $G_L$. For $m>9/20$, the outer-contour unamplified
estimate has gain at least its value at $9/20$, which is certified
larger than $G_N$. For $m<3/40$, use ideal counting and
$D_{\rm short}(R)$ directly.

The outer assertion includes AFE lengths above $1/2$, which can be
larger than one when the fixed field has large degree. For these
blocks the no-prime first moment, including the AFE coefficient,
is $(3R+1)/4-\theta m$. Relative to the reference exponent its
complete contour correction is exactly
\begin{equation}\label{en:outer-no-prime}
 (\theta-\theta_0)(d/2-l_y)-d\theta(m-1/2),\qquad m\ge1/2.
\end{equation}
Let $\mathcal E_{\rm out}(m)$ be the unamplified exponent with
$\theta=\delta/2$. The formulas agree at $m=1/2$, and
\[
 \partial_m\mathcal E_{\rm out}=
 \begin{cases}
 -d(\delta/2-\theta_0),&9/20<m<1/2,\\
 -d\delta/2,&m>1/2,
 \end{cases}
 \qquad(d>0).
\]
Both derivatives are negative. Hence every outer AFE block is bounded
by $\mathcal E_{\rm out}(9/20)$; the scale-slope estimate is applied
to this single endpoint bound.

At $m=m_L$ the limiting selected width vanishes, so no uniform
positive-width norm is applied at that endpoint. First choose a fixed
small $\epsilon_L>0$. Use the unamplified central-contour estimate
through $m_L+\epsilon_L$. Its gain on the added strip is at least
$G_L-h\theta_0\epsilon_L$, and $h\theta_0<0.054$ on the main and
bridge domains. Since $E-G_L<-10^{-6}$ there, taking
$0.054\epsilon_L<\nu/100$, with the margin $0<\nu<10^{-6}$ fixed in
Section~\ref{en:scalar-continuation}, preserves a strict saving. Apply the selected
norm only on $[m_L+\epsilon_L,9/20]$, where the limiting width has
a uniform positive lower bound. Then choose the interior width loss
and the prime and dyadic meshes inside its strict margins in the length hypotheses.
The comparison-length and exceptional constraints also have uniform
strict margins on this closed band after the interior decrement.

The contour endpoints $0$ and $\delta/2$ are permitted by
Lemma~\ref{jwa:contours}: the final $s$ buffer keeps $s+w$ strictly
inside its holomorphy region. If strictly interior contours are used,
take $\theta_-=\epsilon_\theta$ and
$\theta_+=\delta/2-\epsilon_\theta$ instead. On the retained
compact ranges the change in the exponent is at most
$2\epsilon_\theta$, so choose this loss below $\nu/100$ as well.
For outer blocks use their $m=9/20$ bound first, so this constant
does not depend on their possibly large lengths.
Thus neither a zero-width endpoint nor a limiting contour is used
without a positive-margin approximation.

\subsection{Exact inequalities over the complete parameter range}
In this subsection, we prove
Proposition~\ref{en:scalar-certificate} and treat the remaining
amplitude and summation ranges. Appendix~\ref{en:computations}
verifies the required rational inequalities.

Let $R_s=R_\kappa(\delta,x)$ be the count exponent of
Proposition~\ref{jdc:count} at the current moment parameter $\kappa$;
then $c_{\rm cnt}(\kappa)=1/(3\kappa)=2/p$.

Use $R_d$ on $\mathcal D$. On the bridge
$\mathcal H=[3/10,8/25]\times[9/25,1/2]$, use $R_s$ with
the amplified numerator. On the following complementary rectangles,
use $R_s$ and the old numerator estimate:
\[
\mathcal C_1=[1/8,5/6]\times[0,9/25],\quad
\mathcal C_2=[1/8,3/10]\times[9/25,1/2],\quad
\mathcal C_3=[3/5,5/6]\times[9/25,1/2].
\]
Boundary overlaps may use either valid estimate.

\begin{proposition}[Rational comparison inequalities]\label{en:scalar-certificate}
For the parameters \eqref{en:rational-parameters}, one has
\begin{align*}
 E(R_i)-G_N&<-10^{-6},&E(R_i)-G_L&<-10^{-6}
   &&(i=o,j;\ \mathcal D),\\
 E(R_s)-G_N&<-10^{-6},&E(R_s)-G_L&<-10^{-6}
   &&(\mathcal H),\\
 E(R_s)&<-10^{-5}&&&&(\mathcal C_1\cup\mathcal C_2\cup\mathcal C_3).
\end{align*}

The corresponding reference exponents on $\mathcal D,\mathcal H$
are below $1/450$ and their slopes satisfy $1/5<S<1$.
On the complementary rectangles $0<S(R_s)<1$.
On the main and bridge domains,
\[
 E(R)+hD_{\rm short}(R)<-10^{-5},\qquad
 0<S(R)+D_{\rm short}(R)<2,
\]
and the moment supply $(p-2\delta x)L_0>R$ holds.
The old moment supply is also certified on all of
$[1/8,5/6]\times[0,1/2]$.
\end{proposition}
\begin{proof}
Substitute~\eqref{en:rational-parameters}. For each required rational
inequality $f>0$ on a closed rectangle $\mathcal R$, all inverted denominators
exclude zero. With $c_X$ the midpoint and $[f](X)$ the natural interval
evaluation, use
\[
 \mathcal I_f(X)=[f](X)\cap
 \left(f(c_X)+\sum_{j=1}^2[\partial_jf](X)(X_j-c_{X,j})\right).
\]
Outward rational arithmetic and a finite subdivision $\mathfrak X$ give
\[
 \mathcal R=\bigcup_{X\in\mathfrak X}X,\qquad
 \inf\mathcal I_f(X)>0\quad(X\in\mathfrak X)
 \quad\Longrightarrow\quad f>0\ \text{on }\mathcal R.
\]
The expressions in $R$ are affine, so the inequalities for $R_o,R_j$
hold for $R_d=\max(R_o,R_j)$. The same enclosures give the cutoff,
supply, width, numerator-slope, short-sum and bridge conditions.
\end{proof}

The remaining ranges are treated as follows. For
$d\le h-1/80$ in the range of arithmetic parameters where the affine exponent
formula~\cite[equation (14.7)]{NF3} applies, the main and bridge estimates give
\[
 E(R)+(d-h)S(R)<1/450-1/400=-1/3600.
\]

The complementary estimates improve as $d$ decreases, since $S(R_s)>0$.
On the main and bridge domains, $\delta\le3/5$ gives
$\theta_0\le3/(10p)<0.067$, $(\delta/2-\theta_0)(1-m)\le3/10$ and
$\gamma=aW_n/2\le(3/10)(59/2000)/2<0.0045$; also $1/5<S<1$. Since
$\partial_d$ of~\eqref{en:full-exponent} is $S+(\theta-\theta_0)(1-m)-\gamma$,
for each selected or unamplified
comparison exponent $\mathcal E$ with $3/40\le m\le9/20$,
\[
 \frac18<\frac15-0.067\frac{37}{40}-0.0045
 <\partial_d\mathcal E<1+0.3<2.
\]
The same bound applies to the outer endpoint $m=9/20$; the short-sum
slope is checked directly. Thus extending to $d\le h+\zeta$ costs
at most $2\zeta$.

For $0<\delta<1/8$, keep the old numerator moment at $3/4$.
The sharpened small-amplitude calculation gives
\[
 E_{\rm small}\le C_0+(1-h)/16<-1/250;
\]
its required coefficient $Q_{\rm sm}<0$ is certified. The lowest-amplitude class
endpoint satisfies
\[
 C_0+(1/2+3\ell/2)/50<-1/250.
\]

The proof of Lemma~\ref{jfm:floor}, applied with this hypothesis, gives
\[
 \mathcal E_{\rm low}(d)
 \le C_0+(1/2+3\ell/2)/50+2\zeta
 <-1/250+1/1000=-3/1000.
\]

The small-amplitude bound has the same extension. Choose the
remaining losses for the lowest-amplitude classes inside this margin.
The small-parameter estimate, including bounded nonprincipal unit parameters,
has the certified bound
\[
 13h/75-l_y/2+1/50<-1/20.
\]

The parameters in the far range use the right-hand contours of~\cite[Section 14.6]{NF3} and
sufficiently large $z_\infty$. The principal residues and their
normalizer are unchanged. The savings of~\cite[Section 14.6]{NF3} apply since
$B-437/500=1/12500>0$.

\subsection{Smooth weights, error terms and analytic continuation}
\label{en:scalar-continuation}
In this subsection, we choose the losses and analytic parameters
in the required order and deduce $\beta_*(F)\le5463/6250$ from
Proposition~\ref{en:scalar-certificate}.
Section~\ref{en:endpoint-section} starts the final iteration from
this bound.

Fix $F$ and the rational parameters. Choose $0<\nu<10^{-6}$ below
the common comparison, detector-crossing and supply margins. First
choose the endpoint strips, strict interior widths, contour and
comparison-length buffers, with total comparison loss
$\epsilon_1<\nu/4$. Their retained compact sets have a positive
minimum norm margin. Choose the factor meshes and input losses below
that minimum and the remaining comparison margin, and take a finite
cover before the target-dependent arithmetic data.

The piecewise rational count, width and class expressions have bounded
derivatives on these compact sets. Thus the width, amplitude, length,
detector and fractional-factor losses can be chosen with total
comparison cost $\epsilon_2$, before the target-dependent data, with
\[
 \epsilon_1<\frac\nu4,\qquad\epsilon_2<\frac\nu4,\qquad
 0<2\zeta<\frac\nu4,\qquad\frac\ell{h+\zeta}>L_0.
\]
For each original dyad use the order
\[
 \begin{aligned}
 (s,z)&\longrightarrow\text{amplitude classes}
 \longrightarrow\text{original prime selection}\\
 &\longrightarrow\text{differentiation in the common Sobolev boxes}.
 \end{aligned}
\]
These boxes include detector frequencies, original prime frequencies
and actual conductors. Fix finite derivative orders before external
heights. Move each complete holomorphic numerator dyad before taking
absolute values; retain both AFE halves, root numbers, actual-conductor
factors and every simultaneous strict error tuple.

Theorem~\ref{en:variable-rectangle-norm} applies to the same independent
ordinary and prime weights. Lemma~\ref{jca:additive} cancels the
selected-prime conductor errors before the moment. The Euler numerator
and principal coefficient remain unchanged as functions of the
arithmetic summation parameter.

Include the finite count and numerator exponents in the
nonprincipal error estimate of~\cite[Proposition 14.6]{NF3}. The high-side inequalities, with thresholds
$1/450$ and $1/250$, give a positive nonprincipal saving; the direct,
small- and large-parameter estimates, principal correction and exact
theta/Mellin identity retain their verified length hypotheses.
Choose the remaining smooth-weight and contour loss
$\epsilon_3<\nu/4$, so that
\[
 \epsilon_1+\epsilon_2+2\zeta+\epsilon_3<\nu.
\]
Then fix
\[
 \text{internal orders}\longrightarrow
 \text{target-dependent height exponent and tail order}
 \longrightarrow\text{threshold}.
\]
The height factors consume less than a fixed fraction of the saving.
This gives a common numerical $m_{\rm save}>0$, with target-dependent
constants and thresholds.

Suppose, for contradiction, that $\beta=\beta_*(F)>B$. The previous bound
justifies the fixed moment parameter throughout. Choose
$0<\epsilon_{\rm low}<(\beta-B)/4$ and let
$C_\theta(s)=s-(4+b)/6$. The identity of~\cite[Lemma 14.7]{NF3},
with the high-side estimates just proved, gives for every fixed target
$\eta$ the same functions $J_\eta,f_\eta,H_\eta$ and the estimates
\[
 |J_\eta(Z)|\ll_\eta Z^{C_\theta(B)+\epsilon_{\rm low}},\qquad
 |J_\eta(Z)-f_\eta(Z)|\ll_\eta Z^{C_\theta(\beta)-m_{\rm save}/2}.
\]
Set
\[
 \sigma=\max\{B+\epsilon_{\rm low},\beta-m_{\rm save}/2\}<\beta,
 \qquad f_\eta(Z)\ll_\eta Z^{\sigma-(4+b)/6}.
\]
The Mellin integral over $[1,\infty)$ is holomorphic for
$\Re s>\sigma$; shifting the original absolute-convergence line arbitrarily far right
makes the integral over $(0,1]$ entire. Mellin inversion identifies
this continuation with
\[
 e^{(s-5/6)^2}\frac{H_\eta(s)}{L_F^S(s,\eta)}.
\]

Since $H_\eta$ is holomorphic and nonzero for $\Re s>437/500$,
\[
 \sigma\ge B>\frac{437}{500}
 \quad\Longrightarrow\quad
 \mathcal Z_F\cap\{s:\Re s>\sigma\}=\varnothing.
\]
The numerical $\sigma$ is common to every fixed target, although the
constants and thresholds may depend on $\eta$. Hence
\[
 \beta_*(F)\le\sigma<\beta_*(F),
\]
a contradiction. Thus $\beta_*(F)\le0.87408$, with the moment premise
supplied by Theorem~\ref{jgf:main}.

\begin{remark}[The one-step comparison criterion]\label{en:one-step}
Retain the formulas for $h,l_x,l_y,C_0$. If
$p=6\kappa\in[112/25,9/2]$ has a previously established moment
hypothesis and the same norm, detector, numerator and geometric
inequalities have a positive common margin, the argument gives
\[
 \beta_*(F)\le\frac{11}{12}-\frac\ell4.
\]
Choose all fixed losses inside that margin. The rational values
in~\eqref{en:rational-parameters} are needed only for the starting
comparison.
\end{remark}

\section{Successive moment bounds in the exhaustion range}
\label{en:endpoint-section}
In this section, we iterate the rational bound of
Section~\ref{en:scalar-section} with the same moment parameter in
the zero-detecting estimates and numerator. Lemma~\ref{en:endpoint-signs}
gives the strict inequalities at each step; abelian descent yields
Theorem~\ref{en:main}. Section~\ref{en:optimal} also permits the two
moment parameters to differ when proving optimality.

\subsection{The algebraic parameters}
In this subsection, we define the algebraic parameters used in
Lemma~\ref{en:endpoint-signs}. Appendix~\ref{en:computations}
isolates their values and verifies their defining identities.

Let $\ell_{\rm ex}$ be the unique root in
$(0.1703752759993550355,0.1703752759993550356)$ of
\begin{equation}\label{en:ell-polynomial}
 f(\ell)=621\ell^4-2064\ell^3+1657\ell^2+68\ell-50.
\end{equation}
Put
\begin{equation}\label{en:endpoint-parameters}
\begin{gathered}
 B_{\rm ex}=\frac{11}{12}-\frac{\ell_{\rm ex}}4,
 \qquad \kappa_{\rm ex}=2B_{\rm ex}-1,
 \qquad p_{\rm ex}=6\kappa_{\rm ex}=5-3\ell_{\rm ex},\\
 C(p)=\frac{p+4}{20p},\qquad C_{\rm ex}=C(p_{\rm ex}),\\
 r_{\rm ex}=-\frac{5(3\ell_{\rm ex}-5)(9\ell_{\rm ex}-5)}
 {6(21\ell_{\rm ex}^2-28\ell_{\rm ex}-25)}.
\end{gathered}
\end{equation}

For an independent parameter $C$, define
\begin{align}
 R_C(\delta)&=1-\delta+
 \frac{(5/6-\delta)\delta(1-4C)}
 {2\{(5/6-\delta)(5/2-8C)+\delta(1-4C)\}},
 \label{en:origin-count}\\
 \mathcal Q_{C,b,\ell}(\delta)&=-\frac14+\frac b6+\frac{5\ell}4
 +\frac\delta2+\frac{\delta\ell}2-C\delta T_y
 -\frac{3h}{4}(1-R_C(\delta)),
 \label{en:origin-Q}
\end{align}
where $h=(1+b+3\ell)/2$ and $T_y=(1+b-5\ell)/2$.
The expression is affine in $b$. Define $b_{\rm ex}$ by
\begin{equation}\label{en:b-endpoint}
 b_{\rm ex}=-
 \left.
 \frac{\partial_\delta \mathcal Q_{C,0,\ell}(\delta)}
 {\partial_\delta\partial_b\mathcal Q_{C,b,\ell}(\delta)}
 \right|_{C=C_{\rm ex},\,\ell=\ell_{\rm ex},\,\delta=r_{\rm ex}}.
\end{equation}

The denominator is nonzero, as verified below. Numerically,
\begin{equation}\label{en:endpoint-numbers}
\begin{gathered}
 B_{\rm ex}=0.8740728476668279077786693740\ldots,\\
 r_{\rm ex}=0.4446941731145563527466866926\ldots,\\
 b_{\rm ex}=0.0956750076453764202754832248\ldots,\\
 C_{\rm ex}=0.09455460151844812985\ldots.
\end{gathered}
\end{equation}

The polynomial for $B_{\rm ex}$ is
\begin{equation}\label{en:B-polynomial}
 178848B^4-507168B^3+522846B^2-231405B+37099=0.
\end{equation}
It is irreducible over $\mathbb Q$ and has a unique root in
$(0.87407284,0.87407285)$.

\subsection{Endpoint signs and a strict family}
In this subsection, we prove Lemma~\ref{en:endpoint-signs}.
The limiting exponent is nonpositive, and each parameter in~\eqref{en:strict-family}
gives a strict saving. Proposition~\ref{en:field} uses
these inequalities in the iteration.

For either detector branch $i=o,j$, let
\[
 \mathcal Q_i(\delta,x;\kappa,\ell,b)=E(R_i)-G_N
\]
with the formulas of Section~\ref{en:scalar-section}. At $x=1/2$,
$a=\delta/2$. The origin branch therefore satisfies
\[
 \mathcal Q_o(\delta,1/2;\kappa,\ell,b)
 =\mathcal Q_{C(6\kappa),b,\ell}(\delta).
\]

In particular, no remaining-amplitude loss is incurred in this class.

\begin{lemma}[The endpoint and the strict comparison family]
\label{en:endpoint-signs}
At $\kappa=\kappa_{\rm ex}$, $\ell=\ell_{\rm ex}$ and $b=b_{\rm ex}$,
\[
 \max\{\mathcal Q_o,\mathcal Q_j\}\le0
 \quad\text{on }\mathcal D=[8/25,3/5]\times[9/25,1/2].
\]
Equality holds only at $(\delta,x)=(r_{\rm ex},1/2)$.
Put $\kappa_0=4676/6250=0.74816$ and, for
$\kappa_{\rm ex}<\kappa\le\kappa_0$, set
\begin{equation}\label{en:strict-family}
 b=b_{\rm ex},\qquad
 \ell(\kappa)=\ell_{\rm ex}-\frac{\kappa-\kappa_{\rm ex}}{25}.
\end{equation}
Then both branches satisfy
\begin{equation}\label{en:strict-main}
 \mathcal Q_i(\delta,x;\kappa,\ell(\kappa),b_{\rm ex})
 <-\frac{\kappa-\kappa_{\rm ex}}{100}
 \qquad((\delta,x)\in\mathcal D).
\end{equation}

The bridge, complementary-class, numerator-length and geometric
inequalities used in the rational comparison continue to hold on
this family, with the margins specified below.
\end{lemma}
\begin{proof}
Rational polynomial arithmetic modulo~\eqref{en:ell-polynomial} gives
\[
 \mathcal Q_{C_{\rm ex},b_{\rm ex},\ell_{\rm ex}}(r_{\rm ex})
 =\partial_\delta \mathcal Q_{C_{\rm ex},b_{\rm ex},\ell_{\rm ex}}(r_{\rm ex})
 =\partial_b \mathcal Q_{C_{\rm ex},b,\ell_{\rm ex}}(r_{\rm ex})=0.
\]

In particular,
\begin{equation}\label{en:critical-count-identity}
 R_{C_{\rm ex}}(r_{\rm ex})=\frac{5+12C_{\rm ex}r_{\rm ex}}9.
\end{equation}
On $8/25\le\delta\le3/5$, clearing positive denominators gives
\[
 \mathcal Q_o(\delta,1/2)=\frac{A_o(\delta-r_{\rm ex})^2}{D_o(\delta)},
 \qquad A_o<0,\quad D_o(\delta)>0,
\]
\[
 \mathcal Q_j(\delta,1/2)=\frac{A_j\delta^2+B_j\delta+C_j}{D_j(\delta)},
 \qquad A_j<0,\quad B_j^2-4A_jC_j<0,\quad D_j(\delta)>0.
\]
Hence $\mathcal Q_o\le0$, with equality only at $r_{\rm ex}$, and $\mathcal Q_j<0$.

Exact outward interval arithmetic gives
\begin{align}
 \partial_x\mathcal Q_i&>1/1000
 &&\text{on }\mathcal D\text{ at the endpoint},\label{en:x-sign}\\
 \partial_\kappa \mathcal Q_i-\frac1{25}\partial_\ell \mathcal Q_i&<-1/100
 &&\text{on }\mathcal D\times\mathcal P,\label{en:iteration-sign}
\end{align}
where $\partial_\kappa$ differentiates the common parameter in both
the count and numerator, and the enclosing parameter box is
\[
 \mathcal P:\quad
 \kappa\in[\kappa_{\rm ex},\kappa_0],\quad
 \ell\in[\ell_{\rm ex}-(\kappa_0-\kappa_{\rm ex})/25,\ell_{\rm ex}],
 \quad b=b_{\rm ex}.
\]

The first inequality proves the endpoint assertion. Along
\eqref{en:strict-family}, the common moment parameter satisfies
\[
 \frac{d}{d\kappa}\mathcal Q_i(\delta,x;\kappa,\ell(\kappa),b_{\rm ex})
 =\partial_\kappa \mathcal Q_i-\frac1{25}\partial_\ell \mathcal Q_i<-\frac1{100}.
\]
Integration from $\kappa_{\rm ex}$ gives~\eqref{en:strict-main}.
Here $\kappa=p/6$ is the M2 parameter, whereas $C(p)$ determines
the prime-product length bound. The remaining assertions are the
inequalities of Table~\ref{en:iteration-table}, which the same rational
interval calculation proves on $\mathcal P$ (Appendix~\ref{en:computations}).
\end{proof}

All inequalities in Table~\ref{en:iteration-table} hold on $\mathcal P$. The definitions of $\mathcal H,\mathcal C_i$,
$D_{\rm short}$ and $S$ are those of the rational comparison.
Unless another domain is indicated, an amplitude inequality is on
the main and bridge rectangles with the count prescribed there.
\begingroup\raggedright
\clearpage
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{.42\textwidth}>{\raggedright\arraybackslash}p{.22\textwidth}>{\raggedright\arraybackslash}p{.28\textwidth}@{}}
\caption{Uniform inequalities for the exhaustion-norm iteration.}
\label{en:iteration-table}\\
\toprule quantity and domain & bound & used for\\\midrule\endfirsthead
\toprule quantity and domain & bound & used for\\\midrule\endhead
\bottomrule\endfoot
$E(R_i)-G_L$, $i=o,j$, on $\mathcal D$ & $<-10^{-7}$ & main saving\\
$E(R_s)-G_N$, $E(R_s)-G_L$ on $\mathcal H$ & $<-10^{-7}$ & main saving\\
$E(R_s)$ on each $\mathcal C_i$ & $<-10^{-5}$ & complementary classes\\
$E(R)$; $S(R)$ on the main and bridge rectangles
 & $<1/450$; $1/5<S<1$ & the range $d\le h+\zeta$\\
$E(R)+hD_{\rm short}(R)$; $S(R)+D_{\rm short}(R)$
 & $<-10^{-5}$; $0<S+D_{\rm short}<2$ & short sums $m<3/40$\\
$(p-2\delta x)L_0-R$; $G_L-G_N$ & $>0$; $>0$ & moment supply; $\min\{G_L,G_N\}=G_N$\\
$a$; $2a/p-\theta_0$; $\delta/2-\theta_0-\varrho a/5$ & all $>0$ & signs of $\mathcal F'$\\
$a(59/2000)h/2-G_N$;
$(\delta/2-\theta_0)(l_y-11h/20)-G_N$ & both $>0$ & constant cap; outer blocks\\
$2xL_0-z_L$ & $>31/1000$ & numerator prime supply\\
$m_i$; $T_i-m_i$; $T_i$, $i=o,j$, on $\mathcal D$
 & $(19/50,9/20)$; $(3/5,1)$; $(1,3/2)$ & Lemma~\ref{en:shared-cutoff}\\
$9/10+x/(5p)-F_i(m_i)$ & $>0$ & old M2 beyond $9/20$\\
$S(R_s)$; $(p-2\delta x)L_0-R_s$ on the full class rectangle
 & $0<S(R_s)<1$; $>0$ & complementary classes\\
$p\ell$; $\ell/(h+10^{-9})$; $\ell/(h-1/80)$
 & $>3/4$; $>21/100$; $<2/9$ & prime supply; cited length hypotheses\\
$l_x-\ell$; $l_y-\ell-11b/6$; $1/2-l_y$; $T_y$
 & all $>0$ & direct and geometric hypotheses\\
$m_\theta-(p+4+10t_n)/(2p+18)$;
$59/2000-\varrho(2l_y/h-1)/5$ & both $>0$ & origin branch active at $m_\theta$\\
$\varrho/50-(1/6-2t_n/3)$; $9/20-m_\theta$ & both $>0$ & exceptional constraint; $m_\theta<9/20$\\
$Q_{\rm sm}$; $C_0+(1-h)/16$;
$C_0+(1/2+3\ell/2)/50$ & $<0$; $<-1/250$; $<-1/250$ & small and lowest amplitudes\\
$13h/75-l_y/2+1/50$; $B(\ell)-437/500$ & $<-1/20$; $>0$ & small parameters; far range\\
\end{longtable}\endgroup
All relevant denominators are bounded away from zero. The detector
width crossing is enclosed before the two width branches are checked;
the comparison lengths satisfy the same strict auxiliary inequalities
as in the rational case. Appendix~\ref{en:computations} gives the
exact arithmetic and its independent algebraic checks.

\subsection{Iteration and descent}
In this subsection, we prove Proposition~\ref{en:field} by iterating
Lemma~\ref{en:endpoint-signs}. The descent of
Theorem~\ref{jgf:main} then proves Theorem~\ref{en:main}.
Every finite step uses a previously established moment hypothesis.

\begin{proposition}\label{en:field}
For every number field $F\supset\mu_{12}$,
$\beta_*(F)\le B_{\rm ex}$.
\end{proposition}
\begin{proof}
The comparison of Section~\ref{en:scalar-section} gives
$B_0=5463/6250=0.87408$. Thus $\kappa_0=2B_0-1=4676/6250$ is a
previously justified moment parameter. Suppose
$\beta_*(F)\le B_n$ and $\kappa_n=2B_n-1>\kappa_{\rm ex}$.
Use $\ell(\kappa_n)$ and $b=b_{\rm ex}$, with count and numerator
moment parameters $\kappa_c=\kappa_m=\kappa_n$. These parameters lie in $\mathcal P$.
Theorem~\ref{en:variable-rectangle-norm} applies because
$112/25<6\kappa_n<9/2$, and
Lemma~\ref{en:endpoint-signs} gives the strict main saving
$\nu_n=(\kappa_n-\kappa_{\rm ex})/100$.

Choose all endpoint strips, interior width decrements and contour
buffers within a fixed fraction of the lesser of $\nu_n$ and the
strict side margins. Then take the positive compact norm margins,
choose meshes and losses in the cited estimates inside them, and fix arithmetic data
and finite families of smooth weights before the late heights and threshold.
Section~\ref{en:scalar-continuation} applies with comparison margin
$\nu_n>0$. The small, far and principal
terms satisfy Table~\ref{en:iteration-table}. No original coefficient,
principal numerator or normalizer changes. Consequently
\[
 \beta_*(F)\le B_{n+1}
 =\frac{11}{12}-\frac{\ell(\kappa_n)}4
 =B_{\rm ex}+\frac{\kappa_n-\kappa_{\rm ex}}{100}.
\]
Hence
\[
 \kappa_{n+1}-\kappa_{\rm ex}
 =\frac{\kappa_n-\kappa_{\rm ex}}{50},\qquad
 B_n-B_{\rm ex}=50^{-n}(B_0-B_{\rm ex}).
\]

Each finite step has its previously proved premise, positive margins
and threshold. Since
\[
 \beta_*(F)\le B_n\quad(n\ge0),\qquad B_n\downarrow B_{\rm ex},
\]
we obtain $\beta_*(F)\le\inf_n B_n=B_{\rm ex}$, independently of
any uniformity of the thresholds in $n$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{en:main}]
Apply the descent in Theorem~\ref{jgf:main} to
Proposition~\ref{en:field}. For a finite-order character over $K$,
use its cyclic class-field extension $M/K$ and $F=K(\zeta_{12})$.
The abelian factorizations over $F$, over $M$, and over $K$ show
that a zero of the given $L$-function in $\Re s>B_{\rm ex}$ would
give a zero of $\zeta_{MF}$ there. Nonprincipal factors are entire,
so they cannot cancel that zero by a pole. The case $s=1$ follows
from nonvanishing of nonprincipal finite-order Hecke $L$-functions;
the principal pole is permitted. Deleted Euler factors have their
zeros on $\Re s=0$.
\end{proof}

The first step of the iteration in Proposition~\ref{en:field} already gives
\[
 B_1=0.8740729907134913496\ldots<0.874073.
\]
The distinction between this finite-step bound and the limiting
quartic endpoint will be used in the optimality statement.

\section{Optimality for the exhaustion-norm comparison}
\label{en:optimal}
In this section, we prove Theorem~\ref{en:optimal-theorem}: $B_{\rm ex}$
is the infimum for the specified norm, zero-detecting estimates and
direct comparison. The ordinary comparison lengths and the two
moment parameters may vary. An obstruction below means a necessary
condition for this specified upper-bound comparison. It is not a lower bound for the
real parts of zeros. We retain the direct theta majorant, the M1 and
long-detector branches, the fourth-moment H\"older estimate, the
original amplitude bounds, the geometric length
inequality~\eqref{en:retained-geometry}, and the second-origin width ceiling.

\begin{theorem}[Optimality in the specified comparison system]
\label{en:optimal-theorem}
Let $\kappa_c$ and $\kappa_m$ be moment parameters for the zero-detecting
count and the numerator, each justified by an already proved boundary,
and put $p_d=6\kappa_c$, $p_n=6\kappa_m$. For $0\le m\le1/2$, suppose the
ordinary zero-detecting sum (with $p=p_d$) and the numerator (with
$p=p_n$) are estimated with initial prime-product length at most
$z_0(m)=(1-2m)/p$ and additional prime-product length at most
\[
 W_o(m)=\frac{1-1/p}{5}(1-2m).
\]
For $m>1/2$, use the no-prime estimate with $z_0=W=0$.
Retain the M1 and long-detector counts, fourth-moment H\"older
inequality, buffered pointwise amplitude bounds and direct majorant
used above. Permit arbitrary
allowed comparison rectangles and arbitrary positive length exponents
$l_x,l_y,\ell$. Put $\Sigma=l_x+l_y$, $b=l_y-l_x\ge0$ and
$h=1-l_x+\ell>0$, and retain the length inequality
\begin{equation}\label{en:retained-geometry}
 J_{\rm geo}:=l_y-\ell-\frac{11b}{6}
   =\frac\Sigma2-\ell-\frac{4b}{3}>0.
\end{equation}
Starting with a boundary at least $B_{\rm ex}$, no finite step in
this comparison system can give a boundary below $B_{\rm ex}$.
The successive bounds of Proposition~\ref{en:field} attain
$B_{\rm ex}$ as an infimum. Thus $B_{\rm ex}$ is optimal for this
system, including when the balanced relation $l_x+l_y+\ell=1$
is not imposed.
\end{theorem}
\begin{proof}
The condition~\eqref{en:retained-geometry} is among the strict
inequalities of Table~\ref{en:iteration-table}; hence the constructed
sequence of bounds satisfies it.
At $x=1/2$, grant the full width $W_o$ at every ordinary length and
discard the reflection, exceptional-character and prime-supply restrictions.
This only strengthens the available comparison. The upper bound for the total prime-product length is
\[
 \frac{1-2m}{p}+W_o(m)=4C(p)(1-2m),
 \qquad C(p)=\frac{p+4}{20p}.
\]

Consequently the optimistic ordinary detector saving is
$F_2(m)=2m+4C(p)(1-2m)$. Balancing it with
$F_1(r)=1/2+r/2$ and the long-detector count gives
\eqref{en:origin-count}. This is the best crossing of these three
branches: the short count decreases and the long count increases
with the total cutoff. Restoring any omitted length hypothesis
can only increase the resulting count exponent.
At the critical class $\delta=r_{\rm ex}$ this assertion also gives
a necessary count for every cutoff $1\le\tau\le3/2$. The short
crossing is
\[
 r(\tau)=\frac{4C_{\rm ex}+(2-8C_{\rm ex})\tau-1/2}{5/2-8C_{\rm ex}},
 \qquad m(\tau)=\tau-r(\tau),
\]
and lies in $1/2<r(\tau)\le1$, $0<m(\tau)\le1/2$.
The other allowed split is $(r,m)=(\tau,0)$, by a limiting annulus.
Here the ordinary count $1-4C_{\rm ex}r_{\rm ex}$ exceeds the
long inverse count throughout the cutoff interval, since
\[
 -\frac5{12}+r_{\rm ex}(3/2-4C_{\rm ex})>0.
\]

Thus the two adverse splits give precisely the decreasing short
and increasing long bounds. The comparison must control this allowed
amplitude class; no assertion that the arithmetic class is nonempty
is used in the optimality argument.

For the numerator, at $m_\theta=1-l_y/h$ the contour coefficient vanishes.
The amplitude bound $a\le\delta/2$ and the optimistic width give
the excess~\eqref{en:origin-Q} in the balanced geometry. We now
show that allowing the sum of the length exponents to vary does not remove
the obstruction.

Let $\Sigma=l_x+l_y$, $b=l_y-l_x\ge0$, $\ell>0$,
$h=1-l_x+\ell>0$ and $l_y=(\Sigma+b)/2$. The free-length direct majorant
of~\cite[Section 2.4]{NF3}, with its original normalization
$C_\theta(s)=s-5/6+l_x/3+\ell/6$, is
\[
\begin{gathered}
 B_{\rm low}=\frac56+\frac{l_x}{6}-\frac\ell6
       +G_{\rm dir}+\frac12 k(\Sigma,\ell),\\
 G_{\rm dir}=\max\{0,b/12,b-l_y/2\},\qquad
 k(\Sigma,\ell)=\max\{0,(1+3\ell-2\Sigma)/4,\Sigma+\ell-1,(3\ell-1)/2\}.
\end{gathered}
\]

The supplied comparison requires $B\ge B_{\rm low}$. Taking
$G_{\rm dir}\ge b/12$ and the branches $0$ and $\Sigma+\ell-1$ of $k$ give
\[
 B\ge L_{\rm dir}=\frac56+\frac\Sigma{12}-\frac\ell6,
 \quad B\ge L_K=\frac13+\frac{7\Sigma}{12}+\frac\ell3.
\]
No balanced relation $\Sigma+\ell=1$ is assumed. The
condition~\eqref{en:retained-geometry} is imposed separately from
the direct majorant. Write $N_h=h-l_y=1-\Sigma+\ell$. Direct calculation gives
\begin{equation}\label{en:geometry-separation}
 N_h-\frac25h
 =\frac{341}{60}-\frac{35}{6}L_{\rm dir}-\frac23L_K+\frac3{20}J_{\rm geo}.
\end{equation}
An attempted improvement has $B<B_{\rm ex}<8741/10000$. Therefore
\[
 N_h-\frac25h>
 \frac{341}{60}-\frac{13}{2}B
 \ge\frac{101}{60000}>0,
 \qquad m_\theta=\frac{N_h}h>\frac25.
\]

We must also compare with the pointwise estimate supplied by the
buffered amplitude class. Put $r=r_{\rm ex}$, $C=C_{\rm ex}$ and
$R=R_C(r)$. For $0\le m\le1/2$, the numerator and its allowed smooth
weights satisfy, up to their fixed seminorms,
\[
 |S_m(u)|^2\ll U^{rm+\epsilon},\qquad
 \sum_{u\in\mathscr B}|S_m(u)|\ll U^{P_{\rm pt}(m;R)+\epsilon},
 \qquad P_{\rm pt}(m;R)=R+\frac{rm}{2}.
\]
The optimistic amplified fourth-moment estimate has first-moment exponent
\[
 P_4(m;R,C)=\frac{3R+1}{4}-Cr(1-2m).
\]
The detector crossing is
\[
 m_d=\frac{1-R-4Cr}{2r(1-4C)}
     =\frac{2(1-12Cr)}{9r(1-4C)}
     \in(0.39816,0.39818),
\]
where the second equality uses~\eqref{en:critical-count-identity}.
Thus
\begin{equation}\label{en:pointwise-comparison}
 P_{\rm pt}(m;R)-P_4(m;R,C)
 =\frac{r(1-4C)}2(m-m_d)>0
 \qquad\left(\frac25\le m\le\frac12\right).
\end{equation}
Since $0<r<1$, absolute ideal counting gives the still larger
exponent $R+m/2\ge P_{\rm pt}(m;R)$. Neither pointwise estimate
improves on $P_4$ at the lengths used below.

First suppose $T_y=2l_y-h>0$, so $m_\theta<1/2$. Evaluating the optimistic
high-side comparison at $(\delta,x,d,m)=(r_{\rm ex},1/2,h,m_\theta)$ gives
$B\ge H_{\rm hi}$, where
\[
 H_{\rm hi}=\frac{1+r_{\rm ex}}{2}-\frac{l_y}{2}
 +h\left(\frac{3R_{C_{\rm ex}}(r_{\rm ex})+1}{4}-\frac16\right)
 +\frac{r_{\rm ex}-1}{2}\ell-C_{\rm ex}r_{\rm ex}T_y.
\]
Using \eqref{en:critical-count-identity}, the coefficient of $b$ vanishes and
\[
 H_{\rm hi}=1+(2C_{\rm ex}+1/2)r_{\rm ex}-(1/2+2C_{\rm ex}r_{\rm ex})\Sigma+(2C_{\rm ex}+1/2)r_{\rm ex}\ell.
\]
Set $D_{\rm hi}=16C_{\rm ex}r_{\rm ex}+2r_{\rm ex}+3$ and
\[
 \lambda_{\rm dir}=\frac{44C_{\rm ex}r_{\rm ex}+7r_{\rm ex}+4}{3D_{\rm hi}},\qquad
 \lambda_K=\frac{4C_{\rm ex}r_{\rm ex}-r_{\rm ex}+2}{3D_{\rm hi}},\qquad \lambda_{\rm hi}=\frac1{D_{\rm hi}}.
\]
These numbers are positive and sum to one. The exact dual identity
\begin{equation}\label{en:free-dual}
 \lambda_{\rm dir}L_{\rm dir}+\lambda_KL_K+\lambda_{\rm hi}H_{\rm hi}=\frac{44C_{\rm ex}r_{\rm ex}+7r_{\rm ex}+7}{3D_{\rm hi}}=B_{\rm ex}
\end{equation}
proves $B\ge B_{\rm ex}$ with $\Sigma$ free,
the condition~\eqref{en:retained-geometry} retained, and the other
auxiliary hypotheses of the norm estimate optimistically removed.

Now suppose $T_y\le0$. At $m=1/2$, no prime width remains,
and the optimal contour endpoint is $\theta=0$.
Equation~\eqref{en:pointwise-comparison} still excludes the buffered
pointwise alternative at this endpoint. The necessary high-side
majorant is now $H_{\rm hi,0}=H_{\rm hi}+C_{\rm ex}r_{\rm ex}T_y$. Put
\[
\begin{gathered}
 D_{\rm hi,0}=19-(12C_{\rm ex}+9)r_{\rm ex},\quad
 \lambda^0_K=\frac{3\{2-(4C_{\rm ex}+3)r_{\rm ex}\}}{D_{\rm hi,0}},\\
 \lambda^0_{\rm hi}=\frac{13}{D_{\rm hi,0}},\quad
 \lambda^0_T=\frac{18C_{\rm ex}r_{\rm ex}+7r_{\rm ex}+4}{2D_{\rm hi,0}}.
\end{gathered}
\]
All are positive and $\lambda^0_K+\lambda^0_{\rm hi}=1$. An exact identity gives
\[
 \lambda^0_KL_K+\lambda^0_{\rm hi}H_{\rm hi,0}+\lambda^0_TT_y
 =\frac{52+b(44C_{\rm ex}r_{\rm ex}+7r_{\rm ex}+4)}{4D_{\rm hi,0}}.
\]

Since $T_y\le0$ and $b\ge0$, this forces
$B\ge13/D_{\rm hi,0}=0.89697374236981439\ldots>B_{\rm ex}$. Thus neither edge of the
free-length geometry avoids the obstruction.

\indent{\it Separate moment parameters}.
The count is monotone in its effective amplification parameter:
\[
 \frac{\partial R_C(r)}{\partial C}
 =-\frac{4r(6r-5)^2}{(48Cr-80C-18r+25)^2}<0,
 \qquad C'(p)=-\frac1{5p^2}<0.
\]

For fixed $m\le1/2$, write
\[
 P_4(m;R,C(p_n))=\frac{3R+1}{4}-C(p_n)r(1-2m),
 \qquad P_{\rm pt}(m;R)=R+\frac{rm}{2}.
\]
The relevant derivatives are
\[
 \partial_RP_4=\frac34,\qquad \partial_RP_{\rm pt}=1,\qquad
 \partial_{p_n}P_4(m;R,C(p_n))=\frac{r(1-2m)}{5p_n^2}\ge0,
 \qquad\partial_{p_d}R_{C(p_d)}(r)>0.
\]
Now take
\[
 m=\begin{cases}m_\theta,&T_y>0,\\1/2,&T_y\le0,\end{cases}
 \qquad R_{p_d}=R_{C(p_d)}(r).
\]
For $p_d,p_n\ge p_{\rm ex}$,
\[
 \min\{P_4(m;R_{p_d},C(p_n)),P_{\rm pt}(m;R_{p_d})\}
 \ge\min\{P_4(m;R,C_{\rm ex}),P_{\rm pt}(m;R)\}
 =P_4(m;R,C_{\rm ex}),
\]
where~\eqref{en:pointwise-comparison} gives the equality at the chosen $m$.
Thus the necessary
comparisons remain $B\ge H_{\rm hi}$ and $B\ge H_{\rm hi,0}$.

Starting from any known boundary at least $B_{\rm ex}$, the
moment hypothesis $p_d,p_n\ge12B_{\rm known}-6$ prevents an iteration of
this system from making its first crossing below $B_{\rm ex}$. Variable
comparison lengths cannot change this conclusion because the proof
already grants the full origin width everywhere.

The exact dual identities and their coefficient signs are verified in
Appendix~\ref{en:computations}. Proposition~\ref{en:field} proves
attainability as an infimum with the actual hypotheses of the norm estimate.
This completes the optimality statement.
\end{proof}

\begin{remark}
At the critical parameters the numerator length is
$0.42413539306165\ldots$ and the detector crossing length is
$0.39816812106788\ldots$. The origin ceiling is the binding width
constraint; the optimized reflection and exceptional constraints have
strict slack. At $x=1/2$, the conservative numerator mean and mean of the selected factors both equal $\delta/2$. Further optimization of these
choices therefore does not remove the contact obstruction.
The theorem concerns the stated comparison system. A stronger moment,
a better detector count, a sharper direct estimate, or a different theta
average could leave this system and improve the boundary.
Part~\ref{nf:part-three} leaves it by enlarging the origin width
$W_o$ through a cubic unit twist.
\end{remark}

\part{Unit twists and returned sums}
\label{nf:part-three}

\section{The unit-twisted norm and its statements}
\label{tw:sec:setup}
In this section, we fix the prime-length constant and the relaxation
parameter, recall the bound for returned sums from
Appendix~\ref{tw:app:variants}, and state Theorem~\ref{tw:thm:norm}.
Sections~\ref{tw:sec:margin}--\ref{tw:sec:uniform} prove it.
Sections~\ref{tw:sec:comparison}--\ref{tw:sec:iteration} apply it to
the comparison of Part~\ref{nf:part-two} and prove
Theorem~\ref{nf:main}; Section~\ref{tw:sec:optimality} proves the
optimality of $B_{\rm tw}$.

We keep the notation of Section~\ref{en:enlarged-norm}. Fix
$p=6\kappa\in[112/25,9/2]$, $\varrho=1-1/p$ and
\begin{equation}\label{tw:eq:alpha}
 \alpha_{\max}(p)=\frac{4p-6}{p(p+24)},\qquad
 \lambda_{\max}(p)=1+p\alpha_{\max}(p)=\frac{5p+18}{p+24},
\end{equation}
\begin{equation}\label{tw:eq:rho}
 \rho_{\max}(p)=\frac{6(p-6)(2p-3)}{p^2-193p+198},\qquad
 \frac{d\rho_{\max}}{dp}=-\frac{42(53p^2-108p-72)}{(p^2-193p+198)^2}<0.
\end{equation}
Hence
\begin{equation}\label{tw:eq:rhorange}
 \frac{24}{289}=\rho_{\max}(9/2)\le\rho_{\max}(p)
 \le\rho_{\max}(112/25)=\frac{5662}{67351}<\frac1{10}.
\end{equation}
All numerical margins below use only $0\le\rho<\rho_{\max}(p)$
and~\eqref{tw:eq:rhorange}.

After ordinary reflection puts $0\le n_1,n_2\le M/2$,
Corollary~\ref{tw:cor:return-bound} gives, for $G=M-n_1-n_2>0$ and every
$0<\alpha<\alpha_{\max}(p)$,
\begin{equation}\label{tw:eq:returnbound}
 z<\left(\frac1p+\alpha\right)G
 \ \Longrightarrow\
 \sum_{\psi_k\notin\Theta}|P(k)|^2\ll U^{M+\epsilon},
\end{equation}
uniformly on compact parameter sets with positive margins; here the
sum is over the parameters $k$ whose character $\psi_k$ induces
outside $\Theta$. This replaces the bound $z<G/p$ of
Lemma~\ref{en:exhaustion}. For very small $G$ the remaining primes are
removed and the no-prime M2 estimate is used.

\begin{theorem}[Unit-twisted amplified norm]\label{tw:thm:norm}
Under the hypotheses and conventions of
Theorem~\ref{en:variable-rectangle-norm}, with $0\le\rho<\rho_{\max}(p)$,
replace~\eqref{en:norm-origin} by
\begin{equation}\label{tw:eq:neworigin}
 A_{\max}+(4-\rho)W<1,\qquad
 A_{\max}=2r+\frac{1-2r}{p}+W,
\end{equation}
and retain
\begin{equation}\label{tw:eq:others}
 A_{\max}+3W<\frac56+\frac{2t}{3},\qquad
 2+2t-4m_-+pW<1,\qquad W\le\frac1{25}.
\end{equation}
Then~\eqref{en:norm-centered} and~\eqref{en:norm-ordinary} hold,
uniformly on compact parameter sets with strict conditions.
\end{theorem}

Lemma~\ref{tw:lem:supremum} shows that $\rho_{\max}(p)$ is the
supremum of the relaxation parameters for which the return estimate
closes, and Lemma~\ref{tw:lem:alpha-extremal} shows that
$\alpha_{\max}(p)$ is extremal for the decomposition of the returned
sums. No uniformity is asserted as the margin
in~\eqref{tw:eq:neworigin} or $\rho_{\max}(p)-\rho$ tends to zero.

With the restriction $W\le1/25$ of Theorem~\ref{en:variable-rectangle-norm}
kept for the returned sums, one may take only $\alpha=1/25$, and the
same argument gives the weaker boundary $0.8740670193055\ldots$.

\section{The strict margin}
\label{tw:sec:margin}
In this section, we extract an absolute margin from the strict first
condition~\eqref{tw:eq:neworigin}. It is used for the second origin in
Section~\ref{tw:sec:operation} and for the returned gap in
Section~\ref{tw:sec:return}.

Put
\[
 \Delta=\varrho(1-2r)-(5-\rho)W>0.
\]
Set aside a fixed fraction of $\Delta$ for the edge and support
errors, and choose $\nu>0$ below the remaining margin. For $m\le r$,
$w\le W$ and $z\le(1-2m)/p$, put
\[
 d_m=1-2m,\qquad G_0=d_m-6w,\qquad A_t=2m+z+w.
\]
Then
\begin{align}
 \varrho d_m-(5-\rho)w&\ge\Delta,\label{tw:eq:stronggap}\\
 A_t-1+4w&\le\rho w-\nu,\label{tw:eq:originmargin}\\
 G_0&\ge k_pw+\frac{\nu}{\varrho},\qquad k_p=\frac{6-p-p\rho}{p-1}.
 \label{tw:eq:g0margin}
\end{align}
Indeed,
\[
 A_t-1+4w\le-\varrho d_m+5w,\qquad
 G_0=\frac{\varrho d_m-(5-\rho)w}{\varrho}+k_pw .
\]
The second-origin term and the homogeneous return are separate
summands, so~\eqref{tw:eq:originmargin} and~\eqref{tw:eq:g0margin} bound
different terms.

\section{Selecting twisted positions}
\label{tw:sec:selection}
In this section, we select the twisted unit positions before any
coefficient extension. These positions are not extended; their primes
enter only through the character $\chi_n(a)^2$. The effect of the twist
is computed in
Section~\ref{tw:sec:operation}.

Let $w_f,f_0,f_1,g_{\rm good},v,c_{\rm cor}$ be the first-common, fixed-unit,
fixed-nonunit, free-unit, free-nonunit and fifth-power-correction
widths of the proof of Theorem~\ref{en:variable-rectangle-norm}:
\[
 w=w_f+f_0+f_1+g_{\rm good}+v+c_{\rm cor},\qquad
 L_1=f_1+4T_1+e_1,\qquad L=v+4T+e .
\]
Put $\mu=\min(c_C,d_D)\ge w_f$ and $B_C=(3c_C-5d_D-R)_+/6$. The origin
loss and the homogeneous coefficient are
\begin{align}
 \mathcal S={}&4w_f+5f_1+5v+4c_{\rm cor}+4(T_1+T)
             +S_1+S+e_1+e+\mu+B_C,\label{tw:eq:Sloss}\\
 \mathcal C_{\rm hom}={}&-w+w_f-3(T_1+T)-4c_{\rm cor}-S_1-S-e_1-e,
 \label{tw:eq:C0local}
\end{align}
and the second-origin excess is at most $A_t-1+4w-\mathcal S$.

The complementary bound of Proposition~\ref{jdr:return} assumes
$A_t+4t_{\rm loc}<1$ and $A_t+3t_{\rm loc}<1$. The first enters only
through the zero-frequency term of the second Poisson formula,
\[
 \mathcal O_{\rm total}\le\mathcal R_{\rm loc}+A-M-\mu-B_C
 =A_t-1+4w-\mathcal S,
\]
which is bounded directly below. The second follows
from~\eqref{tw:eq:originmargin}:
\[
 A_t+3t_{\rm loc}\le A_t+3w\le1-(1-\rho)w-\nu<1.
\]

Classify the first-common and nonunit positions before extending any
free unit polynomial. No position is twisted if
\[
 \rho w\le\frac\nu2\qquad\text{or}\qquad w_f+f_1+v\ge\frac{\rho w}4,
\]
since then the second origin has margin $\nu/2$, respectively
$\mathcal S\ge\rho w$. Otherwise
\begin{equation}\label{tw:eq:hard}
 w>\frac{\nu}{2\rho},\qquad
 w-w_f-f_1-v>\Bigl(1-\frac\rho4\Bigr)w,
\end{equation}
and the second expression is the width of the fixed and free unit
positions before extension.

For each fixed local configuration, order the eligible original
positions and select whole positions by their nominal widths until
their total reaches $\rho w/3$. This is done after fixing the factor
list and before the primes in those positions vary. Set
\begin{equation}\label{tw:eq:select}
 s=\frac{\rho w}{3}+\vartheta_{\rm sel},\qquad
 0\le\vartheta_{\rm sel}\le\frac{\nu}{1000},
\end{equation}
after making the complete-factor mesh at most $\nu/1000$. This is
possible, since by~\eqref{tw:eq:rhorange}
\begin{equation}\label{tw:eq:ratios}
 1-\frac\rho4>\frac{97}{100},\qquad
 \frac{s}{w}\le\frac\rho3+\frac{2\rho}{1000}
 =\frac{503}{1500}\rho<\frac3{100}.
\end{equation}
The lower bound for $w$ in~\eqref{tw:eq:hard} lets the mesh be fixed
before the factor list. The difference between nominal widths and
prime norms is part of the $O_N(1/\log U)$ support error, $N$ the
number of original positions. Only untwisted unit positions are
extended, so the selection does not involve $c_{\rm cor}$.

\section{The cubic unit twist}
\label{tw:sec:operation}
In this section, we compute the effect of the twist on the local
terms of the proof of Theorem~\ref{en:variable-rectangle-norm}: the completed parameters,
the second origin, the exceptional term and the terminal terms. The
returned sums are treated in Section~\ref{tw:sec:return}.

On the unit locus,
\[
 \mathcal G(n,a^4h)=\overline{\chi_n(a)^4}\mathcal G(n,h)
 =\chi_n(a)^2\mathcal G(n,h),
\]
and the cubic character $\chi_n(a)^2$ joins the common character of
every remaining ordinary and prime factor. The coprimality condition
$(n,a)=1$ is kept.

For a free twisted tuple, Cauchy's inequality loses at most
$U^{s+\epsilon}$; fixed unit tuples lose no more. With the tuple fixed,
the untwisted orbit and divisor argument has the same coefficient
energy, since the new phases have modulus at most one.

The nonunit divisor Cauchy is applied at the original frequency before
any frequency enlargement, and fixed unit positions are chosen before
their positive enlargement; these positions are disjoint from the
nonunit supports. Every extended untwisted unit position keeps its
fifth-power correction and its $q_p^{-1}$ coefficient mass. The
twisted positions are not extended, and the auxiliary sixth-power
prime pool excludes them within its logarithmic exclusion allowance.

The completed parameters change by
\begin{equation}\label{tw:eq:shifts}
 K\mapsto K-4s,\quad m_*\mapsto m_*+4s,\quad
 q_*\mapsto q_*+s,\quad M_*\mapsto M_*+5s,
\end{equation}
and the nominal cutoff by $-4s$, so $K_0-K$, $D_0$, $J$ and the
auxiliary step are unchanged. The one-sided allowance increases by $s$,
and the count of free unit tuples contributes at most $s$:
\[
 \mathcal R_{\rm loc}\mapsto\mathcal R_{\rm loc}+2s,\qquad
 \mathcal O_{\rm total}\mapsto\mathcal O_{\rm total}-3s.
\]
By~\eqref{tw:eq:originmargin} and~\eqref{tw:eq:select},
\[
 \mathcal O_{\rm total}\le-\nu-3\vartheta_{\rm sel}-\mathcal S\le-\nu .
\]
The exceptional mean exponent $F_1^{\rm loc}$ increases by $s/6$, so
\[
 \text{exceptional exponent}\mapsto\text{exceptional exponent}
 +2s-\frac56\cdot5s-\frac s6
 =\text{exceptional exponent}-\frac{7s}{3},
\]
and condition~\eqref{en:norm-exception} remains sufficient.

The two raw terminal ceilings with the relaxed origin are,
by~\eqref{tw:eq:rhorange},
\begin{equation}\label{tw:eq:raw}
 -\frac{97}{100}+\frac{12+3\rho}{25}<-\frac{47}{100},
 \qquad
 -\frac{93}{200}+\frac{6+3\rho}{25}<-\frac{21}{100}.
\end{equation}
The twist changes the two terminal expressions by
\[
 \mathcal R_{\rm loc}+3A-M_*:\ 2s-5s=-3s,\qquad
 \mathcal R_{\rm loc}+3A-\tfrac72m_*-q_*:\ 2s-\tfrac72\cdot4s-s=-13s .
\]
A new residual or formal length below its cutoff makes the old one
smaller by $4s$, so~\eqref{tw:eq:raw} remains valid, including small or
negative completed lengths. The other terms satisfy the positive-length
hypotheses of Proposition~\ref{jdr:return}.

\section{The returned sums}
\label{tw:sec:return}
In this section, we bound the restoration exponent of every returned sum,
using~\eqref{tw:eq:returnbound} and the margin~\eqref{tw:eq:g0margin} of
Section~\ref{tw:sec:margin}, and we prove in Lemma~\ref{tw:lem:supremum}
that $\rho_{\max}(p)$ is extremal.

\subsection{The returned gap}
\label{tw:sec:returned-gap}
In this subsection, we bound the gap of every returned sum below,
using the shifts~\eqref{tw:eq:shifts} of Section~\ref{tw:sec:operation}.
The bound is used in Sections~\ref{tw:sec:active}
and~\ref{tw:sec:inactive}.

Fix $\rho<\rho_{\max}(p)$. Since $E_\alpha(p,\rho)$ below is
continuous and decreasing in $\alpha$, and
$E_{\alpha_{\max}}(p,\rho)<0$ by Lemma~\ref{tw:lem:supremum}, choose
$\alpha<\alpha_{\max}(p)$ with
\begin{equation}\label{tw:eq:alpha-choice}
 E_\alpha(p,\rho)\le0,\qquad
 \frac{p\alpha}{6\varrho}-\frac{7-5p\alpha}{6000}>\frac1{12},
\end{equation}
which is possible because the second expression exceeds $1/12$ at
$\alpha=\alpha_{\max}(p)$ (Appendix~\ref{tw:app:exact-return}).

In the formulas below, $M_*,q_*,m_*$ denote the completed values
before the twist; the shifts in~\eqref{tw:eq:shifts} are added once. Set
\[
 \lambda=1+p\alpha,\qquad
 e_z=d_m-pz\ge0,\qquad T_*=2m-L_1-L-5c_{\rm cor}.
\]
Then
\begin{equation}\label{tw:eq:gstar}
 G_*=M_*-T_*=G_0+6w_f+5f_1+5v+T_1+T.
\end{equation}
The first-common extraction has prime width $b_C=w_f+z_{C,\rm old}$
and ordinary removal $c_C-b_C$. An auxiliary extraction $a$ removes
only ordinary length. On a second-common side, the full removal
$c_2\ge g_2$ contains prime width $z_2$ and ordinary removal $c_2-z_2$.

The returned width and gap are
\begin{align*}
 M'&=M_*+5s+J-g_{\rm aux}-g_2+t_2,\\
 G'&=G_*+5s+J-g_{\rm aux}-g_2+t_2+(c_C-b_C)+a+(c_2-z_2).
\end{align*}
With $J=D_0-c_C-2a+a_o$ and
\[
 D_0+a_o-J_+=\min(D_0+a_o,c_C+2a)\ge\mu-O(\xi)-O(1/\log U),\qquad
 g_{\rm aux}-J_+=O(\sigma),
\]
dropping $t_2\ge0$ and $c_2-g_2\ge0$ gives
\begin{equation}\label{tw:eq:greturn}
 G'\ge G_0+5w_f+5f_1+5v+T_1+T+\mu+5s
      -z_{C,\rm old}-a-z_2-O(\sigma+\xi+1/\log U).
\end{equation}
The remaining prime width is at most $z-z_{C,\rm old}-z_2$. A final
ordinary removal increases the gap, a final prime removal lowers the
prime width without lowering the gap, and ordinary reflection
increases the gap. Thus~\eqref{tw:eq:greturn} holds for every final
returned sum.

\subsection{The active estimate}
\label{tw:sec:active}
In this subsection, we close the return estimate when the restoration
exponent is positive, using~\eqref{tw:eq:greturn} of
Section~\ref{tw:sec:returned-gap} and the margin~\eqref{tw:eq:g0margin} of
Section~\ref{tw:sec:margin}.

Choose an application parameter $\widehat\alpha$ with
$\alpha<\widehat\alpha<\alpha_{\max}(p)$; the coefficient in the
return estimate remains $\lambda=1+p\alpha$. Let $\eta_{\rm mesh}$ bound one complete prime
factor, and put $D_\lambda=pz'-\lambda G'$. For $G'>\tau>0$,
strip complete factors of total width $v_{\rm str}$ until
$pv_{\rm str}\ge(D_\lambda)_+$ or the list is empty. Then
\[
 v_{\rm str}\le\min\{z',(D_\lambda)_+/p+\eta_{\rm mesh}\},\qquad
 \kappa v_{\rm str}\le(D_\lambda)_+/6+\kappa\eta_{\rm mesh}.
\]
If factors remain, their width satisfies
\[
 z'-v_{\rm str}\le\frac\lambda pG'
 <\Bigl(\frac1p+\widehat\alpha\Bigr)G',
\]
with gap at least $(\widehat\alpha-\alpha)\tau$. Apply
\eqref{tw:eq:returnbound} with $\widehat\alpha$; if none remain, apply
the no-prime M2. Thus the squared restoration exponent is bounded by
\begin{equation}\label{tw:eq:restore}
 \mathcal L_{\rm ret}\le\frac{(pz'-\lambda G')_+}{6}+O(\epsilon),
\end{equation}
with the mesh and subsidiary losses chosen inside $\epsilon$. The
numerator before the positive part is at most
\[
 pz-\lambda(G_0+5w_f+5f_1+5v+T_1+T+\mu+5s)
 -(p-\lambda)(z_{C,\rm old}+z_2)+\lambda a+O(\sigma+\xi+1/\log U).
\]
The normalization of Proposition~\ref{jdr:return} supplies
$\Delta'\ge a+\ell_a\ge0$. The exponent to be bounded is
\[
 \mathcal B_{\rm ret}=\mathcal C_{\rm hom}+2s+\mathcal L_{\rm ret}-\Delta',\qquad
 \frac{\lambda a}{6}-\Delta'
 \le-\Bigl(1-\frac\lambda6\Bigr)a-\ell_a\le0,
\]
since $\lambda<6$. Thus the allowance is subtracted once, including
when $a=0$.

If the positive part in~\eqref{tw:eq:restore} is active, then, with
$pz=G_0+6w-e_z$ and $\mu\ge w_f$,
\begin{equation}\label{tw:eq:active}
 \mathcal C_{\rm hom}+2s+\frac{pz'-\lambda G'}6-\Delta'
 \le-\frac{p\alpha}{6}G_0+\frac{7-5p\alpha}{6}s-\frac{e_z}{6}
       +O(\sigma+\xi+\epsilon+1/\log U),
\end{equation}
besides $\lambda a/6-\Delta'\le0$, the discarded terms being
\[
 -p\alpha w_f-\frac\lambda6(\mu-w_f)-\frac{5\lambda}{6}(f_1+v)
 -\Bigl(3+\frac\lambda6\Bigr)(T_1+T)-4c_{\rm cor}-S_1-S-e_1-e
 -\frac{p-\lambda}{6}(z_{C,\rm old}+z_2).
\]
By~\eqref{tw:eq:g0margin} and~\eqref{tw:eq:select},
\begin{equation}\label{tw:eq:Eendpoint}
 \text{coefficient of }w=E_\alpha(p,\rho)
 =\frac{(7-5p\alpha)\rho}{18}-\frac{p\alpha(6-p-p\rho)}{6(p-1)},
\end{equation}
and, by~\eqref{tw:eq:alpha-choice} and $\vartheta_{\rm sel}\le\nu/1000$, the
remaining terms give
\begin{equation}\label{tw:eq:strictactive}
 E_\alpha(p,\rho)w-\frac{p\alpha\nu}{6\varrho}+\frac{7-5p\alpha}{6}\vartheta_{\rm sel}
 \le-\Bigl(\frac{p\alpha}{6\varrho}-\frac{7-5p\alpha}{6000}\Bigr)\nu
 <-\frac\nu{12}.
\end{equation}

\begin{lemma}[The relaxation parameter is extremal]\label{tw:lem:supremum}
For $p\in[112/25,9/2]$ and $0<\alpha\le\alpha_{\max}(p)$,
\[
\begin{gathered}
 \frac{\partial E_\alpha}{\partial\rho}
 =\frac{7-5p\alpha}{18}+\frac{p^2\alpha}{6(p-1)}>0,\qquad
 \frac{\partial E_\alpha}{\partial\alpha}
 =-\frac{p\{18-3p+(2p-5)\rho\}}{18(p-1)}<0\quad(\rho\ge0),\\
 E_{\alpha_{\max}}(p,\rho)\le0\iff\rho\le\rho_{\max}(p).
\end{gathered}
\]
Let $\rho_{\max}(p)<\rho\le1$ and $0<\alpha\le\alpha_{\max}(p)$. Then
$E_\alpha(p,\rho)>0$, and there are scalar configurations satisfying
the numerical length conditions~\eqref{tw:eq:neworigin} and~\eqref{tw:eq:others}
at this larger value of $\rho$, with origin margin $\Delta$
arbitrarily small compared with $w$, at which the right side
of~\eqref{tw:eq:active}, with the smallest $s$ allowed by the second
origin, is positive. Thus $\rho_{\max}(p)$ is the supremum of the
relaxation parameters for which the return estimate~\eqref{tw:eq:active}
closes uniformly up to the origin boundary. This is not a lower bound
for the underlying norms.
\end{lemma}
\begin{proof}
$E_\alpha$ is affine in $\rho$ and in $\alpha$ with the displayed
slopes; $18-3p>0$ and $2p-5>0$ on $[112/25,9/2]$. The equation
$E_{\alpha_{\max}}(p,\rho)=0$ is solved by~\eqref{tw:eq:rho}. The coefficient of $s$ in~\eqref{tw:eq:active} is
$(7-5p\alpha)/6>0$. Consider the scalar configurations
\[
 w=W=\frac1{50},\quad t=\frac14,\quad
 d_m=\frac{(5-\rho)w+\Delta}{\varrho},\quad m=r=\frac{1-d_m}{2},\quad z=\frac{d_m}p,
\]
with free-unit width $g_{\rm good}=w$ and all other local widths and common
supports zero. Thus the twisted unit primes are free, as in the Cauchy
inequality of Section~\ref{tw:sec:operation}.
For sufficiently small $\Delta>0$, the remaining length conditions
are strict; in particular
\[
 A_t+3w=1-(1-\rho)w-\Delta<1,\qquad
 2+2t-4m+pw=\frac12+2d_m+pw<1.
\]
Here $\mathcal S=e_z=0$ and $G_0=k_pw+\Delta/\varrho$ exactly.
The actual origin requires $3s\ge\rho w-\Delta$. Substitution of its
smallest allowed value into the right side of~\eqref{tw:eq:active} gives
\[
 E_\alpha(p,\rho)w-
 \left\{\frac{p\alpha}{6\varrho}+\frac{7-5p\alpha}{18}\right\}\Delta.
\]
Since $E_\alpha(p,\rho)>0$, this is positive when $\Delta/w$ is
sufficiently small. The argument uses the actual margin $\Delta$;
it does not impose equality in the weakened bound with the margin
$\nu<\Delta$ set aside in Section~\ref{tw:sec:margin}. Thus the return
estimate does not close for a larger relaxation parameter uniformly up
to the origin boundary.
\end{proof}

\subsection{The inactive estimate and the untwisted configurations}
\label{tw:sec:inactive}
In this subsection, we treat the inactive positive part and the two
configurations of Section~\ref{tw:sec:selection} without twist.

If the positive part is inactive, then $\Delta'\ge0$ gives
$\mathcal B_{\rm ret}\le\mathcal C_{\rm hom}+2s+O(\epsilon)$. By~\eqref{tw:eq:hard}
and~\eqref{tw:eq:ratios}
\begin{equation}\label{tw:eq:inactive}
 \mathcal C_{\rm hom}+2s\le-w+w_f+2s
 \le\Bigl(-1+\frac\rho4+\frac{1006}{1500}\rho\Bigr)w
 =\Bigl(-1+\frac{1381}{1500}\rho\Bigr)w<-\frac{9}{10}w .
\end{equation}
Both twisted alternatives are therefore strictly negative before
the losses set aside above, and~\eqref{tw:eq:hard} bounds $w$ below in
terms of $\nu$.

Without twist, $s=0$. With the completed defect
\[
 D_f=6w-e_z-(p-1)z_{C,\rm old}-5w_f-5f_1-T_1-5v-T,
\]
\eqref{tw:eq:C0local} gives
\begin{align*}
 \mathcal C_{\rm hom}+\frac{D_f-\mu}{6}
 ={}&\frac{w_f-\mu}{6}-\frac56(f_1+v)-\frac{19}{6}(T_1+T)
 -\frac{p-1}{6}z_{C,\rm old}-\frac{e_z}{6}\\
 &-4c_{\rm cor}-S_1-S-e_1-e\le0,
\end{align*}
and $\mathcal C_{\rm hom}\le0$, so $\mathcal C_{\rm hom}+(D_f-\mu)_+/6\le0$.
Lemma~\ref{en:exhaustion} applies to this defect, and its allowance contains
the auxiliary extraction once. Section~\ref{tw:sec:selection} gives the
second-origin margin and~\eqref{tw:eq:raw} the terminal terms. These
configurations close, including $w=0$, with a nonpositive homogeneous
exponent.

\section{Uniform choices and the proof of Theorem~\ref{tw:thm:norm}}
\label{tw:sec:uniform}
In this section, we fix the order of choices and complete the proof of
Theorem~\ref{tw:thm:norm} from Sections~\ref{tw:sec:margin}--\ref{tw:sec:return}.

If a reflected returned sum has $0\le G'\le\tau$, remove all
remaining primes and use the no-prime M2, since
\[
 \kappa z'-\frac{(pz'-\lambda G')_+}{6}
 =\frac{\min\{pz',\lambda G'\}}6\le\frac{\lambda\tau}{6}.
\]
The same applies for $M'\le\tau$, since $G'\le M'$. On $G'>\tau$,
the application parameter $\widehat\alpha>\alpha$ supplies the fixed
strict margin proved in Section~\ref{tw:sec:active}.

The reflection lemma includes a length buffer $\xi$. First replace
bounded subunit ordinary scales by declared length zero; the change
is at most the support error $\theta_N=O_N(1/\log U)$ per factor.
The resulting nonnegative lengths satisfy
$n_i\le M'/2+\xi+\theta_N$, and a nonempty parameter range has
$m'\ge-\theta_N$. Set
\[
 \delta_{\rm buf}=2\xi+2\theta_N,\quad
 \widetilde m=m'+\delta_{\rm buf},\quad
 \widetilde M=M'+\delta_{\rm buf},\quad
 \widetilde G=G'+\delta_{\rm buf},
\]
where $G'=M'-n_1-n_2$ uses these nonnegative declared lengths.
Keeping $q'$ unchanged gives
\[
 \widetilde m>0,\qquad 0\le n_i\le\widetilde M/2,\qquad
 0\le\widetilde G\le\widetilde M,\qquad q'/\widetilde M\le1.
\]
The norm exponent increases by $\delta_{\rm buf}$, and the gap increases by
$\delta_{\rm buf}$. Including the clamping error, the net correction
is $O(\xi+\theta_N)$ in~\eqref{tw:eq:greturn}--\eqref{tw:eq:active}.
All applications of M2 and the returned norm above use the buffered
widths. Choose $\xi$ and the threshold so that
$\delta_{\rm buf}<\tau$ and this correction lies inside the set-aside
loss and the strict active margin.

The choices are made in this order:
\begin{enumerate}
\item the geometry, a positive $\nu$ from the strict origin condition,
 and the strict exceptional and reflection margins;
\item the requested final loss, and $\alpha<\alpha_{\max}(p)$
 satisfying~\eqref{tw:eq:alpha-choice}, followed by
 $\widehat\alpha\in(\alpha,\alpha_{\max}(p))$;
\item the gap cutoff $\tau$, the auxiliary steps and the edge buffers, with total error
 in~\eqref{tw:eq:active} below a fixed fraction of $\nu/12$, and inside
 the final loss without twist;
\item the complete-factor mesh, at most $\nu/1000$, and the other
 losses;
\item the factor list, the arithmetic data, the finite families of
 smooth weights and the derivative orders;
\item the height exponent and the threshold, with $1/\log U$ below the
 fixed margins.
\end{enumerate}

The twisted tuple is fixed before the untwisted orbit argument. Once
the mesh and the factor list are fixed, there are finitely many local
configurations, and constants may depend on them and on $\nu$. All
coprimality conditions and moving characters remain in the actual
presentations. Integration against the weighted Fourier measures
proves the centered norm, with the structural count once.

The comparison-product reflection and the expansion of the coprimality
conditions use the unchanged third condition, and the triangle
inequality with the comparison product gives the nonexceptional
uncentered norm. This proves Theorem~\ref{tw:thm:norm}. No constant is
uniform as $\nu\downarrow0$; each finite iteration step has its own
positive margins.

\section{The comparison with the twisted origin width}
\label{tw:sec:comparison}
In this section, we modify the scalar comparison of
Section~\ref{en:scalar-section} by the origin width of
Theorem~\ref{tw:thm:norm}, define the algebraic endpoint $B_{\rm tw}$
and prove its contact identities, Lemma~\ref{tw:lem:contact}.
Section~\ref{tw:sec:family} gives the strict family, and
Section~\ref{tw:sec:optimality} uses the same identities for
optimality.

\subsection{The modified comparison}
\label{tw:sec:modified}
In this subsection, we record the changes to
Sections~\ref{en:selection}--\ref{en:endpoint-section}.

Lemma~\ref{en:joint-selection}, Proposition~\ref{en:joint-detector} and
the numerator estimate of Section~\ref{en:scalar-section} use
Theorem~\ref{en:variable-rectangle-norm} only through its
conclusions~\eqref{en:norm-centered} and~\eqref{en:norm-ordinary} under
its length conditions. They therefore hold with
Theorem~\ref{tw:thm:norm} in its place, under~\eqref{tw:eq:neworigin}
and~\eqref{tw:eq:others}.

Put $\rho=\rho_{\max}(p)$ and $c=c(p)=5-\rho_{\max}(p)$, where $p$ is
the moment parameter of the estimate in which the width occurs;
Section~\ref{tw:sec:iteration} uses slightly smaller values of $\rho$.
In Section~\ref{en:scalar-section} replace
\begin{equation}\label{tw:eq:widths}
 W_o(m)=\frac\varrho5(1-2m)\ \longrightarrow\ \frac\varrho c(1-2m),\qquad
 G_N=\frac{a\varrho}{10}T_y\ \longrightarrow\ \frac{a\varrho}{2c}T_y,
\end{equation}
and the origin branch $\varrho(1-2m)/5$ of $W_n$ by
$\varrho(1-2m)/c$. The width $W_j$, the counts
$R_i,R_s$, the exponents $E,S,D_{\rm short}$, the crossings
$m_i,T_i$ and the moment parameter $p$ are unchanged. Thus
\begin{equation}\label{tw:eq:width-constant}
 z_0(m)+W_o(m)=4C_\rho(p)(1-2m),\qquad
 C_\rho(p)=\frac{p+4-\rho}{4p(5-\rho)},
\end{equation}
and $C_\rho(p)$ at $\rho=0$ is the constant $C(p)$
of~\eqref{en:endpoint-parameters}.

The iteration starts from
\[
 B_0=0.87407285,\qquad \kappa_0=2B_0-1=\frac{7481457}{10000000}.
\]
Proposition~\ref{en:field} gives
$\beta_*(F)\le B_{\rm ex}<(1+\kappa_0)/2$, so $\kappa_0$ is a previously
justified moment parameter.

\subsection{The algebraic endpoint}
\label{tw:sec:endpoint}
In this subsection, we define $B_{\rm tw}$ and the endpoint
parameters, and prove Lemma~\ref{tw:lem:contact}.

Let $\ell_{\rm tw}$ be the unique root in $(0.17043265,0.17043266)$ of
\begin{equation}\label{tw:eq:lpoly}
\begin{split}
 f_{\rm tw}(\ell)={}&184194\ell^6-19294821\ell^5+481077477\ell^4
 -1437647898\ell^3\\
       &+1111054532\ell^2+46823455\ell-33539275.
\end{split}
\end{equation}
Put
\begin{equation}\label{tw:eq:starpars}
\begin{gathered}
 B_{\rm tw}=\frac{11}{12}-\frac{\ell_{\rm tw}}{4},\quad
 \kappa_{\rm tw}=2B_{\rm tw}-1,\quad
 p_{\rm tw}=6\kappa_{\rm tw}=5-3\ell_{\rm tw},\\
 \widetilde C(p)=C_{\rho_{\max}(p)}(p)
      =-\frac{p^2-200p-684}{28p(p+126)},\qquad
 C_{\rm tw}=\widetilde C(p_{\rm tw}).
\end{gathered}
\end{equation}
With $R_C$ and $\mathcal Q_{C,b,\ell}$ as
in~\eqref{en:origin-count} and~\eqref{en:origin-Q}, define
\begin{align}
 r_{\rm tw}&=\frac{5-9\ell_{\rm tw}}
 {6(1+\ell_{\rm tw}+8C_{\rm tw}\ell_{\rm tw})},\label{tw:eq:rstar}\\
 b_{\rm tw}&=-\left.
 \frac{\partial_\delta \mathcal Q_{C,0,\ell}(\delta)}
 {\partial_\delta\partial_b \mathcal Q_{C,b,\ell}(\delta)}
 \right|_{C=C_{\rm tw},\,\ell=\ell_{\rm tw},\,\delta=r_{\rm tw}}.
 \label{tw:eq:bstar}
\end{align}
The denominator in~\eqref{tw:eq:bstar} is nonzero. Numerically,
\begin{equation}\label{tw:eq:endpoint-numbers}
\begin{gathered}
 \ell_{\rm tw}=0.170432651499230646679121715587\ldots,\\
 r_{\rm tw}=0.444284496630054769285578529082\ldots,\\
 b_{\rm tw}=0.095796105959869730628105439808\ldots,\\
 \kappa_{\rm tw}=0.748117007583718009993772475539\ldots,\\
 p_{\rm tw}=4.48870204550230805\ldots,\qquad
 \rho_{\max}(p_{\rm tw})=0.08362272823194174\ldots,\\
 \alpha_{\max}(p_{\rm tw})=0.0934865580979076\ldots,\qquad
 C_{\rm tw}=0.0952172959982581\ldots.
\end{gathered}
\end{equation}

\begin{lemma}[Contact identities]\label{tw:lem:contact}
At $(C,b,\ell)=(C_{\rm tw},b_{\rm tw},\ell_{\rm tw})$,
\begin{equation}\label{tw:eq:contact}
 \mathcal Q(r_{\rm tw})=\partial_\delta\mathcal Q(r_{\rm tw})
       =\partial_b\mathcal Q(r_{\rm tw})=0,
 \qquad R_{C_{\rm tw}}(r_{\rm tw})=\frac{5+12C_{\rm tw}r_{\rm tw}}{9}.
\end{equation}
The polynomials~\eqref{tw:eq:lpoly} and~\eqref{tw:eq:Bpoly} are
irreducible over $\mathbb Q$ and isolate the specified real roots.
\end{lemma}
\begin{proof}
Clear the denominator of~\eqref{en:origin-Q}; its numerator $n$ is
quadratic in $\delta$ and affine in $b$. Eliminating $\delta$ between
$n$ and $\partial_bn$ gives, up to the nonzero factor
$-24300(4C-1)^2(16C-5)(20C+7)$,
\begin{equation}\label{tw:eq:eliminant}
 F(C,\ell)=1600C^2\ell^2-320C^2\ell-228C\ell^2
                  +184C\ell-20C-103\ell^2-14\ell+5.
\end{equation}
Substituting $C=\widetilde C(5-3\ell)$, clearing denominators and
taking the primitive part gives~\eqref{tw:eq:lpoly}.

The eliminant alone does not prove contact. Substituting
\eqref{tw:eq:rstar}--\eqref{tw:eq:bstar} in each expression
of~\eqref{tw:eq:contact}, clearing its denominator and reducing its
numerator modulo $f_{\rm tw}$ gives zero; the denominators are nonzero
on the isolating intervals. The substitution $\ell=11/3-4B$
gives~\eqref{tw:eq:Bpoly}. Exact factorization and Sturm root counts
prove the last assertion; the enclosures are in
Appendix~\ref{tw:app:exact}.
\end{proof}

\section{The strict comparison family}
\label{tw:sec:family}
In this section, we verify the modified comparison of
Section~\ref{tw:sec:modified}, with both detector widths, along a
strict family through the endpoint of Section~\ref{tw:sec:endpoint}.
Section~\ref{tw:sec:iteration} iterates it.

Let $\mathcal Q_i(\delta,x;\kappa,\ell,b,\rho)=E(R_i)-G_N$, $i=o,j$,
with the modifications~\eqref{tw:eq:widths}. At $x=1/2$ one has
$a=\delta/2$ and
\[
 \mathcal Q_o(\delta,1/2;\kappa,\ell,b,\rho_{\max}(6\kappa))
 =\mathcal Q_{\widetilde C(6\kappa),b,\ell}(\delta).
\]
Define the strict family
\begin{equation}\label{tw:eq:family}
 b=b_{\rm tw},\qquad
 \ell(\kappa)=\ell_{\rm tw}-\frac{\kappa-\kappa_{\rm tw}}{25},\qquad
 \rho=\rho_{\max}(6\kappa),\qquad
 \kappa_{\rm tw}<\kappa\le\kappa_0,
\end{equation}
and its closure
\[
 \mathcal P_{\rm tw}=\Bigl\{(\kappa,\ell(\kappa),b_{\rm tw},
 \rho_{\max}(6\kappa)):\ \kappa_{\rm tw}\le\kappa\le\kappa_0\Bigr\}.
\]

\begin{lemma}[The endpoint and the strict family]\label{tw:lem:family}
At $(\kappa,\ell,b)=(\kappa_{\rm tw},\ell_{\rm tw},b_{\rm tw})$,
\[
 \max\{\mathcal Q_o,\mathcal Q_j\}\le0\quad\text{on }\mathcal D,
\]
with equality only at $(\delta,x)=(r_{\rm tw},1/2)$.
On~\eqref{tw:eq:family},
\begin{equation}\label{tw:eq:strict}
 \mathcal Q_i<-\frac{\kappa-\kappa_{\rm tw}}{100}
 \qquad(i=o,j,\ (\delta,x)\in\mathcal D),
\end{equation}
and
\begin{equation}\label{tw:eq:rho-derivative}
 \frac{\partial\mathcal Q_i}{\partial\rho}>-\frac1{100}
 \qquad\text{on }\mathcal D\times\mathcal P_{\rm tw},\
 \rho\in[0.083,0.0841]\ \text{free}.
\end{equation}
The inequalities of Table~\ref{en:iteration-table} hold on
$\mathcal P_{\rm tw}$ with the modifications~\eqref{tw:eq:widths}.
\end{lemma}
\begin{proof}
At $x=1/2$, clearing a positive denominator turns $\mathcal Q_o$ into a
quadratic with a double zero at $r_{\rm tw}$ and negative leading
coefficient, by Lemma~\ref{tw:lem:contact}. The branch $\mathcal Q_j$
has negative leading coefficient and negative discriminant, and its
denominator is positive. Thus $\mathcal Q_o(\delta,1/2)\le0$ and
$\mathcal Q_j(\delta,1/2)<0$.

Exact outward interval arithmetic gives
\[
 \partial_x\mathcal Q_i>\frac1{1000}\quad\text{on }\mathcal D
 \text{ at the endpoint},\qquad
 \frac{d}{d\kappa}\mathcal Q_i<-\frac1{100}\quad
 \text{on }\mathcal D\times\mathcal P_{\rm tw},
\]
where $d/d\kappa$ is the derivative along $\mathcal P_{\rm tw}$, and
it gives~\eqref{tw:eq:rho-derivative}. The first sign places the
maximum at $x=1/2$; integrating the second
proves~\eqref{tw:eq:strict}. Detector and numerator use the common
moment parameter.

The inequalities of Table~\ref{en:iteration-table} that contain the
origin coefficient $5$ become
\[
\begin{gathered}
 \frac\delta2-\theta_0-\frac{\varrho a}{c}>0,\qquad
 m_\theta-\frac{p-1+c(1+2t_n)}{2(p-1)+4c}>0,\\
 \frac{59}{2000}-\frac{\varrho}{c}\Bigl(\frac{2l_y}h-1\Bigr)>0,\qquad
 \frac\varrho{10}\Bigl(1-\frac4c\Bigr)-\Bigl(\frac16-\frac{2t_n}3\Bigr)>0;
\end{gathered}
\]
at $c=5$ these are the corresponding inequalities of
Table~\ref{en:iteration-table}. In
addition, $112/25<p<9/2$, $b>0$ and $1/6<\ell<1/5$ on
$\mathcal P_{\rm tw}$. With $m_{oj}$ defined by $W_o(m_{oj})=W_j(m_{oj})$
and $W$ the active width on each side of $m_{oj}$, the comparison
lengths of Section~\ref{en:scalar-section} satisfy
\[
 0<t_{\rm low}<\frac14,\qquad t_{\rm high}>0,\qquad
 t_{\rm low}>5W,\qquad 0<W<\frac1{25},\qquad
 L_0-\frac{1-2m}p-W>0 .
\]
The ordering $t_{\rm low}<t_{\rm high}$ follows from strictly interior
widths. These checks cover the moving crossing $m_{oj}$, and
Appendix~\ref{tw:app:exact-family} proves all of them.
\end{proof}

\section{Successive bounds and the proof of Theorem~\ref{nf:main}}
\label{tw:sec:iteration}
In this section, we iterate Lemma~\ref{tw:lem:family} from the
starting point $B_0$ of Section~\ref{tw:sec:modified}, using
Theorem~\ref{tw:thm:norm}, and prove Theorem~\ref{nf:main} by the
descent of Theorem~\ref{jgf:main}.

\begin{proposition}\label{tw:field}
For every number field $F\supset\mu_{12}$,
$\beta_*(F)\le B_{\rm tw}$.
\end{proposition}
\begin{proof}
Start with $B_0=0.87407285$. Suppose $\beta_*(F)\le B_n$ with
$B_n>B_{\rm tw}$, and put $\kappa_n=2B_n-1$ and $p_n=6\kappa_n$. Use
the strict family~\eqref{tw:eq:family} with count and numerator
moment parameters $\kappa_c=\kappa_m=\kappa_n$, and the relaxation
parameter
\[
 \rho_n=\rho_{\max}(p_n)-\eta_n,\qquad
 0<\eta_n\le\frac{\kappa_n-\kappa_{\rm tw}}{2}.
\]
Since $\kappa_0-\kappa_{\rm tw}<3\cdot10^{-5}$
and~\eqref{tw:eq:rhorange} holds,
\[
 0.083<\rho_{\max}(6\kappa_0)-\frac{\kappa_0-\kappa_{\rm tw}}2
 \le\rho_n<\rho_{\max}(p_n)<0.0841 .
\]
By~\eqref{tw:eq:strict} and~\eqref{tw:eq:rho-derivative},
\[
 \mathcal Q_i<-\frac{\kappa_n-\kappa_{\rm tw}}{100}+\frac{\eta_n}{100}
 \le-\nu_n,\qquad \nu_n=\frac{\kappa_n-\kappa_{\rm tw}}{200}.
\]
The inequalities of Table~\ref{en:iteration-table} are strict on
compact sets and continuous in $\rho$, so they persist for $\eta_n$
small enough. Since $\rho_n<\rho_{\max}(p_n)$,
Theorem~\ref{tw:thm:norm} applies.

Set aside a fixed fraction of the smaller of $\nu_n$ and these
margins, and make the choices of the proof of
Proposition~\ref{en:field} inside it. Section~\ref{en:scalar-continuation}
applies with comparison margin $\nu_n>0$. Hence
\[
 \beta_*(F)\le B_{n+1}
 =\frac{11}{12}-\frac{\ell(\kappa_n)}4
 =B_{\rm tw}+\frac{\kappa_n-\kappa_{\rm tw}}{100}
 =B_{\rm tw}+\frac{B_n-B_{\rm tw}}{50},
\]
and induction gives
\begin{equation}\label{tw:eq:iteration}
 B_n=B_{\rm tw}+50^{-n}(B_0-B_{\rm tw}).
\end{equation}
Each finite step uses a previously proved moment bound and has its
own positive margins and threshold. Taking the infimum over $n$ gives
$\beta_*(F)\le B_{\rm tw}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{nf:main}]
Apply the descent in Theorem~\ref{jgf:main} to
Proposition~\ref{tw:field}, as in the proof of
Theorem~\ref{en:main}.
\end{proof}

The first step of the iteration already gives
\[
 B_1=0.8740587907160218248\ldots<0.874059 .
\]

\section{Optimality for the unit-twisted comparison}
\label{tw:sec:optimality}
In this section, we prove Theorem~\ref{tw:optimal-theorem}: $B_{\rm tw}$
is the infimum of the comparison system of
Theorem~\ref{en:optimal-theorem} when the origin width is enlarged by
the twist. The proof is that of Theorem~\ref{en:optimal-theorem}, and
we record the changed quantities.

\begin{theorem}[Optimality for the unit-twisted comparison]
\label{tw:optimal-theorem}
In Theorem~\ref{en:optimal-theorem}, replace the additional
prime-product length $W_o(m)$ by
\[
 W_o(m)=\frac{1-1/p}{5-\rho}(1-2m),\qquad
 0\le\rho\le\rho_{\max}(p),
\]
at each moment parameter $p\in\{p_d,p_n\}$, and retain the other
hypotheses, including~\eqref{en:retained-geometry}. Starting with a
boundary at least $B_{\rm tw}$, no finite step in this comparison system
gives a boundary below $B_{\rm tw}$. The successive bounds of
Proposition~\ref{tw:field} attain $B_{\rm tw}$ as an infimum.
\end{theorem}
\begin{proof}
Follow the proof of Theorem~\ref{en:optimal-theorem}, with $C(p)$
replaced by $C_\rho(p)$ of~\eqref{tw:eq:width-constant} and
$(r_{\rm ex},C_{\rm ex},B_{\rm ex})$ by
$(r_{\rm tw},C_{\rm tw},B_{\rm tw})$. The total prime-product length
is $4C_\rho(p)(1-2m)$, and
\[
 \frac{\partial C_\rho(p)}{\partial\rho}=\frac{p-1}{4p(5-\rho)^2}>0,
 \qquad
 \widetilde C'(p)=-\frac{163p^2+684p+43092}{14p^2(p+126)^2}<0 .
\]
Hence, for $\rho\le\rho_{\max}(p)$, the width constant is at most
$\widetilde C(p)$, which decreases in $p$. At a first crossing below
$B_{\rm tw}$ the known boundary is at least $B_{\rm tw}$, so
\[
 p_d,\,p_n\ge12B_{\rm tw}-6=p_{\rm tw},\qquad
 \rho\le\rho_{\max}(p_{\rm tw}),
\]
and the most favorable choice is $p_d=p_n=p_{\rm tw}$,
$\rho=\rho_{\max}(p_{\rm tw})$, with constant $C_{\rm tw}$.

The relaxed count, its cutoff crossing $r(\tau)$ and the two adverse
splits are unchanged in form, since
\[
 -\frac5{12}+r_{\rm tw}\Bigl(\frac32-4C_{\rm tw}\Bigr)>0 .
\]
The separation identity~\eqref{en:geometry-separation} is unchanged,
and $B<B_{\rm tw}<8741/10000$ gives $m_\theta>2/5$. By
Lemma~\ref{tw:lem:contact}, the detector crossing is
\[
 m_d=\frac{2(1-12C_{\rm tw}r_{\rm tw})}{9r_{\rm tw}(1-4C_{\rm tw})}
 \in(0.39776,0.39777),
\]
so~\eqref{en:pointwise-comparison} holds with $(r_{\rm tw},C_{\rm tw})$
for $2/5\le m\le1/2$.

For $T_y>0$, the critical count identity of
Lemma~\ref{tw:lem:contact} gives the formula for $H_{\rm hi}$ with
$(r_{\rm tw},C_{\rm tw})$, and the weights
$\lambda_{\rm dir},\lambda_K,\lambda_{\rm hi}$, with $D_{\rm hi}$ at
$(r_{\rm tw},C_{\rm tw})$, are positive and sum to one. Reduction
modulo $f_{\rm tw}$ gives
\begin{equation}\label{tw:eq:dual}
 \lambda_{\rm dir}L_{\rm dir}+\lambda_KL_K+\lambda_{\rm hi}H_{\rm hi}
 =\frac{44C_{\rm tw}r_{\rm tw}+7r_{\rm tw}+7}{3D_{\rm hi}}=B_{\rm tw}.
\end{equation}
For $T_y\le0$, the weights $\lambda^0_K,\lambda^0_{\rm hi},\lambda^0_T$
at $(r_{\rm tw},C_{\rm tw})$ are positive and force
\[
 B\ge\frac{13}{D_{\rm hi,0}}=0.896935\ldots>B_{\rm tw}.
\]

For separate moment parameters, the derivatives
$\partial_RP_4=3/4$, $\partial_RP_{\rm pt}=1$,
$\partial_{p_n}P_4=-\widetilde C'(p_n)r(1-2m)\ge0$ and
$\partial_{p_d}R_{\widetilde C(p_d)}(r)>0$ give, for
$p_d,p_n\ge p_{\rm tw}$ and the chosen $m$,
\[
 \min\{P_4(m;R_{p_d},\widetilde C(p_n)),P_{\rm pt}(m;R_{p_d})\}
 \ge P_4(m;R,C_{\rm tw}).
\]
Thus the necessary comparisons remain $B\ge H_{\rm hi}$ and
$B\ge H_{\rm hi,0}$, and no first crossing below $B_{\rm tw}$ occurs.
The signs are verified in Appendix~\ref{tw:app:exact-optimality}, and
Proposition~\ref{tw:field} proves attainability.
\end{proof}

\section{Proportional margins and the limit of the method}
\label{tw:sec:proportional}
In this section, we compare the return estimate of
Section~\ref{tw:sec:return} with an argument requiring proportional
margins, and record the limit $13/15$ of the direct-theta comparison.

For $w>0$, write $u_s=s/w$. Without the absolute margin $\nu$, the two
strict proportional requirements are
\[
 3u_s>\rho,\qquad
 \frac{7-5p\alpha}{6}u_s-\frac{p\alpha(6-p-p\rho)}{6(p-1)}<0 .
\]
The resulting interval for $u_s$ is nonempty if and only if
$E_\alpha(p,\rho)<0$; for $\alpha=\alpha_{\max}(p)$ this means
$\rho<\rho_{\max}(p)$. With $p=9/2$ and
$\alpha=\alpha_{\max}(9/2)=16/171$,
\[
 \frac\rho3<u_s<\frac{8(1-3\rho)}{217},\qquad
 \text{of length }\frac{24-289\rho}{651},
\]
which vanishes at $\rho=24/289=\rho_{\max}(9/2)$. Hence an argument
requiring both proportional margins cannot reach $\rho_{\max}(p)$.

The proof of Section~\ref{tw:sec:return} keeps $\nu>0$
in~\eqref{tw:eq:originmargin} and $\nu/\varrho$
in~\eqref{tw:eq:g0margin}. The coefficient of $w$ may then vanish,
and~\eqref{tw:eq:strictactive} remains negative after the excess width
of the last complete factor. Equality in~\eqref{tw:eq:neworigin} is
never used. By Lemmas~\ref{tw:lem:supremum}
and~\ref{tw:lem:alpha-extremal}, no larger relaxation parameter or
prime-length constant is available to this return estimate.

In the relaxed count of Theorem~\ref{tw:optimal-theorem}, the boundary
depends only on the width constant $C$, through $F(C,\ell)=0$
in~\eqref{tw:eq:eliminant} and $B=11/12-\ell/4$. Write
$F(C,\ell)=a_C\ell^2+b_C\ell+c_C$. For $C_{\rm tw}\le C\le1/4$,
\[
 a_C=1600C^2-228C-103<0,\qquad c_C=5(1-4C)\ge0,\qquad
 F\Bigl(C,\frac15\Bigr)=\frac{48}{25}(4C-1)\le0 .
\]
Hence the positive root
\[
 \ell_+(C)=\frac{b_C+\sqrt{b_C^2-4a_Cc_C}}{2|a_C|}
 \in\Bigl(0,\frac15\Bigr]
\]
is continuous on $[C_{\rm tw},1/4]$. Since $b_{1/4}=12>0$ and
$F(1/4,\ell)=-12\ell(5\ell-1)$, $\ell_+(1/4)=1/5$. The boundary tends
to $11/12-1/20=13/15$ as $C\uparrow1/4$, that is, as
$z_0(m)+W(m)\uparrow1-2m$. Here $C_{\rm tw}=0.09521\ldots$.

The branch $(1+3\ell-2\Sigma)/4$ of $k(\Sigma,\ell)$ in the proof of
Theorem~\ref{en:optimal-theorem} gives
$B\ge L_J=23/24-\Sigma/6+5\ell/24$, and
\[
 \frac{17}{30}L_{\rm dir}+\frac1{30}L_K+\frac25L_J=\frac{13}{15},
 \qquad B\ge\max\{L_{\rm dir},L_K,L_J\}\Longrightarrow B\ge\frac{13}{15}.
\]
Hence a change of the norm alone, with these direct estimates fixed,
cannot go below $13/15$. This is a limitation of the stated
estimates, not a lower bound for the true zero-free boundary.

\appendix
\section{Exact rational inequalities in the comparison}
\label{nf:certificates}
In this appendix, we give the rational computation used in
Section~\ref{nf:scalar}. The method proves inequalities on complete
closed rectangles; it does not replace any of the analytic estimates
in Sections~\ref{nf:gauss}--\ref{nf:comparison}.

\subsection{Polynomial inequalities on a rectangle}
\label{nf:bernstein}
In this subsection, we state the coefficient criterion used for the
rational functions in Section~\ref{jcp:section}. The same criterion,
with one more variable, applies to the parameter intervals in
Section~\ref{jcg:section}.

For a polynomial $p$ on a rational rectangle, make the affine change
of variables to $[0,1]^n$ and write
\[
 p(t)=\sum_{\alpha\le d}a_\alpha t^\alpha
     =\sum_{\beta\le d}b_\beta
       \prod_{j=1}^n\binom{d_j}{\beta_j}
           t_j^{\beta_j}(1-t_j)^{d_j-\beta_j}.
\]

The exact conversion is
\begin{equation}\label{nf:bernstein-conversion}
 b_\beta=\sum_{\alpha\le\beta}a_\alpha
              \prod_{j=1}^n
                \frac{\binom{\beta_j}{\alpha_j}}
                     {\binom{d_j}{\alpha_j}}.
\end{equation}

For $t\in[0,1]^n$, the basis functions satisfy
\[
 B_\beta(t):=\prod_{j=1}^n\binom{d_j}{\beta_j}
      t_j^{\beta_j}(1-t_j)^{d_j-\beta_j}\ge0,\qquad
 \sum_{\beta\le d}B_\beta(t)=1.
\]
Consequently
\begin{equation}\label{nf:bernstein-min}
 p(t)\ge\min_\beta b_\beta.
\end{equation}

Rational bisection and~\eqref{nf:bernstein-conversion} give finite covers
with
\[
 X=\bigcup_\nu X_\nu,\qquad
 \min_\beta b_{\nu,\beta}>0
 \ \Longrightarrow\ \inf_Xp>0.
\]
For a rational function $p/q$, apply this criterion separately to
numerator and denominator after fixing their common sign. A cleared
numerator affine in each of $b,\ell$ attains its extrema at the four
corners of their rectangle. Otherwise retain $b,\ell$ as polynomial
variables unless monotonicity permits endpoint evaluation. Treat
$\kappa$ in the same way.

\subsection{The strict rational starting bound}
\label{nf:seed-signs}
In this subsection, we specify the inequalities proving
Theorem~\ref{jcp:theorem}. The functions $E,S,R,\theta_0$ are those
of Sections~\ref{nf:inputs} and~\ref{nf:counts}, evaluated at the
rational parameters of Section~\ref{jcp:section}.

Put $\varepsilon_{\rm cmp}=10^{-7}$, $\zeta=10^{-8}$,
$ m_{\rm seed}=1/10$, $N=(3R+1)/4-\theta_0/2$, and
\[
 \Delta_{\rm short}=R+(1/2-\theta_0) m_{\rm seed}-N,
 \qquad I=[h-1/80,h+\zeta].
\]

Use $\mathcal R=[7/20,3/5]\times[9/20,1/2]$ and
$\mathcal G=[1/8,5/6]\times[0,1/2]$. Its three complementary
rectangles are
\[
\begin{split}
 \mathcal C_1&=[1/8,5/6]\times[0,9/20],\\
 \mathcal C_2&=[1/8,7/20]\times[9/20,1/2],\\
 \mathcal C_3&=[3/5,5/6]\times[9/20,1/2].
\end{split}
\]
On $\mathcal G$, one has $J>0$ and $E<1/500$; on each
$\mathcal C_i$, one has $E<-\varepsilon_{\rm cmp}$. On $\mathcal R$, one has
\begin{gather}
 S>1/5,\qquad a>0,\quad\gamma>0,\qquad
 2x(21/100)-z_L-W>0,\label{nf:seed-supply}\\
 E-t_-\{h(1-m_L)-l_y\}<-\varepsilon_{\rm cmp},\qquad
 E-h\gamma<-\varepsilon_{\rm cmp},\label{nf:seed-left-middle}\\
 E+t_+\{h(1-m_R)-l_y\}<-\varepsilon_{\rm cmp},\qquad
 E+h\Delta_{\rm short}<-\varepsilon_{\rm cmp}.\label{nf:seed-right-short}
\end{gather}

For $d$ equal to either endpoint of $I$, each of
\[
\begin{split}
 E+(d-h)S+d\Delta_{\rm short},\quad
 E+(d-h)S-t_-\{d(1-m_L)-l_y\},\\
 E+(d-h)S-d\gamma,\quad
 E+(d-h)S+t_+\{d(1-m_R)-l_y\}
\end{split}
\]
is less than $-\varepsilon_{\rm cmp}/2$. Their slopes are positive and less than
two on the ordinary left, middle and right ranges. Further,
\[
 \frac15\frac1{80}-\frac1{500}>\varepsilon_{\rm cmp},\qquad
 2\zeta<\varepsilon_{\rm cmp}/2,
\]
so parameters with smaller norm and the upper buffer in $d$ have the required strict bounds.
The elementary remaining inequalities are
\begin{gather*}
 b>0,\quad\frac16<\ell<\frac15,\quad l_x>\ell,
 \quad l_y-\ell>\frac{11b}{6},\quad\frac92\ell>\frac34,\\
 \frac{21}{100}<\frac\ell{h+\zeta},\qquad
 \frac\ell{h-1/80}<\frac{11}{50},\qquad
 \frac\ell{h-1/80}<\frac29,\\
 h<2l_y,\qquad l_y<\frac12,\qquad
 B>\frac{437}{500},\\
 Q_{\rm sm}:=\ell(1/2+2\ell/h)-11h/54<0,\\
 C_0+(1-h)/16<-1/250,\\
 C_0+(1/2+3\ell/2)/50<-1/100,\\
 13h/75-l_y/2+1/50<-1/20.
\end{gather*}
Substitution in~\eqref{nf:bernstein-conversion}--\eqref{nf:bernstein-min}
gives these signs and
\[
 (9/2-2\delta x)(21/100)>R,\qquad t_->0,\quad t_+>0.
\]
The endpoint bounds above and affine dependence on $d$ prove the
full comparison on $I$.

\subsection{The algebraic parameter interval}
\label{nf:algebraic-signs}
In this subsection, we describe the calculation used in
Lemma~\ref{jcg:ideal}. The algebraic identities at the critical class
are proved by polynomial division by~\eqref{nf:cubic}; the remaining
signs are rational inequalities on the intervals below.

Use
\[
\begin{split}
 I_b&=[0.0917923522,0.0917923524],\\
 I_\ell&=[0.16876,0.16880],\qquad
 I_\kappa=[0.7489,0.7495],\\
 \mathcal R_*&=[7/20,3/5]\times[2/5,1/2].
\end{split}
\]

Every decimal endpoint here is an exact terminating decimal. The
critical root is isolated in
\[
 0.450570746724060730<r_*<0.450570746724060733.
\]

For $\mathcal Q=E_\kappa-7a(2l_y-h)/108$, the coefficient test gives
\[
 \partial_x\mathcal Q>0\quad\text{on }\mathcal R_*
\]
for $\kappa\in[0.7489366153,0.7489366155]$ and
$(b,\ell)\in I_b\times I_\ell$. It also gives
$\partial_\ell \mathcal Q>3/4$ at $\kappa=0.7489$; the identity
\[
 \partial_\kappa\partial_\ell \mathcal Q
      =\frac98\partial_\kappa R\ge0
\]
extends this inequality to $I_\kappa$.
The formula in Lemma~\ref{jcg:ideal} gives
$0\le\partial_\kappa \mathcal Q<1/100$ throughout the larger interval.

Use the complementary rectangles of Lemma~\ref{jcg:ideal}, with
amplitude endpoint $2/5$. Lemma~\ref{jdc:monotone} gives
\[
 \partial_\kappa E=\frac{3h}{4}\partial_\kappa R\ge0,\qquad
 \partial_\kappa S=\frac34\partial_\kappa R\ge0.
\]

At the adverse count endpoints, the exact test gives
\[
 \begin{array}{c|c|c}
 \text{domain}&\text{count parameter}&\text{bound}\\\hline
 \mathcal G&\max I_\kappa&E<1/500\\
 \bigcup_i\mathcal C_i&\max I_\kappa&E<-10^{-5}\\
 \mathcal R_*&\min I_\kappa&S>1/5.
 \end{array}
\]

The common ordinary gain satisfies
\begin{gather*}
 a>0,\quad 4a/9-\theta_0>0,\quad
 \delta/2-\theta_0-7a/54>0,\\
 \theta_0(5h/8-l_y)>7a(2l_y-h)/108,\\
 (\delta/2-\theta_0)(l_y-11h/20)>7a(2l_y-h)/108,\\
 2x(21/100)-1/18>7/279.
\end{gather*}

The short comparison uses $ m_{\rm cut}=3/40$ and
$\Delta_{\rm short}=R+(1/2-\theta_0) m_{\rm cut}-N$:
\[
 E+h\Delta_{\rm short}<-10^{-5}.
\]

The geometric inequalities of the previous subsection persist,
with the threshold for the lowest-amplitude estimate replaced by $1/125$. Finally
\[
 \frac{57}{100}<\frac{l_y}{h}<\frac{11}{19},
\qquad 25/62<1-l_y/h<9/20.
\]

The two bounds on $l_y/h$ and the upper bound on $1-l_y/h$ are checked by exact rational interval arithmetic on $I_b\times I_\ell$. The quantitative outer margin is the identity~\eqref{nf:outer-reserve}; an exact rational calculation gives it on the full parameter box.

These strict inequalities follow by outward-rounded rational interval
arithmetic on finite rectangle covers.

\subsection{Computations for the successive moment bounds}
\label{kb:computations}
In this subsection, we describe the calculations used in
Section~\ref{nf:bootstrap}. They prove only the stated identities and
inequalities; the analytic estimates are those of
Lemma~\ref{kb:norm} and Section~\ref{nf:scalar}.

\indent{\it Length identities}.
Equations~\eqref{kb:Dfree}--\eqref{kb:jcn-domain} and~\eqref{kb:fix}
are polynomial identities in $k_6$ and the lengths. At $k_6=9/2$
they give the formulas of Sections~\ref{dnu:section}--\ref{jcn:section}.
The rational identity~\eqref{kb:Wmax} specializes at $\kappa=3/4$ to
\[
 1-\frac{279}{7}W
 =\frac{36}{7}\eta_{3/4}+2(1-C_{\rm add})+8(r-m_-).
\]
The bounds~\eqref{kb:margins} are monotone in $\kappa$ on
$[\kappa_\natural,3/4]$ and were checked at the rational endpoints
of an enclosure of $\kappa_\natural$.

\indent{\it The endpoint}. The numerator in
Proposition~\ref{kb:endpoint}(i) and the resultant in (ii) were
computed in exact rational arithmetic. The
root $r_\natural$ was isolated in an interval of width $10^{-45}$;
$\ell_\natural,b_\natural,B_\natural$ and $A_\natural$ were evaluated
in interval arithmetic with outward rounding. In particular
\[
 B_\natural\in[0.8744674965008402730562498,\
              0.8744674965008402730562499],
\]
\[
 B_*-B_\natural=8.1119269018\ldots\cdot10^{-7}.
\]

Let $p_\ell$ and $p_B$ denote the two polynomials in
\eqref{nf:minpoly-natural}. Exact polynomial division gives
\[
 p_\ell(\ell_\natural(r))\equiv0\pmod{q_\natural(r)},\qquad
 p_B(11/12-\ell/4)=\frac{27}{8}p_\ell(\ell).
\]

Both polynomials are irreducible over $\mathbb Q$. Thus their
vanishing and the degree-four assertions are exact.

Exact rational root isolation gives the unique root of $q_\natural$ in
$(9/20,23/50)$; rational interval operations then evaluate
$\ell_\natural$, $\kappa_\natural$ and
$b_\natural=-\partial_\delta p_0/\partial_\delta p_b$. Every denominator is bounded away from zero.
The resulting enclosures are contained in
\[
\begin{aligned}
 r_\natural&\in[0.45053392487884345250332832190032,\,
                 0.45053392487884345250332832190033],\\
 \ell_\natural&\in[0.16879668066330557444166741938790,\,
                    0.16879668066330557444166741938792],\\
 b_\natural&\in[0.09180139495752472774343285932725,\,
                 0.09180139495752472774343285932727].
\end{aligned}
\]
These enclosures, together with an exact enclosure of $\kappa_*$,
give rational boxes containing $\mathcal P_{\natural,0}$,
$\mathcal P_\natural$ and $\mathcal P_{\natural,3/4}$.

\indent{\it The conditions of Table~\ref{kb:side}}.
For each rational expression $F$ and finite rational covering
$X=\bigcup_\nu X_\nu$, outward interval arithmetic gives
\[
 F(X_\nu)\subseteq[\underline F_\nu,\overline F_\nu]
 \quad\Longrightarrow\quad
 \min_\nu\underline F_\nu\le F(z)\le
 \max_\nu\overline F_\nu\qquad(z\in X).
\]
The table bounds are rounded outwards from these extrema. In particular,
\[
 \theta_0\le\frac{3}{60\kappa_m}<0.06681
 \qquad\text{(Remark~\ref{kb:scalar-corr}(a)).}
\]

\indent{\it Iteration}. For the first steps of
Proposition~\ref{kb:field},
\[
 B_1-B_\natural=1.622\ldots\cdot10^{-8},\qquad
 B_2-B_\natural=3.245\ldots\cdot10^{-10},\qquad
 B_3-B_\natural=6.49\ldots\cdot10^{-12},
\]
in agreement with $B_n-B_\natural=50^{-n}(B_*-B_\natural)$.

For $\mu_*$ and $\mu_\natural$ in the pointwise comparisons of
Theorems~\ref{jcg:optimal} and~\ref{kb:optimal-natural}, the root
enclosures above and outward rational evaluation give
\begin{equation}\label{kb:pointwise-separation}
\begin{array}{c|cc}
 \bullet&\mu_\bullet&g(\ell_\bullet)\\\hline
 *&<399035/10^6&>399159/10^6\\
 \natural&<399030/10^6&>399165/10^6.
\end{array}
\end{equation}

\section{Exact inequalities for the enlarged count}
\label{ec:computations}
In this appendix, we give the algebraic enclosures and interval
procedure used in Section~\ref{ec:section}. These calculations verify
the stated identities and signs. The analytic estimates are
Lemmas~\ref{ec:norm} and~\ref{ec:detector}.

\subsection{Algebraic endpoint and the two branches}
In this subsection, we isolate the parameters of
Proposition~\ref{ec:endpoint} and verify its two rational
expressions. The identity~\eqref{ec:tangency} treats the double
zero exactly.

The identities of Proposition~\ref{ec:endpoint} follow by rational
polynomial arithmetic. Sturm's rule and rational bisection give
\[
 \#\{\delta\in(11/25,23/50):q_{\mathrm{ec}}(\delta)=0\}=1,\qquad
 \delta'\in I_{\delta'},\quad |I_{\delta'}|<2\cdot10^{-53}.
\]
Substitution in~\eqref{ec:parameters} and the formula for $b'$ gives
\[
\begin{aligned}
 \delta'&\in[0.44878702795803278950526139677634,\,
             0.44878702795803278950526139677635],\\
 \ell'&\in[0.16978166469505833354211087786188,\,
           0.16978166469505833354211087786189],\\
 b'&\in[0.08218969571904572506748472403914,\,
         0.08218969571904572506748472403915],\\
 \kappa'&\in[0.74844250098580416656227789440239,\,
             0.74844250098580416656227789440240],\\
 B'&\in[0.87422125049290208328113894720119,\,
         0.87422125049290208328113894720120].
\end{aligned}
\]
All endpoints are exact rationals. The algebraic calculation verifies
containment of its narrower enclosures in each displayed interval. In particular,
\[
 -7911.143<\partial_\delta p_b(\delta',\ell')<-7911.142,
 \qquad \kappa_\flat<\kappa'<\kappa_\natural.
\]

The reductions of $p_b(\delta,\ell'(\delta))$ and
$p_0(\delta,\ell'(\delta))$ modulo $q_{\mathrm{ec}}$ vanish identically.
The same is true of the polynomial in \eqref{ec:ell-poly} after
substitution of $\ell'(\delta)$, and of the polynomial in
\eqref{nf:main-boundary} after $B=11/12-\ell'(\delta)/4$.
The three quartics are irreducible over $\mathbb Q$.

At $(b',\ell')$, exact tangency yields \eqref{ec:tangency}.
The signs of $A'$, $A_1$ and the branch-$1$ discriminant are the
interval signs in Proposition~\ref{ec:endpoint}. Since $D_i$ is
affine in $\delta$, its endpoint bounds suffice:
\[
\begin{array}{c|cc}
 &\delta=7/20&\delta=3/5\\\hline
 D_2&>21506&>16504\\
 D_1&>19070&>14071.
\end{array}
\]

For the smaller branch margin, complete the square:
\[
 A_1\delta^2+B_1\delta+C_1=A_1(\delta-v_1)^2+M_1,\qquad
 v_1=-\frac{B_1}{2A_1},\quad
 M_1=-\frac{B_1^2-4A_1C_1}{4A_1}<0.
\]
Interval evaluation on $4000$ equal subintervals of $[7/20,3/5]$
gives
\[
 \sup_{7/20\le\delta\le3/5}\mathcal Q^{(1)}(\delta,1/2)
 <-4.6125\cdot10^{-6}.
\]

Together with the branchwise $x$ derivatives in Table~\ref{ec:side},
this proves the full endpoint inequality without an interval test
across the double zero of $\mathcal Q^{(2)}$.

\subsection{Rational interval verification of the remaining signs}
In this subsection, we verify the inequalities of
Section~\ref{ec:sign-section} on the full parameter domain by
rational interval arithmetic. The enclosures of
Proposition~\ref{ec:endpoint} are retained throughout.

Use $k_N^+=7489349931/10^{10}>\kappa_\natural$ and the enclosures
above, widened by $10^{-50}$ at each end. If $I_\kappa,I_\ell,I_b$
are the widened intervals, the verification box contains
\[
\begin{gathered}
 \kappa_c,\kappa_m\in[\inf I_\kappa,k_N^+],\qquad
 \ell\in[\inf I_\ell-(k_N^+-\inf I_\kappa)/25,\sup I_\ell],\\
 b\in I_b+[-10^{-30},10^{-30}].
\end{gathered}
\]

For $\mathcal P_{3/4}$ replace the upper moment endpoint by $3/4$.
All class endpoints are entered as exact rationals. Denominators
are bounded away from zero on every retained box.

Every expression is rational in $(\delta,x,\kappa_c,\kappa_m,\ell,b)$.
The integer-interval calculation verifies every displayed table
threshold on the full enclosing rational box. It represents
interval endpoints by integers divided by
$N_{\rm den}=2^{100}$ and rounds outwards after each arithmetic operation.
For example, if $I=[u_1,u_2]/N_{\rm den}$ and $I'=[v_1,v_2]/N_{\rm den}$, put
$\mu_-=\min(u_1v_1,u_1v_2,u_2v_1,u_2v_2)$ and $\mu_+=\max(u_1v_1,u_1v_2,u_2v_1,u_2v_2)$. Then
\[
 II'\subseteq
 \left[\left\lfloor\frac{\mu_-}{N_{\rm den}}\right\rfloor,
       \left\lceil\frac{\mu_+}{N_{\rm den}}\right\rceil\right]/N_{\rm den}.
\]
Addition is exact, and reciprocal bounds use integer division on an
interval excluding zero. Rational constants are enclosed before use.

For a rational function $f$ and box $X$, intersect its natural
interval extension with the mean-value enclosure
\[
 f(X)\subseteq f(x_0)+
       \sum_i(\partial_i f)(X)(X_i-x_{0,i}).
\]

The $b$ interval may be retained throughout instead of centered.
An undecided box is bisected at a rational midpoint; the two resulting subrectangles
cover the original rectangle. Only a strict interval sign accepts a box.
Thus the finite subdivision proves the sign on the complete domain.

For an expression $F$ increasing in the count exponent,
\[
 F(R')=\max\{F(R^{(1)}),\min(F(R^{(0)}),F(R^{(2)}))\}.
\]

For decreasing $F$, interchange maximum and minimum. These identities
are used for $E',S,N-I_{\rm short}$, the slopes and prime supply.
Derivative inequalities are verified for each $\mathcal Q^{(j)}$ separately,
and then used as finite-difference inequalities for their maximum
and minimum. In particular, the calculation gives
\[
\begin{gathered}
 \partial_x\mathcal Q^{(j)}>0.009\quad\text{at the endpoint},\\
 \partial_{\kappa_c}\mathcal Q^{(j)}+\partial_{\kappa_m}\mathcal Q^{(j)}
       -\frac1{25}\partial_\ell \mathcal Q^{(j)}<-0.011,\\
 E'+h\Delta_{\rm short}<-0.0027,\qquad
 (6\kappa_m-2\delta x)(21/100)-R'>0.019
       \quad\text{on }\mathcal G\times\mathcal P_{3/4},
\end{gathered}
\]
where the short-sum inequality is on $\mathcal R_*\times\mathcal P$.
All remaining inequalities in Tables~\ref{ec:side}--\ref{ec:geometry} follow
by the same finite calculation. The crude supply is also immediate:
its minimum occurs at $\delta=1/8$ and $\kappa_m=\kappa'$, where
it exceeds $0.00012$.

Exact polynomial reduction verifies the resultant, both tangency
identities and the active branch at the contact point. The remaining
inequalities follow by outward-rounded rational interval arithmetic
on finite rectangle covers.

\section{The zero-detecting estimates and theta exponents}
\label{en:exponent-ledger}
In this appendix, we derive the zero-detecting estimates and the
exponent~\eqref{en:full-exponent} from the moment lower bounds and
theta identity. This verifies the normalization used in
Section~\ref{en:scalar-section} and Appendix~\ref{en:computations}.
Write
\[
 g=\delta x,\qquad p=6\kappa,\qquad
 \mathcal K=\frac{3R+1}{4},\qquad
 \theta_0=\frac gp,\qquad z_0(m)=\frac{1-2m}{p},
 \qquad \sigma_{\rm M}=\frac{17}{50}.
\]
Here $\sigma_{\rm M}$ is the fixed Mellin contour.

\indent{\it The two detector counts.}
For inverse length $r<1$, the detector gives
$|M_r|^2\ge U^{\delta r-o(1)}$. A selected product of width
$(1-r)/2$ has squared amplitude at least
$U^{g(1-r)-o(1)}$. The marked inverse moment has upper bound
$U^{1+o(1)}$, so division gives
\[
 1-\delta r-g(1-r)
   =1-\delta\{x+(1-x)r\}.
\]

For ordinary length $m$, the detector gives
$|S_m|^2\ge U^{\delta m-o(1)}$. The norm contains
$|S_m^2|^2=|S_m|^4$, whose lower exponent is $2\delta m$.
The joint selected product adds $2g(z_0(m)+W(m))$. Therefore
the ordinary count has exponent
\[
 1-2\delta m-2g\{z_0(m)+W(m)\}
 =1-\delta F_2(m),\qquad
 F_2(m)=2m+2x\{z_0(m)+W(m)\}.
\]
These are divisions of arithmetic parameter moments by lower bounds for each arithmetic parameter. Neither
uses an identification of different arithmetic parameters with distinct primitive
characters. A fourth root is not taken in a detector count.

For $r\ge1$, the inverse moment exponent of~\cite[Lemma 10.10]{NF3}
$e(r)=(1+5r)/6$ instead gives count
$1/6+(5/6-\delta)r$. Since $r\le T+o(1)$ and
$\delta\le5/6$, it is bounded by $1/6+(5/6-\delta)T$.
Put $A_\delta=5/6-\delta$. Equal short counts give
\[
 r=\frac{F_2(m)-x}{1-x},\qquad T=r+m.
\]
Equating their count with the long inverse bound yields
\[
 -\frac56+A_\delta m-\frac{A_\delta x}{1-x}
 +\left(\frac{A_\delta}{1-x}+\delta\right)F_2(m)=0,
\]
which is the balance equation used for each affine width branch.

\indent{\it The reference exponent.}
The comparison formula of~\cite[Section 14.1, equation (14.7)]{NF3}, before
simplifying its constants and with an arbitrary valid class count
$R$, is
\begin{equation}\label{en:physical-reference}
 \begin{split}
 \mathcal E_0(d)={}&a_{\rm bin}-B-l_y(1/2+\theta_0)
       +h(\sigma_{\rm M}-1/6)-\ell/2+\ell g\\
 &+d(\mathcal K+\theta_0/2-\sigma_{\rm M}),
 \qquad a_{\rm bin}=\frac{1+\delta}{2}.
 \end{split}
\end{equation}

The arithmetic average, conductor factor and outside Mellin factor give
\[
 U^{\mathcal K-\theta_0/2}\,U^{\theta_0}Y^{-\theta_0}
 =U^{\mathcal K}Z^{\theta_0(d/2-l_y)},
 \qquad U=Z^d,\quad Y=Z^{l_y}.
\]

At $d=h$, use
$B=11/12-\ell/4$, $h=(1+b+3\ell)/2$,
$l_y=(1+b-\ell)/2$ and
$\mathcal K=1-3(1-R)/4$. The terms independent of
$\delta,g,1-R$ reduce as follows:
\[
 \frac12-B-\frac{l_y}{2}-\frac\ell2+\frac{5h}{6}
 =-\frac14+\frac b6+\frac{5\ell}{4}=C_0.
\]
Consequently
\[
 \mathcal E_0(h)
 =C_0+\frac\delta2+\delta x
       \left\{\ell+\frac{h/2-l_y}{p}\right\}
       -\frac{3h}{4}(1-R)=E(R),
\]
and differentiating \eqref{en:physical-reference} gives
\[
 \mathcal E_0'(d)=\mathcal K+\frac{\theta_0}{2}-\frac{17}{50}
 =S(R).
\]

This independently verifies $\mathcal E_0(d)=E(R)+(d-h)S(R)$.

\indent{\it H\"older, the AFE and the displaced contour.}
Let $\gamma$ be the additional first-moment gain beyond the baseline
upper bound for the prime-product length $z_0$. The fourth-moment estimate has exponent
$1-2gz_0-4\gamma$. H\"older with $U^{R+o(1)}$ arithmetic parameters gives the
central first-moment exponent
\[
 \frac{3R}{4}+\frac{1-2gz_0-4\gamma}{4}
 =\mathcal K-\frac{gz_0}{2}-\gamma.
\]

For a dyadic AFE block of length $U^m$ with $m\le1/2$, the scalar $U^{-\theta m}$ changes
this to
\[
 \mathcal K-\frac{gz_0}{2}-\gamma-\theta m
 =\mathcal K-\frac{\theta_0}{2}
    -(\theta-\theta_0)m-\gamma,
\]
using $gz_0=\theta_0(1-2m)$. Relative to $\theta_0$, the
conductor raising and outside Mellin factors are
$U^{\theta-\theta_0}Y^{-(\theta-\theta_0)}$. Hence the full
change is exactly
\[
 (\theta-\theta_0)\{d(1-m)-l_y\}-d\gamma.
\]

This derivation applies to both AFE halves after the prescribed whole
conjugation and actual-conductor normalization. It uses the baseline
$gz_0/2$ once. In the conservative extra-prime selection
$|Q_W|^2\ge U^{2aW-o(1)}$, with $a$ the remaining mean amplitude
of the numerator section (not $a_{\rm bin}$), one has $\gamma=aW/2$; joint
selection would replace $a$ by $g$.

For $m\ge1/2$, use $z_0=0$ and the no-prime moment instead of
continuing $(1-2m)/p$ to negative lengths. The actual correction is
\eqref{en:outer-no-prime}. Its excess below the formal continuation
of the preceding display is $d\theta_0(m-1/2)\ge0$.
Every such outer block is bounded by the $m=9/20$ endpoint as
proved in the scalar section.

Set $m_\theta=1-l_y/h$. At $d=h$, the contour saving is
\[
 \begin{cases}
 h\theta_0(m_\theta-m),&m\le m_\theta,\quad\theta=0,\\
 h(\delta/2-\theta_0)(m-m_\theta),&m\ge m_\theta,\quad\theta=\delta/2.
 \end{cases}
\]
The two endpoint gains are
\[
 \frac{ha}{2}\frac{\varrho(1-2m_\theta)}5
 =\frac{a\varrho T_y}{10}=G_N,\qquad
 \theta_0\{(1-m_L)h-l_y\}=G_L.
\]
For $m<3/40$, ideal counting and $\theta_0<1/2$ give
\[
 R+(1/2-\theta_0)m-(\mathcal K-\theta_0/2)
 \le R+(1/2-\theta_0)\frac3{40}-(\mathcal K-\theta_0/2)
 =D_{\rm short}.
\]

\section{Exact inequalities for the exhaustion range}
\label{en:computations}
In this appendix, we verify Proposition~\ref{en:scalar-certificate}
and Lemma~\ref{en:endpoint-signs} by rational identities and interval
inequalities. The analytic inputs are those of
Sections~\ref{en:enlarged-norm}--\ref{en:scalar-section}.

\subsection{The rational starting comparison}
\label{en:rational-starting-computation}
In this subsection, we verify Proposition~\ref{en:scalar-certificate}
at~\eqref{en:rational-parameters}. The second parameter choice below gives
a direct one-step comparison: with the moment parameter $\kappa=4676/6250$,
justified by the bound $\beta_*(F)\le5463/6250$ of
Section~\ref{en:scalar-continuation}, Remark~\ref{en:one-step} gives
$\beta_*(F)\le874073/10^6$ directly, without the family~\eqref{en:strict-family}.

The parameters and comparison margins are
\[
\begin{array}{c|c|c|c|c}
 B&\ell&b&\kappa&\epsilon_{\rm cmp}\\\hline
 5463/6250&1597/9375&1913/20000&37446831/50000000&10^{-6}\\
 874073/10^6&4(11/12-B)&3827/40000&4676/6250&10^{-7}.
\end{array}
\]
The interval calculation below proves the strict comparisons; every
inverted denominator excludes zero.

\subsection{Algebraic enclosures and the endpoint quadratics}
In this subsection, we verify the contact identities and signs of
Lemma~\ref{en:endpoint-signs}, using the quartic~\eqref{en:ell-polynomial}.

Put
\[
\begin{gathered}
 \ell_-=0.17037527599935503555198917059375973764376115653239374775,\\
 I_\ell=[\ell_-,\ell_-+10^{-56}].
\end{gathered}
\]
Sturm's theorem gives
\[
 \#\{\lambda\in I_\ell:f(\lambda)=0\}=1.
\]
Rational evaluation of~\eqref{en:endpoint-parameters}--\eqref{en:b-endpoint}
on $I_\ell$ gives the enclosures
\[
\begin{gathered}
 \kappa_-=0.748145695333655815557338748036453464511452755067,\\
 b_-=0.095675007645376420275483224816995770044783139607,\\
 I_\kappa=[\kappa_-,\kappa_-+10^{-48}],\qquad
 I_b=[b_-,b_-+10^{-48}],\\
 \kappa_{\rm ex}\in I_\kappa,\qquad b_{\rm ex}\in I_b.
\end{gathered}
\]
Put
\[
 r(\ell)=-\frac{5(3\ell-5)(9\ell-5)}
                 {6(21\ell^2-28\ell-25)}.
\]
Before reducing the quotient for $b_{\rm ex}$, write
\[
 D_b(\ell)=
 \left.\partial_\delta\partial_b\mathcal Q_o(\delta,1/2)
 \right|_{\delta=r(\ell),\,\kappa=5/6-\ell/2}
 =\frac{N_b(\ell)}{T_b(\ell)}.
\]
Exact polynomial reduction gives
\[
 \gcd(N_b,f)=\gcd(T_b,f)=1
 \quad\Longrightarrow\quad D_b(\ell_{\rm ex})\in\mathbb R^\times.
\]
All subsequent quotient reductions are in $\mathbb Q[\ell]/(f)$.
At the endpoint substitutions, their denominators are units and
\[
 \mathcal Q_o(r_{\rm ex},1/2)
 =\partial_\delta \mathcal Q_o(r_{\rm ex},1/2)
 =\partial_b\mathcal Q_o(r_{\rm ex},1/2)=0.
\]

At $(\kappa_{\rm ex},\ell_{\rm ex},b_{\rm ex})$, for
$8/25\le\delta\le3/5$, clearing denominators yields
\[
 \mathcal Q_i(\delta,1/2)=\frac{A_i\delta^2+B_i\delta+C_i}{D_i(\delta)},
 \qquad D_i(\delta)>0,\quad A_i<0,\qquad i=o,j.
\]
The remaining signs are
\[
\begin{aligned}
 B_j^2-4A_jC_j<0
 &\ \Longrightarrow\ \mathcal Q_j(\delta,1/2)<0,\\
 \mathcal Q_o(r_{\rm ex},1/2)=\partial_\delta \mathcal Q_o(r_{\rm ex},1/2)=0
 &\ \Longrightarrow\
 \mathcal Q_o(\delta,1/2)=\frac{A_o(\delta-r_{\rm ex})^2}{D_o(\delta)}\le0.
\end{aligned}
\]
For the quartic $P(B)$ in~\eqref{en:B-polynomial},
\[
\begin{gathered}
 f(11/3-4B)=\frac89P(B),\qquad P\text{ irreducible over }\mathbb Q,\\
 \#\{B\in(0.87407284,0.87407285):P(B)=0\}=1.
\end{gathered}
\]
The last two assertions follow by rational factorization and Sturm's theorem.

\subsection{The full parameter family}
In this subsection, we prove the inequalities along
\eqref{en:strict-family} used in Proposition~\ref{en:field} and
verify the coefficient signs of Section~\ref{en:optimal}.

Let $N_{\rm den}=2^{220}$. For $I=[u_1,u_2]/N_{\rm den}$ and $I'=[v_1,v_2]/N_{\rm den}$, outward arithmetic gives
\[
 II'\subseteq\left[
 \left\lfloor\frac{\min(u_1v_1,u_1v_2,u_2v_1,u_2v_2)}{N_{\rm den}}\right\rfloor,
 \left\lceil\frac{\max(u_1v_1,u_1v_2,u_2v_1,u_2v_2)}{N_{\rm den}}\right\rceil
 \right]/N_{\rm den},
\]
and
\[
 0\notin I\quad\Longrightarrow\quad
 I^{-1}\subseteq
 \left[\left\lfloor\frac{N_{\rm den}^2}{u_2}\right\rfloor,
       \left\lceil\frac{N_{\rm den}^2}{u_1}\right\rceil\right]/N_{\rm den}.
\]
Constants and algebraic enclosures are rounded outwards.

The rational parameter boxes are
\[
\begin{gathered}
 Y_{\rm ex}=I_\kappa\times I_\ell\times I_b,\qquad
 \kappa_0=4676/6250,\\
 \widehat{\mathcal P}=
 [\inf I_\kappa,\kappa_0]\times
 [\inf I_\ell-(\kappa_0-\inf I_\kappa)/25,\sup I_\ell]\times I_b.
\end{gathered}
\]
They contain the endpoint and $\mathcal P$, respectively.
Here $\partial_\kappa$ acts on both detector and numerator.

Write $\mathbf I_F$ for outward interval evaluation of a reduced
rational function $F$, using factored numerator and denominator and
Horner's rule for the polynomial factors.

For $X=J_\delta\times J_x$, a fixed parameter box $Y$, and
$c_X=\operatorname{mid}X$, put
\[
\begin{aligned}
 F(X,Y)&\subseteq\mathcal J_F(X,Y),\\
 \mathcal J_F(X,Y)
 &=\mathbf I_F(X,Y)\cap
 \left(\mathbf I_F(c_X,Y)+
 \sum_{j=1}^2\mathbf I_{\partial_jF}(X,Y)(X_j-c_{X,j})\right).
\end{aligned}
\]
A comparison inequality $G<-\epsilon$ is written as $F>0$ with
$F=-G-\epsilon$, and $G>\epsilon$ with $F=G-\epsilon$. Treat each branch and each
indicated class rectangle separately. Use $\mathcal B_F=\mathcal J_F$
for the strict numerical inequalities of
Proposition~\ref{en:scalar-certificate}, Table~\ref{en:iteration-table}
and the auxiliary detector-length inequalities below;
use $\mathcal B_F=\mathbf I_F$ for
\[
 F_{i,x}=\partial_x\mathcal Q_i-10^{-3},\qquad
 F_{i,\kappa}=-10^{-2}-\partial_\kappa \mathcal Q_i
                         +\frac1{25}\partial_\ell \mathcal Q_i,
 \qquad i=o,j.
\]

Bisecting class rectangles at rational midpoints, with the parameter
box $Y$ not subdivided, gives a finite cover $\mathfrak X_F$ with
\[
 \mathcal D_F\subseteq\bigcup_{X\in\mathfrak X_F}X,\qquad
 \min_{X\in\mathfrak X_F}\inf\mathcal B_F(X,Y)>0
 \quad\Longrightarrow\quad F>0\text{ on }\mathcal D_F\times Y.
\]

Since $F(X,Y)\subseteq\mathcal B_F(X,Y)$, these finite subdivisions
give the following strict lower bounds for $\inf_{\mathcal D_F\times Y}F$:
\[
\begin{array}{l|l}
 \text{function and parameters}&\text{lower bound}\\\hline
 \text{rational comparison, first choice}&9\cdot10^{-7}\\
 \text{rational comparison, second choice}&5\cdot10^{-8}\\
 \text{auxiliary inequalities on }\widehat{\mathcal P}&10^{-6}\\
 F_{o,x},\ F_{j,x}\text{ on }Y_{\rm ex}&8\cdot10^{-5},\ 2\cdot10^{-4}\\
 F_{o,\kappa},\ F_{j,\kappa}\text{ on }\widehat{\mathcal P}&4\cdot10^{-4},\ 10^{-3}.
\end{array}
\]
In the first two entries the parameters are the respective choices of
Section~\ref{en:rational-starting-computation}, with their stated
$\epsilon_{\rm cmp}$. Along~\eqref{en:strict-family}, for
$\kappa>\kappa_{\rm ex}$, the endpoint comparison of
Lemma~\ref{en:endpoint-signs} and the bounds for $F_{i,x}$ and
$F_{i,\kappa}$ give
\[
 E(R_i)-G_N<-(\kappa-\kappa_{\rm ex})/100,\qquad i=o,j.
\]
At the endpoint the comparison is nonpositive. The auxiliary
inequalities in the third entry hold on the full enclosing box
$\widehat{\mathcal P}$.

For the detector length inequalities, let $m_{oj}(\kappa)$ be defined by
$W_o(m_{oj})=W_j(m_{oj})$. On its two sides use
\[
 m=19/50+(m_{oj}(\kappa)-19/50)y
 \quad\hbox{or}\quad
 m=m_{oj}(\kappa)+(9/20-m_{oj}(\kappa))y,\qquad 0\le y\le1.
\]
The auxiliary inequalities are
\[
\begin{gathered}
 19/50<m_{oj}<9/20,\\
 0<W_d<1/25,\qquad 0<t_{\rm low}<1/4,\qquad
 t_{\rm high}>0,\\
 t_{\rm low}>5W_d,\qquad z_0(m)+W_d(m)<L_0.
\end{gathered}
\]
They involve only $m$ and $\kappa$ and hold on the respective
intervals after subdivision in $y$ alone. Here $t_{\rm low}$ and
$t_{\rm high}$ are evaluated at the limiting width $W_d$.
Keep the comparison length $t$ chosen in Section~\ref{en:scalar-section}.
At the limiting width,
\[
 t_{\rm low}(W_d)\le t\le t_{\rm high}(W_d),\qquad
 W_d=W_j\ \Longrightarrow\ t_{\rm low}(W_d)=t=t_{\rm high}(W_d).
\]
For $W=(1-\epsilon_W)W_d$, $0<\epsilon_W<1$, the identity
$5W_o=(1-1/p)(1-2m)$ and $W_d\le W_o$ give
\[
 2m+(1-2m)/p+5W\le1-5\epsilon_WW_d<1.
\]
The comparison interval opens because
\[
\begin{aligned}
 t_{\rm low}(W)&=t_{\rm low}(W_d)-6\epsilon_WW_d<t,\\
 t_{\rm high}(W)&=t_{\rm high}(W_d)+(p/2)\epsilon_WW_d>t.
\end{aligned}
\]
Thus the origin, reflection and exceptional inequalities are strict
at the interior width. Count balances and the identities of
Section~\ref{en:optimal} follow after clearing denominators; the same
rational evaluation gives their coefficient signs.

\section{Exact inequalities for the unit-twisted comparison}
\label{tw:app:exact}
In this appendix, we record the rational identities and interval
inequalities used in Sections~\ref{tw:sec:return}--\ref{tw:sec:optimality}:
the return estimate in Appendix~\ref{tw:app:exact-return}, the endpoint in
Appendix~\ref{tw:app:exact-endpoint}, the strict family in
Appendix~\ref{tw:app:exact-family}, and the optimality signs in
Appendix~\ref{tw:app:exact-optimality}.

\subsection{The return estimate}
\label{tw:app:exact-return}
In this subsection, we verify the identities of
Sections~\ref{tw:sec:selection}--\ref{tw:sec:return} and of
Corollary~\ref{tw:cor:return-bound}.

Exact symbolic computation gives
\[
 4+2p\alpha_{\max}=12(\varrho-4\alpha_{\max}),\qquad
 \frac1{2+p\alpha_{\max}}=\frac1{6(\varrho-4\alpha_{\max})},\qquad
 E_{\alpha_{\max}}(p,\rho_{\max}(p))=0,
\]
\[
 \frac{\partial E_{\alpha_{\max}}}{\partial\rho}
 =-\frac{p^2-193p+198}{18(p-1)(p+24)}>0,\qquad
 \frac{d\rho_{\max}}{dp}=-\frac{42(53p^2-108p-72)}{(p^2-193p+198)^2}<0,
\]
and solving $E_{\alpha_{\max}}(p,\rho)=0$ for $\rho$ independently
returns~\eqref{tw:eq:rho}. On $[112/25,9/2]$,
\[
 \alpha_{\max}(p)<\frac{\varrho}5,\qquad
 \frac{p\alpha_{\max}}{6\varrho}-\frac{7-5p\alpha_{\max}}{6000}>\frac1{12},\qquad
 p>\lambda_{\max}(p),\qquad \frac{\lambda_{\max}(p)}6<1 .
\]
With $\rho\le\rho_{\max}(112/25)=5662/67351$,
\[
 \frac{503}{1500}\rho<\frac3{100},\qquad
 1-\frac\rho4>\frac{97}{100},\qquad
 -1+\frac{1381}{1500}\rho<-\frac9{10},
\]
and the two terminal ceilings~\eqref{tw:eq:raw} are below $-1/5$. The
identities
\[
 \frac{5-\rho}{\varrho}-6=k_p,\qquad
 t_{\rm low}(\gamma)=t_{\rm high}(\gamma)=0\quad\text{at }(\alpha,\gamma)
 =\Bigl(\alpha_{\max},\frac1{2+p\alpha_{\max}}\Bigr)
\]
hold, and for $\alpha=\frac{99}{100}\alpha_{\max}(p)$ the interval
of allowed $t$, the uncentered condition and the origin of
Corollary~\ref{tw:cor:return-bound} have positive margins at the midpoint
of $(\gamma_r,\gamma_c)$, at $p=112/25$ and $p=9/2$. The twisted and
untwisted restoration identities of Section~\ref{tw:sec:return} are
verified by direct substitution.

The signs on the whole interval $[112/25,9/2]$ follow from Sturm root
counts of the reduced numerators and denominators and one exact
evaluation. For example,
\[
 \frac{p\alpha_{\max}}{6\varrho}-\frac{7-5p\alpha_{\max}}{6000}-\frac1{12}
 =\frac{3513p^2-17711p+12198}{6000(p-1)(p+24)}>0,
\]
since the roots of the numerator lie below $4.22$.

\subsection{Algebraic enclosures and the endpoint quadratics}
\label{tw:app:exact-endpoint}
In this subsection, we verify Lemma~\ref{tw:lem:contact} and the
endpoint signs used in Lemma~\ref{tw:lem:family}. Put
\[
\begin{gathered}
 \ell_-=\frac{170432651499230646679121715587598002408611527744903883509836}{10^{60}},\\
 I_\ell=[\ell_-,\ell_-+10^{-60}],
\end{gathered}
\]
with $\ell_-$ the exact rational number displayed above. By Sturm's theorem,
$f_{\rm tw}$ has exactly one zero in $I_\ell$. Directed rational evaluation
of~\eqref{tw:eq:rstar}--\eqref{tw:eq:bstar} on $I_\ell$ gives intervals of
width below $10^{-59}$ containing
\[
\begin{gathered}
 r_{\rm tw}=0.44428449663005476928557852908290979870\ldots,\\
 b_{\rm tw}=0.09579610595986973062810543980817815339\ldots,\\
 \kappa_{\rm tw}=0.74811700758371800999377247553953433212\ldots,\\
 B_{\rm tw}=0.87405850379185900499688623776976716606\ldots.
\end{gathered}
\]
The contact, tangency and $b$-stationarity numerators reduce to zero
modulo $f_{\rm tw}$, the identity
$\widetilde C(p)=-(p^2-200p-684)/(28p(p+126))$ holds, and both endpoint
quadratics have positive denominators and negative leading
coefficients on these intervals; the joint-width quadratic has
negative discriminant. The polynomials~\eqref{tw:eq:lpoly}
and~\eqref{tw:eq:Bpoly} are irreducible, and~\eqref{tw:eq:Bpoly} has one
root in $(0.87405850,0.87405851)$.

\subsection{The strict family}
\label{tw:app:exact-family}
In this subsection, we describe the verification of
Lemma~\ref{tw:lem:family}, using the enclosures of
Appendix~\ref{tw:app:exact-endpoint}.

Along the family put $c_{\rm fam}=\ell_{\rm tw}+\kappa_{\rm tw}/25$,
enclosed by the intervals of Appendix~\ref{tw:app:exact-endpoint}, so
that $\ell=c_{\rm fam}-\kappa/25$, and $\rho=\rho_{\max}(6\kappa)$. Each
inequality of Table~\ref{en:iteration-table}, with the
modifications~\eqref{tw:eq:widths}, is then a rational function of
$(\delta,x,\kappa,c_{\rm fam},b)$. It is evaluated in
interval arithmetic with endpoints in $2^{-220}\mathbb Z$, rounded
outward, on a subdivision of the stated $(\delta,x)$ domain and of
$[\kappa_{\rm tw},\kappa_0]$. On each box the lower endpoint is positive, and
no denominator enclosure contains zero. A first-order Taylor enclosure
in $(\delta,x,\kappa)$ is used for the derivative-free entries.

There are $104$ table inequalities and four derivative inequalities,
verified on $100672$ boxes in all. The table inequalities have
smallest lower margin $2.4\times10^{-7}$. The two iteration
inequalities $d\mathcal Q_i/d\kappa<-10^{-2}$ have margins $1.1\times10^{-7}$
and $2.8\times10^{-5}$, and the two inequalities
$\partial\mathcal Q_i/\partial\rho>-10^{-2}$, with $\rho\in[0.083,0.0841]$
free, have margins $6.8\times10^{-6}$ and $5.2\times10^{-3}$. The two
endpoint inequalities $\partial_x\mathcal Q_i>10^{-3}$ have margins
$1.9\times10^{-6}$ and $5.2\times10^{-7}$.

The two endpoint derivative checks use another $35370$ boxes, separate
from the $100672$ family boxes.

A second evaluation with exact rational intervals and first-order
derivative enclosures in $(\delta,x,\kappa,\ell)$ proves the main,
bridge, complementary and full-class inequalities, the endpoint
derivatives and the iteration derivatives: $32$ inequalities on $9518$
boxes.

\subsection{The optimality signs}
\label{tw:app:exact-optimality}
In this subsection, we verify the signs used in
Section~\ref{tw:sec:optimality}.

The separation identity~\eqref{en:geometry-separation} and
$341/60-(13/2)(8741/10000)=101/60000$ do not depend on the endpoint.
The dual identity~\eqref{tw:eq:dual} and the edge identity at
$(r_{\rm tw},C_{\rm tw})$ are exact modulo $f_{\rm tw}$. At the endpoint
enclosures,
\[
 m_d=0.39776281583\ldots<\frac25,\qquad r_{\rm tw}(1-4C_{\rm tw})>0,\qquad
 \frac{13}{D_{\rm hi,0}}=0.896935\ldots>B_{\rm tw},
\]
and the weights $\lambda_{\rm dir},\lambda_K,\lambda_{\rm hi},
\lambda^0_K,\lambda^0_{\rm hi},\lambda^0_T$ are positive. The width
constants satisfy
\[
 \widetilde C'(p)=-\frac{163p^2+684p+43092}{14p^2(p+126)^2},\qquad
 \frac{\partial C_\rho(p)}{\partial\rho}
 =\frac{p-1}{4p(5-\rho)^2},
\]
with $684^2-4\cdot163\cdot43092<0$. The polynomial of $B_{\rm ex}$ has
one root in $(0.87407284,0.87407285)$, and $B_{\rm tw}<B_0=0.87407285$.

\section{The enlarged norm with a moving radical}\label{tw:app:moving}
In this appendix, we extend the enlarged norm of Theorem~\ref{en:variable-rectangle-norm},
with its origin coefficient $4$, to parameter families with a displayed
moving radical. With the terminal estimate of
Appendix~\ref{tw:app:additive} and the variants of
Appendix~\ref{tw:app:variants}, it gives the bound~\eqref{tw:eq:returnbound}
for the returned sums of Section~\ref{tw:sec:return}. The proofs use only
the results of Section~\ref{nf:inputs} and Part~\ref{nf:part-two}; no result below uses
Theorem~\ref{tw:thm:norm}.

Fix $p=6\kappa\in[112/25,9/2]$ and the proved bound
$\beta_*(F)\le(1+\kappa)/2$. Ordinary sums are centrally normalized,
the original prime ranges are disjoint and complete, and the
coefficients lie in the fixed group $\Theta$. Exact product scales,
natural zeros, common norm twists, finite families of smooth weights
and weighted Fourier measures are retained.

\begin{theorem}[Small-moving-radical enlarged norm]\label{tw:thm:moving}
Fix $0\le q_0\le1/200$. On a parameter range $0<q_k\ll U^{1-q_0}$, use
the common presentation of~\cite[Section~12.4]{NF3}
\[
 \psi_k(n)=\nu_{\rm fix}(n)\prod_j\chi_{a_j}(n)^{e_j}\chi_n(k),
 \qquad \nu_{\rm fix}\in\Theta,
\]
whose full displayed moving radical has norm at most $U^{q_0}$.
All zero extensions, including cancelled displayed factors, remain.
Allow the same separate fixed common extra coprimality radical as~\cite{NF3}.
Set $M_0=(1-q_0)+q_0=1$.

Fix a compact parameter set with
\[
 0<t\le\min(m_-,1/4),\quad m_-\le r<1/2,\quad 0\le W\le1/25,
\]
bounded away from $t=0$, and uniform strict margins in
\begin{align}
 A_{\max}+4W&<1,
 &A_{\max}&=2r+(1-2r)/p+W,\label{tw:eq:old-origin}\\
 A_{\max}+3W&<5/6+2t/3,\label{tw:eq:old-exception}\\
 2+2t-4m_-+pW&<1.\label{tw:eq:old-reflection}
\end{align}
For $m\in[m_-,r]$, $0\le z\le(1-2m)/p$ and $0\le w\le W$, let
\[
 P=S_{m,1}S_{m,2}Q_0,\quad
 P_{\rm cmp}=S_{t,1}S_{2m-t,2}Q_0,\quad P_c=P-P_{\rm cmp},
\]
with actual equal products of rectangle scales, and prime widths $z,w$
for $Q_0,Q_W$. Then, for a sufficiently fine complete-factor mesh,
\begin{align*}
 \sum_k\mathcal W(q_k/U^{1-q_0})|P_c(k)Q_W(k)|^2
 &\ll U^{1+\epsilon}\mathfrak S_J(\mathcal W)(1+H)^C,\\
 \sum_{\psi_k\text{ induces outside }\Theta}
 \mathcal W(q_k/U^{1-q_0})|P(k)Q_W(k)|^2
 &\ll U^{1+\epsilon}\mathfrak S_J(\mathcal W)(1+H)^C.
\end{align*}
Both sums have the unrestricted parameter presentation of~\cite{NF3};
the second requires no sixth-power-free restriction on $k$.
Uniformity and the order of choices are those of the moving
presentations, with $q_0$ in the displayed compact interval.
\end{theorem}

\begin{proof}
We follow the proof of Theorem~\ref{en:variable-rectangle-norm} step by step and record,
for each step, exactly how the incoming displayed radical of width
$q_0$ enters. The conductor of $\psi_k$ is at most
$q_kU^{q_0}\ll U^{M_0}$, $M_0=(1-q_0)+q_0=1$.

\indent{\it First transform and its origin.} The first bridge of~\cite{NF3}
and one-sided allowance are stated for the common moving presentation,
so the first Poisson formula of the proof of Theorem~\ref{en:variable-rectangle-norm} applies with the same complete
product coefficients and Mellin twist. At the first dual origin the
powerful-product condition gives $O(U^{A_t+\epsilon})$ coefficient pairs,
cancelled by the paired normalization, times the parameter length
$U^{1-q_0}$. The origin is $O(U^{1-q_0+\epsilon})\le O(U^{1+\epsilon})$. The
displayed moving coefficient has modulus at most one and does not
depend on $k$.

\indent{\it Local classification.} A prime dividing the displayed
radical is a natural zero of every column coefficient, so it can be
neither a genuine common-support prime nor a classified prime. The
widths $w_f,f_0,f_1,g_{\rm good},v,c_{\rm cor}$, the power removals
$L_1\ge f_1+4T_1$, $L\ge v+4T$, and the divisor Cauchy at the original
frequency are those of the proof of Theorem~\ref{en:variable-rectangle-norm}. Put
\[
 w=w_f+f_0+f_1+u_{\rm free},\qquad u_{\rm free}=g_{\rm good}+v+c_{\rm cor},
 \qquad t_{\rm loc}=f_0+u_{\rm free}.
\]

\indent{\it Completed parameters.} The incoming radical stays in the
displayed radical, and the width normalization is $M_0=1$.
Hence
\begin{align*}
 A&=A_t-f_1-t_{\rm loc}-L_1-L-5c_{\rm cor},\\
 M&=1-6t_{\rm loc}-f_1-L_1-L-5c_{\rm cor}+T_1+5v+T,\\
 q&=q_0+f_1+v+c_{\rm cor},\qquad m_*=M-q,\\
 \mathcal R_{\rm loc}
 &=-f_0-L_1+T_1-S_1-u_{\rm free}-L+v-4c_{\rm cor}+T-S .
\end{align*}
The one-sided allowance of~\cite[(12.3)]{NF3} contains the
displayed radical. Thus
\[
 \Lambda_{\rm in}=A_t-c+q_0+u+B_C-s_0,\qquad
 \Lambda_*=(A-c)+q+u+B_C-s'_0,
\]
and $\Lambda_*-\Lambda_{\rm in}=A-A_t+f_1+v+c_{\rm cor}+f_0+f_1$ as in
the proof of Theorem~\ref{en:variable-rectangle-norm}; $\mathcal R_{\rm loc}$ is unchanged. No displayed radical is
reclassified as an extra coprimality condition.

\indent{\it Homogeneous restoration.} Put $e_z=1-2m-pz$ and
$\mu=\min(c_C,d_D)$. With $e_1=L_1-f_1-4T_1\ge0$ and $e=L-v-4T\ge0$,
\[
 D_f=6w-e_z-(p-1)z_{C,\rm old}-5w_f-5f_1-T_1-5v-T,
\]
\begin{align*}
 \mathcal R_{\rm loc}+\frac{D_f-\mu}6
 ={}&\frac{w_f-\mu}6-\frac56(f_1+v)-\frac{19}6(T_1+T)\\
 &-\frac{p-1}6z_{C,\rm old}-\frac{e_z}6
   -4c_{\rm cor}-S_1-S-e_1-e\le0 .
\end{align*}
So $\mathcal R_{\rm loc}+(D_f-\mu)_+/6\le0$. Lemma~\ref{en:exhaustion} is
stated with the full displayed moving radical and applies on each
returned sum, with the same single mesh excess.

\indent{\it Direct terminal branches.} With $m_*=M-q$ the exact
identity is
\begin{align*}
 \mathcal R_{\rm loc}+3A-M
 ={}&3A_t-4+20t_{\rm loc}+4f_1+4c_{\rm cor}
       -3T_1-16v-3T\\
 &+3m_*+3q_0-S_1-S,
\end{align*}
and $\mathcal R_{\rm loc}+3A-\tfrac72m_*-q$ acquires $\tfrac52q_0$.
The direct bounds of that proof therefore give
\[
 3A_t-4+24W+\tfrac3{100}+3q_0<-\tfrac{19}{40},\qquad
 3A_t-\tfrac72+18W+\tfrac7{200}+\tfrac52q_0<-\tfrac{17}{80}
 \qquad(q_0\le1/200).
\]
Proposition~\ref{tw:prop:additive-terminal} removes the restriction on
$q_0$.

\indent{\it Complementary return.} Proposition~\ref{jdr:return} is stated
for a completed Gauss norm with $M=m+q$ and
$\widetilde q=q+R+E_0$, for an arbitrary displayed radical $q$. Its
returned width $M'=M+J-g-g_2+t_2$ keeps the full moving radical in
the combined width. Its formulas for $J,g,\Delta'$ and the
sparse-character savings do not involve $q_0$ separately.

\indent{\it Second origin.} By the completed parameters and the identity
$\mathcal R_{\rm loc}+A-M-\mu-B_C=A_t-1+4w-\mathcal S$, which does not
contain $q_0$,
\[
 \mathcal O_{\rm total}\le A_t-1+4t_{\rm loc}+O(\sigma+\xi+\theta_N)
 \le A_{\max}+4W-1+o(1)<0 .
\]

\indent{\it Exceptional centered means.} The first sparse saving
$F_1^{\rm loc}$ of that proof contains $\widetilde q/6\ge q_0/6$, which only helps.
The common character, mode and both actual rectangles are retained,
so the bound $A_t-5/6-2t/3+3t_{\rm loc}$ holds, and
\eqref{tw:eq:old-exception} gives a strict margin.

\indent{\it Integration, reflection and coprimality conditions.} Integrate in the
original weighted Fourier measures. For parameters $k$ with $\psi_k$ inducing outside
$\Theta$, reflect the long comparison factor at its conductor
$\ll U^{M_0}=U$; \cite[Lemma~12.6]{NF3} is uniform in the moving
presentation. The reflected exponent is
$t+1-(2m-t)+p(z+w)\le2+2t-4m_-+pW<1$. A fixed extra coprimality condition is expanded
with its coefficients as at the end of the proof of Theorem~\ref{en:variable-rectangle-norm}. Then
$P=P_c+P_{\rm cmp}$ gives the second estimate, without a
sixth-power-free restriction on $k$.

All margins are uniform on the compact parameter set, and the strict
terminal savings absorb the finite support, mesh, derivative and
Fourier losses in the order of choices of that proof.
\end{proof}

\begin{remark}
Theorem~\ref{tw:thm:moving} is not an application of Theorem~\ref{en:variable-rectangle-norm} to a
family outside its stated hypotheses: the preceding proof checks the extra
radical and the change of parameter family. It proves only the old coefficient 4.
Its use for a returned sum, towards a stronger norm, requires the
uniform return estimate of Section~\ref{tw:sec:return}.
\end{remark}

\section{An additive large-sieve terminal estimate}
\label{tw:app:additive}
In this appendix, we prove the additive large sieve for full Gauss
sums, first over $\mathbb Q$ and $\mathbb Q(\sqrt{-3})$
(Lemma~\ref{tw:lem:additive}) and then in the $S$-arithmetic setting
(Proposition~\ref{tw:prop:realization}). We apply it to the terminal
terms of Theorem~\ref{tw:thm:moving} in
Proposition~\ref{tw:prop:additive-terminal} and
Corollary~\ref{tw:cor:full-moving}.

\label{tw:sec:additive}
The next lemma is independent of the zero-free hypothesis and of the
sextic-character moment. Write $F=\mathbb Q$ or
$\mathbb Q(\sqrt{-3})$, $\OO$ for its integer ring, and use a
fixed additive character and fixed lattice normalization. In the
imaginary quadratic case the finite unit multiplicity is fixed.

\begin{lemma}[Full Gauss polynomials]\label{tw:lem:additive}
For moduli $\mathfrak n$ of norm comparable to $N\ge1$, let
$\chi_{\mathfrak n}$ be any characters of the corresponding residue
unit groups, extended by zero at nonunits; primitivity is not required.
Put
\[
 G_{\mathfrak n}(h)=(N\mathfrak n)^{-1/2}
       \sum_{x\bmod\mathfrak n}\chi_{\mathfrak n}(x)
              e_F(hx/n),\qquad
 \Phi(h)=N^{-1/2}\sum_{\mathfrak n}b_{\mathfrak n}G_{\mathfrak n}(h),
\]
with a consistent generator convention. Let $d=1$ or $2$ be the
real dimension, and fix a nonnegative Schwartz function $\Omega$
majorizing the relevant fixed ball. For $H\ge1$ put
$\omega_H(h)=\Omega(h/H^{1/d})$. Then
\begin{equation}\label{tw:eq:additive-ls}
 \sum_h\omega_H(h)|\Phi(h)|^2
 \ll (H+N^2)\frac1N\sum_{\mathfrak n}|b_{\mathfrak n}|^2
           \frac{\varphi(\mathfrak n)}{N\mathfrak n}.
\end{equation}
The implied constant depends on fixed lattices, annular constants and
finitely many weight seminorms. If $b_{\mathfrak n}$ is the
divisor-bounded convolution supported on $\mathfrak s\mid\mathfrak n$,
the energy on the right is $\ll(N\mathfrak s)^{-1}N^\epsilon$ times
its retained coefficient seminorms.
\end{lemma}
\begin{proof}
Expand each full Gauss sum as written. A frequency $x/n$ with
$(x,n)=1$ has reduced denominator $\mathfrak n$, so frequencies
from distinct moduli are distinct modulo the fixed additive dual
lattice. Over $\mathbb Q$ their spacing is $\gg N^{-2}$.
Over the Eisenstein lattice two distinct frequencies differ by a
nonzero lattice element divided by $nm$, modulo the dual lattice;
since $|n|,|m|\asymp N^{1/2}$, their spacing is $\gg N^{-1}$.
Fixed different and additive-character normalizations change only
the constant.

For completeness, the needed separated-frequency inequality follows
from a smooth Poisson majorant. In real dimension $d=1$ or $2$, let
$R=H^{1/d}$, let $\delta_{\rm sep}$ be the above separation, and choose a
fixed Schwartz function $\Omega$ from the statement. The Gram kernel from Poisson summation
is bounded in absolute value by
\[
 C_JR^d\sum_{\varpi\in\Lambda^*}
          (1+R|\phi-\phi'+\varpi|)^{-J}.
\]
Packing the $\delta_{\rm sep}$-separated frequencies in each Euclidean shell
gives a Schur sum $\ll R^d+\delta_{\rm sep}^{-d}$ for $J$ sufficiently large.
The Schur bound, or $2|c_\phi c_{\phi'}|\le
|c_\phi|^2+|c_{\phi'}|^2$, therefore bounds the quadratic form by
$(R^d+\delta_{\rm sep}^{-d})\sum|c_\phi|^2$.
In both dimensions $\delta_{\rm sep}^{-d}\ll N^2$.

The exact frequency coefficient is
$c_{\mathfrak n,x}=N^{-1/2}b_{\mathfrak n}
(N\mathfrak n)^{-1/2}\chi_{\mathfrak n}(x)$, hence
\[
 \sum|c_{\mathfrak n,x}|^2
 =\frac1N\sum_{\mathfrak n}|b_{\mathfrak n}|^2
                       \frac{\varphi(\mathfrak n)}{N\mathfrak n}.
\]
This proves \eqref{tw:eq:additive-ls}. Divisor-bounded coefficients and
the count of multiples of $\mathfrak s$ in a norm annulus give the
last assertion. A finite number of ray components or fixed lattice
translates is handled by a fixed Cauchy factor.
\end{proof}

\begin{proposition}[The $S$-arithmetic additive large sieve]\label{tw:prop:realization}
Let $F\supset\mu_{12}$, $S$, $R=\OO_{F,S}$ and $\Gamma=U_S^6$ be
the data of~\cite{NF3}, so that $S$ contains the archimedean places,
the places above $6$ and the support of the different, and $R$ is
self-dual for the trace character $\psi_S=\prod_{v\in S}\psi_v$ of
$F_S=\prod_{v\in S}F_v$. Let $d=[F:\mathbb Q]$. For exterior generators
$n$ modulo $\Gamma$ with $q_n\asymp N\ge1$ and coefficients $b_n$,
choose characters $\chi_n$ of $(R/nR)^\times$, extended by zero, with
\[
 \chi_n(\gamma)=1,\qquad \chi_{\gamma n}=\chi_n
 \quad(\gamma\in\Gamma),
\]
where the second equality uses $R/\gamma nR=R/nR$. The sextic
characters used here satisfy these conditions. Put
\[
 \mathcal G(n,h)=q_n^{-1/2}\sum_{a\bmod n}\chi_n(a)\psi_S(ha/n),\qquad
 \Phi(h)=N^{-1/2}\sum_nb_n\mathcal G(n,h).
\]
Then, summing over exterior generators $h$ modulo $\Gamma$,
\begin{equation}\label{tw:eq:S-large-sieve}
 \sum_{0<q_h\le H}|\Phi(h)|^2
 \ll(H+N^2)\,\frac1N\sum_n|b_n|^2\frac{\varphi(n)}{q_n},
\end{equation}
for $H\ge1$, with a constant depending on $F,S$ and the fixed annular
constants. The same bound holds with $0\le\omega\le1$ supported in
$q_h\le C_0H$, with dependence also on $C_0$. More generally, if
$|\omega(h)|\le C_A(1+q_h/H)^{-A}$ for some $A>1$, the bound holds
for $\sum_{h\ne0}|\omega(h)|\,|\Phi(h)|^2$, with dependence on $C_A,A$.
\end{proposition}
\begin{proof}
\indent{\it Invariance.} Changing the residue variable gives
\[
 \mathcal G(n,\epsilon h)=\overline{\chi_n(\epsilon)}\mathcal G(n,h)
 \qquad(\epsilon\in U_S).
\]
Thus $\mathcal G(n,\gamma h)=\mathcal G(n,h)$ for $\gamma\in\Gamma$.
Replacing $n$ by $\gamma n$ and $a$ by $\gamma a$ also leaves the sum
unchanged, by the two compatibility conditions. Hence $\Phi$ is a
function on the orbits $h\Gamma$, and $\mathcal G(n,h)$ depends only
on $n\Gamma$. For the sextic characters this is the identity
of~\cite[(3.7)]{NF3}.

\indent{\it Balanced representatives.} By the product formula,
$|y|_S=q_y$ for an exterior generator $y$. The $S$-unit theorem
makes $\log|\Gamma|$ a full lattice in
$\{x\in\mathbb R^S:\sum_vx_v=0\}$. Hence each orbit $y\Gamma$ with
$q_y=T$ contains $y$ with
\[
 |y_v|_v\asymp T^{d_v/d}\ (v\mid\infty),\qquad
 |y_v|_v\asymp1\ (v\in S_f),
\]
where $d_v=[F_v:\mathbb R]$. Choose such representatives for the frequencies and
moduli. Every representative of a frequency then lies in
$\mathcal B_H=\{y:\|y_\infty\|\le c_0H^{1/d},\ y_v\in\mathfrak p_v^{-k}\
(v\in S_f)\}$ for fixed $c_0,k$. Different orbits have different
representatives.

\indent{\it Frequencies.} For $(a,n)=1$ put $\phi=a/n\in F_S/R$ and
$c_{n,a}=N^{-1/2}b_nq_n^{-1/2}\chi_n(a)$. Then
$\Phi(h)=\sum_{n,a}c_{n,a}\psi_S(h\phi)$ and
\[
 \sum_{n,a}|c_{n,a}|^2=\frac1N\sum_n|b_n|^2\frac{\varphi(n)}{q_n}.
\]
If $a/n\equiv a'/n'\pmod R$, then $n\mid an'$ and $n'\mid a'n$, so
$nR=n'R$; writing $n'=\epsilon n$ gives $a'\equiv\epsilon a\pmod n$.
Each frequency class therefore arises from at most $[U_S:\Gamma]$ pairs.
Grouping equal frequencies multiplies the energy by at most this
fixed factor.

\indent{\it Poisson summation.} Let $\Omega_S=\Omega_\infty\otimes
\bigotimes_{v\in S_f}1_{\mathfrak p_v^{-k}}$ with
$\Omega_\infty(y)=e^{\pi c_0^2}\exp(-\pi\|y\|^2/H^{2/d})\ge1$ on the
archimedean part of $\mathcal B_H$. By positivity,
\[
 \sum_{0<q_h\le H}|\Phi(h)|^2\le\sum_{h\in R}\Omega_S(h)|\Phi(h)|^2
 =\sum_{\phi,\phi'}c_\phi\overline{c_{\phi'}}K(\phi-\phi'),
\]
\[
 K(\varsigma)=\sum_{h\in R}\Omega_S(h)\psi_S(h\varsigma)
 =\mathrm{vol}(F_S/R)^{-1}\sum_{\varpi\in R}\widehat\Omega_S(\varpi+\varsigma),
\]
by self-duality of $R$. Here $\widehat\Omega_S=\widehat\Omega_\infty\otimes
\bigotimes_v\mathrm{vol}(\mathfrak p_v^{-k})1_{L_v}$ with fixed compact
open subgroups $L_v$, and
$|\widehat\Omega_\infty(\xi)|\ll H\exp(-\pi H^{2/d}\|\xi\|^2)$.

\indent{\it Separation.} Fix $\phi$ and let
$P_\phi=\{(\phi-\phi'+\varpi)_\infty:(\phi-\phi'+\varpi)_v
\in L_v\ (v\in S_f)\}$. If $\varsigma=\phi-\phi'+\varpi\ne0$ with
$\varsigma_v\in L_v$ for $v\in S_f$, then $nn'\varsigma\in R\setminus\{0\}$.
Hence $|nn'\varsigma|_S\ge1$, so $|\varsigma|_S\ge(q_nq_{n'})^{-1}\gg N^{-2}$.
Since $|\varsigma_v|_v\ll1$ on $S_f$,
\[
 \prod_{v\mid\infty}|\varsigma_v|_v\gg N^{-2},\qquad
 \|\varsigma_\infty\|\gg N^{-2/d}.
\]
The difference of two points of $P_\phi$ has the same form (with
$\phi'=\phi''$ allowed, when it is a nonzero element of $R$ with
$|\cdot|_S\ge1$). So $P_\phi$ is $\delta_{\rm sep}$-separated in
$F_\infty\cong\mathbb R^d$ with $\delta_{\rm sep}\gg N^{-2/d}$, and the map
$(\phi',\varpi)\mapsto\varsigma_\infty$ is injective.

\indent{\it Schur bound.} Counting $\delta_{\rm sep}$-separated points in shells,
\[
 \sum_{\phi'}|K(\phi-\phi')|
 \ll H\sum_{y\in P_\phi}\exp(-\pi H^{2/d}\|y\|^2)
 \ll H+\delta_{\rm sep}^{-d}\ll H+N^2 .
\]
The Schur test, $2|c_\phi c_{\phi'}|\le|c_\phi|^2+|c_{\phi'}|^2$,
gives \eqref{tw:eq:S-large-sieve}. For a smooth weight $0\le\omega\le1$
the same majorant applies. For a rapidly decreasing weight, sum the
bounds for $q_h\le2^jH$ with weights $2^{-Aj}$, $A>1$.
\end{proof}

\begin{remark}
For $F=\mathbb Q$ or $\mathbb Q(\sqrt{-3})$ with $S$ the archimedean
place, the same argument is Lemma~\ref{tw:lem:additive}.

With $\alpha_{\rm t}=A-c$, the coefficient scale written $\alpha$ in the
proof of Theorem~\ref{en:variable-rectangle-norm}, its terminal
polynomial is $U^{-\alpha_{\rm t}/2}\sum_nB(n)\vartheta(n)
1_{s'\mid n}1_{(n,\mathfrak r_*)=1}\mathcal G(n,h)$ with the normalized
$\mathcal G$, so it is $\Phi(h)$ above with $N=U^{\alpha_{\rm t}}$ and
$b_n=B(n)\vartheta(n)1_{s'\mid n}1_{(n,\mathfrak r_*)=1}$. Its energy is
$\ll(N\mathfrak s')^{-1}U^{\epsilon}=U^{-s'_0+\epsilon}$ by the divisor bound.
\end{remark}

\begin{proposition}[Application to the terminal allowances]
\label{tw:prop:additive-terminal}
In the setting of Proposition~\ref{tw:prop:realization}, both direct
terminal branches in the proof of Theorem~\ref{en:variable-rectangle-norm} close for every incoming displayed
radical width $0\le q_0\le1$, under the origin condition
$A_{\max}+4W<1$ of Theorem~\ref{tw:thm:moving}.
\end{proposition}
\begin{proof}
Use the notation of that proof, writing $\alpha_{\rm t}=A-c$ for its $\alpha$; also $u=R+E_0$, $M=m_*+q$ and
$m_{\rm f}=m_*-c+d-u$. The cutoff is
$K_0=2\alpha_{\rm t}-m_{\rm f}$ and the allowance is
\[
 \Lambda_* =\alpha_{\rm t}+q+u+B_C-s'_0.
\]
On a nonempty coefficient support, $\alpha_{\rm t}\ge-\theta_{\rm supp}$,
where $\theta_{\rm supp}=O_{\mathcal F}(1/\log U)$ for the fixed original
factor list $\mathcal F$. Use $N_{\rm add}=\max(1,U^{\alpha_{\rm t}})$ and
$H_{\rm add}=\max(1,U^K)$ as the two scales in
Proposition~\ref{tw:prop:realization}, retaining the normalization
$U^{-\alpha_{\rm t}/2}$. Its ratio to $N_{\rm add}^{-1/2}$ is bounded, and
replacing $\alpha_{\rm t}$ by $(\alpha_{\rm t})_+$ changes the exponent by at most $\theta_{\rm supp}$.
Empty supports contribute zero. As in Lemma~\ref{jtf:raw}, extract
the fixed weight seminorms and height factor before applying the sieve:
the retained frequency cutoff satisfies
$0\le\omega\le1$, $\operatorname{supp}\omega\subset\{0<q_h\ll U^K\}$.
The discarded Fourier tails are estimated before this truncation;
the zero frequency is a separate origin term. With $H$ still denoting
the incoming norm-twist height, the coefficient energy
$U^{-s'_0+\epsilon}$ gives
\[
 \sum_h\omega(h)|\Phi(h)|^2
 \ll U^{\max(K_+,2\alpha_{\rm t})-s'_0+\epsilon}
          \mathfrak S_J(\mathcal W)(1+H)^C.
\]
For a nonempty frequency range, $K_+\le K_0+O(\xi)+O(1/\log U)$.
Subtracting $\Lambda_*$, the two relative exponents before
$\mathcal R_{\rm loc}$ are
\begin{align*}
 K_0-\alpha_{\rm t}-q-u-B_C&=A-M-d-B_C,\\
 \alpha_{\rm t}-q-u-B_C&=A-M+(m_*-c-u)-B_C.
\end{align*}
The second is at most $A-M+\tau$ if $m_*\le\tau$, and at most
$A-M+\tau-d$ if $m_{\rm f}\le\tau$. In either terminal branch the relative
exponent is at most
\[
 \mathcal R_{\rm loc}+A-M+\tau+O(\xi)+O(1/\log U)
 \le A_t-1+4t_{\rm loc}+\tau+O(\xi)+O(1/\log U).
\]
Choose $\tau$ and $\xi$ below one tenth of the margin in
$1-A_{\max}-4W$, in place of the cutoff $1/100$ of that proof. Both
terminal branches are then strictly negative after the threshold.

Otherwise both global and formal lengths exceed $\tau$,
and Proposition~\ref{jdr:return} applies, since its proof uses the
cutoff $1/100$ only through its positivity. The auxiliary outer-length
replacement keeps its cutoff and allowance identities.
\end{proof}

\begin{corollary}[Full moving-width extension]
\label{tw:cor:full-moving}
Theorem~\ref{tw:thm:moving} holds for $0\le q_0\le1$ and without the
condition $W\le1/25$, in the fixed-field $S$-arithmetic realization,
uniformly in its retained smooth weights and finite components.
\end{corollary}
\begin{proof}
Proposition~\ref{tw:prop:realization} supplies the additive realization,
and Proposition~\ref{tw:prop:additive-terminal} closes the two terminal
branches using only $A_{\max}+4W<1$. In the proof of
Theorem~\ref{tw:thm:moving}, as in the proof of Theorem~\ref{en:variable-rectangle-norm},
the conditions $q_0\le1/200$ and $W\le1/25$ enter only through the two
direct terminal bounds
\[
 3A_t-4+24W+\tfrac3{100}+3q_0,\qquad
 3A_t-\tfrac72+18W+\tfrac7{200}+\tfrac52q_0 .
\]
The other steps use $W$ only through
$A_{\max}+4W<1$, $A_{\max}+3W<5/6+2t/3$ and $2+2t-4m_-+pW<1$, and
contain no upper bound on $q_0$ beyond the nonnegative incoming
parameter length.
\end{proof}

\begin{remark}[Arithmetic setting]
Lemma~\ref{tw:lem:additive} is an unconditional statement over
$\mathbb Q$ and the Eisenstein field. The full arithmetic
package is formulated over fields containing $\mu_{12}$; the
Eisenstein field does not contain $\mu_{12}$. Consequently
Corollary~\ref{tw:cor:full-moving} uses the field $F\supset\mu_{12}$ and the compatible
realization checked in Proposition~\ref{tw:prop:realization}. It is not
a claim that Theorem~\ref{nf:main} is proved over $\mathbb Q$ or the
Eisenstein field without the general-field formulation.
\end{remark}

\section{Unbalanced and uncentered variants}\label{tw:app:variants}
In this appendix, we prove the unbalanced and uncentered variants of
Theorem~\ref{tw:thm:moving} and Corollary~\ref{tw:cor:full-moving}, and
deduce the bound~\eqref{tw:eq:returnbound} for returned sums in
Corollary~\ref{tw:cor:return-bound}.

\begin{corollary}[Unbalanced ordinary rectangle]\label{tw:cor:unbalanced}
In Theorem~\ref{tw:thm:moving} and Corollary~\ref{tw:cor:full-moving},
replace $S_{m,1}S_{m,2}$ by $S_{n_1,1}S_{n_2,2}$, where
$n_1+n_2=2m$ and $\min(n_1,n_2)\ge t$. Keep the same comparison
$S_{t,1}S_{2m-t,2}$ at exact equal actual products. The same norm
conclusions hold under the same conditions.
\end{corollary}
\begin{proof}
Every local identity and homogeneous defect involves only $n_1+n_2$,
and the first-origin and coefficient-square counts only the total
product scale. The exceptional centered mean involves only
\[
 \min(n_1,n_2,t,2m-t)\ge t,
\]
so its extraction and volume branches are unchanged. Reflection acts
on the same long comparison factor. No other step uses $n_1=n_2$.
\end{proof}

\begin{proposition}[Uncentered low-total enlarged norm]\label{tw:prop:raw}
Fix $p\in[112/25,9/2]$ and $\beta_*(F)\le(1+p/6)/2$.
Use the moving presentations and whole-product coefficient families of
Theorem~\ref{tw:thm:moving}, now with $0\le q_0\le1$, parameter range
$q_k\ll U^{1-q_0}$ and displayed radical at most $U^{q_0}$.
Let $n_1,n_2\ge0$, $T_{\rm ord}=n_1+n_2\le T_{\max}<1$,
$z\le(1-T_{\rm ord})/p$, $w\le W$, and put
$A_{\max}=T_{\max}+(1-T_{\max})/p+W$.
Assume uniform strict margins in
\[
 A_{\max}+4W<1,\qquad A_{\max}+3W<5/6.
\]
Then the uncentered norm of $S_{n_1,1}S_{n_2,2}Q_0E$ is
$\ll U^{1+\epsilon}$ with the same seminorm and height dependence.
No comparison rectangle, reflection condition, or positive lower
bound on $\min(n_1,n_2)$ is needed. The estimate may include the
original parameters inducing in $\Theta$.
\end{proposition}
\begin{proof}
Apply the first transform and the local decomposition to the raw
whole-product convolution. The origin, the coefficient energy, the
homogeneous restoration and the nonexceptional return are as before,
and Proposition~\ref{tw:prop:additive-terminal} applies without
centering.

For a returned exceptional parameter use the raw-volume branch in the proof of Theorem~\ref{en:variable-rectangle-norm}
instead of a cancelled fixed-character mean. Here $T_1,T$ are the
local principal lengths of Appendix~\ref{tw:app:moving};
$T_{\rm ord}$ denotes the ordinary total. The relative exponent
before the local contribution is at most
$A-5M/6-F_1-F_2$; the sparse-count savings of that proof satisfy
$F_1,F_2\ge-O(\sigma+\xi)-O(1/\log U)$. Direct substitution gives
\begin{align*}
 \mathcal R_{\rm loc}+A-5M/6
 ={}&A_t-5/6+3t_{\rm loc}-f_1/6-7(L_1+L)/6
       -29c_{\rm cor}/6\\
 &+(T_1+T)/6-19v/6-S_1-S\\
 \le{}& A_t-5/6+3t_{\rm loc}.
\end{align*}
The discarded terms are nonpositive, since $T_1+T\le(L_1+L)/4$.
Hence the second condition controls the exceptional terms without
cancellation or a comparison rectangle. The argument starts from the
full positive extension, so the original exceptional parameters are
included.
\end{proof}

\begin{corollary}[A prime-length bound for returned sums]\label{tw:cor:return-bound}
Let $M=m'+q'>0$ be a returned total width with $m',q'\ge0$,
suppose ordinary reflection has
placed two lengths $0\le n_1,n_2\le M/2$, and put
$T_{\rm ord}=n_1+n_2$, $g=M-T_{\rm ord}>0$ and $\gamma=g/M$. For every $0<\alpha<\alpha_{\max}(p)$, the
estimates of Corollary~\ref{tw:cor:full-moving} and
Proposition~\ref{tw:prop:raw} admit any total prime width strictly below
\[
 \Bigl(\frac1p+\alpha\Bigr)g,
\]
with a complete-factor mesh chosen inside the strict margins. The
uncentered conclusion is for parameters whose final inducing character
lies outside $\Theta$; inclusion of exceptional parameters is asserted
only in the range of Proposition~\ref{tw:prop:raw}. The
statements are uniform on compact parameter sets with positive $M$,
$\gamma$ and margins, and retain the moving radical and the
coefficient families of Theorem~\ref{en:variable-rectangle-norm}.
\end{corollary}
\begin{proof}
By Lemma~\ref{en:exhaustion} and the presentation of the returned sum
in~\cite[Section~12.7.3]{NF3}, a returned sum has parameters
$q_{h'}\ll U^{m'}$, a displayed moving radical of norm at most
$U^{q'}$, $M=m'+q'$, centrally normalized annular ordinary factors
with the original finite coefficients, and complete original prime
factors on disjoint ranges. With $U^M$ in place of $U$ this is the
family of Corollary~\ref{tw:cor:full-moving} and
Proposition~\ref{tw:prop:raw}, with $q_0=q'/M\le1$.

Rescale all exponents by $M$. Order the remaining complete prime
factors and let $Q_0$ be a maximal initial segment of width at most
$\gamma/p$; let $Q_W$ be the rest, of width at most $W=\alpha\gamma$ up
to one complete factor. Then $Q_0$ and $Q_W$ have disjoint prime ranges,
the mesh excess lies in the margin, and
\[
 A_{\max}\le1-(\varrho-\alpha)\gamma,\qquad
 A_{\max}+4W\le1-(\varrho-5\alpha)\gamma<1,
\]
since $\alpha<\alpha_{\max}(p)<\varrho/5$.

\indent{\it Centered estimate.} Take $m_-=r=(1-\gamma)/2$. The
exceptional and reflection conditions of Theorem~\ref{tw:thm:moving} read
\[
 t>t_{\rm low}(\gamma)=\frac32\Bigl(\frac16-(\varrho-4\alpha)\gamma\Bigr),\qquad
 t<t_{\rm high}(\gamma)=\frac{1-(2+p\alpha)\gamma}{2}.
\]
For $\gamma<1/2$, the normalized ordinary lengths satisfy
\[
 \min(n_1,n_2)=1-\gamma-\max(n_1,n_2)\ge\frac12-\gamma
 \ge t_{\rm high}(\gamma).
\]
Also $t_{\rm low}(\gamma)<1/4$, since $\varrho-4\alpha>0$.
Thus Corollary~\ref{tw:cor:unbalanced} applies with some
$t\in(\max(t_{\rm low},0),\min(t_{\rm high},1/4))$ if and only if $t_{\rm high}>0$ and $t_{\rm low}<t_{\rm high}$.
With $D_\alpha=4+2p\alpha-6(\varrho-4\alpha)$,
\[
 t_{\rm low}\ge t_{\rm high}\iff D_\alpha\gamma\ge1,
\]
so this holds whenever $\gamma<\gamma_c$, where
\[
 \gamma_c=\frac1{2+p\alpha}\quad(D_\alpha\le0),\qquad
 \gamma_c=\min\Bigl(\frac1{2+p\alpha},\frac1{D_\alpha}\Bigr)\quad(D_\alpha>0).
\]

\indent{\it Uncentered estimate.} Proposition~\ref{tw:prop:raw} applies
whenever
\[
 (\varrho-4\alpha)\gamma>\frac16,\qquad\text{that is,}\qquad
 \gamma>\gamma_r=\frac1{6(\varrho-4\alpha)}.
\]

\indent{\it Coverage.} Since $D_\alpha<6(\varrho-4\alpha)\iff
2+p\alpha<6(\varrho-4\alpha)$,
\[
 \gamma_r<\gamma_c\iff 2+p\alpha<6(\varrho-4\alpha)
 \iff\alpha<\frac{4p-6}{p(p+24)}=\alpha_{\max}(p).
\]
Choose $\gamma_s\in(\gamma_r,\gamma_c)$ and use the centered estimate
for $\gamma\le\gamma_s$ and the uncentered one for $\gamma\ge\gamma_s$.
On each compact range of $\gamma$ all conditions hold with positive
margins, stable under the support and mesh losses. No uniformity is
claimed as $\gamma\to0$.
\end{proof}

\begin{lemma}[The prime-length constant is extremal]\label{tw:lem:alpha-extremal}
Let $\alpha>\alpha_{\max}(p)$. Then there are a relative gap
$\gamma\in(0,1/2)$ and a total prime width strictly below
$(1/p+\alpha)\gamma$ for which, whatever the division of the complete
prime factors into $Q_0$ and $Q_W$, neither the conditions of
Corollary~\ref{tw:cor:unbalanced}, for any $t>0$, nor the exceptional
condition of Proposition~\ref{tw:prop:raw} hold. The failure persists
under small changes of the widths. Thus $\alpha_{\max}(p)$ is the
supremum of the prime-length constants obtained from the centered and
uncentered estimates.
\end{lemma}
\begin{proof}
Choose $\alpha_0\in(\alpha_{\max}(p),\alpha)$ and set
\[
 u=2+p\alpha_0,\qquad v=\varrho-4\alpha_0,\qquad \gamma=1/u\in(0,1/2).
\]
With $t_{\rm low},t_{\rm high}$ of Corollary~\ref{tw:cor:return-bound} at $\alpha_0$ in
place of $\alpha$,
\[
 u-6v=(p+24)(\alpha_0-\alpha_{\max}(p))>0,\qquad
 t_{\rm high}=0,\qquad t_{\rm low}=\frac{u-6v}{4u}>0,\qquad
 v\gamma=\frac vu<\frac16.
\]
In the normalized scale put $z_{\rm tot}=(1/p+\alpha_0)\gamma$ and
$T_{\rm ord}=1-\gamma$. Every division of the complete prime factors
with $z_{\rm base}\le\gamma/p$ has
$W\ge z_{\rm tot}-\gamma/p=\alpha_0\gamma$. Thus even the actual
coefficient length satisfies
\[
 T_{\rm ord}+z_{\rm tot}+3W\ge1-v\gamma>5/6,
\]
so the raw exceptional condition fails. For a centered comparison,
reflection of the long factor would require
\[
 t+1-(T_{\rm ord}-t)+pz_{\rm tot}
 =2t+(2+p\alpha_0)\gamma=1+2t<1,
\]
which is impossible for $t>0$. Moreover, the centered exceptional
condition requires
\[
 t>\frac32\bigl(T_{\rm ord}+z_{\rm tot}+3W-5/6\bigr)
 \ge\frac{u-6v}{4u}>0.
\]
Thus the two centered conditions have a positive separation, and
both obstructions persist for sufficiently small changes of the
widths. The width $(1/p+\alpha_0)g$ lies strictly
below $(1/p+\alpha)g$, proving failure of uniform coverage of that
open range, for every division of the complete prime factors.
\end{proof}

\printauthorcontact
\end{document}